\documentclass[10pt,a4paper]{article}
\newcommand{\Operator}{Wilhelm Klopp}
\newcommand{\AuthorLine}{\Operator}
\newcommand{\Mlast}{1336}   % largest size that is left open
\newcommand{\Mnext}{1337}   % \Mlast + 1
\usepackage[margin=24mm,top=22mm,bottom=22mm,headheight=14pt,headsep=5mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm}
\usepackage{newtxmath}
\usepackage{microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{101010}
\definecolor{charcoal}{HTML}{262626}
\definecolor{slate}{HTML}{474747}
\hypersetup{pdftitle={A finite problem that implies the Chad conjecture},
 pdfauthor={\AuthorLine},linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{6pt plus 1pt}{6pt plus 1pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}{Conjecture}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Yc}{Y^{\mathrm c}}
\newcommand{\mar}{\mathcal D}              % margin H_k-1-2\nu(B)
\newcommand{\ck}{\ensuremath{\,{}^{\dagger}}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\Part}[2]{\par\bigskip\noindent{\Large\bfseries Part #1. #2\par}\pdfbookmark[0]{Part #1. #2}{part#1}\nobreak\vskip9pt\csname @afterheading\endcsname}
\newcommand{\Appendices}{\par\bigskip\noindent{\Large\bfseries Appendices\par}\pdfbookmark[0]{Appendices}{appendices}\nobreak\vskip9pt\csname @afterheading\endcsname}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\begin{document}
\color{ink}\thispagestyle{opening}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{20}{24}\selectfont\bfseries\color[HTML]{111111}A finite problem that implies the Chad conjecture\par}
\vspace{7pt}
{\large\AuthorLine\footnotemark\par}
\endgroup
\footnotetext{AI-generated. Human understanding: none. No human has checked the proofs or programs. The end of Section~\ref{sec:intro} says what was checked by whom.}
\vspace{8pt}
\noindent
\begingroup\small\textbf{Abstract.}
A puck rests at a point on a line. At the times $0,1,\dots,M-1$ it is kicked. The strengths of the kicks are $M$ given positive numbers in random order, and each kick goes to the left or to the right with probability $\frac12$. It was conjectured in~\cite{Chad} that the puck changes sides at most $\frac12(\frac12+\frac13+\dots+\frac1M)$ times on average, whatever the $M$ numbers are. We call this conjecture on random kicks~K. The Chad conjecture is an explicit upper bound for the mean number of real roots of a random polynomial whose coefficients are independent with a common symmetric law without atoms. We show, with computer assistance: A first counterexample to K has at most $\Mlast$ kicks. K implies the Chad conjecture; this does not reduce the Chad conjecture to finitely many degrees. So, to prove~K, it would be enough to settle the sizes up to $\Mlast$. For each size this is a finite computation in principle. The full range remains out of reach, and both conjectures remain open. The proof and the programs were produced by AI systems, and no human has checked them.\par
\endgroup

\section{Introduction}\label{sec:intro}

\step{Random kicks} Let $B$ be a list of $M\ge1$ positive numbers, the \emph{magnitudes}. Put them in uniformly random order and give them independent fair signs. A puck rests at the point $0$ of a line. At the times $0,1,\dots,M-1$ its velocity is changed by the signed magnitudes, one after the other. Between the kicks, and after the last one, it moves with constant velocity. A \emph{passage} is a change of side. Let $\nu(B)$ be the mean number of passages, and let $H_M=1+\frac12+\dots+\frac1M$. We call $M$ the \emph{size} of the list. The following statement is called K in this paper.

\begin{conjecture}[Random kicks]\label{conj:K}
For every list $B$ of $M\ge1$ positive magnitudes $\nu(B)\le\frac12(H_M-1)$.
\end{conjecture}

This is Conjecture~2 of~\cite{Chad}. There is equality if the magnitudes are of very different sizes~\cite[Section~3]{Chad}. The harmonic sum has a classical relative. Erd\H{o}s and Hunt~\cite{EH} showed in 1953 that the partial sums of independent variables with a common continuous symmetric law change their sign \emph{at least} $\frac12(H_M-1)$ times on average. Partial sums are the velocities of the puck. Here we ask for the positions, and for an upper bound. What is known about it is said below under ``Related work''.

\step{Real roots} Let $a_0,\dots,a_n$ be independent with a common symmetric law without atoms, and let $N_n$ be the number of real roots of $a_0+a_1x+\dots+a_nx^n$. The \emph{Chad conjecture}, which is Conjecture~1 of~\cite{Chad}, says that
\[
 \EE N_n\le2\Bigl(\frac12+\frac13+\dots+\frac1{n+1}\Bigr)\qquad(n\ge1).
\]
It follows from Conjecture~\ref{conj:K} for $M=n+1$ kicks. The reason goes back to S\"oze~\cite{S2}. The coefficients of the power series $(a_0+\dots+a_nx^n)/(1-x)^2$ are the positions of a puck that is kicked with $a_0,\dots,a_n$. By Descartes' rule of signs for power series the polynomial has at most as many roots in $(0,1)$ as there are passages. The absolute values of the coefficients are in random order, and the signs are fair. By symmetry the same bound holds on average for $(1,\infty)$, $(-1,0)$ and $(-\infty,-1)$. So $\EE N_n$ is at most four times the bound of Conjecture~\ref{conj:K}. The details are in~\cite[Proposition~9]{Chad}.

\step{The result} We do not know whether Conjecture~\ref{conj:K} is true. We show that it cannot fail for the first time at a size above $\Mlast$.

\begin{theorem}[computer-assisted]\label{thm:main}
If Conjecture~\ref{conj:K} is false, then the smallest $M$ for which it fails is at most $\Mlast$. In other words, if Conjecture~\ref{conj:K} holds for all lists of at most $\Mlast$ magnitudes, then it holds for all lists.
\end{theorem}

We call a counterexample of the smallest possible size a \emph{first} or \emph{smallest} counterexample. So the result is this. A first counterexample to K has at most $\Mlast$ kicks. K implies the Chad conjecture; this does not reduce the Chad conjecture to finitely many degrees.

Beyond $M\le7$~\cite[Section~S7]{Chad}, separate unpublished computations certified K for $8,9,10$. They play no part in this proof. A second program replayed the certificates for $8,9$. For $10$ an exact check covered all $60$ parts of the final tree and an independent replay verified all $10\,726\,413$ nodes. Counting these external results leaves $11$ to $\Mlast$. Section~\ref{sec:finite} gives a finite procedure for each size.

\step{What the theorem does not say} It does not prove Conjecture~\ref{conj:K} or the Chad conjecture, for any size or degree. In particular it does not say that Conjecture~\ref{conj:K} holds for lists of more than $\Mlast$ magnitudes. It says this only under the hypothesis that the conjecture holds for all lists of at most $\Mlast$ magnitudes. The computation over the full remaining range is far out of reach. If the mean $\nu(B)$ is computed term by term, a single list of $25$ magnitudes already needs more than $10^{32}$ terms. Nor does the theorem reduce the Chad conjecture to finitely many \emph{degrees}. We only know that Conjecture~\ref{conj:K} implies the Chad conjecture. If a counterexample to Conjecture~\ref{conj:K} were found, the Chad conjecture could still be true. The number $\Mlast$ has no meaning of its own, and it does not make the computation feasible. It is where our estimates stop, and we do not claim that it is the best that they can give.

\subsection*{Related work}

\step{The order of the bound is known} S\"oze's proof of his theorem on real roots~\cite{S2} already gives the bound $C\log M$ for the mean number of passages, for every list of $M\ge2$ magnitudes, with a constant $C$ that does not depend on the list and that he does not compute. The lists with equality in Conjecture~\ref{conj:K} show that no smaller order is possible. So the order is known, and what is conjectured is the explicit harmonic bound. For the partial sums the theorem of Erd\H{o}s and Hunt~\cite{EH} has an upper side as well: the mean number of changes of sign is at most an explicit sum of the order $\sqrt M$, for the same laws. Siegmund-Schultze and von Weizs\"acker~\cite{SW} give a short proof that a symmetric random walk whose steps are never $0$ changes its sign at the time $n\ge2$ with probability at least $\frac1{2n}$, and they show that this is sharp. Krishnapur and Sarkar~\cite{KS} conjecture a general bound for the probability that one linear form in independent variables with the same law is smaller in absolute value than another one, prove special cases, and name the inequality behind S\"oze's theorem as an example. Do, Nguyen, Phan, Tran and Vu~\cite{DNPTV} prove bounds for the concentration of sums over random permutations, and deduce the order $\log n$ also for the real roots of the derivatives of a random polynomial, under a condition on the coefficients. Dembo, Poonen, Shao and Zeitouni~\cite{DPSZ} report a conjecture of Shepp that $\limsup\EE N_n/\log n$ is at most a universal constant.

\step{Exchangeable steps with fair signs} Three papers use random walks whose steps, as here, are exchangeable and have fair signs. They ask for the probability that the walk stays on one side. Berger and B\'ethencourt~\cite{BB} give a short proof of a theorem of Sparre Andersen for such steps and apply it to integrated random walks and more general processes. Balister, Donderwinkel, Groenland, Johnston and Scott~\cite{BDGJS} count the degree sequences of graphs by means of integrated random walks, and they conjecture that among all ordinary random walks with such steps, all different from $0$, the simple random walk is most likely to stay nonnegative. I\v{l}kovi\v{c} and Yan~\cite{IY} prove this conjecture for every number of steps.

\step{Thresholds, and the method} He and Cheng~\cite{HC} prove the Berry--Esseen inequality with Esseen's constant for all sample sizes $n\ge N$, with an explicit $N>\exp(10^{17})$, which is far out of reach of a computer. There the inequality is proved beyond the threshold. Our theorem is weaker in this respect, because it needs the smaller sizes as a hypothesis. Keller and Klein~\cite{KK} prove Tomaszewski's conjecture on sums with random signs, for any number of terms, by a division into cases, an induction on the number of terms and small computer checks. For interval arithmetic see Rump~\cite{Rump}.

\step{The search} Apart from~\cite{Chad} we found no earlier statement of the harmonic bound for the positions, and we found no earlier reduction of such a statement to finitely many sizes, in a search of 25~December 2026. A search of arXiv and Hexagon was repeated on 1~January 2027. It covered the web, arXiv, MathOverflow, Hexagon and some lists of citing papers. MathSciNet and zbMATH were not searched.

\subsection*{The plan of the proof}

\step{One kick at a time} The proof studies a \emph{smallest counterexample}, that is, a counterexample to Conjecture~\ref{conj:K} of the smallest possible size. We may assume that it is \emph{generic}: its magnitudes are linearly independent over the rational numbers. All lists in this plan are generic. For a list $B$ of $k$ magnitudes let $\mar(B)=H_k-1-2\nu(B)$ be its \emph{margin}. Conjecture~\ref{conj:K} says $\mar(B)\ge0$. Compare the path with the path without the last kick. For $k\ge2$ this gives
\begin{equation}\label{eq:plan1}
 k\,\mar(B)=1-\Theta(B)+\sum_{i\in B}\mar(B\setminus i),
\end{equation}
where $\Theta(B)$ is a sum over $i\in B$ of probabilities (Section~\ref{sec:deletion}). The $i$-th one is the probability of two things: the sum $T$ of the other signed magnitudes is smaller in absolute value than $a_i$, and the sum of the other signed magnitudes with the weights $1,\dots,k-1$ in random order lies between $0$ and $kT$. If $\Theta(B)\le1$ held for all lists, induction would prove the conjecture. But $\Theta(B)$ can exceed $1$. For example, it is $\frac98$ for every generic list that is close enough to $101$, $100$, $99$, $98$, $97$, $96$, as one finds by going through all signs and orders. In a smallest counterexample $B$ all proper nonempty sublists have margin at least $0$. So $\mar(B)<0$ forces $\Theta(B)>1$.

\step{Random times} Replace the weights, divided by $k$, by independent uniform variables on $[0,1]$. Then $\Theta(B)$ becomes a number $F(B)$ that can be studied by analysis. Let $\Yc$ be the sum of all signed magnitudes of $B$ with such weights, and let $a$ be the largest magnitude. Let $q(B)$ be twice the probability that $\Yc$ and the kick $a$ have opposite signs. Let $\rho(B)$ be twice the probability that $\Yc$ and the sum of all signed magnitudes have opposite signs. Put $L(B)=q(B)-\rho(B)$. Part~II shows $L(B)\ge0$. For a function $\Phi$ of lists let $\nabla\Phi(B)=\sum_{i\in B}(\Phi(B)-\Phi(B\setminus i))$. With $C=B\setminus a$ there are two identities, which follow from~\eqref{eq:id1} and~\eqref{eq:id2}:
\begin{equation}\label{eq:plan2}
 \nabla L(B)=1-F(B)-q(C)+J(B),\qquad
 \nabla q(B)=\delta(B)-q(C)+J(B).
\end{equation}
Here $J(B)$ and $\delta(B)$ are explicit means. Put $e(B)=\Theta(B)-F(B)$. This is the error that we make with random times.

\step{A reserve} The error can be positive, and a margin $\ge0$ does not pay for it. So we show more than $\mar\ge0$ for the proper sublists of a smallest counterexample. For lists of $k\ge196$ magnitudes we put
\begin{equation}\label{eq:plan3}
 W_k(B)=\sigma_k\bigl(L(B)-\tau_k\,q(B)\bigr)^+ .
\end{equation}
We call $W_k(B)$ the \emph{reserve} of $B$. The threshold $\tau_k$ is $0.70$ for $k=196$. It decreases slowly and is $0.22$ for all $k\ge2048$. The factor $\sigma_k$ decreases from $1$ to $0.69$. Both are given by an explicit recursion and a short table (Section~\ref{X:sec:schedule}). The list is \emph{active} if $W_k(B)>0$, and \emph{inactive} otherwise.

\step{The induction} Let $B$ be a smallest counterexample with at least $\Mnext$ magnitudes. We claim that $\mar(A)\ge W_k(A)$ for all proper sublists $A$ of $B$ with $k\ge196$ members. The start is simple, because $L\le0.70\,q$ for all lists with at least two members (Lemma~\ref{X:lem:start}). So at the size $196$ no list is active, and the claim is only $\mar(A)\ge0$, which we know. At every other size it is just as trivial for inactive lists. For an active list $A$ of $k\ge197$ magnitudes we show
\begin{equation}\label{eq:plan4}
 \Theta(A)-1+k\,W_k(A)-\sum_{i\in A}W_{k-1}(A\setminus i)\le0 .
\end{equation}
With~\eqref{eq:plan1} and the claim for $k-1$ this gives $\mar(A)\ge W_k(A)$.

\step{Active lists} Let $\tau=\tau_{k-1}$, $\sigma=\sigma_k$ and $U=L-\tau q$. By~\eqref{eq:plan2}, applied to $A$ with $C=A\setminus a$,
\begin{equation}\label{eq:plan5}
 \Theta(A)-1+\sigma\nabla U(A)=e(A)-(1-\sigma)\bigl(1-F(A)\bigr)-\sigma\bigl[(1-\tau)\bigl(q(C)-J(A)\bigr)+\tau\,\delta(A)\bigr].
\end{equation}
The left side of~\eqref{eq:plan4} is at most this number plus the price $\sigma\varkappa_k\,q(A)$ for the lower threshold, where $\varkappa_k$ bounds $k(\tau_{k-1}-\tau_k)$ and is at most $0.26$. So the bracket has to pay for the error and for this price. The proof also uses that $L(A)>\tau_k\,q(A)$, and that the reserves of the sublists are never negative. The error $e(A)$ is bounded row by row, that is, for each $i$ in the sum $\Theta(A)$. If the largest magnitude is large compared with the others, we insert it at a random place into the order of the others. If not, we use Fourier analysis for $k\le2048$, and for longer lists swaps and a concentration bound for sums over random permutations (Theorem~\ref{thm:conc}). The sizes $197\le k\le2048$ are treated in six bands (Proposition~\ref{X:prop:active}). For $k\ge2049$ the numbers $\tau_k$ and $\sigma_k$ no longer change, and one computation covers all sizes (Proposition~\ref{X:prop:hybridone}).

\step{What the programs do} Let $a>b$ be the two largest magnitudes of a list, $D$ the list of the others, and $\norm D$ its Euclidean norm. We bound the left side of~\eqref{eq:plan4} by a mean $\EE\Phi(x)$. Here $x=|S_D|/\norm D$, where $S_D$ is the sum of the signed magnitudes in $D$, and $\Phi$ is an explicit function. (In some ranges of shapes the list $B\setminus a$ takes the place of $D$.) After some estimates it depends only on $x$ and on the \emph{shape} of the list, that is, on the ratios of $a$, $b$ and $\norm D$. We do not know the law of $x$. But there are explicit functions $\Psi$, built from powers and cosines, with $\EE\Psi(x)\le0$ for all lists $D$ that can occur. So it suffices that $\Phi\le\Psi$. A program verifies this inequality on finitely many boxes that cover a bounded region of shapes and of $x$. What lies outside is treated by hand, or it does not occur. Proposition~\ref{X:prop:hybridtwo} and Proposition~\ref{X:prop:last} below are proved in the same way. The programs prove these inequalities with integers and fractions only, and they round to the safe side.

\step{The last size} Let $B$ be a smallest counterexample with $n\ge\Mnext$ magnitudes. If $B$ were active, the induction step would also hold for $B$ and give $\mar(B)\ge W_n(B)>0$. So $B$ is inactive, that is, $L(B)\le\tau_n\,q(B)$. If $n\ge2049$, then $\tau_n=0.22$, and Proposition~\ref{X:prop:hybridtwo} shows $\Theta(B)\le1$ for inactive lists with $\norm D\ge\frac b8$. But a smallest counterexample has $\Theta(B)>1$. If $\Mnext\le n\le2048$, we use the reserve of one sublist, $C=B\setminus a$. Proposition~\ref{X:prop:last} shows
\[
 \Theta(B)-1\le W_{n-1}(C)\le\mar(C) .
\]
The other sublists in~\eqref{eq:plan1} have margin at least $0$. So $\mar(B)\ge0$, a contradiction.

This step is the origin of the bound. The proof of Proposition~\ref{X:prop:last} needs $\tau_{n-1}<0.302$, and the first $k$ with $\tau_k<0.302$ is $k=\Mlast$. So it works from $n=\Mnext$ on.

\step{Two dominant magnitudes} In both cases of the last step we need $\norm D>\frac b8$. If $a$ and $b$ dominate the rest more strongly, then $1-F(B)$ can be tiny, and random times are of no help. Theorem~\ref{WE:thmE} in Part~IV excludes this shape directly for every smallest counterexample with $M\ge112$ magnitudes. Suppose that $\norm D\le\frac b8$. By~\eqref{eq:plan1} the number $\Theta(B)-1$ is greater than $\mar(B\setminus a)+\mar(B\setminus b)$. These two margins are bounded from below by means of the sublists that contain exactly one of $a$ and $b$. In such a sublist one magnitude is at least eight times the norm of the others. Theorem~\ref{WE:oneleader} shows that then $\Theta\le1$, usually with a gain. A direct count bounds $\Theta(B)-1$ from above, and the sum of the gains is larger. The case in which the magnitudes after the third one have a very small sum, compared with the third one, is excluded before. There Theorem~\ref{WE:match} gives $\Theta(B)\le1$ by a matching.

\medskip
Section~\ref{X:sec:induction} contains the induction in full and derives Theorem~\ref{thm:main} from the schedule of the numbers $\tau_k$ and $\sigma_k$, from Theorem~\ref{WE:thmE} and from five more statements. The rest of the proof consists of the proofs of these statements. A reader who wants to see the logic first can read Sections~\ref{X:sec:schedule} and~\ref{X:sec:induction} directly after Section~\ref{sec:times}. All statements whose own proof uses a program for more than comparisons of single numbers are marked \emph{computer-assisted}. A statement that only rests on a marked one need not have the mark. Daggers and Section~\ref{sec:programs} show all places where a program is used.

\subsection*{What was checked, and by whom}

\textbf{No human has checked the proof or the programs.} They were found and written by AI systems (Claude, GPT-6.3 Astra, Gemini 4 Neon), directed by Wilhelm Klopp. Each step of the proof was read by at least two AI systems that had not written it, in the form of the working texts. The last part (Parts~VI and~VII) was read once more as a whole by two AI systems (Claude, Gemini Neon). The readers found one wrong constant ($9\cdot7$ for $27\cdot7$ in a tail bound) and some slips. All were repaired, and none had an effect on the result. After the parts had been merged, the text was read as a whole by two AI systems (new instances of Claude and Gemini Neon). They found no error in the proof, but some sentences about the programs and the plan that were wrong or incomplete, and minor slips in statements and notation. These have been corrected. The two did not derive every calculation again. Two auxiliary moment formulas (N1 and N2 in the working texts, here~\eqref{X:eq:N1raw} and Lemma~\ref{X:lem:spacing}) had been derived again by one reader only; one of the two later readers (Gemini Neon) derived both once more. All programs were run once completely on a fresh copy on a second computer (305 seconds, 25~December 2026), and all passed. Nothing is formalised. The section on related work and the last corrections, which change no step of the proof, were made after these readings.

\section{Notation and known facts}\label{sec:notation}

Lists of magnitudes are finite, and equal magnitudes are allowed unless a list is called generic. We use the same letter for a magnitude and its label. $B\setminus i$ is the list $B$ without the label $i$, and $|B|$ is the number of its labels. We write $y^+=\max(y,0)$, $\sgn0=0$, and $\one[\,\cdot\,]$ for an indicator. A \emph{fair sign} is $\pm1$ with probability $\frac12$ each. For a function $\Phi$ of lists and $|B|\ge2$ put
\begin{equation}\label{eq:nabla}
 \nabla\Phi(B)=\sum_{i\in B}\bigl(\Phi(B)-\Phi(B\setminus i)\bigr).
\end{equation}

\begin{center}\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
$\eps_i$, $a_i$ & fair sign and magnitude of the label $i$ & \\
$S_B$, $\norm B$ & $\sum_{i\in B}\eps_ia_i$ and $(\sum_{i\in B}a_i^2)^{1/2}$ & \\
$\nu(B)$, $\mar(B)$ & mean number of passages, and the margin $H_{|B|}-1-2\nu(B)$ & Section~\ref{sec:deletion}\\
$\Theta_n(B)$ & the row sum for $n$ slots; $\Theta(B)=\Theta_{|B|}(B)$ & \eqref{eq:Theta}\\
$\psi(B)$ & $1-\Theta(B)$ for $|B|\ge2$, and $0$ for $|B|\le1$ & \\
$I_i$ & pivotal probability $\PP(|S_{B\setminus i}|<a_i)$ & Lemma~\ref{lem:signs}\\
$\overline\mar_j$, $\overline\psi_j$ & averages of $\mar$ and $\psi$ over $j$-member sublists & \eqref{eq:average}\\
\midrule
$U_i$, $V_i$ & independent uniform variables on $[-1,1]$ and on $[0,1]$ & \\
$Z_B$, $f_B$, $G_B(t)$ & $\sum_{i\in B}a_iU_i$, its density, and $\PP(|Z_B|<t)$ & Section~\ref{sec:uniform}\\
$\Yc_B$ & $\sum_{i\in B}\eps_ia_iV_i$ & Section~\ref{sec:times}\\
$F(B)$ & the row sum for random times & \eqref{eq:F}\\
$L(B)$ & $\EE(\sgn S_B-\eps_a)\sgn\Yc_B$, where $a$ is the largest magnitude & \eqref{eq:L}\\
$q(B)$ & $\EE\min(1,|Z_{B\setminus a}|/a)$ & \eqref{eq:q}\\
$\rho(B)$ & $\PP(|Z_B|>|S_B|)$ & \eqref{eq:rho}\\
$\delta(B)$ & the deficit $1-4\,\EE|S_B|f_B(S_B)$ & \eqref{eq:delta}\\
$g(t)$, $g_0$ & $g_0e^{-3t^2/2}$, the normal density of variance $\frac13$; $g_0=\sqrt{3/(2\pi)}$ & \\
\midrule
$m$, $n$ & number of entries and of slots in a row, $n=m+1$; in Parts~VI and~VII $n$ is the number of kicks & Part III\\
$X_1,\dots,X_m$ & given numbers in uniformly random order & \\
$T$, $d$ & sum and Euclidean norm of the entries of a row (in Theorem~\ref{thm:conc} $d$ is the centred norm) & \\
$Y$, $\Yc$ & the sum of a row with weights $r_i/n$ and with weights $V_i$ & \eqref{eq:XY}\\
$e(B)$ & the error $\Theta(B)-F(B)$ & Part V\\
$W_k(B)$, $\tau_k$, $\sigma_k$ & the reserve of a list of $k$ magnitudes, its threshold and its factor & \eqref{X:eq:tau}\\
\bottomrule
\end{tabular}
\end{center}
Other letters, such as $u$, $v$, $s$, $t$, $b$, $q$, $w$, $A$, $J$, $K$, $Q$ and $R$, are explained where they are used, and they are used again with other meanings in other sections. In particular $q$ without an argument is never $q(B)$, $J$ without an argument is never the number $J(B)$ of~\eqref{eq:J}, and the weighted sum $W_i$ in~\eqref{eq:Theta} has nothing to do with the reserve $W_k(B)$. The letter $g$ also denotes Lipschitz functions in Section~\ref{W3:sec:hinge}, a constant in Section~\ref{W3:sec:small} and a magnitude in Section~\ref{WE:sec:two}. The letters $\sigma$, $\tau$ and $\kappa$ have several meanings, too. Besides the factor $\sigma_k$ and the threshold $\tau_k$, $\sigma$ is a norm or the root of a variance, and $\tau$ is a sum of weights, a fraction or a ratio. The letter $\kappa$ is the density $f_B(0)$ or, mostly with an index, a constant. The number $\rho(B)$ always has the same meaning, and $\rho^{\mathrm d}$ in~\eqref{WE:eq:rhod} is its analogue for integer times. The letters of Parts~VI and~VII are listed in Section~\ref{X:sec:toollist}.

\step{Daggers} A dagger\ck{} marks a comparison of explicit numbers that is also checked by a program in rational arithmetic (Section~\ref{sec:programs}). Most of these comparisons can be checked with a pocket calculator.

\step{Known facts} We use the following. (1)~\emph{Ball's theorem}~\cite{Ball}: the density of $Z_B$ is at most $1/(\sqrt2\,\norm B)$. A proof for this normalization is given in Lemma~\ref{lem:ball}. (2)~Convolutions of log-concave functions are log-concave~\cite{Prekopa}. (3)~\emph{Spitzer's identity}~\cite{Spitzer} for the mean of the maximum of partial sums. A proof is given in Lemma~\ref{lem:spitzer}. (4)~The variance formula for permutations: if $X_1,\dots,X_m$ are given numbers $x_1,\dots,x_m$ in random order, $m\ge2$, and $c_1,\dots,c_m$ are real, then with the means $\overline x$ and $\overline c$
\begin{equation}\label{eq:permvar}
 \Var\sum_jc_jX_j=\frac1{m-1}\sum_j(c_j-\overline c)^2\sum_j(x_j-\overline x)^2 .
\end{equation}
Indeed the $X_j$ have the variance $\frac1m\sum(x_j-\overline x)^2$, and the covariance of any two of them is $-\frac1{m-1}$ times this, because their sum is constant.

%------------------------------------------------------------------ PART I
\Part{I}{Kicks at integer times}

\section{One kick at a time}\label{sec:deletion}

\step{Paths} Let $B$ be a list of $k\ge1$ magnitudes, let the order of the kicks and the signs be given, and let $x(t)$ be the position at time $t$. The number of passages is the largest $r$ for which there are times $t_0<t_1<\dots<t_r$ with $x(t_{j-1})\,x(t_j)<0$ for $1\le j\le r$. Since $x$ is linear between integer times and after the last kick, this is the number of sign changes in the sequence of the positions at the times $1,2,\dots,k$ and the final velocity, after zeros are deleted.

\step{Generic lists} We call a list \emph{generic} if its members are linearly independent over the rational numbers. Then they are different, and a linear form in them with rational coefficients vanishes only if all coefficients are $0$. Sublists and multiples of generic lists are generic. The lists of $k$ magnitudes that are not generic lie in countably many hyperplanes of $\mathbb R^k$. So the generic ones are dense. For given order and signs the number of passages is a lower semicontinuous function of the magnitudes, because each strict inequality $x(t_{j-1})\,x(t_j)<0$ survives a small perturbation. Therefore the finite average $\nu(B)$ is lower semicontinuous too. If $\nu(B)>\frac12(H_k-1)$ for some list, then this also holds for a generic list of the same size. \emph{So it suffices to prove Conjecture~\textup{\ref{conj:K}} for generic lists.} For such lists there are no ties in the comparisons below.

\step{Rows} Let $B$ be generic with $k\ge2$ members, and let $n\ge k$ be an integer, the number of \emph{slots}. For $i\in B$ let $(r_j)_{j\in B\setminus i}$ be a uniformly random injection of $B\setminus i$ into $\{1,\dots,n-1\}$, independent of the signs. We call $r_j$ the \emph{age} of the kick $j$. Put
\begin{equation}\label{eq:Theta}
 \Theta_n(B)=\sum_{i\in B}\PP\Bigl(|S_{B\setminus i}|<a_i,\ 0<\frac{W_i}{S_{B\setminus i}}<n\Bigr),\qquad W_i=\sum_{j\in B\setminus i}r_j\eps_ja_j ,
\end{equation}
and $\Theta(B)=\Theta_k(B)$. The $i$-th term is called the \emph{row} of $i$. We say that $i$ is \emph{pivotal} if $|S_{B\setminus i}|<a_i$, and the second condition is called the \emph{age test}. The condition does not involve the sign $\eps_i$. We may also add $n-k$ blank labels with magnitude $0$ and let all $n-1$ labels other than $i$ have the ages $1,\dots,n-1$ in random order. This does not change the law of the ages of the labels in $B\setminus i$. If $k=2$, say $B=\{a,b\}$ with $a>b$, then only $a$ is pivotal, and it always passes the age test. So
\begin{equation}\label{eq:pair}
 \Theta_n(\{a,b\})=1 .
\end{equation}

\begin{proposition}[Deletion]\label{prop:deletion}
For a generic list $B$ of $k\ge2$ magnitudes $\nabla(2\nu)(B)=\Theta(B)$. Hence $\nabla\mar(B)=1-\Theta(B)$ for the margin $\mar(B)=H_k-1-2\nu(B)$, that is,
\begin{equation}\label{eq:recursion}
 \mar(B)=\frac1k\sum_{i\in B}\mar(B\setminus i)+\frac{1-\Theta(B)}k .
\end{equation}
\end{proposition}

\begin{proof}
Let kick $i$ be the last one. It comes at time $k-1$. The other kicks came at the times $0,\dots,k-2$ in random order. At time $k-1$ they contribute to the position with weights that are the numbers $1,\dots,k-1$ in random order. So the position at time $k-1$ is $W_i$ with $n=k$, and it is not $0$. Compare the path with the path without the kick $i$. Both agree up to time $k-1$. Afterwards they are straight, with the velocities $S_B$ and $S_{B\setminus i}$. These are not $0$. A straight path that starts at $y\ne0$ with velocity $w\ne0$ has $\frac12(1-\sgn y\sgn w)$ passages. So the difference of the numbers of passages, with $i$ minus without $i$, is $\frac12(\sgn S_{B\setminus i}-\sgn S_B)\sgn W_i$. The path without $i$ is the path of a random order of $B\setminus i$. The last kick is uniformly random in $B$, so
\[
 \nabla(2\nu)(B)=\sum_{i\in B}\EE\bigl[(\sgn S_{B\setminus i}-\sgn S_B)\sgn W_i\bigr].
\]
Fix $i$ and all signs except $\eps_i$, and let $T=S_{B\setminus i}$. If $|T|>a_i$, then $S_B$ has the sign of $T$. If $|T|<a_i$, then $\sgn S_B=\eps_i$ has mean $0$. So the conditional mean of the first factor is $\sgn(T)\one[|T|<a_i]$. The ages $k-r_j$ have the same law as the ages $r_j$, and they replace $W_i$ by $kT-W_i$. So $\EE\sgn T\sgn W_i$, for fixed $T$, is the mean of $\frac12\bigl(\sgn\frac{W_i}T+\sgn(k-\frac{W_i}T)\bigr)$. This is $1$ if $0<W_i/T<k$ and $0$ otherwise. The values $0$ and $k$ do not occur, since $W_i$ and $W_i-kT$ are linear forms with nonzero integer coefficients. This proves the first claim. The second one follows from $\nabla H_k=k(H_k-H_{k-1})=1$.
\end{proof}

\section{Signs}\label{sec:signs}

\begin{lemma}[Pivotal probabilities]\label{lem:signs}
Let $B$ be a list of $k\ge1$ magnitudes, and let $c$ be a real number such that $c+S_B\ne0$ for all signs. Put $I_i=\PP(|c+S_{B\setminus i}|<a_i)$. Then
\begin{equation}\label{eq:pivotal}
 I_i=\EE\,\eps_i\sgn(c+S_B),\qquad\sum_iI_i^2\le1,\qquad\sum_iI_i\le\sqrt k,\qquad\sum_ia_iI_i=\EE\,S_B\sgn(c+S_B).
\end{equation}
For $c=0$ the last number is $\EE|S_B|$.
\end{lemma}

\begin{proof}
Fix the signs other than $\eps_i$ and let $T=c+S_{B\setminus i}$. By assumption $|T|\ne a_i$. If $|T|>a_i$, then $\sgn(T+\eps_ia_i)=\sgn T$, and the mean of $\eps_i\sgn(T+\eps_ia_i)$ over $\eps_i$ is $0$. If $|T|<a_i$, it is $1$. This is the first claim. The $\eps_i$ are orthonormal in $L^2$, and $\sgn(c+S_B)$ has norm $1$. So Bessel's inequality gives the second claim and the Cauchy--Schwarz inequality the third one. The last claim follows by linearity.
\end{proof}

\begin{lemma}[Moments of the signed sum]\label{lem:moments}
For every nonempty list $B$ with norm $\sigma=\norm B$
\begin{equation}\label{eq:signmoments}
 \EE S_B^2=\sigma^2,\qquad\EE S_B^4=3\sigma^4-2\sum_{i\in B}a_i^4\le3\sigma^4,\qquad\frac\sigma{\sqrt2}\le\EE|S_B|\le\sigma .
\end{equation}
\end{lemma}

\begin{proof}
The first identity is clear, and it gives $\EE|S_B|\le\sigma$. We have $\EE S_B^4=\sum a_i^4+3\sum_{i\ne j}a_i^2a_j^2$, which is the second identity. For the lower bound let $\mu=\EE|S_B|$. The products $\eps_A=\prod_{i\in A}\eps_i$, $A\subseteq B$, are an orthonormal basis of the functions of the signs. Let $|S_B|=\sum_Ah_A\eps_A$. Then $h_\varnothing=\mu$, and $h_A=0$ if $|A|$ is odd, because $|S_B|$ does not change if all signs change. The half difference $\Delta_i=\frac12\bigl(|S_{B\setminus i}+a_i|-|S_{B\setminus i}-a_i|\bigr)$ is $\sum_{A\ni i}h_A\eps_{A\setminus i}$. So
\[
 \sum_i\EE\Delta_i^2=\sum_A|A|\,h_A^2\ge2\sum_{A\ne\varnothing}h_A^2=2(\sigma^2-\mu^2).
\]
On the other hand $|\Delta_i|\le a_i$, so the left side is at most $\sigma^2$. Hence $\mu^2\ge\frac12\sigma^2$.
\end{proof}

\begin{lemma}[The two largest magnitudes]\label{lem:toptwo}
Let $B$ be a generic list with at least two members, $a>b$ its two largest members, and $D=B\setminus\{a,b\}$. Then the pivotal probabilities of $a$ and $b$ have the sum $\PP(|S_D|<a+b)\le1$. In particular, for every $n\ge|B|$, the rows of $a$ and $b$ contribute together at most $1$ to $\Theta_n(B)$.
\end{lemma}

\begin{proof}
Fix the signs in $D$, and let $x=|S_D|$. In the row of $a$ the number $|S_{B\setminus a}|$ is $b+x$ or $|b-x|$ with probability $\frac12$ each. It is less than $a$ if $x<a-b$, respectively if $x<a+b$. In the row of $b$ the number $|S_{B\setminus b}|$ is $a+x$, which is never less than $b$, or $|a-x|$, which is less than $b$ if $a-b<x<a+b$. So the two conditional probabilities add up to $\frac12+\frac12$ if $x<a-b$, to $\frac12+\frac12$ if $a-b<x<a+b$, and to $0$ if $x>a+b$.
\end{proof}

\section{The smallest counterexample}\label{sec:minimal}

\step{Averages over sublists} Let $B$ be a generic list of $M\ge2$ magnitudes. For $1\le j\le M$ let $\overline\mar_j(B)$ and $\overline\psi_j(B)$ be the averages of $\mar$ and of $\psi$ over all sublists of $B$ with $j$ members. Here $\psi(A)=1-\Theta(A)$ for $|A|\ge2$ and $\psi(A)=0$ for $|A|\le1$. If we remove from a uniformly random $j$-member sublist a uniformly random member, we get a uniformly random sublist with $j-1$ members. The margin of a singleton is $0$. So~\eqref{eq:recursion} gives
\begin{equation}\label{eq:average}
 \overline\mar_1=0,\qquad\overline\mar_j-\overline\mar_{j-1}=\frac{\overline\psi_j}j\quad(2\le j\le M),\qquad\mar(B)=\sum_{j=2}^M\frac{\overline\psi_j(B)}j .
\end{equation}

\begin{lemma}[Smallest counterexample]\label{lem:smallest}
Suppose that Conjecture~\textup{\ref{conj:K}} is false, and let $M$ be the least size for which it fails. Then $M\ge2$, and there is a generic list $B$ of $M$ magnitudes with $\mar(B)<0$. We call such a list a \emph{smallest counterexample}. All its proper nonempty sublists have margin at least $0$, and
\begin{equation}\label{eq:smallest}
 \sum_{j=2}^M\frac{\overline\psi_j(B)}j<0,\qquad\Theta(B)>1 .
\end{equation}
\end{lemma}

\begin{proof}
For $M=1$ there is no passage, and $H_1-1=0$. So $M\ge2$. By Section~\ref{sec:deletion} the conjecture also fails for a generic list $B$ of $M$ magnitudes, that is, $\mar(B)<0$. Smaller lists have margin at least $0$, because $M$ is minimal. The first inequality in~\eqref{eq:smallest} is~\eqref{eq:average}. In~\eqref{eq:recursion} the margins on the right side are at least $0$. So $1-\Theta(B)\le M\mar(B)<0$.
\end{proof}

\begin{proposition}[Sublists that avoid given labels]\label{prop:avoid}
Let $B$ be a generic list of $M\ge2$ magnitudes, let $1\le h\le M$, let $h$ of its labels be specified, and let $C$ be the list of the other $m=M-h$ labels. The contribution to the sum $\sum_{j=2}^M\overline\psi_j(B)/j$ of all sublists that contain none of the specified labels is
\begin{equation}\label{eq:avoid}
 \sum_{j=2}^m\omega_j\frac{\overline\psi_j(C)}j,\qquad\omega_j=\binom mj\Big/\binom Mj,\qquad\frac{\omega_{j+1}}{\omega_j}=\frac{m-j}{M-j}<1\quad(1\le j<m).
\end{equation}
It is $0$ for $m\le1$. If $\overline\mar_j(C)\ge0$ for $1\le j\le m$, it is not negative. In particular this holds if $B$ is a smallest counterexample.
\end{proposition}

\begin{proof}
A uniformly random sublist of $B$ with $j$ members avoids the $h$ labels with probability $\omega_j$, and then it is a uniformly random $j$-member sublist of $C$. This is the first formula. We have $\binom m{j+1}=\frac{m-j}{j+1}\binom mj$ and $\binom M{j+1}=\frac{M-j}{j+1}\binom Mj$. This gives the ratio. For $m\ge2$ use~\eqref{eq:average} for $C$ and sum by parts:
\[
 \sum_{j=2}^m\omega_j\bigl(\overline\mar_j(C)-\overline\mar_{j-1}(C)\bigr)=\omega_m\overline\mar_m(C)+\sum_{j=2}^{m-1}(\omega_j-\omega_{j+1})\,\overline\mar_j(C)\ge0.
\]
The term with $\overline\mar_1(C)=0$ was left out. If $B$ is a smallest counterexample, all nonempty sublists of $C$ are proper sublists of $B$ and have margin at least $0$.
\end{proof}

%------------------------------------------------------------------ PART II
\Part{II}{Random times}

\section{Sums of uniform variables}\label{sec:uniform}

For a list $B$ let $Z_B=\sum_{i\in B}a_iU_i$ with independent $U_i$, uniform on $[-1,1]$, and $Z_\varnothing=0$. If $B$ is not empty, let $f_B$ be the density of $Z_B$. It is even and does not increase on $[0,\infty)$, since a convolution with a uniform density on $[-a,a]$ preserves these two properties. For at least two summands it is continuous. We call $f_B(0)$ the \emph{height}. If $a\in B$ then $f_B\le\frac1{2a}$. Let $G_B(t)=\PP(|Z_B|<t)$ for $t\ge0$. Write $\sinc y=\frac{\sin y}y$, $\sinc0=1$. This is the characteristic function of $U_i$.

\subsection*{Random flights and moments}

\begin{lemma}[Random flight]\label{lem:flight}
Let $B$ be a nonempty list with norm $\sigma$. There is a random variable $R_B$ with $R_B>0$ almost surely and $\EE R_B^2=\sigma^2$ such that, conditionally on $R_B$, $Z_B$ is uniform on $[-R_B,R_B]$. Hence $G_B(t)=\EE\min(1,t/R_B)$ for $t>0$ and $\EE|Z_B|=\frac12\EE R_B$. Moreover
\begin{equation}\label{eq:Zmoments}
 0.46\,\sigma\le\EE|Z_B|\le\tfrac12\sigma,\qquad\EE Z_B^2=\tfrac13\sigma^2,\qquad\EE Z_B^4=\tfrac13\sigma^4-\tfrac2{15}\sum_{i\in B}a_i^4\le\tfrac13\sigma^4 .
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathbf e_i$ be independent random vectors, uniform on the unit sphere of $\mathbb R^3$. The area of a zone of the sphere is proportional to its height. So the first coordinate of $\mathbf e_i$ is uniform on $[-1,1]$, and $Z_B$ has the law of the first coordinate of the vector $\sum a_i\mathbf e_i$. The law of this vector is invariant under rotations. Let $R_B$ be its length. Since $B$ is not empty and no point has positive probability for a single $a_i\mathbf e_i$, we have $R_B>0$ almost surely. Moreover $\EE R_B^2=\sum a_i^2$, and given $R_B$ the first coordinate is uniform on $[-R_B,R_B]$. So $\EE|Z_B|=\frac12\EE R_B\le\frac12\sigma$. The second and the fourth moment follow from $\EE U_i^2=\frac13$ and $\EE U_i^4=\frac15$.

It remains to prove the lower bound. Let $y\in\mathbb R^3$ with $|y|=r>0$, let $w>0$, and let $\mathbf e$ be uniform on the unit sphere. Integration over the angle gives
\[
 \EE|y+w\mathbf e|=\frac12\int_{-1}^1\sqrt{r^2+w^2+2rwt}\,dt=\begin{cases}r+\frac{w^2}{3r}&(w\le r),\\[1pt] w+\frac{r^2}{3w}&(w\ge r).\end{cases}
\]
This is a concave function of $w^2$. It is linear for $w\le r$. For $w>r$ its second derivative with respect to $w^2$ is $\frac{r^2-w^2}{4w^5}\le0$, and at $w=r$ its derivative is $\frac1{3r}$ from both sides. For $r=0$ it is $w$, which is concave in $w^2$ too. Now replace the steps $a_i\mathbf e_i$ one after the other by $R_i\mathbf e_i$, where $R_i\ge0$ is independent of $\mathbf e_i$, $\EE R_i^2=a_i^2$, and $R_i\mathbf e_i$ is a centred normal vector in $\mathbb R^3$ with a multiple of the unit matrix as covariance. By Jensen's inequality no replacement increases the mean length. At the end the first coordinate is normal with mean $0$ and variance $\frac{\sigma^2}3$. So $\EE|Z_B|\ge\sigma\sqrt{2/(3\pi)}>0.46\,\sigma\ck$.
\end{proof}

\subsection*{Ball's theorem}

\begin{lemma}[Ball~\cite{Ball}]\label{lem:ball}
$f_B\le\dfrac1{\sqrt2\,\norm B}$ for every nonempty list $B$. If $\ell_1,\dots,\ell_m\ge0$ are not all $0$ and the $V_i$ are independent and uniform on $[0,1]$, then $\sum\ell_iV_i$ has a density of at most $\sqrt2\,(\sum\ell_i^2)^{-1/2}$. The same holds with arbitrary signs of the $\ell_i$.
\end{lemma}

\begin{proof}
The second and the third statement follow from the first one, because $\ell V_i$ has the law of $\frac12\ell+\frac12\ell U_i$. For the first one let $\norm B=1$. If $a_i\ge\frac1{\sqrt2}$ for some $i$, then $f_B\le\frac1{2a_i}\le\frac1{\sqrt2}$. Otherwise put $p_i=a_i^{-2}>2$. Then $\sum\frac1{p_i}=1$, and there are at least three summands. Let $I(p)=\int_0^\infty|\sinc t|^p\,dt$. Fourier inversion and H\"older's inequality give
\[
 f_B\le\frac1\pi\int_0^\infty\prod_i|\sinc(a_it)|\,dt\le\frac1\pi\prod_i\Bigl(\int_0^\infty|\sinc(a_it)|^{p_i}dt\Bigr)^{1/p_i}=\prod_i\Bigl(\frac{\sqrt{p_i}}\pi I(p_i)\Bigr)^{1/p_i}.
\]
So it suffices to show that $\sqrt p\,I(p)\le\pi/\sqrt2$ for all real $p\ge2$.

\step{The values at $2$, $3$ and $4$} Fourier inversion at $0$ for the sum of two, three and four variables $U_i$ gives $\int_0^\infty\sinc^jt\,dt=\pi h_j$, where $h_j$ is the value at $0$ of the density of $U_1+\dots+U_j$. For $j=2$ this density is $\frac14(2-|z|)^+$. Its mean over $[-1,1]$ is $h_3$, and the integral of its square is $h_4$. So $h_2=\frac12$, $h_3=\frac38$, $h_4=\frac13$. Hence $I(2)=\frac\pi2$ and $I(4)=\frac\pi3$. Let $N$ be the integral of $|\sinc t|^3$ over the set where $\sinc t<0$. Then $I(3)=\frac{3\pi}8+2N$. The set consists of the intervals $((2j+1)\pi,(2j+2)\pi)$, $j\ge0$. Divide $[\pi,2\pi]$ into four equal parts. The integral of $|\sin t|^3$ over the first and over the last part is $\frac23-\frac{5\sqrt2}{12}<0.078\ck$, and over each of the two others it is $\frac{5\sqrt2}{12}<0.59\ck$. Bound $t^{-3}$ on each part by its value at the left end. On the intervals with $j\ge1$ do the same without a division. There the integral of $|\sin t|^3$ is $\frac43$, and $\sum_{j\ge1}(2j+1)^{-3}\le\frac1{27}+\int_1^\infty(2z+1)^{-3}dz=\frac1{27}+\frac1{36}$. So
\begin{equation}\label{eq:I3}
\begin{gathered}
 N\le\pi^{-3}\Bigl[0.078\bigl(1+(\tfrac47)^3\bigr)+0.59\bigl((\tfrac45)^3+(\tfrac23)^3\bigr)+\tfrac43\bigl(\tfrac1{27}+\tfrac1{36}\bigr)\Bigr],\\
 \frac{I(3)}{I(2)}=\frac34+\frac{4N}\pi<0.778\ck<e^{-1/4}\ck,\qquad\frac{I(4)}{I(2)}=\frac23 .
\end{gathered}
\end{equation}

\step{$2\le p\le3$} By H\"older's inequality $\log I$ is convex. So $I(p)/I(2)\le(I(3)/I(2))^{p-2}\le e^{-(p-2)/4}\le\sqrt{2/p}$, because $\log\frac p2\le\frac{p-2}2$. This says $\sqrt p\,I(p)\le\sqrt2\,I(2)=\pi/\sqrt2$.

\step{$3\le p\le4$} We have $\frac23<0.778\,e^{-1/8}\ck$. So convexity between $3$ and $4$ gives $I(p)/I(2)\le0.778\,e^{-(p-3)/8}$. Moreover $\sqrt{p/3}\le e^{(p-3)/6}$ and $e^{1/24}\le\frac{24}{23}$. Hence
\[
 \frac{I(p)}{I(2)}\sqrt{\frac p2}\le0.778\sqrt{\tfrac32}\;e^{(p-3)/24}\le0.778\sqrt{\tfrac32}\cdot\tfrac{24}{23}<1\ck .
\]

\step{$p\ge4$} For $0\le t\le\pi$ the product formula of the sine gives
\begin{equation}\label{eq:sincgauss}
 0\le\sinc t=\prod_{j\ge1}\Bigl(1-\frac{t^2}{j^2\pi^2}\Bigr)\le\exp\Bigl(-\sum_{j\ge1}\frac{t^2}{j^2\pi^2}\Bigr)=e^{-t^2/6} .
\end{equation}
For $t\ge\pi$ use $|\sinc t|\le\frac1t$. So
\[
 \frac{\sqrt p}\pi I(p)\le\frac{\sqrt p}\pi\Bigl(\frac12\sqrt{\frac{6\pi}p}+\frac{\pi^{1-p}}{p-1}\Bigr)=\sqrt{\frac3{2\pi}}+\frac{\sqrt p}{(p-1)\pi^p}\le0.691+\frac2{3\pi^4}<\frac1{\sqrt2}\ck. \qedhere
\]
\end{proof}

We often use the consequence, for $a\in B$ and $C=B\setminus a$,
\begin{equation}\label{eq:heights}
 f_B(0)\le\min\Bigl(\frac1{2a},\frac1{\sqrt2\,\norm B}\Bigr),\qquad G_C(a)=\PP(|Z_C|<a)=2a\,f_B(0).
\end{equation}
The second formula is the convolution of $f_C$ with the density of $aU$, evaluated at $0$. It holds for $C\ne\varnothing$.

\subsection*{Comparison with the normal law}

Let $\mathcal G$ be a normal variable with mean $0$ and variance $\frac13$. Its density is $g(t)=g_0e^{-3t^2/2}$ with $g_0=\sqrt{3/(2\pi)}<0.691\ck$, and its characteristic function is $e^{-t^2/6}$.

\begin{lemma}[computer-assisted]\label{lem:charfct}
Let $B$ be a list with $\norm B=1$ and all $a_i\le b\le1$. Put $\varphi(t)=\prod_{i\in B}\sinc(a_it)$. Then
\begin{align}
 0\le e^{-t^2/6}-\varphi(t)&\le b^2e^{-t^2/6}\Bigl(\frac{t^4}{180}+\frac{b^2t^6}{1800}\Bigr)&&(0\le t\le\pi/b),\label{eq:phi1}\\
 |\varphi(t)|&\le(bt)^{-1/b^2}&&(t\ge\pi/b).\label{eq:phi2}
\end{align}
\end{lemma}

\begin{proof}
For~\eqref{eq:phi1} we first show for $0\le y\le\pi$
\begin{equation}\label{eq:sincfine}
 0\le1-e^{y^2/6}\sinc y\le\frac{y^4}{180}+\frac{y^6}{1800}.
\end{equation}
The left inequality is~\eqref{eq:sincgauss}. For the right one let $z=y^2\in[0,\pi^2]\subset[0,10]$, and let $E_8(z)$ and $S_8(z)$ be the sums of the first eight terms of the power series of $e^{z/6}$ and of $\frac{\sin\sqrt z}{\sqrt z}$. The terms of the second series that are left out alternate, begin with a positive one and decrease in absolute value for $z\le10$. So $\sinc y\ge S_8$. With $\sinc y\ge0$ and $e^{z/6}\ge E_8>0$ we get $e^{z/6}\sinc y\ge E_8\sinc y\ge E_8S_8$. The polynomial $E_8S_8-1+\frac{z^2}{180}+\frac{z^3}{1800}$ is divisible by $z^3$. Write the quotient $\sum_{j\le n}p_jz^j$ in the Bernstein basis of degree $n$ for the interval $[0,10]$. Its $i$-th coefficient is $\sum_{j\le i}p_j10^j\binom ij/\binom nj$. All these coefficients are nonnegative\ck, and so is the quotient on $[0,10]$. This proves~\eqref{eq:sincfine}.

Let $0\le t\le\pi/b$. Then $\varphi(t)=e^{-t^2/6}\prod_i(1-e_i)$, where $e_i\in[0,1]$ is the middle of~\eqref{eq:sincfine} for $y=a_it$. Now $0\le1-\prod(1-e_i)\le\sum e_i$, $\sum a_i^4\le b^2$ and $\sum a_i^6\le b^4$. This gives~\eqref{eq:phi1}.

Let $t\ge\pi/b$, $r=bt\ge\pi$ and $y=a_it\le r$. We claim that $|\sinc y|\le r^{-y^2/r^2}$. If $y\le\pi$, then $\sinc y\le e^{-y^2/6}$ by~\eqref{eq:sincgauss}, and $\frac{r^2}6\ge\log r$ for $r\ge\pi$. If $y>\pi$, then $|\sinc y|\le\frac1y$. The function $\frac{\log y}{y^2}$ decreases for $y\ge\sqrt e$, so $\log y\ge\frac{y^2}{r^2}\log r$. This proves the claim. Multiply over $i$ and use $\sum_i(a_it)^2/r^2=b^{-2}$.
\end{proof}

\begin{proposition}[Normal comparison]\label{prop:normal}
Let $B$ be a list with $\norm B=1$ and all $a_i\le b\le\frac25$. Then
\begin{equation}\label{eq:N}
 \sup_z|f_B(z)-g(z)|\le0.14\,b^2,\qquad\sup_I\bigl|\PP(Z_B\in I)-\PP(\mathcal G\in I)\bigr|\le0.09\,b^2,
\end{equation}
where $I$ runs over all intervals. Both bounds remain true if the same independent random variable is added to $Z_B$ and to $\mathcal G$. Moreover
\begin{equation}\label{eq:N1}
 3\,\EE|Z_B|\le1.382+0.25\,b^2 .
\end{equation}
\end{proposition}

\begin{proof}
Put $\phi_0(t)=e^{-t^2/6}$. By~\eqref{eq:phi2} and $b^{-2}>6$ the function $\varphi$ is integrable. By Fourier inversion the left sides of~\eqref{eq:N} are at most
\[
 \frac1\pi\int_0^\infty|\varphi-\phi_0|\,dt\qquad\text{and}\qquad\frac2\pi\int_0^\infty|\varphi-\phi_0|\,\frac{dt}t ,
\]
because the Fourier transform of the indicator of a bounded interval is at most $\frac2t$ in absolute value. (Unbounded intervals are limits of bounded ones.) Split the integrals at $\frac\pi b$. On $[0,\frac\pi b]$ use~\eqref{eq:phi1}. We have $\frac1\pi\int_0^\infty\phi_0=g_0$, and the fourth and sixth moments of the normal law with variance $3$ are $27$ and $405$. The substitution $w=\frac{t^2}6$ gives $\int_0^\infty t^3\phi_0\,dt=18$ and $\int_0^\infty t^5\phi_0\,dt=216$. On $[\frac\pi b,\infty)$ bound $|\varphi-\phi_0|$ by $(bt)^{-1/b^2}+\phi_0(t)$, and in the second summand use $1\le\frac{bt}\pi$. So
\[
 \frac1\pi\int_{\pi/b}^\infty|\varphi-\phi_0|\,dt\le b^2\mathcal T(b),\qquad\mathcal T(b)=\frac{\pi^{-1/b^2}}{b(1-b^2)}+\frac{3e^{-\pi^2/(6b^2)}}{\pi^2b} .
\]
In the second integral also use $\frac1t\le\frac b\pi$ there. So the left sides of~\eqref{eq:N} are at most $b^2$ times
\[
 g_0\Bigl(\frac{27}{180}+\frac{405\,b^2}{1800}\Bigr)+\mathcal T(b)\qquad\text{and}\qquad\frac2\pi\Bigl(\frac{18}{180}+\frac{216\,b^2}{1800}\Bigr)+\frac{2b}\pi\mathcal T(b).
\]
Both summands of $\mathcal T$ increase for $0<b\le\frac25$, since $b^3$ times the derivatives of their logarithms is $2\log\pi-b^2+\frac{2b^4}{1-b^2}>0$ and $\frac{\pi^2}3-b^2>0$. At $b=\frac25$ the two numbers are at most $0.131648\ck$ and $0.076681\ck$. In particular $\mathcal T(b)\le0.14$. A further independent summand can be added by conditioning on its value.

For~\eqref{eq:N1} use $|x|=\frac2\pi\int_0^\infty(1-\cos tx)\frac{dt}{t^2}$. This gives
\[
 3\,\EE|Z_B|-3\,\EE|\mathcal G|\le\frac6\pi\int_0^\infty|\varphi-\phi_0|\,\frac{dt}{t^2}.
\]
On $[0,\frac\pi b]$ use~\eqref{eq:phi1} and the second and fourth moments $3$ and $27$ of the normal law with variance $3$, and on the rest $t^{-2}\le(\frac b\pi)^2$. So the right side is at most
\[
 6\,b^2\Bigl[g_0\Bigl(\frac3{180}+\frac{27\,b^2}{1800}\Bigr)+\Bigl(\frac b\pi\Bigr)^2\mathcal T(b)\Bigr]\le0.25\,b^2\ck .
\]
Finally $3\,\EE|\mathcal G|=\sqrt{6/\pi}=2g_0<1.382$.
\end{proof}

\subsection*{The probability \texorpdfstring{$\rho(B)$}{rho(B)}}

For a nonempty list $B$ let
\begin{equation}\label{eq:rho}
 \rho(B)=\PP(|Z_B|>|S_B|),
\end{equation}
where $Z_B$ and $S_B$ are independent. For a singleton $\rho(B)=0$.

\begin{lemma}\label{lem:rho}
For every list $B$ with at least two members
\begin{equation}\label{eq:halfheight}
 \EE f_B(S_B)=\tfrac12f_B(0),
\end{equation}
and $\rho(B)\le\frac12$ for every nonempty list $B$.
\end{lemma}

\begin{proof}
A fair sign plus an independent $U_i$ has the law of $2U_i$. So $S_B+Z_B$ has the law of $2Z_B$. Both sides have continuous densities. At $0$ they are $\EE f_B(-S_B)=\EE f_B(S_B)$ and $\frac12f_B(0)$. This is~\eqref{eq:halfheight}. The density $f_B$ is log-concave, as a convolution of log-concave densities~\cite{Prekopa}. So if $x\ge0$ and $f_B(x)>0$, then $\frac{f_B(x+t)}{f_B(x)}\le\frac{f_B(t)}{f_B(0)}$ for $t\ge0$. Integrate over $t$. This gives $\PP(Z_B>x)\le\frac{f_B(x)}{2f_B(0)}$. If $f_B(x)=0$, both sides are $0$. Hence $\rho(B)=2\,\EE\,\PP(Z_B>|S_B|\mid S_B)\le\EE f_B(S_B)/f_B(0)=\frac12$.
\end{proof}

\section{The row sum for random times}\label{sec:times}

\step{Definitions} For a list $E$ let $\Yc_E=\sum_{i\in E}\eps_ia_iV_i$, where the $V_i$ are independent, uniform on $[0,1]$, and independent of the signs. Since $\eps_i(2V_i-1)$ is uniform on $[-1,1]$ for each value of $\eps_i$, we have, given the signs, $2\Yc_E=S_E+Z_E$ in law. Hence for $E\ne\varnothing$ and all signs with $S_E\ne0$
\begin{equation}\label{eq:signmean}
 \EE\bigl(\sgn\Yc_E\bigm|\eps\bigr)=\sgn(S_E)\,G_E(|S_E|).
\end{equation}
Without a condition on the signs $\Yc_E$ has the law of $Z_E$, because $\eps_iV_i$ is uniform on $[-1,1]$.

Let $B$ be a generic list with $k\ge2$ members. The \emph{row sum for random times} is
\begin{equation}\label{eq:F}
 F(B)=\sum_{i\in B}\EE\Bigl[\one\bigl[|S_{B\setminus i}|<a_i\bigr]\,G_{B\setminus i}(|S_{B\setminus i}|)\Bigr]=\sum_{i\in B}\EE\bigl[(\sgn S_{B\setminus i}-\sgn S_B)\sgn\Yc_{B\setminus i}\bigr].
\end{equation}
The two expressions are equal by~\eqref{eq:signmean}, because the mean of $\sgn S_{B\setminus i}-\sgn S_B$ over $\eps_i$ is $\sgn(S_{B\setminus i})\one[|S_{B\setminus i}|<a_i]$. Since $\Yc_{B\setminus i}$ lies between $0$ and $T=S_{B\setminus i}$ if and only if $|2\Yc_{B\setminus i}-T|<|T|$, we also have
\begin{equation}\label{eq:Frow}
 F(B)=\sum_{i\in B}\PP\bigl(|S_{B\setminus i}|<a_i,\ \Yc_{B\setminus i}\text{ lies between $0$ and }S_{B\setminus i}\bigr).
\end{equation}

Let $a$ be the largest member of a generic nonempty list $B$, $\eps_a$ its sign, and $C=B\setminus a$. Put
\begin{align}
 L(B)&=\EE\bigl[(\sgn S_B-\eps_a)\sgn\Yc_B\bigr]=\EE\bigl[(1-\eps_a\sgn S_B)\,G_B(|S_B|)\bigr]\ge0,\label{eq:L}\\
 q(B)&=1-\EE\,\eps_a\sgn\Yc_B=\EE\min\Bigl(1,\frac{|Z_C|}a\Bigr),\label{eq:q}\\
 \delta(B)&=1-4\,\EE|S_B|f_B(S_B)\qquad(|B|\ge2).\label{eq:delta}
\end{align}
The two expressions for $L$ are equal by~\eqref{eq:signmean}. For $q$ average over $\eps_a$ first: the mean of $\eps_a\sgn(\eps_aaV_a+\Yc_C)$ is $\one[|\Yc_C|<aV_a]$ almost surely, and $\PP(|\Yc_C|<aV_a)=\EE(1-|Z_C|/a)^+$. For a singleton $L$, $q$ and $\rho$ are $0$. By~\eqref{eq:signmean} $\EE\sgn S_B\sgn\Yc_B=\EE G_B(|S_B|)=1-\rho(B)$. So
\begin{equation}\label{eq:qrhoL}
 q(B)=\rho(B)+L(B).
\end{equation}

\begin{lemma}\label{lem:parts}
Let $B$ be a list with at least two members. Then for all signs with $S_E\ne0$ for nonempty $E\subseteq B$
\[
 \sum_{i\in B}\EE\bigl[\sgn\Yc_B-\sgn\Yc_{B\setminus i}\bigm|\eps\bigr]=4\,S_Bf_B(S_B).
\]
\end{lemma}

\begin{proof}
Fix the signs. For $\eta>0$ let $h_\eta(w)=\max(-1,\min(1,w/\eta))$. As a function of $V_i$, $h_\eta(\Yc_B)$ is Lipschitz with derivative $\eps_ia_ih_\eta'(\Yc_B)$ for almost every $V_i$. Integration by parts against $1-V_i$ gives
\[
 \EE\bigl[\eps_ia_i(1-V_i)h_\eta'(\Yc_B)\bigm|\eps\bigr]=\EE\bigl[h_\eta(\Yc_B)-h_\eta(\Yc_{B\setminus i})\bigm|\eps\bigr].
\]
Since $\sum_i\eps_ia_i(1-V_i)=S_B-\Yc_B$, the sum of the left sides is $\EE[(S_B-\Yc_B)h_\eta'(\Yc_B)\mid\eps]$. Given the signs, $\Yc_B$ has the density $w\mapsto2f_B(2w-S_B)$, which is continuous. As $\eta\to0$ the sum of the left sides tends to $2\cdot S_B\cdot2f_B(-S_B)=4S_Bf_B(S_B)$. On the right side $h_\eta$ is bounded and tends to $\sgn$.
\end{proof}

\begin{proposition}[Two identities]\label{prop:identities}
Let $B$ be a generic list with at least two members, $a$ its largest member and $C=B\setminus a$. Put
\begin{equation}\label{eq:J}
 J(B)=8\,\EE\bigl[(S_C-a)^+f_B(S_C-a)\bigr].
\end{equation}
Then
\begin{align}
 F(B)+\nabla L(B)&=1-q(C)+J(B),\label{eq:id1}\\
 1-F(B)&=\delta(B)-\nabla\rho(B).\label{eq:id2}
\end{align}
\end{proposition}

\begin{proof}
Let $b$ be the largest member of $C$. The largest member of $B\setminus i$ is $a$ for $i\ne a$ and $b$ for $i=a$. Insert the second formula of~\eqref{eq:F} and the first one of~\eqref{eq:L}. The products $\sgn S_{B\setminus i}\sgn\Yc_{B\setminus i}$ cancel, and
\[
 F(B)+\nabla L(B)=\EE\Bigl[(\sgn S_B-\eps_a)\sum_{i\in B}\bigl(\sgn\Yc_B-\sgn\Yc_{B\setminus i}\bigr)\Bigr]+\EE\bigl[(\eps_b-\eps_a)\sgn\Yc_C\bigr].
\]
In the last term $\eps_a$ is independent of $\Yc_C$ and contributes $0$. So this term is $1-q(C)$ by~\eqref{eq:q}. By Lemma~\ref{lem:parts} the first term is $4\,\EE(\sgn S_B-\eps_a)S_Bf_B(S_B)=8\,\EE\,|S_B|f_B(S_B)\one[\eps_aS_B<0]$. This expression does not change if all signs are changed. So we may take $\eps_a=-1$. Then $S_B=S_C-a$, and the result is $J(B)$. This proves~\eqref{eq:id1}.

For~\eqref{eq:id2} let $A(E)=\EE\sgn S_E\sgn\Yc_E=1-\rho(E)$ for nonempty $E\subseteq B$. In the same way
\[
 F(B)+\nabla A(B)=\EE\Bigl[\sgn S_B\sum_{i\in B}\bigl(\sgn\Yc_B-\sgn\Yc_{B\setminus i}\bigr)\Bigr]=4\,\EE|S_B|f_B(S_B)=1-\delta(B),
\]
and $\nabla A(B)=-\nabla\rho(B)$.
\end{proof}

\section{The two largest magnitudes}\label{sec:two}

Let $B$ be a generic list with at least three members,
\begin{equation}\label{eq:abD}
 B=\{a,b\}\cup D,\quad a>b>\max D,\quad D\ne\varnothing,\qquad u=a-b,\quad v=a+b,\quad s=\norm D,\quad\kappa=f_B(0).
\end{equation}
Put $\xi=|S_D|$. We write $bD$ for the list $\{b\}\cup D=C$ and $aD$ for $\{a\}\cup D$. For $x\ge0$ let
\begin{equation}\label{eq:H}
 R(x)=\begin{cases}
 \frac12\bigl[G_{bD}(b+x)+G_{bD}(|b-x|)\bigr]&(x\le u),\\[2pt]
 \frac12\bigl[G_{bD}(|b-x|)+G_{aD}(|a-x|)\bigr]+\kappa x&(u\le x\le v),\\[2pt]
 2\kappa x&(x\ge v),
 \end{cases}
\end{equation}
\begin{equation}\label{eq:j}
 j(x)=2\bigl[(x-u)^+f_B(x-u)+(x-v)^+f_B(x-v)\bigr].
\end{equation}

\begin{lemma}\label{lem:H}
At $x=u$ and at $x=v$ the two formulas for $R$ agree. We have
\begin{equation}\label{eq:FleR}
 F(B)\le\EE R(\xi),\qquad J(B)=\EE j(\xi),\qquad q(C)=\EE\min\Bigl(\frac{|Z_D|}b,1\Bigr),
\end{equation}
and for all $x\ge0$
\begin{equation}\label{eq:allrows}
 R(x)\le\kappa\bigl(\max(x,u)+\max(x,v)\bigr),\qquad\EE\,\kappa\bigl(\max(\xi,u)+\max(\xi,v)\bigr)=2\kappa\,\EE|S_B| .
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:heights} $G_{B\setminus i}(a_i)=2a_i\kappa$ for $i\in B$. In particular $G_{bD}(a)=2a\kappa$ and $G_{aD}(b)=2b\kappa$. At $x=u$ the first formula minus the second one is $\frac12(2a\kappa-2b\kappa)-\kappa u=0$. At $x=v$ the second formula is $\frac12(2a\kappa+2b\kappa)+\kappa v=2\kappa v$.

Consider the rows of the first formula in~\eqref{eq:F}. For $i\in D$ use $G_{B\setminus i}(|S_{B\setminus i}|)\le G_{B\setminus i}(a_i)=2a_i\kappa$ on the event that $i$ is pivotal. By Lemma~\ref{lem:signs} the pivotal probability is $\EE\eps_i\sgn S_B$. So these rows add up to at most $2\kappa\,\EE S_D\sgn S_B$. Fix $\xi=x$ and average over the signs of $a$, $b$ and $S_D$. The mean of $S_D\sgn S_B$ is $\frac x4[\sgn(x+v)+\sgn(x+u)+\sgn(x-u)+\sgn(x-v)]$, that is, $0$ for $x<u$, $\frac x2$ for $u<x<v$ and $x$ for $x>v$. This gives the terms $0$, $\kappa x$ and $2\kappa x$ in~\eqref{eq:H}. The values $x=u$ and $x=v$ do not occur, since $B$ is generic. In the row of $a$ the number $|S_{B\setminus a}|$ is $b+x$ or $|b-x|$ with equal probability. We have $b+x<a$ if and only if $x<u$, and $|b-x|<a$ if and only if $x<v$. In the row of $b$ it is $a+x>b$ or $|a-x|$, and $|a-x|<b$ if and only if $u<x<v$. So the rows of $a$ and $b$ give the other terms in~\eqref{eq:H}. This proves $F(B)\le\EE R(\xi)$.

Given $\xi=x$, the number $S_C-a$ takes the values $x-u$, $x-v$, $-x-u$ and $-x-v$ with probability $\frac14$ each, and the last two are not positive. So $J(B)=\EE j(\xi)$. The formula for $q(C)$ is~\eqref{eq:q}.

Since $G_{bD}$ and $G_{aD}$ do not decrease, $R(x)$ is at most $2a\kappa=\kappa(u+v)$ for $x\le u$, at most $\frac12(2a\kappa+2b\kappa)+\kappa x=\kappa(x+v)$ for $u\le x\le v$, and equal to $2\kappa x$ for $x\ge v$. This is the first part of~\eqref{eq:allrows}. Given $\xi=x$, the number $|S_B|$ takes the values $x+v$, $x+u$, $|x-u|$ and $|x-v|$ with probability $\frac14$ each. Their sum is $2\max(x,u)+2\max(x,v)$. This gives the second part.
\end{proof}

\step{The function $h$} Let $r=0.707\,s$ and
\begin{equation}\label{eq:h}
 h(t)=\EE(|Z_D|-t)^+\qquad(t\ge0).
\end{equation}

\begin{lemma}\label{lem:KL}
Let $D$ be a nonempty list with norm $s$, and let $a\ge b>0$. Put $B=\{a,b\}\cup D$, $u=a-b$, $v=a+b$. The function $h$ does not increase, and
\begin{equation}\label{eq:K}
 \max\Bigl(0.46s-t,\ \frac{((r-t)^+)^2}{2r}\Bigr)\le h(t)\le\min\Bigl(\frac s2,\ \frac s2-t+\frac{t^2}{2r},\ \frac{s^2}{12t},\ \frac{9s^4}{256t^3}\Bigr)\qquad(t\ge0),
\end{equation}
where for $t=0$ the last two terms are omitted. For $t\ge0$ and $c>0$
\begin{align}
 G_{\{c\}\cup D}(t)&=\min\Bigl(1,\frac tc\Bigr)-\frac{h(|c-t|)-h(c+t)}{2c},\label{eq:L1}\\
 8ab\,f_B(t)&=2\min\bigl(2b,(v-t)^+\bigr)+h(|v-t|)+h(v+t)-h(|u-t|)-h(u+t),\label{eq:L3}\\
 4ab\,f_B(0)&=2b-h(u)+h(v).\label{eq:L2}
\end{align}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:ball} the density of $|Z_D|$ is at most $\frac{\sqrt2}s\le\frac1r\ck$. So $\PP(|Z_D|>y)\ge(1-\frac yr)^+$ and $\PP(|Z_D|<y)\le\frac yr$. Now $h(t)=\int_t^\infty\PP(|Z_D|>y)\,dy$ gives the second lower bound, and $h(t)=\EE|Z_D|-t+\EE(t-|Z_D|)^+$ with $\EE|Z_D|\ge0.46s$ and $\EE|Z_D|\le\frac s2$ gives the first lower and the second upper bound. For $t>0$ and $y\ge0$
\begin{equation}\label{eq:plus}
 (y-t)^+\le\frac{y^2}{4t},\qquad(y-t)^+\le\frac{27\,y^4}{256\,t^3}.
\end{equation}
Indeed $\frac{y-t}{y^2}$ and $\frac{y-t}{y^4}$ are largest for $y=2t$ and $y=\frac43t$. With~\eqref{eq:Zmoments} this gives the last two upper bounds.

The intervals $[-c,c]$ and $[y-t,y+t]$ have an overlap of length $(c+t-|y|)^+-(|c-t|-|y|)^+$, and $2c\,G_{\{c\}\cup D}(t)$ is the mean of this for $y=Z_D$. For $w\ge0$ we have $\EE(w-|Z_D|)^+=w-\EE|Z_D|+h(w)$, and $c+t-|c-t|=2\min(c,t)$. This gives~\eqref{eq:L1}. The density of $aU+bU'$, with independent $U$, $U'$ uniform on $[-1,1]$, is $\frac{l(z)}{4ab}$ with
\[
 l(z)=\min\bigl(2b,(v-|z|)^+\bigr)=(v-z)^+-(u-z)^+-(-u-z)^++(-v-z)^+ .
\]
So $4ab\,f_B(t)=\EE\,l(t-Z_D)=\EE\,l(t+Z_D)$. Since $Z_D$ has an even law, $\EE(w-Z_D)^+=w^++\frac12h(|w|)$ for all real $w$. Apply this to $w=v-t$, $u-t$, $-u-t$ and $-v-t$ and use $(v-t)^+-(u-t)^+=\min(2b,(v-t)^+)$. This gives~\eqref{eq:L3}, and $t=0$ gives~\eqref{eq:L2}.
\end{proof}

We also use, for $B$ as in the lemma, $c\in\{a,b\}$ and $t\ge0$,
\begin{equation}\label{eq:extras}
 G_{\{c\}\cup D}(t)\le\min\Bigl(1,\frac tr,\frac tc\Bigr),\qquad f_B(t)\le\kappa\le\frac{0.70711}{\sqrt{a^2+b^2+s^2}}\ck,\qquad2tf_B(t)\le1 .
\end{equation}
The densities of $Z_{\{c\}\cup D}$ are at most $\frac1{2r}$ and $\frac1{2c}$. The last bound holds because $f_B$ does not increase on $[0,\infty)$, so $tf_B(t)\le\int_0^tf_B\le\frac12$.

\section{One largest magnitude}\label{sec:onelargest}

This section collects formulas for $\delta(B)$, $q(B)$ and $L(B)$ in which one member $a$ of the list is singled out. They are used in the later parts.

\begin{lemma}[Convolution with one magnitude]\label{lem:conv}
Let $B$ be a list with at least two members, $a\in B$, $C=B\setminus a$, and $p(y)=\PP(Z_C>y)$ for real $y$. Then for all real $y$
\begin{equation}\label{eq:conv}
 f_B(y)=\frac{p(y-a)-p(y+a)}{2a} .
\end{equation}
Let $\xi=|S_C|$. The conditional mean of $4|S_B|f_B(S_B)$, given $\xi=x\ge0$, is
\begin{equation}\label{eq:w}
 w(x)=\frac1a\Bigl[2\min(x,a)\,p(x)-(x+a)\,p(x+2a)+|x-a|\,p(x-2a)\Bigr].
\end{equation}
So $1-\delta(B)=\EE w(\xi)$ if $B$ is generic.
\end{lemma}

\begin{proof}
The density of $aU+Z_C$ at $y$ is $\frac1{2a}\PP(|y-Z_C|<a)$, and $Z_C$ has no atoms. This is~\eqref{eq:conv}. Both sides are continuous in $y$. Given $\xi=x$, the number $|S_B|$ is $x+a$ or $|x-a|$ with probability $\frac12$ each, and $f_B$ is even. So the conditional mean is
\[
 2(x+a)f_B(x+a)+2|x-a|f_B(x-a)=\frac{(x+a)\bigl(p(x)-p(x+2a)\bigr)+|x-a|\bigl(p(x-2a)-p(x)\bigr)}a .
\]
Since $x+a-|x-a|=2\min(x,a)$, this is~\eqref{eq:w}. The last claim is~\eqref{eq:delta}.
\end{proof}

\begin{lemma}[A bound for the tail]\label{lem:tangent}
For $0\le y\le\frac23$ and $z>0$
\begin{equation}\label{eq:tangentz}
 \Bigl(1-\frac y{\sqrt z}\Bigr)^+\le1-\frac{3y}2+\frac{yz}2 .
\end{equation}
Let $C$ be a nonempty list with norm $r$, let $R_C$ be as in Lemma~\textup{\ref{lem:flight}}, and put $\ell(y)=1-y$ for $0\le y\le\frac23$ and $\ell(y)=\frac4{27y^2}$ for $y\ge\frac23$. The function $\ell$ is decreasing and convex, and for $x>0$
\begin{equation}\label{eq:pell}
 2\,\PP(Z_C>x)=\EE\Bigl(1-\frac x{R_C}\Bigr)^+\le\ell\Bigl(\frac xr\Bigr),
\end{equation}
For $x=0$ the left side is $1=\ell(0)$.
\end{lemma}

\begin{proof}
The function $z\mapsto1-yz^{-1/2}$ is concave, and its tangent at $z=1$ is the right side of~\eqref{eq:tangentz}. For $y\le\frac23$ the tangent is not negative for $z\ge0$. So it is also at least the positive part. At $y=\frac23$ both formulas for $\ell$ have the value $\frac13$ and the derivative $-1$. So $\ell$ is decreasing and convex.

Let $x>0$. Given $R_C$, $|Z_C|$ is uniform on $[0,R_C]$. This gives the equality in~\eqref{eq:pell}. Let $y=\frac xr$ and $z=R_C^2/r^2$. So $\EE z=1$. For $y\le\frac23$ the mean of~\eqref{eq:tangentz} is $1-y$. (For $z=0$ the positive part is $0$, and the right side is not negative.) For $y\ge\frac23$ use $(1-w)w^2\le\frac4{27}$ for $0\le w\le1$ with $w=\frac x{R_C}$. This gives $(1-\frac x{R_C})^+\le\frac{4R_C^2}{27x^2}$, and the mean of the right side is $\frac4{27y^2}$.
\end{proof}

\begin{lemma}[Bounds for $q$ and $L$]\label{lem:qL}
Let $B$ be a generic list with at least two members, $a$ its largest member, $C=B\setminus a$ and $r=\norm C/a$. Then
\begin{align}
 q(B)&\le\frac r2,\qquad q(B)\le1-\frac1{2r}\quad\text{for }r\ge1,\label{eq:qup}\\
 q(B)&\ge1-\frac1{\sqrt2\,r},\qquad q(B)\ge0.46\,r-\frac{9r^4}{256},\label{eq:qdown}\\
 L(B)&=\EE\,G_B\bigl((|S_C|-a)^+\bigr),\label{eq:Lcond}\\
 0\le L(B)&\le\frac{r^2}4 .\label{eq:Lup}
\end{align}
Moreover, for the number $J(B)$ of~\eqref{eq:J},
\begin{equation}\label{eq:Jabs}
 J(B)=4\,\EE\bigl[(|S_C|-a)^+f_B\bigl((|S_C|-a)^+\bigr)\bigr].
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:q} $q(B)=\EE\min(1,|Z_C|/a)$. Let $w=R_C/a$. Given $w>0$, $|Z_C|/a$ is uniform on $[0,w]$, and the conditional mean of $\min(1,|Z_C|/a)$ is $\frac w2$ for $w\le1$ and $1-\frac1{2w}$ for $w\ge1$. This is a function of $w^2$. It is concave on both parts, and at $w^2=1$ both derivatives with respect to $w^2$ are $\frac14$. So it is concave. We have $\EE w^2=r^2$, and Jensen's inequality gives~\eqref{eq:qup}, since $1-\frac1{2r}\le\frac r2$.

By Lemma~\ref{lem:ball} the density of $|Z_C|$ is at most $\frac{\sqrt2}{ra}$. So
\[
 1-q(B)=\EE\Bigl(1-\frac{|Z_C|}a\Bigr)^+\le\frac{\sqrt2}{ra}\int_0^a\Bigl(1-\frac ya\Bigr)dy=\frac1{\sqrt2\,r}.
\]
Further $q(B)=\frac1a\bigl(\EE|Z_C|-\EE(|Z_C|-a)^+\bigr)$. By~\eqref{eq:Zmoments} $\EE|Z_C|\ge0.46\,ra$, and by~\eqref{eq:plus} $\EE(|Z_C|-a)^+\le\frac{27}{256a^3}\EE Z_C^4\le\frac{9r^4a}{256}$. This proves~\eqref{eq:qdown}.

In~\eqref{eq:L} we have $1-\eps_a\sgn S_B=2\cdot\one[\eps_aS_B<0]$. Now $\eps_aS_B=a+\eps_aS_C$ is negative if and only if $\eps_aS_C<-a$, and then $|S_B|=|S_C|-a$. Given $|S_C|>a$, this has probability $\frac12$. So $L(B)=\EE\one[|S_C|>a]\,G_B(|S_C|-a)$. Since $G_B(0)=0$, this is~\eqref{eq:Lcond}. The density $f_B$ is at most $\frac1{2a}$, so $G_B(y)\le\frac ya$. With~\eqref{eq:plus} we get $L(B)\le\frac1a\EE(|S_C|-a)^+\le\frac{\EE S_C^2}{4a^2}=\frac{r^2}4$.

In~\eqref{eq:J} only the signs with $S_C>a$ contribute. The law of $S_C$ is symmetric. So $J(B)$ is half of the corresponding mean with $|S_C|$ in place of $S_C$. This is~\eqref{eq:Jabs}.
\end{proof}

%------------------------------------------------------------------ PARTS III TO VII
%------------------------------------------------------------------ PART III
\Part{III}{From random times to integer times}

\section{Sums with a random permutation: tools}\label{sec:perm}

In this section $x_1,\dots,x_m$ are given real numbers and $X_1,\dots,X_m$ are these numbers in uniformly random order. We call the list $(x_j)$ \emph{centred} if $\sum x_j=0$, and \emph{normalized} if moreover $\sum x_j^2=1$. The \emph{centred norm} of a list is the Euclidean norm of the list of the numbers $x_j-\frac1m\sum_ix_i$. We study sums $\sum t_jX_j$ with \emph{separated ranks}, that is, with real numbers $t_1<\dots<t_m$ and $t_{j+1}-t_j\ge1$. The numbers $t_j=j$ are the case of consecutive ranks.

\subsection*{Partial sums}

\begin{lemma}[Spitzer's identity~\cite{Spitzer}]\label{lem:spitzer}
Let $(y_1,\dots,y_\mu)$ be a random vector whose law does not change if the coordinates are permuted, with $\EE|y_j|<\infty$. Let $B_0=0$ and $B_s=y_1+\dots+y_s$. Then
\[
 \EE\max_{0\le s\le\mu}B_s=\sum_{s=1}^\mu\frac{\EE(B_s)^+}s,\qquad\EE\Bigl(\max_{0\le s\le\mu}B_s-\min_{0\le s\le\mu}B_s\Bigr)=\sum_{s=1}^\mu\frac{\EE|B_s|}s .
\]
\end{lemma}

\begin{proof}
Let $M_s=\max_{t\le s}B_t$. Then $M_s-M_{s-1}=(B_s-M_{s-1})^+$ is the positive part of the least of the $s$ nonempty sums $y_t+\dots+y_s$, $1\le t\le s$, at the end of the list $(y_1,\dots,y_s)$. The mean does not change if we permute $y_1,\dots,y_s$ cyclically. So the first identity follows from this statement about fixed numbers: \emph{the sum, over the $s$ cyclic shifts of $(y_1,\dots,y_s)$, of the positive part of the least end sum is $\beta^+$, where $\beta=y_1+\dots+y_s$.} If $\beta\le0$, then the whole list is an end with sum $\beta\le0$, and all terms are $0$. Let $\beta>0$. Continue the list to a sequence $(y_t)_{t\in\mathbb Z}$ with period $s$, and choose $(h_t)$ with $h_t-h_{t-1}=y_t$. Then $h_{t+s}=h_t+\beta$. The shift that ends at the index $t$ has the end sums $h_t-h_{t-l}$, $1\le l\le s$. Since $h_{j-s}<h_j$, the largest of $h_{t-1},\dots,h_{t-s}$ is $m_{t-1}$, where $m_t=\sup_{j\le t}h_j$. So the positive part of the least end sum is $(h_t-m_{t-1})^+=m_t-m_{t-1}$. Over one period these differences add up to $m_{t+s}-m_t=\beta$.

Apply the first identity also to $-y_1,\dots,-y_\mu$ and add.
\end{proof}

\begin{lemma}[Range of partial sums]\label{lem:range}
Let $y_1,\dots,y_\mu$ be given numbers in uniformly random order, with sum $\beta$ and centred norm $d'$. Let $B_s=\sum_{j\le s}(y_j-\frac\beta\mu)$ and $R=\max_{0\le s\le\mu}B_s-\min_{0\le s\le\mu}B_s$. For $\mu\ge2$ put
\begin{equation}\label{eq:qmu}
 \gamma^*_\mu=\sum_{s=1}^{\mu-1}\sqrt{\frac{\mu-s}{s\mu(\mu-1)}} .
\end{equation}
Then
\begin{equation}\label{eq:range}
 R\le\tfrac12\sqrt\mu\,d',\qquad\EE R\le\gamma^*_\mu d'\quad(\mu\ge2),\qquad\gamma^*_\mu\le\frac\pi2\sqrt{\frac\mu{\mu-1}} .
\end{equation}
Always $\EE R\le1.7\,d'$, and $\EE R\le1.6\,d'$ for $\mu\ge28$. The range of the partial sums $\sum_{j\le s}y_j$, $0\le s\le\mu$, is at most $|\beta|+R$.
\end{lemma}

\begin{proof}
$R$ is the absolute value of a sum $\sum_{j\in S}(y_j-\frac\beta\mu)$ over a segment $S$. This is the scalar product of the centred list with the vector $\one[j\in S]-\frac{|S|}\mu$. The norm of this vector is $\sqrt{|S|(\mu-|S|)/\mu}\le\frac12\sqrt\mu$. This gives the first bound. By~\eqref{eq:permvar} $\EE B_s^2=\frac{s(\mu-s)}{\mu(\mu-1)}d'^2$. So Lemma~\ref{lem:spitzer} gives the second one. The function $\sqrt{(\mu-x)/x}$ decreases, so
\[
 \sum_{s=1}^{\mu-1}\sqrt{\frac{\mu-s}s}\le\int_0^\mu\sqrt{\frac{\mu-x}x}\,dx=\frac{\pi\mu}2 .
\]
This gives the third bound. For $\mu\le10$ we have $\frac12\sqrt\mu<1.6$, and for $\mu\ge11$ and $\mu\ge28$ the number $\frac\pi2\sqrt{\mu/(\mu-1)}$ is less than $1.7\ck$ and $1.6$, respectively. (The second bound is close. It follows from $\pi<3.1416$.) Finally the partial sums of the $y_j$ differ from the $B_s$ by $\frac{s\beta}\mu$, which lies between $0$ and $\beta$.
\end{proof}

\subsection*{Insertion of the largest number}

\begin{lemma}[Insertion]\label{lem:insertion}
Let $m\ge2$, let $t_1<\dots<t_m$ be separated ranks, let $x_1,\dots,x_m$ be a normalized list, and suppose that a largest absolute value $A$ belongs to a member with the value $+A$. Let $y_1,\dots,y_{m-1}$ be the other members in some order. For $1\le j\le m$ let $\Upsilon_j$ be the value of the sum $\sum t_iX_i$ if $+A$ has the rank $j$ and the others follow in the given order. Then
\begin{equation}\label{eq:insertstep}
 \Upsilon_{j+1}-\Upsilon_j=(t_{j+1}-t_j)(A-y_j)\ge A-y_j\ge0 .
\end{equation}
Let $J$ be an interval of length $\Lambda$, let $N$ be the number of $j$ with $\Upsilon_j\in J$, and let $O$ be the length of $J\cap[\Upsilon_1,\Upsilon_m]$. Let $R$ be the range of the partial sums of the centred numbers $y_j+\frac A{m-1}$ as in Lemma~\textup{\ref{lem:range}}. Then
\begin{equation}\label{eq:insertcount}
 N\le1+\frac{m-1}{mA}(O+R)\le1+\frac{\Lambda+R}A .
\end{equation}
The centred norm $d'$ of $(y_j)$ is given by $d'^2=1-\frac m{m-1}A^2$.
\end{lemma}

\begin{proof}
If $+A$ moves from rank $j$ to rank $j+1$, then $y_j$ moves from $t_{j+1}$ to $t_j$. This is~\eqref{eq:insertstep}. The $\Upsilon_j$ do not decrease. So the $j$ with $\Upsilon_j\in J$ are consecutive. If $N\ge1$, the $N-1$ differences between them have a sum of at most $O$. By~\eqref{eq:insertstep} it is at least
\[
 \sum(A-y_j)=(N-1)\Bigl(A+\frac A{m-1}\Bigr)-\sum\Bigl(y_j+\frac A{m-1}\Bigr)\ge(N-1)\frac{mA}{m-1}-R,
\]
where the sums are over $N-1$ consecutive $j$. This is the first inequality in~\eqref{eq:insertcount}. It also holds for $N=0$. The second one is clear. Since $\sum y_j=-A$, we have $d'^2=1-A^2-\frac{A^2}{m-1}$.
\end{proof}

\subsection*{Swaps at a fixed distance}

Let $m\ge2$ and $1\le r<m$. We regard the numbers $1,\dots,m$ as places, and we join the places $p$ and $p+r$ by an edge. This splits the places into $r$ \emph{chains}, one for each residue class modulo $r$. On a chain of length $h$, with the places $p_1<\dots<p_h$, the edge $\{p_j,p_{j+1}\}$ gets the weight
\begin{equation}\label{eq:edgeweight}
 w^{(r)}=\frac{j(h-j)}{\tau_r},\qquad\tau_r=\sum_{\text{chains}}\frac{h(h^2-1)}6 .
\end{equation}
Since $\sum_{j<h}j(h-j)=\frac{h(h^2-1)}6$, the sum of all weights is $1$. Put
\begin{equation}\label{eq:Qr}
 b_r=\frac{6r^2\tau_r}{m(m^2-1)},\qquad Q^{(r)}=\frac{m-1}2\sum_{\{p,p+r\}}w^{(r)}_{\{p,p+r\}}(X_p-X_{p+r})^2 .
\end{equation}
For $r=1$ there is one chain, the weight of $\{j,j+1\}$ is
\begin{equation}\label{eq:w1}
 w_j=\frac{6j(m-j)}{m(m^2-1)},
\end{equation}
and $b_1=1$.

\begin{lemma}[Swaps]\label{lem:swap}
Let $x_1,\dots,x_m$ be a normalized list with $|x_j|\le A$ for all $j$. Let $t_1<\dots<t_m$ be separated ranks, $J$ an interval of length $\Lambda$, and $\mathcal E$ the event that $\sum t_jX_j\in J$. Then for $1\le r<m$
\begin{equation}\label{eq:swap}
 m\,\EE\,Q^{(r)}\one_{\mathcal E}\le\frac K{b_r}(\Lambda+2rA),\qquad K=6\,\EE\Bigl|\sum_j\frac{jX_j}{m+1}\Bigr| .
\end{equation}
Moreover $K\le3\,\EE|\sum_jx_jU_j|\le\frac32$, and $K\le1.382+0.25A^2$ if $A\le\frac25$. Finally
\begin{equation}\label{eq:brlow}
 1-\frac{3(r-1)^2}{m^2-1}\le b_r\le1 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{The swap.} Put $Y=\sum t_jX_j$. Let $\Gamma$ be a continuous function with slope $1$ on $J$, slope $\frac12$ at the points outside $J$ with distance at most $2rA$ from $J$, and slope $0$ elsewhere. It increases by $\Lambda+2rA$ in total, and we choose the additive constant such that $|\Gamma|\le\frac12(\Lambda+2rA)$. Take an edge $\{p,p+r\}$ and swap the numbers at its two places. With $z=X_p-X_{p+r}$ the sum $Y$ becomes $Y'=Y+(t_{p+r}-t_p)z$. Here $t_{p+r}-t_p\ge r$ and $|z|\le2A$. We claim
\begin{equation}\label{eq:ramp}
 z\bigl(\Gamma(Y')-\Gamma(Y)\bigr)\ge\tfrac12rz^2\bigl(\one[Y\in J]+\one[Y'\in J]\bigr).
\end{equation}
The left side is $|z|$ times the increase of $\Gamma$ over the segment between $Y$ and $Y'$. The length of the segment is at least $r|z|$. If both ends are in $J$, the increase is at least $r|z|$. If exactly one end is in $J$, the slope is at least $\frac12$ on the first $r|z|\le2rA$ of the segment, counted from this end. So the increase is at least $\frac12r|z|$. If no end is in $J$, the right side is $0$.

Take the mean of~\eqref{eq:ramp} and add over the edges with the weights $w^{(r)}$. The pair (order, swapped order) is exchangeable, and the swap changes $z$ into $-z$. So the right side gives $r\sum w^{(r)}\EE z^2\one_{\mathcal E}=\frac{2r}{m-1}\EE\,Q^{(r)}\one_{\mathcal E}$, and the left side gives $-2\,\EE\,\Gamma(Y)\sum w^{(r)}z$. On a chain summation by parts gives
\[
 \sum_{j<h}j(h-j)\bigl(X_{p_j}-X_{p_{j+1}}\bigr)=\sum_{j\le h}(h+1-2j)X_{p_j}.
\]
For the $j$-th place $p$ of a chain of length $h$ let $c_p=r(j-\frac{h+1}2)$. Then $\sum w^{(r)}z=-\frac2{r\tau_r}\sum_pc_pX_p$. With $r^2\tau_r=\frac16b_rm(m^2-1)$ we get
\begin{equation}\label{eq:swapmean}
 m\,\EE\,Q^{(r)}\one_{\mathcal E}\le\frac{12}{b_r}\,\EE\Bigl[\Gamma(Y)\sum_p\frac{c_pX_p}{m+1}\Bigr]\le\frac6{b_r}(\Lambda+2rA)\,\EE\Bigl|\sum_p\frac{c_pX_p}{m+1}\Bigr| .
\end{equation}

\emph{The coefficients.} For $r=1$ we have $c_p=p-\frac{m+1}2$, and $\sum_pc_pX_p=\sum_ppX_p$ because the list is centred. This is~\eqref{eq:swap} for $r=1$. For $r>1$ we show that the last mean in~\eqref{eq:swapmean} is not larger than for $r=1$. It depends only on the multiset of the numbers $c_p$, since the $X_p$ are exchangeable. Let $m=lr+s$ with $l\ge1$ and $0\le s<r$. There are $s$ chains of length $l+1$. Their values $c_p$ are $-\frac{lr}2,-\frac{lr}2+r,\dots,\frac{lr}2$. There are $r-s$ chains of length $l$. Their values are $-\frac{(l-1)r}2,-\frac{(l-1)r}2+r,\dots,\frac{(l-1)r}2$. On the other hand divide the sequence of the centred ranks $p-\frac{m+1}2$, $1\le p\le m$, into consecutive blocks of the sizes $s,r-s,s,r-s,\dots,s$, where blocks of size $0$ are left out. The mean of the first block is $\frac{s+1}2-\frac{m+1}2=-\frac{lr}2$, the mean of the second one is $\frac{s+1+r}2-\frac{m+1}2=-\frac{(l-1)r}2$, and from then on the means increase by $r$ if one goes two blocks further. So the numbers $c_p$, in increasing order, are the centred ranks averaged over the blocks. Let $\sigma$ be a random permutation of the places that permutes each block uniformly, independent of the $X_p$. Then the conditional mean of $\sum_p(\sigma(p)-\frac{m+1}2)X_p$, given the $X_p$, is $\sum_pc_pX_p$ (with the $c_p$ in increasing order). By Jensen's inequality and exchangeability $\EE|\sum_pc_pX_p|\le\EE|\sum_p(p-\frac{m+1}2)X_p|$.

\emph{The bound for $K$.} Let $V_{(1)}<\dots<V_{(m)}$ be the order statistics of $m$ independent uniform variables on $[0,1]$, independent of the $X_j$. Then $\EE V_{(j)}=\frac j{m+1}$. By Jensen's inequality $K\le6\,\EE|\sum_jV_{(j)}X_j|=6\,\EE|\sum_jx_jV_j|=3\,\EE|\sum_jx_jU_j|$. In the last step we used that $\sum x_j=0$ and that $2V_j-1$ is uniform on $[-1,1]$. By~\eqref{eq:Zmoments} this is at most $\frac32$, and for $A\le\frac25$ the bound~\eqref{eq:N1} applies. (Members of the list that are $0$ may be left out, and the signs do not matter.)

\emph{The bound for $b_r$.} The sum $\sum_pc_p^2$ is $\sum r^2\frac{h(h^2-1)}{12}=\frac12r^2\tau_r$, and the sum of the squares of all centred ranks is $\frac1{12}m(m^2-1)$. So $b_r$ is the quotient of the two. The number $c_p$ is the difference between $p$ and the mean of its chain. So $1-b_r$ is $\frac{12}{m(m^2-1)}$ times $\sum h(\overline p-\frac{m+1}2)^2$, where the sum is over the chains and $\overline p$ is the mean of the chain. The first place of a chain is one of $1,\dots,r$ and the last one is one of $m-r+1,\dots,m$. So $|\overline p-\frac{m+1}2|\le\frac{r-1}2$. This gives~\eqref{eq:brlow}.
\end{proof}

\subsection*{The random variable \texorpdfstring{$Q$}{Q}}

\begin{lemma}[Decomposition]\label{lem:decomp}
Let $m\ge4$, let $x_1,\dots,x_m$ be a normalized list, and let $w_e\ge0$ be weights with sum $1$ for the pairs $e=\{p,p'\}$ of different places in $\{1,\dots,m\}$. Put
\begin{equation}\label{eq:Q}
 Q=\frac{m-1}2\sum_{e=\{p,p'\}}w_e(X_p-X_{p'})^2,\qquad D_p=\sum_{e\ni p}w_e,\qquad t_p=\frac{m-1}{m-2}\Bigl(1-\frac{mD_p}2\Bigr).
\end{equation}
Then $\sum_pt_p=0$, and $Q=1-\sum_pt_pX_p^2+Q_2$ with $\EE Q_2=0$ and
\begin{equation}\label{eq:varQ2}
 \Var Q_2=\sigma^2\Bigl(U-\frac{2V}{m-2}+\frac{2(1-U-2V)}{(m-2)(m-3)}\Bigr),\qquad0\le\sigma^2\le\Bigl(\frac{m-1}m\Bigr)^2,
\end{equation}
where $U=\sum_ew_e^2$ and $V$ is the sum of $w_ew_{e'}$ over all unordered pairs of different edges with a common place. In particular
\begin{equation}\label{eq:varQ2simple}
 \Var Q_2\le U+\frac2{(m-2)(m-3)} .
\end{equation}
For the weights~\eqref{eq:w1} of the edges $\{j,j+1\}$
\begin{equation}\label{eq:tformula}
 t_p=\frac{3(2p-m-1)^2-(m^2-1)}{2(m+1)(m-2)},\qquad U=\frac{6(m^2+1)}{5m(m^2-1)},\qquad V=U-\frac6{m(m^2-1)} .
\end{equation}
\end{lemma}

\begin{proof}
Put
\[
 \phi(x)=\frac{m(m-1)}{2(m-2)}\Bigl(x^2-\frac1m\Bigr),\qquad\Psi(x,y)=\frac{m-1}2(x-y)^2-1-\phi(x)-\phi(y).
\]
Given $X_1$, the variable $X_2$ is uniform among the other members. So $\EE(X_2\mid X_1)=-\frac{X_1}{m-1}$, $\EE(X_2^2\mid X_1)=\frac{1-X_1^2}{m-1}$ and
\[
 \EE\Bigl(\frac{m-1}2(X_1-X_2)^2\Bigm|X_1\Bigr)-1=\frac{m-1}2X_1^2+X_1^2+\frac{1-X_1^2}2-1=\frac m2\Bigl(X_1^2-\frac1m\Bigr).
\]
Since $\sum_j\phi(x_j)=0$, we have $\EE(\phi(X_2)\mid X_1)=-\frac{\phi(X_1)}{m-1}$, and $\phi(X_1)-\frac{\phi(X_1)}{m-1}=\frac m2(X_1^2-\frac1m)$. Therefore
\begin{equation}\label{eq:degenerate}
 \EE\bigl(\Psi(X_1,X_2)\bigm|X_1\bigr)=0,\qquad\text{that is,}\quad\sum_{i\ne j}\Psi(x_j,x_i)=0\ \text{ for each }j.
\end{equation}
Let $Q_2=\sum_ew_e\Psi(X_p,X_{p'})$. Then $\EE Q_2=0$ and $Q-1-Q_2=\sum_pD_p\phi(X_p)=\sum_pD_p\frac{m(m-1)}{2(m-2)}(X_p^2-\frac1m)$. Here $D_p\frac{m(m-1)}{2(m-2)}=\frac{m-1}{m-2}-t_p$. The numbers $X_p^2-\frac1m$ have the sum $0$, and so have the $t_p$, because $\sum D_p=2$. So $Q-1-Q_2=-\sum_pt_pX_p^2$.

Let $\sigma^2=\EE\Psi(X_1,X_2)^2$. By~\eqref{eq:degenerate} $\Psi(X_1,X_2)$ is orthogonal to all functions of $X_1$ alone and of $X_2$ alone, and it differs from $-(m-1)X_1X_2$ by such functions. So $\sigma^2=\EE[\Psi(X_1,X_2)\cdot(-(m-1)X_1X_2)]$, and by the Cauchy--Schwarz inequality
\[
 \sigma^2\le(m-1)^2\,\EE X_1^2X_2^2=(m-1)^2\,\frac{1-\sum x_j^4}{m(m-1)}\le(m-1)^2\,\frac{1-\frac1m}{m(m-1)}=\Bigl(\frac{m-1}m\Bigr)^2 .
\]
Next consider the covariances of the variables $\Psi$ for two different edges. If the edges have a common place, \eqref{eq:degenerate} gives $\EE(\Psi(X_2,X_3)\mid X_1,X_2)=-\frac{\Psi(X_1,X_2)}{m-2}$, and the covariance is $-\frac{\sigma^2}{m-2}$. For disjoint edges fix $X_1=x_1$ and $X_2=x_2$. The sum of $\Psi(x_i,x_j)$ over all ordered pairs $i\ne j$ is $0$, and so are the sums over the pairs with $i\in\{1,2\}$ and over those with $j\in\{1,2\}$. By inclusion and exclusion the sum over the pairs with $i,j\notin\{1,2\}$ is $2\Psi(x_1,x_2)$. So the covariance is $\frac{2\sigma^2}{(m-2)(m-3)}$. The sum of $w_ew_{e'}$ over all ordered pairs of disjoint edges is $1-U-2V\ge0$. This proves~\eqref{eq:varQ2}, and~\eqref{eq:varQ2simple} follows from $\sigma^2\le1$, $V\ge0$ and $U\ge0$.

Let the weights be~\eqref{eq:w1}, with $w_0=w_m=0$. Then $D_p=w_{p-1}+w_p$, and
\[
 p(m-p)+(p-1)(m-p+1)=2p(m+1-p)-(m+1)=\tfrac12\bigl[(m^2-1)-(2p-m-1)^2\bigr].
\]
So $\frac{mD_p}2=\frac{3[(m^2-1)-(2p-m-1)^2]}{2(m^2-1)}$, and this gives the formula for $t_p$. From $\sum_{j<m}j^2(m-j)^2=\frac{m(m^4-1)}{30}$ we get $U$. Since $w_{j+1}-w_j=\frac{6(m-1-2j)}{m(m^2-1)}$ for $0\le j\le m-1$, we have $2U-2V=\sum_{j=0}^{m-1}(w_{j+1}-w_j)^2=\frac{36}{m^2(m^2-1)^2}\cdot\frac{m(m^2-1)}3$. This gives $V$.
\end{proof}

\section{Concentration at separated ranks}\label{sec:concentration}

\begin{theorem}[computer-assisted]\label{thm:conc}
Let $m\ge2$, let $t_1<\dots<t_m$ be real numbers with $t_{j+1}-t_j\ge1$, and let $X_1,\dots,X_m$ be given real numbers with centred norm $d>0$ in uniformly random order. Then for every interval $J$ of length $\Lambda$
\begin{equation}\label{eq:conc}
 \PP\Bigl(\sum_{j=1}^mt_jX_j\in J\Bigr)\le\frac1m\Bigl(c_1\frac\Lambda d+c_2\Bigr),\qquad c_1=\frac{11}5,\quad c_2=\frac{25}4 .
\end{equation}
\end{theorem}

The gaps may be larger than $1$, and this is essential for the induction: if a number is removed together with its rank, the other ranks are still separated, but in general they are no longer consecutive.

\begin{proof}
If we subtract the mean from all numbers, then $J$ is translated, and $\Lambda$ and $d$ do not change. If we multiply all numbers by $\lambda\ne0$, then $J$ is multiplied by $\lambda$, and $\Lambda$ and $d$ are multiplied by $|\lambda|$. So we may assume that the list is normalized, that is, centred with $d=1$. We use induction on $m$. For $m\le c_2$ the right side of~\eqref{eq:conc} is at least $1$. Let $m>c_2$, so $m\ge7$. Let $\mathcal E$ be the event in~\eqref{eq:conc}, $\alpha=\frac1{c_1}$, and let $A$ be the largest absolute value in the list.

\step{Case 1: $A\ge\alpha$} We may change the signs of all numbers together with $J$. So we may assume that $+A$ is in the list. Put the other $\mu=m-1$ numbers in random order and insert $+A$ at a uniformly random rank. By~\eqref{eq:insertcount}
\[
 m\,\PP(\mathcal E)=\EE N\le1+\frac{\Lambda+\EE R}A\le c_1\Lambda+1+\frac{\EE R}A .
\]
Let $d'$ be the centred norm of the other numbers. We have $\frac{d'}A=(A^{-2}-\frac m{m-1})^{1/2}\le(c_1^2-1)^{1/2}$. By~\eqref{eq:range} $\EE R\le\frac32d'$ for $m\le10$ and $\EE R\le\frac{11}7\sqrt{\frac{m-1}{m-2}}\,d'$ for $m\ge11$. The second factor is greater than $\frac32$ and is largest for $m=11$. So $1+\frac{\EE R}A\le1+\frac{11}7\sqrt{\frac{10}9}\,(c_1^2-1)^{1/2}\le c_2\ck$. This proves~\eqref{eq:conc}.

\step{Case 2: $A<\alpha$} Use Lemma~\ref{lem:decomp} with the weights~\eqref{eq:w1}. Let $p=m\,\PP(\mathcal E)$. Since $\one_{\mathcal E}=(Q+\sum_jt_j'X_j^2-Q_2)\one_{\mathcal E}$, where $t_j'$ is the number $t_j$ of~\eqref{eq:tformula},
\begin{equation}\label{eq:three}
 p=m\,\EE Q\one_{\mathcal E}+m\sum_jt_j'\,\EE X_j^2\one_{\mathcal E}-m\,\EE Q_2\one_{\mathcal E}.
\end{equation}
\emph{The first term} is at most $\frac32(\Lambda+2\alpha)$ by Lemma~\ref{lem:swap} with $r=1$ and $\alpha$ in place of $A$.

\emph{The second term.} Condition on the number at rank $j$, say $X_j=x$. The other $m-1$ numbers are in random order, their ranks are separated, and the square of their centred norm is $1-x^2-\frac{x^2}{m-1}\ge d_0^2$, $d_0=(1-\frac m{m-1}\alpha^2)^{1/2}>0$. By the induction hypothesis the conditional probability of $\mathcal E$ is at most $\frac1{m-1}(c_1\Lambda/d_0+c_2)$. Since $\EE X_j^2=\frac1m$, the second term is at most
\[
 \varrho\,\Bigl(\frac{c_1\Lambda}{d_0}+c_2\Bigr),\qquad\varrho=\frac1{m-1}\sum_j(t_j')^+ .
\]

\emph{The third term.} Since $\EE Q_2=0$, we have $|\EE Q_2\one_{\mathcal E}|=|\EE Q_2(\one_{\mathcal E}-\PP(\mathcal E))|\le(\Var Q_2\cdot\frac pm(1-\frac pm))^{1/2}$. For the weights~\eqref{eq:w1} we have $V\le U$, so the bracket in~\eqref{eq:varQ2} is not negative, and
\[
 m\Var Q_2\le\mathcal W=m\Bigl(\frac{m-1}m\Bigr)^2\Bigl(U-\frac{2V}{m-2}+\frac{2(1-U-2V)}{(m-2)(m-3)}\Bigr).
\]
Hence the third term is at most $\sqrt{\mathcal Wp(1-p/m)}$. Together
\begin{equation}\label{eq:pineq}
 p\le\tfrac32(\Lambda+2\alpha)+\varrho\Bigl(\frac{c_1\Lambda}{d_0}+c_2\Bigr)+\sqrt{\mathcal Wp\Bigl(1-\frac pm\Bigr)} .
\end{equation}

Suppose that~\eqref{eq:conc} is false, that is, $p>c_1\Lambda+c_2$. Then $c_2<p\le m$ and $\Lambda<(p-c_2)/c_1$. Insert this into~\eqref{eq:pineq}. The result is
\begin{equation}\label{eq:impossible}
 \theta p-\zeta<\sqrt{\mathcal Wp\Bigl(1-\frac pm\Bigr)},\qquad\theta=1-\frac3{2c_1}-\frac\varrho{d_0},\qquad\zeta=3\alpha+\varrho c_2-(1-\theta)c_2 .
\end{equation}
We show that~\eqref{eq:impossible} is false for all $p\in[c_2,m]$. This is a statement about finitely many explicit numbers for each $m$.

\step{Verification} The program \texttt{permutation\_bound.py} works with fractions. For $c_2<m<4096$ it computes $U$, $V$, $\mathcal W$ and $\varrho$ exactly and a lower bound for $d_0$. (A smaller $d_0$ makes $\theta p-\zeta$ smaller for $p\ge c_2$, so this is allowed.) It checks that the linear function $\theta p-\zeta$ is not negative at $p=c_2$ and, unless $\theta>0$, at $p=m$. So it is not negative on $[c_2,m]$. Then it checks that the quadratic polynomial $(\theta p-\zeta)^2-\mathcal Wp(1-\frac pm)$ in $p$, whose leading coefficient is positive, is not negative at its minimum on $[c_2,\infty)$. So~\eqref{eq:impossible} is false.

For $m\ge4096$ we use bounds that do not depend on $m$. Put $z_j=(2j-m-1)/m$. By~\eqref{eq:tformula} $(t_j')^+\le\frac{m^2(3z_j^2-1)^++1}{2(m+1)(m-2)}$. The $z_j$ are the midpoints of the $m$ parts of a division of $[-1,1]$ into intervals of equal length. The function $\frac12(3z^2-1)^+$ is convex, so its mean over the $z_j$ is at most its mean over $[-1,1]$, which is $\frac1{3\sqrt3}<0.192451\ck$. Hence
\begin{equation}\label{eq:rhobound}
 \varrho\le\frac m{m-1}\cdot\frac{0.192451+\frac1{2m^2}}{1-\frac1m-\frac2{m^2}},\qquad\mathcal W\le\frac{6(m^2+1)}{5(m^2-1)}+\frac{2m}{(m-2)(m-3)} .
\end{equation}
For the second bound we left out the term with $V$ and used~\eqref{eq:tformula}. The two bounds in~\eqref{eq:rhobound} decrease in $m$, and $d_0$ increases. So~\eqref{eq:pineq} remains true for all $m\ge4096$ if $\varrho$, $\mathcal W$ and $d_0$ are replaced by the bounds for $m=4096$ and $1-\frac pm$ by $1$. With these numbers in~\eqref{eq:impossible} the program checks $\theta>0$, $\theta c_2-\zeta\ge0$ and that $(\theta p-\zeta)^2-\mathcal Wp$ is not negative at its minimum on $[c_2,\infty)$. This contradicts~\eqref{eq:impossible} for all $m\ge4096$ and completes the induction.
\end{proof}

\section{Coupling ranks and uniform variables}\label{sec:coupling}

Let $n\ge2$ and $m=n-1$, let $v_1,\dots,v_m$ be real numbers, not all $0$, and
\[
 T=\sum_iv_i,\qquad d^2=\sum_iv_i^2>0 .
\]
Let $V_1,\dots,V_m$ be independent and uniform on $[0,1]$, and let $r_i$ be the rank of $V_i$ among them, counted from below. Then $(r_i)$ is a uniformly random permutation of $1,\dots,m$. Put
\begin{equation}\label{eq:XY}
 \Yc=\sum_iv_iV_i,\qquad Y=\sum_iv_i\frac{r_i}n .
\end{equation}
Let $J_T$ be the open interval between $0$ and $T$.

\step{Rows} Let $B$ be a generic list with $k\ge2$ members and $n\ge k$. Fix a row $i\in B$ and all signs except $\eps_i$. Let $v_1,\dots,v_m$ be the $k-1$ numbers $\eps_ja_j$, $j\in B\setminus i$, and $n-k$ zeros. Then $T=S_{B\setminus i}$, and $Y$ has the law of $\frac1nW_i$ in~\eqref{eq:Theta}. So the probability that $i$ passes the age test, given the signs, is $\PP(Y\in J_T\mid\eps)$. In the row sum for random times $Y$ is replaced by $\Yc$, see~\eqref{eq:Frow}. Hence
\begin{equation}\label{eq:rowdiff}
 \Theta_n(B)-F(B)=\sum_{i\in B}\EE\Bigl[\one\bigl[|S_{B\setminus i}|<a_i\bigr]\bigl(\PP(Y\in J_T\mid\eps)-\PP(\Yc\in J_T\mid\eps)\bigr)\Bigr],
\end{equation}
where $Y$, $\Yc$ and $T$ belong to the row $i$. Here $\PP(\Yc\in J_T\mid\eps)=G_{B\setminus i}(|S_{B\setminus i}|)$.

\begin{lemma}\label{lem:coupling}
We have $\EE(\Yc\mid r_1,\dots,r_m)=Y$ and
\begin{equation}\label{eq:Zsecond}
 \EE(Y-\Yc)^2=\frac{d^2+T^2}{12n} .
\end{equation}
\end{lemma}

\begin{proof}
Given the ranks, $V_i$ is the $r_i$-th order statistic, and its mean is $\frac{r_i}n$. This is the first claim. It implies $\EE(Y-\Yc)^2=\Var\Yc-\Var Y$. We have $\Var\Yc=\frac{d^2}{12}$. For $m=1$ the variable $Y$ is constant and $T^2=d^2$, and the claim holds. Let $m\ge2$. The numbers $\frac rn$, $1\le r\le m$, have the mean $\frac12$, and the sum of the squares of their deviations is $\frac{m(m^2-1)}{12n^2}=\frac{m(m-1)}{12n}$. So~\eqref{eq:permvar} gives $\Var Y=\frac m{12n}\bigl(d^2-\frac{T^2}m\bigr)=\frac{md^2-T^2}{12n}$. Since $n-m=1$, the difference is $\frac{d^2+T^2}{12n}$.
\end{proof}

\step{Insertion} Suppose that $m\ge2$ and that one of the numbers $v_i$ is $+A$ with $A>0$. Let $T_0=T-A$ and $d_0^2=d^2-A^2$ be the sum and the sum of the squares of the others. Let $z_1,\dots,z_{m-1}$ be the others in random order, and
\begin{equation}\label{eq:shorter}
 P_i=\sum_{j\le i}z_j,\qquad Y_0=\sum_{j=1}^{m-1}\frac jm\,z_j,\qquad\Yc_0=\sum_{j=1}^{m-1}V_{(j)}z_j ,
\end{equation}
where $V_{(1)}<\dots<V_{(m-1)}$ are the order statistics of $m-1$ independent uniform variables, independent of the order. Let $V$ be another independent uniform variable and $r=\lceil mV\rceil$. Then $r$ is uniform on $\{1,\dots,m\}$. If $A$ is inserted at rank $r$, the numbers $z_j$ with $j\ge r$ get the rank $j+1$. So
\begin{equation}\label{eq:insertY}
 nY=mY_0+T_0-P_{r-1}+rA\quad\text{in law},\qquad\Yc=\Yc_0+AV\quad\text{in law}.
\end{equation}
The pair $(Y_0,\Yc_0)$ is the pair $(Y,\Yc)$ for the $m-1$ numbers $z_j$, with $m$ in place of $n$.

\section{Hinge functions and intervals}\label{W3:sec:hinge}

We compare the laws of $Y$ and $\Yc$ in~\eqref{eq:XY}. All bounds are uniform in the numbers $v_i$. Zeros are allowed among them. For real $t$ let $\eta_t(y)=(y-t)^+$. For $s,t\in[0,1]$ let $K(s,t)=\min(s,t)-st$, and put
\[
 \mathcal K=\sum_{i,j=1}^mv_iv_jK(V_i,V_j).
\]

\begin{lemma}\label{W3:lem:kernel}
We have $\mathcal K\ge0$ and $\EE\mathcal K=\frac1{12}(d^2+T^2)$. For every Lipschitz function $g$ on the real line
\begin{equation}\label{W3:eq:kernel}
 n\,\EE\bigl[(\Yc-Y)\,g(\Yc)\bigr]=\EE\bigl[\mathcal K\,g'(\Yc)\bigr].
\end{equation}
\end{lemma}

\begin{proof}
For $s,t\in[0,1]$ we have $K(s,t)=\int_0^1(\one[z<s]-s)(\one[z<t]-t)\,dz$. So
\begin{equation}\label{W3:eq:square}
 \mathcal K=\int_0^1\Bigl(\sum_iv_i\bigl(\one[z<V_i]-V_i\bigr)\Bigr)^2dz\ge0 .
\end{equation}
Moreover $\EE K(V_i,V_i)=\frac12-\frac13=\frac16$ and $\EE K(V_i,V_j)=\frac13-\frac14=\frac1{12}$ for $i\ne j$. So $\EE\mathcal K=\frac{d^2}6+\frac{T^2-d^2}{12}$.

The derivative $g'$ exists outside a null set, and $\Yc$ has a density because $d>0$. So $g'(\Yc)$ is defined almost surely. For given $V_j$, $j\ne i$, the variable $g(\Yc)$ is a Lipschitz function of $V_i$ with the derivative $v_ig'(\Yc)$. (For $v_i=0$ it is constant.) We have $r_i=1+\sum_{j\ne i}\one[V_j<V_i]$. Since $n=(m-1)+2$,
\[
 n(\Yc-Y)=\sum_iv_i(nV_i-r_i)=\sum_iv_i(2V_i-1)-\sum_{i\ne j}v_i\bigl(\one[V_j<V_i]-V_i\bigr).
\]
Multiply by $g(\Yc)$ and take means. In the first sum integrate by parts over $V_i$. The function $-t(1-t)$ has the derivative $2t-1$ and vanishes at $0$ and $1$. So
\[
 \EE v_i(2V_i-1)g(\Yc)=\EE v_i^2V_i(1-V_i)g'(\Yc)=\EE v_i^2K(V_i,V_i)g'(\Yc).
\]
In the second sum integrate by parts over $V_j$. For fixed $s$ the function $t\mapsto K(s,t)$ has the derivative $\one[t<s]-s$ for $t\ne s$ and vanishes at $0$ and $1$. So
\[
 -\EE v_i\bigl(\one[V_j<V_i]-V_i\bigr)g(\Yc)=\EE v_iv_jK(V_i,V_j)g'(\Yc).
\]
The sum of all terms is the right side of~\eqref{W3:eq:kernel}.
\end{proof}

\begin{proposition}[Hinge functions]\label{W3:hinge}
Let $m=n-1\ge1024$. Then for all real $t$
\begin{equation}\label{W3:eq:hinge}
 0\le n\bigl(\EE\,\eta_t(\Yc)-\EE\,\eta_t(Y)\bigr)\le0.35\,d+0.22\,\frac{T^2}d .
\end{equation}
\end{proposition}

\begin{proof}
The left inequality is Jensen's inequality, since $\EE(\Yc\mid r_1,\dots,r_m)=Y$. If all numbers $v_i$ and $t$ are multiplied by the same positive number, both sides of the right inequality are multiplied by it. So let $d=1$.

\step{Case 1: $\max|v_i|\le\frac14$} Put the positive $v_i$ in decreasing order. Those at the odd places go into group~$1$ and those at the even places into group~$2$. Do the same with the negative $v_i$, in decreasing order of $|v_i|$. Zeros go into any group. Let $d_j^2$ and $T_j$ be the sum of the squares and the sum of the members of group $j$. The alternating sum of a decreasing list of positive numbers lies between $0$ and its first member. So $0\le d_1^2-d_2^2\le\frac2{16}$ and $|T_1-T_2|\le\frac14$. With $d_1^2+d_2^2=1$ we get $p=d_2^2\in[\frac7{16},\frac12]$. Let $\mathcal K_j$ be the variable $\mathcal K$ for group $j$ alone. By~\eqref{W3:eq:square} and $(x+y)^2\le2x^2+2y^2$ we have $\mathcal K\le2\mathcal K_1+2\mathcal K_2$, and Lemma~\ref{W3:lem:kernel} for a group gives $\EE\mathcal K_j=\frac1{12}(d_j^2+T_j^2)$.

Let $\beta>0$, and let $g$ be $0$ on $(-\infty,t]$, $1$ on $[t+\beta,\infty)$ and linear between. Given the $V_i$ of group $j$, the number $\mathcal K_j$ is fixed, and $\Yc$ has a density of at most $\sqrt2/d_{3-j}$ by Lemma~\ref{lem:ball}. So the conditional mean of $g'(\Yc)$ is at most $\sqrt2/d_{3-j}$. With~\eqref{W3:eq:kernel}
\[
 n\,\EE\bigl[(\Yc-Y)g(\Yc)\bigr]\le\frac{\sqrt2}6\Bigl(\frac{d_1^2+T_1^2}{d_2}+\frac{d_2^2+T_2^2}{d_1}\Bigr)\le\frac{\sqrt2}6\Bigl(\frac{1-p}{\sqrt p}+\frac p{\sqrt{1-p}}+\frac{T^2+\frac1{16}}{2\sqrt p}\Bigr).
\]
In the second step we used $d_2\le d_1$ and $T_1^2+T_2^2=\frac12(T^2+(T_1-T_2)^2)$. The function $\frac{1-p}{\sqrt p}=p^{-1/2}-p^{1/2}$ is convex. So the sum of the first two terms is convex in $p$. It is symmetric about $\frac12$, and hence it does not increase on $[\frac7{16},\frac12]$. The third term decreases in $p$. So the bound is largest at $p=\frac7{16}$, and there it is at most $0.35+0.22\,T^2\ck$.

As $\beta\to0$, the bounded functions $g$ tend to $\one[y>t]$. So $n\,\EE(\Yc-Y)\one[\Yc>t]\le0.35+0.22\,T^2$. Finally
\[
 \eta_t(\Yc)-\eta_t(Y)\le(\Yc-Y)\,\one[\Yc>t].
\]
Indeed, for $\Yc>t$ the left side is $\Yc-t-(Y-t)^+\le\Yc-Y$, and for $\Yc\le t$ it is $-(Y-t)^+\le0$. This proves~\eqref{W3:eq:hinge} in Case~1.

\step{Case 2: $\max|v_i|>\frac14$} If all $v_i$ change their signs, the difference in~\eqref{W3:eq:hinge} changes into the difference for $-t$, because $\eta_t(-y)=\eta_{-t}(y)-y-t$ and $\EE Y=\EE\Yc$. So we may assume that a member of largest absolute value is $+A$, with $\frac14<A\le1$. Use~\eqref{eq:shorter} and~\eqref{eq:insertY}, with $d_0^2=1-A^2$. We compare $Y$ and $\Yc$, in the form~\eqref{eq:insertY}, with $Y'=Y_0+AV$.

\emph{From $Y'$ to $\Yc$.} The function $\Gamma(y)=\EE\eta_t(y+AV)$ has a derivative with Lipschitz constant $\frac1A$. By Lemma~\ref{lem:coupling}, for the $m-1$ numbers $z_j$, we have $\EE(\Yc_0\mid(z_j))=Y_0$ and $\EE(\Yc_0-Y_0)^2=\frac{d_0^2+T_0^2}{12m}$. (If all $z_j$ are $0$, then $Y_0=\Yc_0=0$, and this remains true.) So the linear term in the expansion of $\Gamma(\Yc_0)$ at $Y_0$ has mean $0$, and
\begin{equation}\label{W3:eq:cost1}
 n\bigl(\EE\,\eta_t(\Yc)-\EE\,\eta_t(Y')\bigr)\le\frac{n(d_0^2+T_0^2)}{24mA}=\frac{n(1+T^2)}{24mA}-\frac{nT}{12m},
\end{equation}
because $d_0^2+T_0^2=1-A^2+(T-A)^2=1+T^2-2AT$.

\emph{From $Y$ to $Y'$.} The function $\eta_t$ is convex. So $\eta_t(Y)\ge\eta_t(Y')+(Y-Y')\one[Y'>t]$. Let $Q_r=\sum_{j\ge r}z_j=T_0-P_{r-1}$. By~\eqref{eq:insertY}
\[
 n(Y-Y')=A(r-nV)+Q_r-Y_0 .
\]
Let $p$ be the number in $[0,1]$ that is nearest to $\frac{t-Y_0}A$. It depends only on the order $(z_j)$. Up to null sets $Y'>t$ means $V>p$. So
\begin{equation}\label{W3:eq:cost2}
 n\bigl(\eta_t(Y')-\eta_t(Y)\bigr)\le-\bigl(A(r-nV)+Q_r-Y_0\bigr)\one[V>p] .
\end{equation}
Put $\overline z_j=z_j-\frac{T_0}{m-1}$, $\overline Q_r=\sum_{j\ge r}\overline z_j$, $\overline Y_0=\sum_j\frac jm\overline z_j$ and $\zeta_r=\overline Q_r-\overline Y_0$. Since $Q_r=\frac{m-r}{m-1}T_0+\overline Q_r$ and $Y_0=\frac12T_0+\overline Y_0$,
\[
 Q_r-Y_0=-\frac{T_0}{m-1}\Bigl(r-\frac{m+1}2\Bigr)+\zeta_r .
\]

\emph{The part $\zeta_r$.} For a fixed order $\sum_{r=1}^m\overline Q_r=\sum_jj\overline z_j=m\overline Y_0$. So $\zeta_r$ has mean $0$ over $r$, and $\EE\zeta_r^2=\EE\overline Q_r^2-\EE\overline Y_0^2$. Let $\overline d\le d_0\le1$ be the norm of the list $(\overline z_j)$. By~\eqref{eq:permvar} the variance of $\overline Q_r$ for fixed $r$ is $\frac{(m-r)(r-1)}{(m-1)(m-2)}\overline d^2$. The mean of this over $r$ is $\frac16\overline d^2$. In the same way $\EE\overline Y_0^2=\frac{m-1}{12m}\overline d^2$, because $\sum_{j=1}^{m-1}(\frac jm-\frac12)^2=\frac{(m-1)(m-2)}{12m}$. So $\EE\zeta_r^2=\frac{m+1}{12m}\overline d^2$. For a fixed order $p$ is fixed and the mean of $\zeta_r$ over $V$ is $0$. So
\[
 -\EE\zeta_r\one[V>p]=-\EE\zeta_r\bigl(\one[V>p]-\tfrac12\bigr)\le\tfrac12\EE|\zeta_r|\le\Bigl(\frac{m+1}{48m}\Bigr)^{1/2}.
\]

\emph{The other part.} Let $\tau=mp-\lfloor mp\rfloor$. For almost all $V$ we have $r=mV+\frac12+w(V)$ with $w(V)=\frac12-(mV-\lfloor mV\rfloor)$. So
\[
 A(r-nV)-\frac{T_0}{m-1}\Bigl(r-\frac{m+1}2\Bigr)=-\Bigl(A+\frac{mT_0}{m-1}\Bigr)\bigl(V-\tfrac12\bigr)+\Bigl(A-\frac{T_0}{m-1}\Bigr)w(V).
\]
We have $\int_p^1(V-\frac12)\,dV=\frac{p(1-p)}2$. The integral of $w$ over $[0,1]$ and over each interval $[\frac lm,\frac{l+1}m]$ is $0$. So $\int_p^1w\,dV=-\frac1m\int_0^\tau(\frac12-s)\,ds=-\frac{\tau(1-\tau)}{2m}$. Hence the contribution of this part to the mean of the right side of~\eqref{W3:eq:cost2}, for a fixed order, is
\[
 \Bigl(A+\frac{mT_0}{m-1}\Bigr)\frac{p(1-p)}2+\Bigl(A-\frac{T_0}{m-1}\Bigr)\frac{\tau(1-\tau)}{2m} .
\]
Here $A+\frac{mT_0}{m-1}=\frac{mT-A}{m-1}\le\frac{mT^+}{m-1}$ and $A-\frac{T_0}{m-1}=\frac{mA-T}{m-1}\le\frac{m+|T|}{m-1}$. So it is at most
\[
 \frac{mT^+}{8(m-1)}+\frac1{8(m-1)}+\frac{|T|}{8m(m-1)} .
\]

\emph{Sum.} Add this, the bound for the part $\zeta_r$ and~\eqref{W3:eq:cost1}, where $\frac1A<4$. For $m\ge1024$ we have $\frac{m+1}{6m}<0.167$, $(\frac{m+1}{48m})^{1/2}<0.145$ and $\frac1{8(m-1)}<0.00013\ck$. The terms that are linear in $T$ add up to at most $0.084\,|T|\ck$. For $T>0$ this is so because $\frac m{8(m-1)}-\frac{m+1}{12m}+\frac1{8m(m-1)}<0.084$, and for $T<0$ because $\frac{m+1}{12m}+\frac1{8m(m-1)}<0.084$. (All these expressions, except the difference for $T>0$, decrease in $m$. In this difference $\frac m{8(m-1)}+\frac1{8m(m-1)}$ decreases, and $\frac{m+1}{12m}>\frac1{12}$.) So the difference in~\eqref{W3:eq:hinge} is at most
\[
 0.167(1+T^2)+0.14513+0.084\,|T|\le0.35+0.22\,T^2 .
\]
The last step holds because $0.084^2<4\cdot(0.22-0.167)(0.35-0.167-0.14513)\ck$.
\end{proof}

\begin{proposition}[Intervals]\label{W3:interval}
\textup{(a)} Let $m=n-1\ge1024$. For every interval $J$
\begin{equation}\label{W3:eq:D3}
 \PP(Y\in J)-\PP(\Yc\in J)\le2\Bigl(\frac{2\sqrt2\,(0.35+0.22\,T^2/d^2)}n\Bigr)^{1/2}.
\end{equation}
If $v_j=\eps_jc_j$ with independent fair signs $\eps_j$ and fixed numbers $c_j$, and if $J$ is an interval that may depend on the signs, then
\begin{equation}\label{W3:eq:D3avg}
 \EE\bigl(\PP(Y\in J\mid\eps)-\PP(\Yc\in J\mid\eps)\bigr)^+\le\frac{2.55}{\sqrt n} .
\end{equation}
\textup{(b)} Let $m\ge1025$. Suppose that a member of largest absolute value is $+A$, and let $T_0=T-A$ and $d_0^2=d^2-A^2>0$. If $T<mA$, then
\begin{equation}\label{W3:eq:D4gen}
 m\bigl(\PP(Y\in J_T)-\PP(\Yc\in J_T)\bigr)\le1+\frac{2|T|+(T-A)^++2.273\,d_0+0.44\,T_0^2/d_0}{A-T/m} .
\end{equation}
If $T\le A$, then
\begin{equation}\label{W3:eq:D4}
 m\bigl(\PP(Y\in J_T)-\PP(\Yc\in J_T)\bigr)\le1+\frac{2|T|+2.273\,d_0+0.44\,T_0^2/d_0}A .
\end{equation}
\end{proposition}

\begin{proof}
(a) Let $c\le c'$ be the ends of $J$ and $\beta>0$. The function
\[
 \phi=\tfrac1\beta\bigl(\eta_{c-\beta}-\eta_c-\eta_{c'}+\eta_{c'+\beta}\bigr)
\]
is $1$ on $[c,c']$, decreases linearly to $0$ at $c-\beta$ and at $c'+\beta$, and is $0$ elsewhere. So $\PP(Y\in J)\le\EE\phi(Y)$. By~\eqref{W3:eq:hinge} $\EE\phi(Y)-\EE\phi(\Yc)\le\frac2{\beta n}(0.35\,d+0.22\,T^2/d)$. Indeed the terms with the coefficient $+1$ contribute nothing positive, and each of the two others contributes at most half of this bound. By Lemma~\ref{lem:ball} $\Yc$ has a density of at most $\sqrt2/d$, and the two triangles have the area $\beta$ together. So $\EE\phi(\Yc)\le\PP(\Yc\in J)+\sqrt2\,\beta/d$. The minimum of the sum of the two bounds over $\beta$ is the right side of~\eqref{W3:eq:D3}.

In the situation of~\eqref{W3:eq:D3avg} the norm $d$ does not depend on the signs, and $\EE T^2=d^2$. By Jensen's inequality the mean of the right side of~\eqref{W3:eq:D3} is at most $2(2\sqrt2\cdot0.57/n)^{1/2}\le2.55/\sqrt n\ck$.

(b) Use~\eqref{eq:shorter} and~\eqref{eq:insertY}. For a fixed order $(z_j)$ let $N$ be the number of ranks $r\in\{1,\dots,m\}$ for which $\Upsilon_r=mY_0+T_0-P_{r-1}+rA$ lies in $nJ_T$. So $m\,\PP(Y\in J_T)=\EE N$. We have $\Upsilon_{r+1}-\Upsilon_r=A-z_r\ge0$, $\Upsilon_1=mY_0+T$ and $\Upsilon_m=mY_0+mA$. The interval $[\Upsilon_1,\Upsilon_m]$ has the length $mA-T>0$, and its centre is
\[
 mY_0+\tfrac12(mA+T)=\tfrac12nT+m\bigl(Y_0-\tfrac12T_0\bigr).
\]
The centre of $nJ_T$ is $\frac12nT$. Let $O$ be the length of $[\Upsilon_1,\Upsilon_m]\cap nJ_T$. The $r$ with $\Upsilon_r\in nJ_T$ are consecutive. If $N\ge1$, the $N-1$ steps between them add up to at most $O$. Since $A-\frac{T_0}{m-1}=\frac{mA-T}{m-1}$, the sum of these steps is $(N-1)\frac{mA-T}{m-1}$ minus a sum of $N-1$ consecutive numbers $z_j-\frac{T_0}{m-1}$. So
\begin{equation}\label{W3:eq:steps}
 (N-1)\,\frac{mA-T}{m-1}\le O+R,
\end{equation}
where $R$ is the range of the partial sums of the numbers $z_j-\frac{T_0}{m-1}$. This is also true for $N=0$. By~\eqref{eq:range} with $\mu=m-1\ge1024$ we have $\EE R\le1.573\,d_0\ck$, since the centred norm is at most $d_0$.

Now replace the length $mA-T$ of the first interval by $mA$ and the length $n|T|$ of the second one by $m|T|$, and keep the centres. The first change makes the overlap smaller by at most $|T|$, and only if $T<0$. The second one makes it smaller by at most $|T|$. So $O\le2|T|+m\,o(Y_0-\frac12T_0)$, where $o(y)$ is the length of the overlap of $[y-\frac A2,y+\frac A2]$ and $[-\frac{|T|}2,\frac{|T|}2]$. With $\alpha=\frac12(A+|T|)$ and $\alpha'=\frac12\bigl|A-|T|\bigr|$
\[
 o(y)=(\alpha-|y|)^+-(\alpha'-|y|)^+=\eta_{-\alpha}(y)-\eta_{-\alpha'}(y)-\eta_{\alpha'}(y)+\eta_\alpha(y).
\]
Apply~\eqref{W3:eq:hinge} to the $m-1\ge1024$ numbers $z_j$, with $m$ in place of $n$. As in (a) only the two hinge functions with a negative sign cost something, and
\[
 m\,\EE\,o\bigl(Y_0-\tfrac12T_0\bigr)\le m\,\EE\,o\bigl(\Yc_0-\tfrac12T_0\bigr)+0.7\,d_0+0.44\,\frac{T_0^2}{d_0} .
\]
With the uniform variable $V$ the number $\EE\,o(\Yc_0-\frac12T_0)$ is $A$ times the probability that $\Yc_0-\frac12T_0+A(V-\frac12)=\Yc_0+AV-\frac12T$ lies in $[-\frac{|T|}2,\frac{|T|}2]$. By~\eqref{eq:insertY} this is $A\varpi$ with $\varpi=\PP(\Yc\in J_T)$. Take the mean of~\eqref{W3:eq:steps}. With $E=2|T|+2.273\,d_0+0.44\,T_0^2/d_0$ we get
\[
 m\,\PP(Y\in J_T)\le1+\frac{m-1}{mA-T}\,(mA\varpi+E),
\]
and
\[
 \frac{(m-1)mA}{mA-T}\,\varpi-m\varpi=\frac{m(T-A)}{mA-T}\,\varpi=\frac{T-A}{A-T/m}\,\varpi .
\]
Moreover $\frac{m-1}{mA-T}\le\frac1{A-T/m}$. This proves~\eqref{W3:eq:D4gen}, because $\varpi\le1$. If $T\le A$, then $(m-1)A\le mA-T$, so $\frac{m-1}{mA-T}\le\frac1A$, and the term with $\varpi$ is not positive. This proves~\eqref{W3:eq:D4}.
\end{proof}

\section{Lists of small numbers}\label{W3:sec:small}

If all numbers $v_i$ are small, \eqref{W3:eq:D3} is not good enough. Theorem~\ref{thm:conc} has the right form, but its constant $2.2$ is too large. We improve it to $1.431$ for long lists and consecutive ranks. We use swaps at the distances $1,\dots,10$ and remove ten numbers one after the other. After a removal the ranks are no longer consecutive. This is why the lemmas in Section~\ref{sec:perm} are stated for separated ranks and arbitrary intervals. Section~\ref{X:sec:hybrid} uses the two proofs of this section with other numbers. For $1\le r\le10$ let $\alpha_r=\frac{11-r}{55}$. Then
\begin{equation}\label{eq:alphas}
 \sum_r\alpha_r=1,\qquad\sum_rr\alpha_r=4,\qquad\sum_r\alpha_r^2=\frac{385}{3025}=\frac{42}{330} .
\end{equation}

\begin{lemma}[One removal]\label{lem:removal}
Let $m\ge2038$, let $x_1,\dots,x_m$ be a normalized list with $|x_j|\le A\le\frac25$, let $t_1<\dots<t_m$ be separated ranks, $J$ an interval of length $\Lambda$ and $\mathcal E$ the event $\sum t_jX_j\in J$. Let $d_0=(1-\frac m{m-1}A^2)^{1/2}$. Suppose that for each $j$ and each possible value $x$ of $X_j$
\begin{equation}\label{eq:removalhyp}
 \PP(\mathcal E\mid X_j=x)\le\frac1{m-1}\Bigl(c'\frac\Lambda{d_0}+c''\Bigr)
\end{equation}
with constants $c',c''\ge0$. Let $g\ge\frac{1.382+0.25A^2}{b_r}$ for $1\le r\le10$, and $w=\frac{0.517\,m}{m-1}$. Then
\begin{equation}\label{eq:removal}
 m\,\PP(\mathcal E)\le\frac1{1.499}\Bigl(g+\frac{wc'}{d_0}\Bigr)\Lambda+\frac1{1.499}\Bigl(8gA+wc''+\frac{0.156}{0.072}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Give the edge $\{p,p+r\}$, $1\le r\le10$, the weight $w_e=\alpha_rw_e^{(r)}$ with $w^{(r)}$ from~\eqref{eq:edgeweight}. The sum of all weights is $1$, and different $r$ have disjoint sets of edges. Use Lemma~\ref{lem:decomp}. Its variable $Q$ is $\sum_r\alpha_rQ^{(r)}$. By Lemma~\ref{lem:swap}
\begin{equation}\label{eq:rem1}
 m\,\EE Q\one_{\mathcal E}\le\sum_r\alpha_rg\,(\Lambda+2rA)=g(\Lambda+8A).
\end{equation}

\emph{The numbers $t_p$ of~\eqref{eq:Q}.} On a chain of length $h$ the sum of the weights $j(h-j)$ of the one or two edges at the $j$-th place is $2j(h+1-j)-(h+1)\le\frac12(h+1)^2-(h+1)\le\frac{h^2}2$. By~\eqref{eq:Qr} $\tau_r=\frac{b_rm(m^2-1)}{6r^2}$, and $h\le\frac{m+r}r$. So $w^{(r)}$ has at each place $p$ the degree
\[
 D_p^{(r)}\le\frac{h^2}{2\tau_r}\le\frac{3(m+r)^2}{b_rm(m^2-1)} .
\]
With~\eqref{eq:brlow}, $r\le10$ and $m\ge2038$ the degrees $D_p=\sum\alpha_rD_p^{(r)}$ satisfy $\frac{m-1}{m-2}(\frac{mD_p}2-1)\le0.517\ck$, that is,
\begin{equation}\label{eq:tlow}
 t_p\ge-0.517 .
\end{equation}

\emph{The variance of $Q_2$.} Since $\sum_jj^2(h-j)^2=\frac{h(h^4-1)}{30}$ is $\frac{h^2+1}5$ times $\sum_jj(h-j)$, the sum of the squares of the weights $w^{(r)}$ is at most
\[
 \frac1{\tau_r}\max_h\frac{h^2+1}5\le\frac{6\bigl((m+r)^2+r^2\bigr)}{5\,b_rm(m^2-1)} .
\]
So by~\eqref{eq:varQ2simple}, \eqref{eq:alphas} and~\eqref{eq:brlow}
\begin{equation}\label{eq:rem2}
 m\Var Q_2\le\max_{r\le10}\frac{6\bigl((m+r)^2+r^2\bigr)}{5\,b_r(m^2-1)}\cdot\frac{42}{330}+\frac{2m}{(m-2)(m-3)}<0.156\ck .
\end{equation}
The bounds used for~\eqref{eq:tlow} and~\eqref{eq:rem2} decrease in $m$. So it suffices to insert $m=2038$, $r=10$ and $b_r\ge1-\frac{243}{2038^2-1}$.

\emph{The recursion.} Let $\varpi=\PP(\mathcal E)$. We have $\one_{\mathcal E}=(Q+\sum_pt_pX_p^2-Q_2)\one_{\mathcal E}$ and $\sum_pX_p^2=1$. So
\[
 1.517\,\varpi=\EE Q\one_{\mathcal E}+\sum_p(t_p+0.517)\,\EE X_p^2\one_{\mathcal E}-\EE Q_2\one_{\mathcal E} .
\]
The coefficients $t_p+0.517$ are not negative, and their sum is $0.517\,m$. By~\eqref{eq:removalhyp} and $\EE X_p^2=\frac1m$ we have $\EE X_p^2\one_{\mathcal E}\le\frac1{m(m-1)}(c'\Lambda/d_0+c'')$. The Cauchy--Schwarz inequality gives $|\EE Q_2\one_{\mathcal E}|\le(\varpi\Var Q_2)^{1/2}$. Multiply by $m$ and use~\eqref{eq:rem1} and~\eqref{eq:rem2}. With $q=m\varpi$
\[
 1.517\,q\le g(\Lambda+8A)+w\Bigl(\frac{c'\Lambda}{d_0}+c''\Bigr)+\sqrt{0.156\,q} .
\]
Finally $\sqrt{0.156\,q}\le0.018\,q+\frac{0.156}{0.072}$. This gives~\eqref{eq:removal}.
\end{proof}

\begin{proposition}[computer-assisted]\label{W3:smallrow}
Let $m\ge2048$ and $n=m+1$. Let $v_1,\dots,v_m$ be real numbers with sum $T$ and norm $d>0$. Suppose that $|v_i|\le0.18\,d$ for all $i$ and $|T|\le0.18\,d$. Then in the notation of~\eqref{eq:XY}
\begin{equation}\label{W3:eq:smallrow}
 \PP(Y\in J_T)\le1.431\,\frac{|T|}d+\frac{4.30}m .
\end{equation}
\end{proposition}

\begin{proof}
\step{Normalization} Let $\vartheta=|T|/d\le0.18$. The numbers $x_j=(v_j-\frac Tm)/(d\sqrt{1-\vartheta^2/m})$ form a normalized list. Let $X_1,\dots,X_m$ be these numbers in the order of the ranks. Since $\sum_jj\cdot\frac Tm=\frac{nT}2$, we have $nY-\frac{nT}2=d\sqrt{1-\vartheta^2/m}\,\sum_jjX_j$. So $Y\in J_T$ if and only if $\sum_jjX_j$ lies in the open interval $J$ with centre $0$ and length
\begin{equation}\label{W3:eq:Lambda}
 \Lambda=\frac{(m+1)\vartheta}{\sqrt{1-\vartheta^2/m}}\le1.0006\,m\vartheta\ck .
\end{equation}
Moreover $|x_j|\le0.18\,(1+\frac1m)\,(1-0.18^2/m)^{-1/2}\le0.181\ck$.

\step{Ten removals} Remove $j$ numbers, $0\le j\le10$, together with their ranks. The other $m-j\ge2038$ numbers are in random order at separated ranks. The sum of the removed numbers has absolute value at most $0.181\,j$. So subtracting the mean changes the other numbers by at most $\frac{0.181\,j}{m-j}\le\frac{0.181\,j}{2038}$. The square of the centred norm of the others is at least $1-0.181^2j-\frac{(0.181\,j)^2}{2038}$. So after centring and normalizing them, all of them are at most
\begin{equation}\label{eq:Aj}
 A_j=\frac{0.181\,(1+\frac j{2038})}{\bigl(1-0.181^2j\,(1+\frac j{2038})\bigr)^{1/2}}
\end{equation}
in absolute value. We have $A_j<0.22$ for $j\le9$. The normalized list has its own interval, whose length we call $\Lambda_j$, and the sum lies in it exactly if the original sum lies in $J$, given the removed numbers and their ranks. If one more number with the value $x$ is removed from the normalized list, then the interval must be divided by the centred norm of the rest, which is at least $(1-\frac{m-j}{m-j-1}A_j^2)^{1/2}$. This is the number $d_0$ of Lemma~\ref{lem:removal} for the size $m-j$ and $A=A_j$. Suppose that $c_{j+1}'\Lambda_{j+1}+c_{j+1}''$ is an upper bound for the product of the size $m-j-1$ and the probability after $j+1$ removals, whatever numbers, ranks and interval of length $\Lambda_{j+1}$ occur. Then~\eqref{eq:removalhyp} holds after $j$ removals with $c'=c_{j+1}'$ and $c''=c_{j+1}''$. So the lemma gives such a bound $c_j'\Lambda_j+c_j''$ after $j$ removals, with
\[
 c_j'=\frac1{1.499}\Bigl(g_j+\frac{w\,c_{j+1}'}{\sqrt{1-\frac{2038}{2037}A_j^2}}\Bigr),\qquad
 c_j''=\frac1{1.499}\Bigl(8g_jA_j+w\,c_{j+1}''+\frac{0.156}{0.072}\Bigr),
\]
where $g_j=(1.382+0.25A_j^2)/(1-\frac{243}{2038^2-1})$ and $w=0.517\cdot\frac{2038}{2037}$. These are the values for the size $2038$, and for larger sizes the bounds of the lemma are smaller. We start with $(c_{10}',c_{10}'')=(2.2,6.25)$ from Theorem~\ref{thm:conc} and apply the lemma ten times, for $j=9,8,\dots,0$. The results, rounded up, are in the table. The program \texttt{grid3.py} repeats this computation with fractions that are rounded up.
\begin{center}\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}ccccccccccc@{}}
\toprule
$j$ & $9$ & $8$ & $7$ & $6$ & $5$ & $4$ & $3$ & $2$ & $1$ & $0$\\
\midrule
$A_j$ & $0.217$ & $0.212$ & $0.207$ & $0.203$ & $0.199$ & $0.195$ & $0.191$ & $0.188$ & $0.185$ & $0.181$\\
$c_j'$ & $1.708$ & $1.533$ & $1.470$ & $1.447$ & $1.438$ & $1.435$ & $1.433$ & $1.431$ & $1.431$ & $1.4293$\\
$c_j''$ & $5.22$ & $4.82$ & $4.65$ & $4.56$ & $4.50$ & $4.45$ & $4.40$ & $4.36$ & $4.32$ & $4.278$\\
\bottomrule
\end{tabular}
\end{center}
So $m\,\PP(Y\in J_T)\le1.4293\,\Lambda+4.278\le1.431\,m\vartheta+4.30\ck$ by~\eqref{W3:eq:Lambda}.
\end{proof}

\section{Two facts on signs}\label{W3:sec:signs}

\begin{lemma}[A cubic identity]\label{lem:cubic}
Let $B$ be a list with $\norm B=1$, $\mu=\EE|S_B|$ and $T_i=S_{B\setminus i}$. Then
\begin{equation}\label{eq:cubic}
 \tfrac12\,\EE|S_B|^3=\mu-\tfrac12\sum_{i\in B}a_i\,\EE\bigl(a_i^2-T_i^2\bigr)^+\qquad\text{and}\qquad\tfrac12\,\EE|S_B|^3\le\sqrt{2/\pi} .
\end{equation}
\end{lemma}

\begin{proof}
We have $|S_B|^3=\sum_ia_i\eps_iS_B|S_B|$. Fix the signs other than $\eps_i$ and let $t=|T_i|$. The mean of $\eps_iS_B|S_B|$ over $\eps_i$ is $\frac12\bigl[(t+a_i)^2-(t-a_i)|t-a_i|\bigr]$. This is $2ta_i$ for $t\ge a_i$ and $t^2+a_i^2$ for $t\le a_i$. In both cases it is $2a_i\max(t,a_i)-(a_i^2-t^2)^+$. The mean of $|S_B|$ over $\eps_i$ is $\frac12(|t+a_i|+|t-a_i|)=\max(t,a_i)$. So $\EE\max(|T_i|,a_i)=\mu$, and the sum over $i$ is
\[
 \EE|S_B|^3=2\mu\sum_ia_i^2-\sum_ia_i\,\EE\bigl(a_i^2-T_i^2\bigr)^+ .
\]
This is the first claim. For the second one replace the terms $\eps_ia_i$ of $S_B$ one after the other by independent normal variables with mean $0$ and variance $a_i^2$. We claim that no replacement makes $\EE|S_B|^3$ smaller. Let $t\ge0$ be the absolute value of the sum of the other terms. For a fair sign $\eps$ and $c\ge0$
\[
 \EE|t+\eps c|^3=t^3+3tc^2+\bigl((c-t)^+\bigr)^3 .
\]
This is a convex function of $c^2$, because the derivative of the last term with respect to $c^2$ is $\frac{3((c-t)^+)^2}{2c}$, which does not decrease in $c$. A centred normal variable is a fair sign times its absolute value. So the claim follows from Jensen's inequality. At the end we have a standard normal variable, whose third absolute moment is $2\sqrt{2/\pi}$.
\end{proof}

\begin{lemma}\label{lem:sumI}
Let $n\ge2049$, and let $B$ be a generic list with at least one and at most $n$ members. For the pivotal probabilities $I_i$ of Lemma~\textup{\ref{lem:signs}} with $c=0$
\begin{equation}\label{eq:sumI}
 \sum_{i\in B}I_i\le0.8\,\sqrt n .
\end{equation}
\end{lemma}

\begin{proof}
Add independent fair signs for further labels until there are $n$ signs $\eps_1,\dots,\eps_n$. The additional ones are independent of $S_B$. So $\sum_{i\in B}I_i=\EE\sgn(S_B)\sum_{i\le n}\eps_i\le\EE|\Sigma_n|$ with $\Sigma_n=\eps_1+\dots+\eps_n$. Let $\gamma_h=4^{-h}\binom{2h}h$, and let $n=2h$ or $n=2h+1$. By symmetry $\EE|\Sigma_n|=n\,\EE\eps_n\sgn\Sigma_n$, and the mean of $\eps_n\sgn\Sigma_n$ over $\eps_n$ is $1$ if $\Sigma_{n-1}=0$, $\frac12$ if $|\Sigma_{n-1}|=1$, and $0$ otherwise. For $n=2h+1$ we have $\PP(\Sigma_{2h}=0)=\gamma_h$, and for $n=2h$ we have $\PP(\Sigma_{2h-1}=1)=\PP(\Sigma_{2h-1}=-1)=\gamma_h$. So $\EE|\Sigma_n|=n\gamma_h$ in both cases. On $[0,\frac\pi2)$ we have $\cos t\le e^{-t^2/2}$, and so
\[
 \gamma_h=\frac2\pi\int_0^{\pi/2}\cos^{2h}t\,dt\le\frac2\pi\int_0^\infty e^{-ht^2}dt=\frac1{\sqrt{\pi h}} .
\]
Since $h\ge\frac{n-1}2$, we get $\EE|\Sigma_n|\le\sqrt n\,\bigl(\frac{2n}{\pi(n-1)}\bigr)^{1/2}\le0.8\sqrt n\ck$. The bracket decreases in $n$, and so $n=2049$ is the worst case.
\end{proof}

%------------------------------------------------------------------ PART IV
\Part{IV}{One or two dominant magnitudes}

In this part we work directly with integer times. We prove three statements. If the magnitudes after the third one have a small sum, then $\Theta_n(B)\le1$ (Section~\ref{WE:sec:match}). If the largest magnitude is at least eight times the norm of the others, then $\Theta(B)\le1$, with an explicit gain (Section~\ref{WE:sec:one}). This holds for lists of every length. And in a smallest counterexample with at least $112$ magnitudes the two largest ones do not dominate the others in this way (Section~\ref{WE:sec:two}). From Part~III we use only the identity~\eqref{W3:eq:kernel} and the first claim of Lemma~\ref{lem:coupling}. Both hold for lists of every length. The estimates of Part~III for long lists are not used here. The proof of Proposition~\ref{WE:rho} also uses Lemmas~\ref{W3:lem:169} and~\ref{W3:lem:cos} and the formulas~\eqref{W3:eq:majorant} to~\eqref{W3:eq:ranges} of Part~V. Their proofs use only Section~\ref{sec:uniform} and Lemma~\ref{lem:moments}, so there is no circle. If $a$ and $b$ are the two largest magnitudes, we also call them the two \emph{leaders}. The letters $r$, $r'$ and $t_j$ denote ages. In Section~\ref{WE:sec:match} $q$ is an age too. In the later sections of this part it is the number of members of a list.

\section{Ages, signs and leaders}\label{WE:sec:tools}

\step{Failed age tests} Let $B$ be a generic list with at least two members, $n\ge|B|$ and $i\in B$. Let $T=S_{B\setminus i}$, and let $W=W_i$ be the weighted sum in~\eqref{eq:Theta}. The kick $i$ passes the age test if $W$ lies between $0$ and $nT$. If each age $t$ is replaced by $n-t$, then $W$ is replaced by $nT-W$. The ages have the same law as before. So for every event $\mathcal A$ that depends only on the signs
\begin{equation}\label{WE:eq:fail}
 \PP(\mathcal A,\ i\text{ fails the age test})=2\,\PP\bigl(\mathcal A,\ \tfrac WT<0\bigr).
\end{equation}

\step{Counting ages} Let $i$ be pivotal, so $|T|<a_i$. Then $i$ passes the age test only if $W$ lies in an open interval of length $n|T|<n\,a_i$. Fix all signs, and let only the ages vary in such a way that $W$ takes one after the other the values $W_1,W_2,\dots$. Suppose that these values all increase, or all decrease, by at least $\beta>0$ from each one to the next. Then
\begin{equation}\label{WE:eq:count}
 \text{at most }1+\frac{n\,a_i}\beta\text{ of these values pass the age test.}
\end{equation}

\begin{lemma}[A large shift]\label{WE:lem:shift}
Let $C$ be a nonempty list and $A>0$ a number with $A+S_C\ne0$ for all signs. Then the numbers $I_i=\PP(|A+S_{C\setminus i}|<a_i)$, $i\in C$, satisfy
\begin{equation}\label{WE:eq:shift}
 \Bigl(\sum_{i\in C}I_i^2\Bigr)^{1/2}\le2\,\PP(S_C>A)^{1/2},\qquad\PP(S_C>A)\le\exp\Bigl(-\frac{A^2}{2\norm C^2}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:signs} $I_i=\EE\eps_i\sgn(A+S_C)=\EE\eps_i\bigl(\sgn(A+S_C)-1\bigr)=-2\,\EE\eps_i\one[S_C<-A]$. The $\eps_i$ are orthonormal. So Bessel's inequality gives $\sum I_i^2\le4\,\PP(S_C<-A)=4\,\PP(S_C>A)$. For $\lambda>0$ we have $\EE e^{\lambda S_C}=\prod_i\cosh(\lambda a_i)\le e^{\lambda^2\norm C^2/2}$, and so $\PP(S_C>A)\le e^{\lambda^2\norm C^2/2-\lambda A}$. Take $\lambda=A/\norm C^2$.
\end{proof}

\begin{lemma}[Monotone functions of signs]\label{WE:lem:assoc}
Let $\phi$ and $\chi$ be functions of finitely many independent fair signs that do not decrease in any sign. Then $\EE\phi\chi\ge\EE\phi\,\EE\chi$. If $\phi$ does not increase and $\chi$ does not decrease in any sign, then $\EE\phi\chi\le\EE\phi\,\EE\chi$.
\end{lemma}

\begin{proof}
The second claim is the first one for $-\phi$ and $\chi$. We use induction on the number of signs. For one sign $\EE\phi\chi-\EE\phi\,\EE\chi=\frac14(\phi(1)-\phi(-1))(\chi(1)-\chi(-1))\ge0$. For more signs apply the induction hypothesis for each value of the last sign to the others. So $\EE\phi\chi$ is at least the mean of the product of the two conditional means. These are functions of the last sign that do not decrease, and the case of one sign completes the induction.
\end{proof}

\begin{lemma}[A sum of signs]\label{WE:lem:walk}
Let $n\ge109$, and let $\eps_1,\dots,\eps_n$ be independent fair signs. Then
\begin{equation}\label{WE:eq:walk}
 \EE|\eps_1+\dots+\eps_n|\le0.803\,\sqrt n .
\end{equation}
\end{lemma}

\begin{proof}
Let $\Sigma_j=\eps_1+\dots+\eps_j$ and $\gamma_h=4^{-h}\binom{2h}h$, and let $n=2h$ or $n=2h+1$. By symmetry $\EE|\Sigma_n|=n\,\EE\eps_n\sgn\Sigma_n$. The mean of $\eps_n\sgn\Sigma_n$ over $\eps_n$ is $1$ if $\Sigma_{n-1}=0$, $\frac12$ if $|\Sigma_{n-1}|=1$, and $0$ otherwise. For $n=2h+1$ we have $\PP(\Sigma_{2h}=0)=\gamma_h$, and for $n=2h$ we have $\PP(\Sigma_{2h-1}=1)=\PP(\Sigma_{2h-1}=-1)=\gamma_h$. So $\EE|\Sigma_n|=n\gamma_h$ in both cases. On $[0,\frac\pi2)$ we have $\cos t\le e^{-t^2/2}$, and so
\[
 \gamma_h=\frac2\pi\int_0^{\pi/2}\cos^{2h}t\,dt\le\frac2\pi\int_0^\infty e^{-ht^2}dt=\frac1{\sqrt{\pi h}} .
\]
Since $h\ge\frac{n-1}2$, we get $\EE|\Sigma_n|\le\sqrt n\,\bigl(\frac{2n}{\pi(n-1)}\bigr)^{1/2}$. The bracket decreases in $n$, and for $n=109$ its root is at most $0.803\ck$.
\end{proof}

The next lemma describes a list in random order, also after one large negative number has been inserted into it. For real $y$ let $[y]_0^1=\min(1,\max(0,y))$.

\begin{lemma}[A list in random order]\label{WE:lem:order}
Let $E$ be a list of $\mu\ge1$ magnitudes with $S_E\ne0$ for all signs, and let $N=\mu+1$ and $\sigma=\norm E$. Let $z_1,\dots,z_\mu$ be the signed members $\eps_ia_i$ of $E$ in uniformly random order. For $1\le r\le N$ let $P_r=\sum_{j\ge r}z_j$, so $P_N=0$. Put
\[
 X=\sum_{j=1}^\mu z_j=S_E,\qquad Y=\sum_{j=1}^\mu jz_j,\qquad R=\max_{1\le r\le N}(-P_r)\ge0,\qquad\overline R=\max_{1\le r\le N}|P_r| .
\]
\textup{(a)} Given the signs, $Y$ and $NX-Y$ have the same law. In particular $\EE(Y\mid\eps)=\frac N2X$.\\
\textup{(b)} $\EE Y^4\le\frac35N^4\sigma^4$.\\
\textup{(c)} $2\,\EE[R;X>0]\le\EE|X|\le\sigma$, and $\EE\overline R\le2\sigma$.\\
\textup{(d)} Let $A>0$. Insert $-A$ at the place $r\in\{1,\dots,N\}$ and move $z_j$ to the place $j+1$ for $j\ge r$. The new weighted sum is $W_r=Y+P_r-rA$. For every order and all signs the number of $r\in\{1,\dots,N\}$ with $W_r>0$ is at least
\begin{equation}\label{WE:eq:positive}
 N\Bigl[\frac Y{NA}\Bigr]_0^1-\frac RA-1 .
\end{equation}
\end{lemma}

\begin{proof}
(a) Reverse the order. Then $Y$ becomes $\sum(N-j)z_j=NX-Y$.

(b) Fix the order, and let $c_j=|z_j|$. By~\eqref{eq:signmoments} the mean of $Y^4$ over the signs is at most $3(\sum j^2c_j^2)^2\le3\sigma^2\sum j^4c_j^2$. The mean of $c_j^2$ over the orders is $\sigma^2/\mu$. Since $\mu=N-1$, we have
\[
 \frac1\mu\sum_{j=1}^{N-1}j^4=\frac{N(2N-1)(3N^2-3N-1)}{30}\le\frac{N^4}5 .
\]

(c) Fix the order. Let $t>0$, and add the numbers in the order $z_\mu,z_{\mu-1},\dots,z_1$. If $R>t$, there is a first partial sum less than $-t$. The sum of the remaining numbers is independent of what came before and symmetric, so it is at most $0$ with probability at least $\frac12$. Hence $\PP(R>t)\le2\,\PP(X<-t)$. Integrate over $t$. This gives $\EE R\le2\,\EE(-X)^+=\EE|X|\le\sigma$. In each sign $R$ does not increase and $\one[X>0]$ does not decrease. So Lemma~\ref{WE:lem:assoc} and $\PP(X>0)=\frac12$ give $\EE[R;X>0]\le\frac12\EE R$ for each order.

If $\overline R>t$, there is a first partial sum with absolute value greater than $t$. Given the numbers added so far, the conditional mean of $|X|$ is at least the absolute value of this partial sum, by Jensen's inequality. So $t\,\PP(\overline R>t)\le\EE[|X|;\overline R>t]$. Multiply by $2$ and integrate over $t>0$. This gives $\EE\overline R^2\le2\,\EE|X|\overline R\le2\sigma(\EE\overline R^2)^{1/2}$. So $\EE\overline R\le(\EE\overline R^2)^{1/2}\le2\sigma$.

(d) We have $W_r\ge Y-R-rA$. So all $r<x$ with $x=(Y-R)/A$ belong to the set, and there are at least $\min(N,x-1)$ of them in $\{1,\dots,N\}$. If $Y\ge0$, then $\min(N,x-1)\ge\min(N,\frac YA)-\frac RA-1$, which is~\eqref{WE:eq:positive}. If $Y<0$, then~\eqref{WE:eq:positive} is negative.
\end{proof}

\begin{lemma}[Two leaders with opposite signs]\label{WE:lem:opposite}
Let $B$ be a generic list, $n\ge|B|$, let $a>b$ be two of its members, $u=a-b$, and let $i\in B$ be a third one. The contribution of the signs with $\eps_a\ne\eps_b$ to the row of $i$ in $\Theta_n(B)$ is the probability that $i$ is pivotal and passes the age test and that $r>r'$, where the signs $\eps_a=+1$ and $\eps_b=-1$ are fixed, the other signs are fair, and $r$ and $r'$ are the ages of $a$ and $b$. Moreover, with these signs let $l=r-r'$, let $y_j$ and $t_j$ be the signed magnitudes and the ages of the labels $j$ other than $a$, $b$ and $i$, and let $T=u+\sum_jy_j$. For an age $t$ let $T_t=(n-t)\,T$ if $T>0$ and $T_t=t\,|T|$ if $T<0$. If $i$ passes the age test, then
\begin{equation}\label{WE:eq:opposite}
 l\,b<T_r+\sum_j(r-t_j)\,y_j\qquad\text{and}\qquad l\,a<T_{r'}+\sum_j(r'-t_j)\,y_j .
\end{equation}
\end{lemma}

\begin{proof}
A change of all signs does not change anything. So the contribution is $\frac12$ times the probability of success with $\eps_a=+1$ and $\eps_b=-1$. Replace all ages $t$ by $n-t$. This exchanges the events $r>r'$ and $r<r'$ and preserves success. So $\frac12$ of the probability is the probability with $r>r'$. The weighted sum is
\[
 W=ra-r'b+\sum_jt_jy_j=l\,b+rT+\sum_j(t_j-r)\,y_j=l\,a+r'T+\sum_j(t_j-r')\,y_j .
\]
If $T>0$, success implies $W<nT$. If $T<0$, it implies $W<0$. This gives~\eqref{WE:eq:opposite}.
\end{proof}

\section{A small sum after the third magnitude}\label{WE:sec:match}

\begin{theorem}[computer-assisted]\label{WE:match}
Let $B$ be a generic list of $k\ge3$ magnitudes, $a>b>c$ its three largest members, and $E=B\setminus\{a,b,c\}$. If
\begin{equation}\label{WE:eq:matchhyp}
 \sum_{i\in E}a_i\le\frac c{10}\qquad\text{and}\qquad b>c+\sum_{i\in E}a_i,
\end{equation}
then $\Theta_n(B)\le1$ for every $n\ge k$.
\end{theorem}

The proof is a matching. The rows of $a$ and $b$ together have pivotal probability $1$. We show that they lose at least as much by failed age tests as the other rows contribute.

\subsection*{The rows of the two leaders}

Let the scale be $c=1$. Put $d_i=a_i$ for $i\in E$, $\eta=\sum_{i\in E}d_i\le\frac1{10}$ and $u=a-b>0$. We call $c$ the \emph{unit}. Add $n-k$ blank labels of magnitude $0$, and let $E'$ consist of $E$ and the blank labels. So $|E'|=n-3$. In each row the $n-1$ labels other than $i$ get the ages $1,\dots,n-1$ in random order (Section~\ref{sec:deletion}). The rows of blank labels are not counted.

Suppose first $u>1+\eta$. Then only $a$ can be pivotal. Indeed $|S_{B\setminus b}|\ge a-1-\eta>b$, and for the unit and for $i\in E$ the sum of the other signed magnitudes is in absolute value at least $u-\eta>1$ and at least $u-1-(\eta-d_i)>d_i$, respectively. So $\Theta_n(B)\le1$. Since $B$ is generic, we may now assume $0<u<1+\eta$.

Consider the rows of $a$ and $b$. By symmetry fix the sign $+1$ of the unit. Let $z_i=\eps_id_i$ for $i\in E$ and $x=1+\sum_{i\in E}z_i$. So $0<x\le1+\eta<b$. In the row of $a$ the total is $x-b$ or $x+b$ with probability $\frac12$ each. In the first case $a$ is pivotal, and the total is negative. In the second case $a$ is pivotal if and only if $x<u$. In the row of $b$ the total is $x+a>b$ or $x-a$. In the second case it is negative, and $b$ is pivotal if and only if $x>u$. So the two pivotal probabilities add up to $\frac12+\frac12\PP(x<u)+\frac12\PP(x>u)=1$. By~\eqref{WE:eq:fail}, applied in both rows to the negative totals only, where the factor $2$ cancels the probability $\frac12$ of the sign, the rows of $a$ and $b$ together contribute at most $1-\Lambda_b-\Lambda_a$ with
\begin{equation}\label{WE:eq:losses}
 \Lambda_b=\PP\Bigl(l\,b<q+\sum_{i\in E}t_i'z_i\Bigr),\qquad
 \Lambda_a=\PP\Bigl(x>u,\ l\,a<q+\sum_{i\in E}t_i'z_i\Bigr).
\end{equation}
Here $l$ is the age of the remaining leader, $q$ is the age of the unit, and $t'_i$ are the ages of the labels in $E'$. They are a random order of $1,\dots,n-1$. We call the elementary events (signs in $E$ and ages) that are counted in $\Lambda_b$ and in $\Lambda_a$ the \emph{targets}. There are two disjoint kinds, the $b$-targets and the $a$-targets.

Now let $i$ be the unit or a member of $E$, with magnitude $d_i$, where $d_i=1$ for the unit. If $\eps_a=\eps_b$, then $|S_{B\setminus i}|\ge a+b-(1+\eta-d_i)>d_i$, because $a+b>1+\eta$. So $i$ is pivotal only if $\eps_a\ne\eps_b$. By Lemma~\ref{WE:lem:opposite} the row of $i$ is the probability of success with $r>r'$, $\eps_a=+1$ and $\eps_b=-1$. We call the elementary events counted there the \emph{sources} of the row $i$. In all these probabilities there are $2^{|E|}(n-1)!$ elementary events, and they are equally likely. For the unit the free signs are those in $E$. For $i\in E$ they are those of the unit and of $E\setminus i$. \emph{So it suffices to show that there are at most as many sources, in all rows together, as targets.}

We use the following remark. Let $\mathcal S$ and $\mathcal S'$ be two sets of ages that arise from $\{1,\dots,n-1\}$ by removing $j$ elements each. The $p$-th smallest element of each of them lies between $p$ and $p+j$. So the increasing bijection from $\mathcal S$ to $\mathcal S'$ moves each element by at most $j$.

\subsection*{The row of the unit}

Let a source of the unit be given, and put $z_i=-y_i$ for $i\in E$. Since $|T|<1$, we have $x=1-\sum y_i=1+u-T>u$. We define a target. It has the signs of the $z_i$, the age $l=r-r'$ for the leader and the age $q=n-j$ for the unit, where
\begin{itemize}\setlength\itemsep{1pt}
\item if $r'=8v+h$ with $v\ge0$ and $1\le h\le7$, then $j=7v+h$, and the target is a $b$-target;
\item if $r'=8v$ with $v\ge1$, then $j=7v$, and the target is an $a$-target.
\end{itemize}
In both cases $1\le j\le r'=r-l<n-l$. So $l<q\le n-1$. The labels in $E'$ get their new ages $t_i'$ by the increasing bijection from the complement of $\{r,r'\}$ to the complement of $\{l,q\}$. So $|t_i'-t_i|\le2$.

We check the inequalities in~\eqref{WE:eq:losses}. In the first case $r-j=v+l$ and $r+2=8v+h+l+2\le10(v+l)$, because $h+2\le9\le2v+9l$. Let $T>0$. By~\eqref{WE:eq:opposite} and $T<1$ we have $l\,b<n-r+\sum(r-t_i)y_i$. This is at most $q-\sum t_i'y_i$ if
\[
 \sum_{i\in E}(r-t_i+t_i')\,y_i\le q-(n-r)=r-j .
\]
The left side is at most $(r+2)\eta\le\frac{r+2}{10}\le r-j$. In the second case $x>u$, $r'-j=v$ and $r'+2=8v+2\le10v$, and the same calculation with $r'$ and $a$ in place of $r$ and $b$ gives $l\,a<q-\sum t_i'y_i$. Let $T<0$. Then $W<0$ for the source, that is, $l\,b<-ru-\sum t_iy_i$ and $l\,a<-r'u-\sum t_iy_i$. Since $\sum(t_i'-t_i)y_i\le2\eta<1\le q$, both right sides are less than $q-\sum t_i'y_i$.

So we get a target in each case. Different sources give different targets: the target determines its kind, $l$, $j$ and the $z_i$. The kind and $j$ determine $r'$, because $j=7v+h$ with $1\le h\le7$ determines $v$ and $h$. Then $r=r'+l$, and the bijection of the ages can be inverted. Hence the row of the unit has at most as many sources as there are targets of the form just used. All these targets have $x>u$, and the $a$-targets among them have $7\mid j$.

\step{Free targets} Consider all signs in $E$ and all ages with $q=n-j$, $l<q$, $7\nmid j$ and
\begin{equation}\label{WE:eq:free}
 l\,a<q+\sum_{i\in E}t_i'z_i .
\end{equation}
We call them \emph{free events}. To a free event with $x>u$ belongs an $a$-target. It was not used for the unit, since $7\nmid j$. To a free event with $x<u$ belongs a $b$-target, because $b<a$. It was not used for the unit either, because $x<u$. So there are at least as many targets not used for the unit as free events. It remains to show that the rows $i\in E$ have together at most as many sources as there are free events.

\subsection*{The rows of the small magnitudes}

Let $i\in E$, $d=d_i$, and suppose that the row of $i$ has a source. Then $n\ge k\ge4$. If the unit had the sign $+1$, we would have $T\ge u+1-(\eta-d)>d$. So the unit has the sign $-1$, and $T=u-1+\sum_{j\in E\setminus i}y_j$. From $|T|<d$ we get $|u-1|<\eta$. Hence $u>0.9$ and $a=b+u>(1+\eta)+(1-\eta)=2$.

Fix $l$, the signs of the $y_j$ for $j\in E\setminus i$, and the order of the $n-4$ labels in $E'\setminus i$ by age. We call this a \emph{class}. In a class $T$ is fixed. A source of the class is determined by two integers: the age $r'$ of $b$ and the number $H=n-h\ge1$, where $h$ is the age of the unit. Indeed $r=r'+l$, and the labels in $E'\setminus i$ take the remaining ages in the given order. Put
\[
 p=(n-3)\,d,\qquad R=\max(H+r'u),
\]
where the maximum is taken over all sources of the class. (If there is none, there is nothing to prove.)

\step{The number of sources in a class} The weighted sum is
\begin{equation}\label{WE:eq:Wsmall}
 W=l\,a+r'u-h+\sum_{j\in E\setminus i}t_jy_j .
\end{equation}
Fix also $r'$, and compare two sources with $h<h^*$. The labels in $E'\setminus i$ take the ages in the complement of $\{r,r',h\}$ and of $\{r,r',h^*\}$, in the same order. In the complement of $\{r,r'\}$ each of them moves by at most one step, and one step changes the age by at most $3$. So the two values of $W$ differ by at least $h^*-h-3(\eta-d)$. Both lie in an open interval of length $n|T|<nd$. Hence $h^*-h<nd+3(\eta-d)=p+3\eta\le p+0.3$. So for given $r'$ the values of $H$ that belong to sources have a difference less than $p+0.3$, and there are at most $N=\lceil p+0.3\rceil$ of them. All of them satisfy $H\ge1$ and $H+0.9\,r'\le H+r'u\le R$. For each $r'$ replace them by the same number of smallest positive integers $1,2,\dots$. The two conditions remain true. Now count the pairs $(H,r')$ by $H$. For each $H\le N$ there are at most $\lfloor\frac{10}9(R-H)^+\rfloor$ integers $r'\ge1$ with $0.9\,r'\le R-H$. So the class has at most
\begin{equation}\label{WE:eq:S}
 \mathcal S(R,p)=\sum_{H=1}^N\Bigl\lfloor\frac{10}9(R-H)^+\Bigr\rfloor,\qquad N=\lceil p+0.3\rceil,
\end{equation}
sources.

\step{The number of free events for a class} Let $z_j=-y_j$ for $j\in E\setminus i$. We look for free events with this $l$, these $z_j$ and the same order of the labels in $E'\setminus i$ by age. Such an event is determined by $j$ with $q=n-j$, by the age $w$ of the label $i$ and by the sign of $z_i=\pm d$. The labels in $E'\setminus i$ take the ages $t_v'$ in the complement of $\{l,q,w\}$.

Take a source of the class with $H+r'u=R$ and let $t_v$ be its ages. Since $W$ lies between $0$ and $nT$, we have $W<nd$. So~\eqref{WE:eq:Wsmall} with $h=n-H$ gives
\begin{equation}\label{WE:eq:Rbound}
 1.9<R=n-l\,a+\sum_{v\in E\setminus i}t_vz_v+W<n-l\,a+\sum_{v\in E\setminus i}t_vz_v+nd .
\end{equation}
The right side is at most $n(1+\eta)-l\,a<1.1\,n-2l$. Therefore $\frac{10}{11}R<n-l$. So for all $j$ with $1\le j<\frac{10}{11}R$ and $7\nmid j$ the age $q=n-j$ satisfies $l<q\le n-1$, and there are $n-3$ possible values of $w$. We have $|t_v'-t_v|\le3$. By~\eqref{WE:eq:Rbound} $l\,a<n-R+\sum t_vz_v+nd$. So~\eqref{WE:eq:free} holds if
\begin{equation}\label{WE:eq:suff}
 j+nd-wz_i+3(\eta-d)\le R .
\end{equation}

Let $z_i=d$. Then the left side is at most $j+(n-w)d-3d+0.3$. List the $n-3$ possible $w$ in the order of increasing $n-w$. The $\varrho$-th value of $n-w$ is at most $\varrho+2$. So~\eqref{WE:eq:suff} holds if $\varrho\le\frac{R-0.3-j}d+1$. The number of such $\varrho\in\{1,\dots,n-3\}$ is at least $\min\bigl(n-3,\frac{(R-0.3-j)^+}d\bigr)$. Let $z_i=-d$. Then the left side is at most $j+p+wd+0.3$. List the $w$ in increasing order. The $\varrho$-th one is at most $\varrho+2$. So~\eqref{WE:eq:suff} holds if $\varrho\le\frac{R-0.3-p-j}d-2$. Rounding down costs at most $1$, and $3d\le0.3$. So the number of such $\varrho$ is at least $\min\bigl(n-3,\frac{(R-0.6-p-j)^+}d\bigr)$. With
\[
 \tau_p(y)=\min\Bigl(1,\frac{y^+}p\Bigr)
\]
and $p=(n-3)d$ we find at least $(n-3)\,\mathcal T(R,p)$ free events for the class, where
\begin{equation}\label{WE:eq:T}
 \mathcal T(R,p)=\sum_{\substack{1\le j<10R/11\\7\,\nmid\,j}}\bigl[\tau_p(R-0.3-j)+\tau_p(R-0.6-p-j)\bigr].
\end{equation}

\step{Summation} We show below that
\begin{equation}\label{WE:eq:ST}
 \mathcal S(R,p)\le\Bigl(\frac34+\frac52\,p\Bigr)\,\mathcal T(R,p)\qquad(R\ge1.9,\ p>0).
\end{equation}
So the number of sources in a class of the row $i$ is at most
\[
 \frac1{n-3}\Bigl(\frac34+\frac52\,p\Bigr)=\frac3{4(n-3)}+\frac52\,d_i
\]
times the number of free events found for it. For fixed $i$ a free event determines $l$, the signs in $E\setminus i$ and the order of the labels in $E'\setminus i$. So it is found for at most one class. Hence the row of $i$ has at most $\frac3{4(n-3)}+\frac52d_i$ times as many sources as there are free events. Now sum over $i\in E$. Since $|E|\le n-3$, the sum of the factors is at most $\frac34+\frac52\eta\le1$. So the rows $i\in E$ have together at most as many sources as there are free events. This proves Theorem~\ref{WE:match}, except for~\eqref{WE:eq:ST}.

\subsection*{Proof of \texorpdfstring{\eqref{WE:eq:ST}}{the inequality for S and T}}

\step{$R\ge80$} For $\beta\ge0$ let $\mathcal I(\beta)=\int_0^\beta(R-v)^+dv$. The summands in~\eqref{WE:eq:S} without the brackets decrease in $H$. So $\mathcal S(R,p)\le\frac{10}9\,\mathcal I(N)$. For the other side we have $\min(1,y^+)+\min(1,(y-1)^+)=\min(2,y^+)$. So the summand in~\eqref{WE:eq:T} is at least $\phi(j)$ with $\phi(t)=\min\bigl(2,\frac{(R-0.6-t)^+}p\bigr)$. This function does not increase. Among the integers $1,\dots,\kappa$ at least $\frac67\kappa$ are not divisible by $7$. By summation by parts the sum of $\phi(j)$ over the admissible $j$ is at least $\frac67$ of the sum over all integers $1\le j<\frac{10}{11}R$, and this sum is at least $\int_1^{10R/11}\phi(t)\,dt$. Substitute $t=1+\bigl(\frac{10}{11}-\frac1R\bigr)v$ with $0\le v\le R$. Then
\[
 R-0.6-t-\Bigl(1-\frac{1.6}R\Bigr)(R-v)=v\Bigl(\frac1{11}-\frac{0.6}R\Bigr)\ge0 .
\]
Since $\min(2,\theta y)\ge\theta\min(2,y)$ for $0\le\theta\le1$ and $y\ge0$, and since
\[
 \int_0^R\min\Bigl(2,\frac{R-v}p\Bigr)dv=\frac1p\int_0^R\int_0^{2p}\one[w<R-v]\,dw\,dv=\frac{\mathcal I(2p)}p,
\]
we get
\[
 \mathcal T(R,p)\ge\frac67\Bigl(\frac{10}{11}-\frac1R\Bigr)\Bigl(1-\frac{1.6}R\Bigr)\frac{\mathcal I(2p)}p .
\]
For $R\ge80$ we have $\frac{10}9\cdot\frac76\le\frac32\bigl(\frac{10}{11}-\frac1R\bigr)\bigl(1-\frac{1.6}R\bigr)\ck$, because the right side increases with $R$ and this holds for $R=80$. (The program \texttt{triangles.py} also checks this.) The function $\mathcal I$ is concave with $\mathcal I(0)=0$. So $\mathcal I(N)\le\max(1,\frac N{2p})\,\mathcal I(2p)$. Altogether
\[
 \mathcal S(R,p)\le\frac32\max\Bigl(p,\frac N2\Bigr)\,\mathcal T(R,p).
\]
If $p\le0.7$, then $N=1$, and the factor is $\max(\frac32p,\frac34)$. If $p>0.7$, then $N<p+1.3$, and $\frac34(p+1.3)\le\frac34+\frac52p$. In both cases the factor is at most $\frac34+\frac52p$.

\step{$1.9\le R<80$} Here we use the program \texttt{triangles.py}. Let $t=\lfloor10R\rfloor$, so $19\le t<800$. For fixed $p$ a summand of~\eqref{WE:eq:S} changes as a function of $R$ only if $R-H$ is a multiple of $\frac9{10}$. So it changes only at multiples of $\frac1{10}$, and there it takes the larger value. Hence $\mathcal S(R,p)=\mathcal S(\frac t{10},p)$. On the other hand $\mathcal T(R,p)\ge\mathcal T(\frac t{10},p)$. So it suffices to prove~\eqref{WE:eq:ST} for $R=\frac t{10}$.

Let first $p\le\frac t{10}$. Choose the integer $d$ with $\frac{d-1}{100}<p\le\frac d{100}$. Then $1\le d\le10t$. The number $\mathcal S$ does not decrease in $p$, and $\mathcal T$ does not increase in $p$. So it suffices that
\begin{equation}\label{WE:eq:rect}
 \mathcal S\Bigl(\frac t{10},\frac d{100}\Bigr)\le\Bigl(\frac34+\frac52\cdot\frac{d-1}{100}\Bigr)\,\mathcal T\Bigl(\frac t{10},\frac d{100}\Bigr).
\end{equation}
For an integer $v$ let $\mathcal F(v)=\sum_j(v-100j)^+$, where the sum is over the integers $j$ with $1\le j<\frac t{11}$ and $7\nmid j$. Since $\min(d,y^+)=y^+-(y-d)^+$, we have
\begin{equation}\label{WE:eq:dT}
 d\;\mathcal T\Bigl(\frac t{10},\frac d{100}\Bigr)=\mathcal F(10t-30)-\mathcal F(10t-30-d)+\mathcal F(10t-60-d)-\mathcal F(10t-60-2d).
\end{equation}
The program computes $\mathcal F(v)$ as the difference of two arithmetic sums, over all $j\le J=\min\bigl(\lfloor\frac{t-1}{11}\rfloor,\lfloor\frac v{100}\rfloor\bigr)$ and over the multiples of $7$ among them. It computes $\mathcal S$ as the sum of the integers $\lfloor\frac{(t-10H)^+}9\rfloor$ for $1\le H\le\lceil\frac{d+30}{100}\rceil$. Then it checks~\eqref{WE:eq:rect}, multiplied by $40\,d$, for all $19\le t\le800$ and $1\le d\le10t$. These are $3\,202\,290$ pairs.

Let now $p\ge\frac t{10}$. (This includes $\frac t{10}\le p<R$ for the original $R$.) In~\eqref{WE:eq:S} all $H$ with $H<\frac t{10}$ occur, so $\mathcal S(\frac t{10},p)$ does not depend on $p$. In~\eqref{WE:eq:T} the second terms are $0$, and no first term reaches the cap $1$. So $p\,\mathcal T(\frac t{10},p)=\frac1{100}\mathcal F(10t-30)$. Hence~\eqref{WE:eq:ST} follows from
\[
 \mathcal S\Bigl(\frac t{10},\frac t{10}\Bigr)\le\frac52\cdot\frac{\mathcal F(10t-30)}{100},
\]
and the program checks this for $19\le t\le800$. It uses only integers, there is no rounding, and it ends with \texttt{PASS}. This proves~\eqref{WE:eq:ST} and Theorem~\ref{WE:match}. \qed

\section{How often one large magnitude fails}\label{WE:sec:loss}

Let $C$ be a nonempty generic list of $q$ magnitudes. We use the variables $Y$ and $\Yc$ of~\eqref{eq:XY} for $n=q+1$ and $v_j=\eps_ja_j$, $j\in C$, with independent fair signs $\eps_j$. So
\[
 Y=\sum_{j\in C}\eps_ja_j\frac{r_j}{q+1},\qquad\Yc=\sum_{j\in C}\eps_ja_jV_j,
\]
where $r_j$ is the rank of $V_j$. Then $\EE(\Yc\mid\eps,(r_j))=Y$ by Lemma~\ref{lem:coupling}. The variable $\Yc$ has the law of $Z_C$, and given the signs $2\Yc$ has the law of $S_C+Z_C$ (Section~\ref{sec:times}). We say that $C$ \emph{fails} if $Y$ does not lie between $0$ and $S_C$, and we put
\begin{equation}\label{WE:eq:rhod}
 \rho^{\mathrm d}(C)=\PP(C\text{ fails})=2\,\PP(S_CY<0).
\end{equation}
The second equality is~\eqref{WE:eq:fail}: replace the ranks $r_j$ by $q+1-r_j$. The values $Y=0$ and $Y=S_C$ do not occur, because $C$ is generic. If $a\ge\max C$ and $B=\{a\}\cup C$ is generic, then $\rho^{\mathrm d}(C)$ is the probability that $a$ fails the age test in the row of $a$ in $\Theta(B)$. The analogous probability for $\Yc$ is $\rho(C)$, that is,
\begin{equation}\label{WE:eq:rhoc}
 \rho(C)=\PP(|Z_C|>|S_C|)=2\,\PP(S_C\Yc<0).
\end{equation}
Indeed $\Yc$ has the sign opposite to $S_C$ if and only if $Z_C\sgn S_C<-|S_C|$, and the law of $Z_C$ is even.

\begin{lemma}[The hinge at zero]\label{WE:lem:zero}
Let $C$ be a nonempty list of $q$ magnitudes and $\sigma=\norm C$. Then
\begin{equation}\label{WE:eq:zero}
 0\le(q+1)\,\EE\bigl[(\Yc)^+-Y^+\bigr]\le\tfrac14\sigma^2f_C(0)\le\frac\sigma{4\sqrt2},
\end{equation}
and therefore
\begin{equation}\label{WE:eq:absmean}
 (q+1)\,\EE|Y|\ge\bigl(0.46\,(q+1)-0.354\bigr)\,\sigma .
\end{equation}
\end{lemma}

\begin{proof}
The left inequality is Jensen's inequality, since $\EE(\Yc\mid\eps,(r_j))=Y$. For the right one let $\eta>0$, and let $g_\eta$ be the function that is $0$ on $(-\infty,-\eta]$, $1$ on $[\eta,\infty)$ and linear between. Apply~\eqref{W3:eq:kernel} for fixed signs, which is allowed for every $q\ge1$, and take the mean over the signs. With $K(s,t)=\min(s,t)-st\ge0$
\[
 (q+1)\,\EE\bigl[(\Yc-Y)\,g_\eta(\Yc)\bigr]=\frac1{2\eta}\sum_{i,j\in C}a_ia_j\,\EE\bigl[\eps_i\eps_jK(V_i,V_j)\one[|\Yc|<\eta]\bigr].
\]
\emph{The terms with $i\ne j$ are at most $0$.} Fix $V_i=s$ and $V_j=t$. The sum $W$ of the other terms of $\Yc$ is independent of $\eps_i$, $\eps_j$, $V_i$ and $V_j$. It is $0$, or it has an even density that does not increase on $[0,\infty)$. So $\PP(|y+W|<\eta)$ is a function of $|y|$ that does not increase. For $\eps_i=\eps_j$ the number $y=\eps_ia_is+\eps_ja_jt$ has the absolute value $a_is+a_jt$, and for $\eps_i\ne\eps_j$ it has the absolute value $|a_is-a_jt|$, which is not larger. So the mean of $\eps_i\eps_j\one[|\Yc|<\eta]$ is at most $0$.

\emph{The terms with $i=j$.} We have $K(s,s)=s(1-s)\le\frac14$, and the density of $\Yc$ is at most $f_C(0)$. So these terms together are at most $\frac{\sigma^2}4\cdot\frac1{2\eta}\PP(|\Yc|<\eta)\le\frac{\sigma^2}4f_C(0)$.

Let $\eta\to0$. Then $g_\eta(\Yc)\to\one[\Yc>0]$ almost surely. So $(q+1)\,\EE(\Yc-Y)\one[\Yc>0]\le\frac14\sigma^2f_C(0)$. Moreover $(\Yc)^+-Y^+\le(\Yc-Y)\one[\Yc>0]$. Indeed, for $\Yc>0$ the left side is $\Yc-Y^+\le\Yc-Y$, and for $\Yc\le0$ it is $-Y^+\le0$. With Lemma~\ref{lem:ball} this proves~\eqref{WE:eq:zero}.

We have $|y|=2y^+-y$ and $\EE Y=\EE\Yc$. So $(q+1)(\EE|\Yc|-\EE|Y|)$ is twice the number in~\eqref{WE:eq:zero}. It is at most $\frac\sigma{2\sqrt2}<0.354\,\sigma\ck$. Now~\eqref{WE:eq:absmean} follows from $\EE|\Yc|=\EE|Z_C|\ge0.46\,\sigma$ in~\eqref{eq:Zmoments}.
\end{proof}

\begin{proposition}\label{WE:loss}
For every nonempty generic list $C$ of $q$ magnitudes
\begin{equation}\label{WE:eq:loss}
 \rho^{\mathrm d}(C)\ge\rho(C)-\frac1{\sqrt{q+1}} .
\end{equation}
\end{proposition}

\begin{proof}
For $q=1$ we have $\rho(C)=0$. Let $q\ge2$, $n=q+1$, $\sigma=\norm C$ and $\kappa=f_C(0)$. Put $X'=-\Yc\sgn S_C$ and $Y'=-Y\sgn S_C$. So $\rho(C)=2\,\PP(X'>0)$ and $\rho^{\mathrm d}(C)=2\,\PP(Y'>0)$. Let $\beta>0$ and $p(y)=\frac1\beta\bigl(y^+-(y-\beta)^+\bigr)$. This function is $0$ for $y\le0$, $1$ for $y\ge\beta$, and linear between. So $\rho^{\mathrm d}(C)\ge2\,\EE p(Y')$.

\emph{From $\EE p(X')$ to $\EE p(Y')$.} We have
\[
 2\,\EE p(X')-2\,\EE p(Y')=\frac2\beta\Bigl(\EE\bigl[X'^+-Y'^+\bigr]-\EE\bigl[(X'-\beta)^+-(Y'-\beta)^+\bigr]\Bigr).
\]
The conditional mean of $X'$, given the signs and the ranks, is $Y'$. So the second mean is at least $0$ by Jensen's inequality. The first mean is $\EE[(\Yc)^+-Y^+]$. To see this fix the signs. If $S_C<0$, then $X'=\Yc$ and $Y'=Y$. If $S_C>0$, use $(-y)^+=y^+-y$ and the fact that $\Yc$ and $Y$ have the same conditional mean. So by~\eqref{WE:eq:zero} the difference is at most $\frac{\sigma^2\kappa}{2\beta n}$.

\emph{From $\PP(X'>0)$ to $\EE p(X')$.} Given the signs, $\Yc$ has the density $w\mapsto2f_C(2w-S_C)$. So the density of $X'$ at $y>0$ is $2\,\EE f_C(|S_C|+2y)$. Since $f_C$ does not increase on $[0,\infty)$, this is at most $2\,\EE f_C(S_C)=\kappa$ by~\eqref{eq:halfheight}. Hence
\[
 2\,\PP(X'>0)-2\,\EE p(X')\le2\kappa\int_0^\beta\Bigl(1-\frac y\beta\Bigr)dy=\kappa\beta .
\]

Together $\rho(C)-\rho^{\mathrm d}(C)\le\kappa\beta+\frac{\sigma^2\kappa}{2\beta n}$. For $\beta=\sigma/\sqrt{2n}$ the right side is $\sqrt2\,\kappa\sigma/\sqrt n$. By Lemma~\ref{lem:ball} this is at most $\frac1{\sqrt n}$.
\end{proof}

\begin{proposition}[computer-assisted]\label{WE:rho}
Let $C$ be a list with at least two members, $c$ its largest member, and suppose $\norm{C\setminus c}\ge\frac c2$. Then
\begin{equation}\label{WE:eq:rho}
 \rho(C)\ge\tfrac15 .
\end{equation}
\end{proposition}

\begin{proof}
There is no condition on the number of members. Let the scale be $\norm{C\setminus c}=1$, and put $t=c$, $x=|S_{C\setminus c}|$ and $\sigma=\norm C=\sqrt{1+t^2}$. So $0<t\le2$. All members of $C\setminus c$ are at most $t$.

\step{An upper bound for $G_C$} Let $\kappa_t=1.382$ if $2t^2\le1$ and $\kappa_t=1.41422$ otherwise. Then $2f_C(0)\le\kappa_t/\sigma$. For $2t^2\le1$ this is Lemma~\ref{W3:lem:169}, because then $3t^2\le\sigma^2$, and otherwise it is Lemma~\ref{lem:ball}. (Lemma~\ref{W3:lem:169} stands in Part~V. Its proof uses only Section~\ref{sec:uniform}.) Let
\[
 h_-(y)=\max\Bigl(0.46-y,\ \frac{((0.707-y)^+)^2}{1.414}\Bigr),\qquad h_+(y)=\min\Bigl(\frac12,\ \frac12-y+\frac{y^2}{1.414},\ \frac1{12y},\ \frac9{256y^3}\Bigr)
\]
for $y\ge0$, where the last two terms are left out for $y=0$. By~\eqref{eq:K} these are bounds for the function $h$ of~\eqref{eq:h} with $D=C\setminus c$. So by~\eqref{eq:L1} for $y\ge0$
\begin{equation}\label{WE:eq:Ubound}
 G_C(y)\le U(y)=\min\Bigl(1,\ \frac{\kappa_ty}\sigma,\ \min\Bigl(1,\frac yt\Bigr)-\frac{\bigl(h_-(|t-y|)-h_+(t+y)\bigr)^+}{2t}\Bigr),
\end{equation}
because $h$ does not increase.

\step{Reduction} Given $x$, the number $|S_C|$ is $x+t$ or $|x-t|$ with probability $\frac12$ each, and $1-\rho(C)=\EE G_C(|S_C|)$. So $-\rho(C)\le\EE\Phi(x)$ with
\[
 \Phi(x)=\tfrac12\bigl(U(|x-t|)+U(x+t)\bigr)-1 .
\]
It suffices that $\EE\Phi(x)\le-0.20$. We use a function $\Psi$ of the form~\eqref{W3:eq:majorant} with $\kappa_0=0.20$ and coefficients in the ranges~\eqref{W3:eq:ranges}. By Lemma~\ref{W3:lem:cos} for the list $C\setminus c$ we have $\EE\Psi(x)\le-0.20$, if the numbers $b_i$ are computed with a $\beta\ge t$. So it suffices that $\Phi\le\Psi$ on $[0,\infty)$. For $x\ge20$ we have $\Phi(x)\le0$ and
\[
 \Psi(x)\ge-0.20-0.35\,x^2-x-18+10^{-5}(x^6-15)>0\ck .
\]
The last step holds at $x=20$, and for $x\ge20$ the derivative is positive, because $6\cdot10^{-5}x^4>0.70+\frac1x\ck$.

\step{The program} \texttt{rhocheck.cpp} covers $0\le t\le2$ and $0\le x\le20$. (The point $t=0$ is included only for convenience.) It reads the file \texttt{rho\_data.txt}. This file contains a binary tree that divides the interval $[0,2]$ for $t$ by repeated bisection into $17$ closed intervals, and for each of them the coefficients of a function $\Psi$. For each interval the program checks~\eqref{W3:eq:ranges} and $|g_i|\le3$, and it computes the $b_i$ with~\eqref{W3:eq:cos1} and~\eqref{W3:eq:cos2}. There $\beta$ is the right end of the interval, or $0.05$ if this is larger. Then it proves $\Phi\le\Psi$ for all $t$ in the interval and all $x\in[0,20]$. For this it divides the rectangle of all $(t,x)$ by bisection into boxes, until on each box an upper bound of $\Phi$ minus the lower bound~\eqref{W3:eq:chord} of $\Psi$ is at most $0$. It halves the edge in $x$ if its length is at least twice the length of the edge in $t$, and otherwise the edge in $t$. It stops with an error if a box that is not done has an edge in $x$ shorter than $10^{-6}$ and an edge in $t$ shorter than $\frac12\cdot10^{-6}$, or if there are more than $10^7$ boxes for one of the $17$ intervals.

The arithmetic is that of Section~\ref{sec:programs}, with integer ends in units of $10^{-8}$ and outward rounding. The exponential function in the $b_i$, the square roots and the case $\omega_i\beta\le1.57079$ are treated as described there. In~\eqref{WE:eq:Ubound} the third term is used only on boxes with $t\ge0.1$. The value $\kappa_t=1.382$ is used only if $2t^2\le1$ on the whole box. The last two terms of $h_+$ are left out if the interval for $y$ contains $0$. The program ends with \texttt{PASS} only if the file has been read to its end and no box is left. There are $17$ intervals and $36\,979$ boxes, where boxes that were divided are counted too. This proves~\eqref{WE:eq:rho}.
\end{proof}

\section{One dominant magnitude}\label{WE:sec:one}

For $q\ge1$ and $y\ge0$ let
\begin{equation}\label{WE:eq:phi}
 \phi_q(y)=\Bigl(0.459-\frac{2.354}q\Bigr)y-\Bigl(0.697+\frac{3.64}q\Bigr)y^4,\qquad\phi_q^*=0.199999-\frac1{\sqrt{q+1}} .
\end{equation}

\begin{theorem}[computer-assisted]\label{WE:oneleader}
Let $B$ be a generic list of $q+1\ge2$ magnitudes, $a$ its largest member and $C=B\setminus a$, and suppose $a\ge8\,\norm C$. Then
\begin{equation}\label{WE:eq:nogain}
 \Theta(B)\le1 .
\end{equation}
Moreover, with $c=\max C$ and $w=\norm{C\setminus c}/c$
\begin{equation}\label{WE:eq:oneleader}
 1-\Theta(B)\ge\begin{cases}\phi_q(w)-\dfrac1q&(w\le\frac12),\\[6pt]\phi_q^*&(w\ge\frac12).\end{cases}
\end{equation}
\end{theorem}

\begin{proof}
There are $q+1$ slots, and each row has the ages $1,\dots,q$. The row of $a$ contributes at most $1-\rho^{\mathrm d}(C)$, the probability that $a$ passes the age test.

\step{The rows in $C$} Let $i\in C$. If $a>\sum_{j\in C}a_j$, then $|S_{B\setminus i}|\ge a-\sum_{j\in C\setminus i}a_j>a_i$. So $i$ is never pivotal, and the rows in $C$ contribute $0$. Now let $a\le\sum_{j\in C}a_j$. Then $8\norm C\le a\le\sqrt q\,\norm C$, and so $q\ge64$. By symmetry we may take $\eps_a=+1$. Then $i$ is pivotal with probability $I_i=\PP(|a+S_{C\setminus i}|<a_i)$. Fix the signs and the order of the labels in $C\setminus i$ by age, and insert $a$ at the ages $1,\dots,q$. From each age to the next one $a$ is exchanged with a number that is at most $c$, and the weighted sum increases by at least $a-c$. By~\eqref{WE:eq:count} at most $1+(q+1)\frac{a_i}{a-c}$ of the $q$ ages pass the test. By Lemma~\ref{WE:lem:shift} and the Cauchy--Schwarz inequality the rows in $C$ contribute together at most
\[
 \sum_{i\in C}I_i\Bigl(\frac1q+\frac{q+1}q\cdot\frac{a_i}{a-c}\Bigr)\le\Bigl(\frac1{\sqrt q}+\frac{q+1}q\cdot\frac{\norm C}{a-c}\Bigr)\,2\,\PP(S_C>a)^{1/2}.
\]
Since $c\le\norm C\le\frac a8$ and $q\ge64$, the bracket is at most $\frac18+\frac{65}{64}\cdot\frac17<\frac12$. So in all cases the rows in $C$ contribute at most
\begin{equation}\label{WE:eq:weak}
 \PP(S_C>a)^{1/2}\le e^{-a^2/(4\norm C^2)}\le e^{-16}<10^{-6}\ck .
\end{equation}

\step{Proof of~\eqref{WE:eq:oneleader} for $w\ge\frac12$} By~\eqref{WE:eq:loss}, \eqref{WE:eq:rho} and~\eqref{WE:eq:weak}
\[
 1-\Theta(B)\ge\rho^{\mathrm d}(C)-10^{-6}\ge\frac15-\frac1{\sqrt{q+1}}-10^{-6}=\phi_q^* .
\]

\step{Proof of~\eqref{WE:eq:oneleader} for $w\le\frac12$: the plan} If $w=0$, then $q=1$, and only $a$ can be pivotal. So $1-\Theta(B)\ge0$, and the right side is $-1$. Let $0<w\le\frac12$. So $q\ge2$. We scale $c=1$. Let $E=C\setminus c$. So $\norm E=w$ and $|E|=q-1\ge1$. If $a\le\sum_{j\in C}a_j$, then the rows in $C$ contribute at most $\PP(S_C>a)^{1/2}$. Now $a\ge8\norm C\ge8$, so $S_C>a$ implies $S_E>7$. By Lemma~\ref{WE:lem:shift} the rows contribute at most $e^{-49/(4w^2)}$. The function $\frac1we^{-49/(4w^2)}$ increases for $0<w\le\frac12$, and at $w=\frac12$ it is $2e^{-49}<10^{-18}\ck$. So in all cases the rows in $C$ contribute at most $10^{-18}w$, and it suffices to show
\begin{equation}\label{WE:eq:smallw}
 \rho^{\mathrm d}(C)\ge\Bigl(0.46-\frac{2.354}q\Bigr)w-\Bigl(0.697+\frac{3.64}q\Bigr)w^4-\frac1q .
\end{equation}

Let $z_1,\dots,z_{q-1}$ be the signed members of $E$ in the order of their ages. Use $X$, $Y$, $P_l$ and $\overline R$ of Lemma~\ref{WE:lem:order} for the list $E$. So $\mu=q-1$, $N=q$ and $\sigma=w$. Let $\eps$ be the sign of $c$ and $l$ its age. Then $l$ is uniform on $\{1,\dots,q\}$ and independent of $\eps$, of the signs in $E$ and of the order. The numbers $z_j$ with $j\ge l$ have the ages $j+1$. So the weighted sum in the row of $a$ is $W=\eps l+Y+P_l$, and $S_C=\eps+X$. Since $W\ne0$, \eqref{WE:eq:rhod} gives
\[
 \rho^{\mathrm d}(C)=1-\EE\sgn S_C\sgn W=q^{\mathrm d}-L^{\mathrm d},\qquad q^{\mathrm d}=1-\EE\,\eps\sgn W,\quad L^{\mathrm d}=\EE(\sgn S_C-\eps)\sgn W .
\]
These are the analogues of $q(C)$ and $L(C)$ in~\eqref{eq:q}, \eqref{eq:L} and~\eqref{eq:qrhoL}.

\step{The number $q^{\mathrm d}$} The mean of $\eps\sgn(\eps l+Y+P_l)$ over $\eps$ is $\one[|Y+P_l|<l]$. So $q^{\mathrm d}=\PP(|Y+P_l|>l)$. Fix the signs and the order. The event occurs for all $l$ with $l<|Y|-\overline R$. The number of integers $l$ with $1\le l\le q$ and $l<x$ is at least $\min(q,x-1)$ for every real $x$. For $x=|Y|-\overline R$ this is at least $|Y|-\overline R-1-(|Y|-q)^+$. Hence
\[
 q\,q^{\mathrm d}\ge\EE|Y|-\EE\overline R-1-\EE(|Y|-q)^+ .
\]
By~\eqref{WE:eq:absmean} for the list $E$, whose number of members plus $1$ is $q$, we have $\EE|Y|\ge(0.46\,q-0.354)\,w$. (There the numbers $z_j$ have the weights $\frac jq$, and here they have the weights $j$.) By Lemma~\ref{WE:lem:order} $\EE\overline R\le2w$, and with~\eqref{eq:plus}
\[
 \EE(|Y|-q)^+\le\frac{27\,\EE Y^4}{256\,q^3}\le\frac{27}{256}\cdot\frac35\,q\,w^4 .
\]
So
\begin{equation}\label{WE:eq:qd}
 q^{\mathrm d}\ge\Bigl(0.46-\frac{2.354}q\Bigr)w-\frac1q-\frac{81}{1280}\,w^4 .
\end{equation}

\step{The number $L^{\mathrm d}$} We have $\sgn(\eps+X)\ne\eps$ only if $|X|>1$ and $\eps=-\sgn X$. Then $\sgn S_C-\eps=2\sgn X$. A change of all signs does not change $\sgn X\sgn W$. So
\[
 L^{\mathrm d}=2\,\EE\bigl[\one[X>1]\sgn(Y+P_l-l)\bigr].
\]
Fix the signs with $X>1$. This is the row of $a$ with $\eps=-1$. Its total is $T=X-1>0$, and its weighted sum is $W=Y+P_l-l$. If all ages $t$ are replaced by $q+1-t$, then $W$ is replaced by $(q+1)T-W$. So the conditional mean of $\sgn W$ is the mean of $\frac12\bigl(\sgn W+\sgn((q+1)T-W)\bigr)$, that is, the conditional probability of $0<W<(q+1)(X-1)$. Now fix also the order. From $l$ to $l+1$ the number $W$ changes by $-1-z_l\le-(1-w)$. So at most $1+\frac{(q+1)(X-1)}{1-w}$ of the $q$ values of $l$ belong to the event. Since the law of $X$ is symmetric,
\[
 L^{\mathrm d}\le\frac{\PP(|X|>1)}q+\frac{q+1}{q(1-w)}\,\EE(|X|-1)^+\le\Bigl(\frac3q+\frac{q+1}q\cdot\frac{81}{128}\Bigr)w^4 .
\]
In the last step we used $\EE X^4\le3w^4$, $\EE(|X|-1)^+\le\frac{27}{256}\EE X^4$ and $1-w\ge\frac12$. Subtract this from~\eqref{WE:eq:qd}. Since $\frac{81}{1280}+\frac{81}{128}<0.697\ck$ and $3+\frac{81}{128}<3.64\ck$, this proves~\eqref{WE:eq:smallw} and~\eqref{WE:eq:oneleader}.

\step{Proof of~\eqref{WE:eq:nogain}} If $a>\sum_{j\in C}a_j$, the rows in $C$ contribute $0$, and the row of $a$ is at most $1$. Let $a\le\sum_{j\in C}a_j$. Then $q\ge64$. If $w\ge\frac12$, then $1-\Theta(B)\ge\phi_q^*>0.199999-\frac18>0\ck$. If $w\le\frac12$, then $8c\le a\le c+\sqrt{q-1}\,wc$. So $\sqrt{q-1}\,w\ge7$. This gives $q>196$ and $\frac1q<\frac{w^2}{49}$. Hence
\[
 \frac1w\Bigl(\phi_q(w)-\frac1q\Bigr)>0.459-\frac{2.354}{196}-\Bigl(0.697+\frac{3.64}{196}\Bigr)w^3-\frac w{49} .
\]
The right side decreases in $w$, and at $w=\frac12$ it is positive\ck.
\end{proof}

\section{Two dominant magnitudes}\label{WE:sec:two}

\begin{theorem}[computer-assisted]\label{WE:thmE}
Let $B$ be a smallest counterexample with $M\ge112$ magnitudes, let $a>b$ be its two largest members and $D=B\setminus\{a,b\}$. Then
\begin{equation}\label{WE:eq:thmE}
 \norm D>\frac b8 .
\end{equation}
\end{theorem}

The proof fills this section. Let $B$ be as in the theorem, and suppose that $\norm D\le\frac b8$. We put
\begin{gather*}
 m=|D|=M-2\ge110,\qquad u=a-b,\qquad c=\max D,\qquad E=D\setminus c,\qquad w=\frac{\norm E}c,\\
 d=\max E,\qquad w'=\frac{\norm{E\setminus d}}d .
\end{gather*}
So $|E|=m-1\ge109$, and $d\le\norm E=wc$. All sizes that occur below are covered by $m\ge110$, that is, $M\ge112$. The proof compares two numbers. The \emph{excess} $\Xi$ belongs to the list $B$, and the \emph{gain} $\Gamma$ belongs to the lists that contain exactly one of the two leaders. For $0\le q\le m$ let $F_q$ be a uniformly random sublist of $D$ with $q$ members. Put
\[
 \Xi=(M-1)\bigl(\Theta(B)-1\bigr),\qquad
 \Gamma=\sum_{q=1}^m\EE\bigl[\psi(\{a\}\cup F_q)+\psi(\{b\}\cup F_q)\bigr].
\]
We first show $\Xi>\Gamma$. Then we bound $\Xi$ from above in terms of $w$ and $m$. For $w>0.26$ the bound is of the order $\sqrt m$, and for $w\le0.20$ it does not grow with $m$, except for a negligible term. Finally we bound $\Gamma$ from below with Theorem~\ref{WE:oneleader}. In each range of $w$ we find $\Gamma>\Xi$, a contradiction.

\subsection*{The excess is greater than the gain}

\begin{lemma}\label{WE:lem:excess}
$\Xi>\Gamma$, and all terms $\psi(\{a\}\cup F_q)$ and $\psi(\{b\}\cup F_q)$ are at least $0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:smallest} $\mar(B)<0$, and all proper nonempty sublists of $B$ have margin at least $0$. So~\eqref{eq:recursion} gives
\[
 \Theta(B)-1=\sum_{i\in B}\mar(B\setminus i)-M\,\mar(B)>\mar(\{a\}\cup D)+\mar(\{b\}\cup D).
\]
The list $\{a\}\cup D$ has $M-1$ members. Write its margin as in~\eqref{eq:average}. The sublists that do not contain $a$ contribute a number that is at least $0$, by Proposition~\ref{prop:avoid} for this list and $h=1$, since all nonempty sublists of $D$ have margin at least $0$. A uniformly random sublist with $j$ members contains $a$ with probability $\frac j{M-1}$, and then it is $\{a\}\cup F_{j-1}$. This probability cancels the denominator $j$ in~\eqref{eq:average}. So
\[
 \mar(\{a\}\cup D)\ge\frac1{M-1}\sum_{j=2}^{M-1}\EE\,\psi(\{a\}\cup F_{j-1}).
\]
The same holds for $b$. This proves $\Xi>\Gamma$. For every nonempty sublist $F$ of $D$ we have $a>b\ge8\norm D\ge8\norm F$. So $\psi(\{a\}\cup F)\ge0$ and $\psi(\{b\}\cup F)\ge0$ by~\eqref{WE:eq:nogain}.
\end{proof}

\begin{lemma}\label{WE:lem:tail}
We have
\begin{equation}\label{WE:eq:tail}
 w\,\sqrt{m-1}>0.1\qquad\text{and}\qquad w\,\bigl(1+w'\sqrt{m-2}\bigr)>0.1 .
\end{equation}
\end{lemma}

\begin{proof}
We have $\Theta(B)>1$ by Lemma~\ref{lem:smallest}. So the hypothesis~\eqref{WE:eq:matchhyp} of Theorem~\ref{WE:match} is not satisfied. If $\sum_{i\in E}a_i\le\frac c{10}$, then $c+\sum_{i\in E}a_i\le1.1\,c<8\norm D\le b$, and it would be satisfied. So $\frac c{10}<\sum_{i\in E}a_i$. By the Cauchy--Schwarz inequality this sum is at most $\sqrt{m-1}\,wc$, and it is also at most $d+\sqrt{m-2}\,w'd\le wc\,(1+w'\sqrt{m-2})$.
\end{proof}

\subsection*{The costs and the losses}

From now on the scale is $b=1$. So $a=1+u$, and with $s=\norm D\le\frac18$ we have $c\le\frac18$ and $a-c\ge\frac78$. Let $X=S_D$ and
\[
 \mu=\EE|X|,\qquad\mu_u=\EE\bigl[|X|;|X|>u\bigr],\qquad I_i=\PP\bigl(|u+S_{D\setminus i}|<a_i\bigr)\quad(i\in D).
\]
These $I_i$ are the pivotal probabilities of Lemma~\ref{lem:signs} for the list $D$ and the shift $u$. So $\sum I_i^2\le1$, and
\begin{equation}\label{WE:eq:muu}
 \sum_{i\in D}a_iI_i=\EE\,X\sgn(u+X)=\mu_u ,
\end{equation}
because the mean of $X\sgn(u+X)$ over a common change of all signs is $0$ for $|X|<u$ and $|X|$ for $|X|>u$. For $i\in D$ let $\mathcal Q_i$ be $M-1$ times the contribution of the signs with $\eps_a\ne\eps_b$ to the row of $i$ in $\Theta(B)$. Let $\Lambda$ be $M-1$ times the sum, over the two rows of $a$ and $b$, of the probability that the leader is pivotal and fails the age test.

\begin{lemma}\label{WE:lem:start}
We have $\Lambda\ge0$ and
\begin{align}
 \Xi&\le10^{-20}\bigl(\sqrt m+Ms\bigr)+\sum_{i\in D}\mathcal Q_i-\Lambda ,\label{WE:eq:start}\\
 \mathcal Q_i&\le\frac12I_i+\frac{M\,a_iI_i}{2(a-c)}\qquad(i\in D),\label{WE:eq:Qi}\\
 \Lambda&\ge(M-1)\Bigl(\frac\mu2+\frac{\mu_u}{2a}-3.26\,s^4\Bigr)-2-2s .\label{WE:eq:firstloss}
\end{align}
Moreover
\begin{equation}\label{WE:eq:lossevent}
 \Lambda\ge2(M-1)\sum_{(A,h_0)}\PP\bigl(h_0<X<1,\ W^{(A)}>0\bigr),
\end{equation}
where the sum is over the two pairs $(A,h_0)=(1,0)$ and $(a,u)$. Here $-A$ and the $m$ signed members of $D$ have the ages $1,\dots,M-1$ in random order, and $W^{(A)}$ is the sum of these $M-1$ numbers with their ages as weights.
\end{lemma}

\begin{proof}
\emph{Rows in $D$, equal signs.} The two leaders have equal signs with probability $\frac12$, and by symmetry we may take both positive. Then $i$ is pivotal with probability $I_i'=\PP(|a+1+S_{D\setminus i}|<a_i)$. Fix the signs and the order of the $m$ labels other than $a$ and $i$ by age, and insert $a$ at the ages $1,\dots,M-1$. From each age to the next one the weighted sum increases, by at least $a-c$ if $a$ is exchanged with a member of $D$, and by $a-b=u>0$ if it is exchanged with $b$. The second case occurs once. If $\ell$ ages pass the test, then $\ell-2$ steps of at least $a-c$ fit into an interval of length less than $Ma_i$. So $\ell\le2+\frac{Ma_i}{a-c}$. By Lemma~\ref{WE:lem:shift} with the shift $a+1>2$ we have $(\sum I_i'^2)^{1/2}\le2e^{-4/(4s^2)}\le2e^{-64}$. By the Cauchy--Schwarz inequality these signs contribute to $(M-1)\,\Theta(B)$ at most
\[
 \frac12\sum_{i\in D}I_i'\Bigl(2+\frac{Ma_i}{a-c}\Bigr)\le e^{-64}\bigl(2\sqrt m+\tfrac87Ms\bigr)\le10^{-20}\bigl(\sqrt m+Ms\bigr)\ck .
\]

\emph{Rows in $D$, opposite signs.} By symmetry take $\eps_a=+1$ and $\eps_b=-1$. Then $i$ is pivotal with probability $I_i$. Insert $a$ at the ages $1,\dots,M-1$ into a fixed order of the other labels. Now each step is at least $a-c$. By~\eqref{WE:eq:count} at most $1+\frac{Ma_i}{a-c}$ of the $M-1$ ages pass the test. The opposite signs have probability $\frac12$. This proves~\eqref{WE:eq:Qi}.

\emph{The rows of $a$ and $b$.} By Lemma~\ref{lem:toptwo} the sum of their pivotal probabilities is at most $1$. So they contribute at most $M-1-\Lambda$ to $(M-1)\,\Theta(B)$. This proves~\eqref{WE:eq:start}.

In the row of $a$ the leader $b$ remains, and we put $(A,h_0)=(1,0)$. In the row of $b$ the leader $a$ remains, and we put $(A,h_0)=(a,u)$. So $A$ is the magnitude of the remaining leader. By symmetry fix its sign $-1$. Consider the event $h_0<X<1$. In the row of $a$ the total is $X-1\in(-1,0)$, and $a>1$. In the row of $b$ it is $X-a$, which lies in $(u-a,1-a)$. This interval is contained in $(-1,0)$, and $b=1$. So in both cases the omitted leader is pivotal and the total is negative. By~\eqref{WE:eq:fail} it is pivotal and fails the test with probability at least $2\,\PP(h_0<X<1,\ W^{(A)}>0)$. This is~\eqref{WE:eq:lossevent}.

\emph{Proof of~\eqref{WE:eq:firstloss}.} In $W^{(A)}$ the number $-A$ is inserted at a uniformly random place $r\in\{1,\dots,M-1\}$ into the list $D$ in random order. Apply Lemma~\ref{WE:lem:order} to $D$. So $N=m+1=M-1$ and $\sigma=s$. We use $N[\frac Y{NA}]_0^1\ge\frac YA-\bigl(\frac YA-N\bigr)^+$ in~\eqref{WE:eq:positive}. Hence $2(M-1)\,\PP(h_0<X<1,\ W^{(A)}>0)$ is at least
\begin{equation}\label{WE:eq:oneloss}
 2\,\EE\Bigl[\frac YA-\Bigl(\frac YA-N\Bigr)^+-\frac RA-1;\ h_0<X<1\Bigr].
\end{equation}
Consider the four terms. Given the signs the mean of $Y$ is $\frac N2X$. So the first term is
\[
 \frac NA\,\EE[X;h_0<X<1]\ge\frac N{2A}\bigl(\EE[|X|;|X|>h_0]-\EE[|X|;|X|\ge1]\bigr)\ge\frac N{2A}\bigl(\EE[|X|;|X|>h_0]-3s^4\bigr),
\]
because $\EE X^4\le3s^4$. (This is also true if $u\ge1$. Then the event is empty, and the first bracket is at most $0$.) By~\eqref{eq:plus} and Lemma~\ref{WE:lem:order}(b) the second term costs at most
\[
 2N\,\EE\Bigl(\frac Y{NA}-1\Bigr)^+\le2N\cdot\frac{27}{256}\cdot\frac{\EE Y^4}{N^4}\le2N\cdot\frac{27}{256}\cdot\frac35\,s^4 .
\]
The third one costs at most $2\,\EE[R;X>0]\le s$, and the last one at most $2\,\PP(0<X<1)\le1$. Add the bounds for both rows. The omitted parts with $|X|\ge1$ cost at most $\frac N2\cdot3s^4$ in each row. Since $3+4\cdot\frac{27}{256}\cdot\frac35<3.26\ck$, this proves~\eqref{WE:eq:firstloss}.
\end{proof}

\begin{proposition}[Bounds for all $w$ and for $w\le0.26$]\label{WE:prop:general}
We have
\begin{equation}\label{WE:eq:general}
 \Xi\le2.001+0.402\,\sqrt m .
\end{equation}
If $w\le0.26$, then also
\begin{equation}\label{WE:eq:general2}
 \Xi\le2.501+0.215\,\sqrt m .
\end{equation}
\end{proposition}

\begin{proof}
Insert~\eqref{WE:eq:Qi} for all $i\in D$ and~\eqref{WE:eq:firstloss} into~\eqref{WE:eq:start}, and use~\eqref{WE:eq:muu}. So $\Xi$ is at most $2+10^{-20}\sqrt m+\frac12\sum_{i\in D}I_i$ plus the terms
\[
 10^{-20}Ms+2s+3.26\,(M-1)s^4-\frac{(M-1)\mu}2+\frac{\mu_u}2\Bigl(\frac M{a-c}-\frac{M-1}a\Bigr).
\]
By~\eqref{eq:signmoments} $\mu\ge0.707\,s$ and $\mu_u\le\mu\le s$. Moreover $s^4\le\frac s{512}$, and
\[
 \frac M{a-c}-\frac{M-1}a=\frac{Mc}{a(a-c)}+\frac1a\le\frac M7+1 ,
\]
since $a\ge1$, $c\le\frac18$ and $a-c\ge\frac78$. So these terms are at most $Ms$ times
\[
 10^{-20}+\frac2M+\frac{3.26}{512}-0.707\,\frac{M-1}{2M}+\frac12\Bigl(\frac1M+\frac17\Bigr)<0\ck .
\]
The left side decreases in $M$, and at $M=112$ the inequality holds. Hence
\begin{equation}\label{WE:eq:halfsum}
 \Xi\le2+10^{-20}\sqrt m+\frac12\sum_{i\in D}I_i .
\end{equation}
By Lemma~\ref{lem:signs} and~\eqref{WE:eq:walk}, for the $m\ge110$ signs in $D$,
\[
 \sum_{i\in D}I_i=\EE\,\sgn(u+X)\sum_{i\in D}\eps_i\le\EE\Bigl|\sum_{i\in D}\eps_i\Bigr|\le0.803\,\sqrt m .
\]
Since $\frac12\cdot0.803+10^{-20}<0.402\ck$, this gives~\eqref{WE:eq:general}.

Let $w\le0.26$. We have $I_c\le1$. For $i\in E$ let $I_i^+$ and $I_i^-$ be the conditional probabilities of $|u+S_{D\setminus i}|<a_i$ given $\eps_c=+1$ and $\eps_c=-1$. So $I_i=\frac12(I_i^++I_i^-)$. The $I_i^+$ are the pivotal probabilities for the list $E$ and the shift $u+c\ge c$. By Lemma~\ref{WE:lem:shift}
\[
 \sum_{i\in E}I_i^+\le\sqrt{m-1}\;2\exp\Bigl(-\frac{c^2}{4w^2c^2}\Bigr)\le0.05\,\sqrt m\ck .
\]
The $I_i^-$ are the pivotal probabilities for the list $E$ and the shift $u-c$. By Lemma~\ref{lem:signs} and~\eqref{WE:eq:walk}, for the $m-1\ge109$ signs in $E$, their sum is at most $0.803\,\sqrt m$. So $\frac12\sum_{i\in D}I_i\le\frac12+\frac14(0.05+0.803)\sqrt m$. With $\frac14\cdot0.853+10^{-20}<0.215\ck$ and~\eqref{WE:eq:halfsum} we get~\eqref{WE:eq:general2}.
\end{proof}

(The bounds hold with $2$ and $2.5$ in place of $2.001$ and $2.501$. We write the constants as the program uses them below.)

\subsection*{Better costs for \texorpdfstring{$w\le0.20$}{w at most 0.20}}

From now on until~\eqref{WE:eq:Efinal} let $w\le0.20$. Put
\[
 z=Mc
\]
and for $0\le w\le0.20$
\begin{equation}\label{WE:eq:RB}
\begin{aligned}
 \mathcal R_m(w)&=\frac{m+1}{m(m-1)}\Bigl[(0.75+0.96\,w)\sqrt m+w+\frac{m+2}{1-w}\bigl(0.75\,w+2.12\,w^2\bigr)\Bigr],\\
 \mathcal B_m(w)&=\mathcal R_m(w)+0.25\,w+0.010 .
\end{aligned}
\end{equation}
We use Lemma~\ref{WE:lem:opposite} with $n=M$. So $\eps_a=+1$, $\eps_b=-1$, and $\mathcal Q_i$ is $M-1$ times the probability that $i$ is pivotal and passes the age test and that $l=r-r'\ge1$. The age $r'$ of $b$ is uniform on $\{1,\dots,M-1\}$. Given $r'$, the age $r$ of $a$ is uniform on the $m$ other ages.

\begin{lemma}[The row of $c$]\label{WE:lem:rowc}
\begin{equation}\label{WE:eq:Qc}
 \mathcal Q_c\le\frac{m+1}m\cdot\frac za\Bigl(\frac12I_c+\Bigl(0.205+\frac4M\Bigr)w\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $z_1,\dots,z_{m-1}$ be the signed members of $E$ in the order of their ages, and use $X$, $Y$, $P_k$ and $\overline R$ of Lemma~\ref{WE:lem:order} for the list $E$, with $\mu=m-1$ and $\sigma=wc$. (In this proof $X=S_E$.) Their order is independent of $(r,r')$. The $k$-th age in the complement of $\{r',r\}$ is $k+\one[k\ge r']+\one[k\ge r-1]$, because $r'<r$. So the sum of the $z_k$ with their ages as weights is $Y+P_{r'}+P_{r-1}$. The total is $T=u+X$. Let $c$ be pivotal, that is, $|T|<c$. The second inequality in~\eqref{WE:eq:opposite} gives
\[
 l\,a<T_{r'}+(r'X-Y)^++2\overline R .
\]
The right side does not depend on $l$. So for fixed $r'$, signs and order the number of possible $l\ge1$ is at most $\frac1a$ times the right side. Each value of $l$ is one of the $m$ equally likely values of $r$. Hence
\[
 \mathcal Q_c\le\frac{m+1}{m\,a}\,\EE\Bigl[\one\bigl[|T|<c\bigr]\,T_{r'}+(r'X-Y)^++2\overline R\Bigr].
\]
We bound the three means.

\emph{First.} Both $r'$ and $M-r'$ have the mean $\frac M2$. So for fixed signs the mean of $T_{r'}$ over $r'$ is $\frac M2|T|$. The first mean is at most $\frac M2c\,I_c=\frac12zI_c$.

\emph{Second.} The law of $r'X-Y=\sum_k(r'-k)z_k$ is symmetric. So the mean of its positive part is half of the mean of its absolute value. In the mean of its square over the signs the mixed terms vanish. The mean over the orders gives $w^2c^2\,\EE(r'-j)^2$, where $j$ is uniform on $\{1,\dots,m-1\}$ and independent of $r'$. The variables $r'$ and $j$ have the means $\frac M2$ and $\frac M2-1$. So
\[
 \EE(r'-j)^2=\frac{(M-1)^2-1}{12}+\frac{(M-3)^2-1}{12}+1=\frac{M^2-4M+10}6\le\frac{M^2}6 .
\]
Hence the second mean is at most $\frac12\cdot\frac{Mwc}{\sqrt6}=\frac{wz}{\sqrt{24}}\le0.205\,wz\ck$.

\emph{Third.} By Lemma~\ref{WE:lem:order}(c) $2\,\EE\overline R\le4wc=\frac4Mwz$.
\end{proof}

\begin{lemma}[The rows in $E$]\label{WE:lem:rowsE}
\begin{equation}\label{WE:eq:QE}
 \sum_{i\in E}\mathcal Q_i\le\mathcal R_m(w)\,z .
\end{equation}
\end{lemma}

\begin{proof}
Let $i\in E$, and let $X_i=S_{E\setminus i}$. Let $H_i$ be the indicator of the event that $i$ is pivotal, that is, $|T|<a_i$ with $T=u+\eps_cc+X_i$. It depends only on $\eps_c$ and the signs in $E\setminus i$. Fix $r'$, these signs with $H_i=1$, and the order of the $m-2$ labels in $E\setminus i$ by age. The age $r=r'+l$ of $a$ and the age $t_c$ of $c$ are still free.

\emph{The number of possible $l$.} Let $Y$ be the sum of the signed members of $E\setminus i$ with the weights $1,\dots,m-2$ in this order. Their ages are the numbers in the complement of $\{r',r,t_c\}$. So their weighted sum is $Y$ plus three sums over final segments of the list. Each of these is at most $\sum_{j\in E\setminus i}a_j\le\sqrt{m-2}\,wc$ in absolute value. We have $T_{r'}\le M|T|<Ma_i$ and $|r'-t_c|\le\max(r'-1,M-1-r')$. So~\eqref{WE:eq:opposite} and $a\ge1$ show that every possible $l$ satisfies $l<N_i$ with
\begin{equation}\label{WE:eq:Ni}
 N_i=Ma_i+\max(r'-1,\,M-1-r')\,c+|r'X_i-Y|+3\sqrt{m-2}\,wc .
\end{equation}

\emph{The number of possible $t_c$.} Fix also $l$. The age $t_c$ is one of the $m-1$ ages other than $r$ and $r'$. If $c$ moves from one of these ages to the next one, it is exchanged with a label of $E\setminus i$, whose magnitude is at most $d\le wc$. The two ages differ by at least $1$. So the weighted sum changes by at least $c(1-w)$, and always in the direction given by $\eps_c$. By~\eqref{WE:eq:count} at most $1+\frac{Ma_i}{c(1-w)}$ ages $t_c$ pass the test.

Given $r'$, the signs and the order, the pair $(r,t_c)$ has $m(m-1)$ equally likely values. Therefore
\begin{equation}\label{WE:eq:Qproduct}
 \mathcal Q_i\le\frac{m+1}{m(m-1)}\Bigl(1+\frac{Ma_i}{c(1-w)}\Bigr)\EE[H_iN_i].
\end{equation}

\emph{The mean of $N_i$ for fixed signs.} We have $\max(r'-1,M-1-r')=\frac{M-2}2+|r'-\frac M2|$, and $\EE|r'-\frac M2|\le\frac M4$. Indeed, for $M=2h$ the mean is $\frac{h(h-1)}{2h-1}\le\frac h2$, and for $M=2h+1$ it is $\frac h2$. So the maximum has a mean of at most $\frac34M$. Given the signs, the mean of $Y$ is $\frac{m-1}2X_i=\frac{M-3}2X_i$. So
\[
 \EE|r'X_i-Y|\le|X_i|\,\EE\Bigl|r'-\frac{M-3}2\Bigr|+\EE\Bigl|Y-\frac{m-1}2X_i\Bigr| .
\]
The first mean on the right side is at most $\frac M4+\frac32\le0.27M\ck$ for $M\ge112$. By~\eqref{eq:permvar} the conditional variance of $Y$ is at most $\frac{(m-2)(m-1)}{12}w^2c^2$, because $\sum_{k\le L}(k-\frac{L+1}2)^2=\frac{L(L^2-1)}{12}$. So the second mean is at most $\frac{Mwc}{\sqrt{12}}\le0.29\,Mwc\ck$. Finally $3\sqrt{m-2}\le0.29\,M$, because $0.29^2M\ge9\ck$ for $M\ge112$. Altogether the conditional mean of $N_i$ is at most
\begin{equation}\label{WE:eq:Nmean}
 M\bigl(a_i+0.75\,c+0.27\,|X_i|+0.58\,wc\bigr).
\end{equation}

\emph{Four sums.} Fix $\eps_c$, let $A=u+\eps_cc$ and $X=S_E$, and let $J_i=\EE(H_i\mid\eps_c)$. These are the pivotal probabilities of Lemma~\ref{lem:signs} for the list $E$ and the shift $A$. We claim that, with conditional means given $\eps_c$,
\begin{equation}\label{WE:eq:foursums}
\begin{aligned}
 \sum_{i\in E}J_i&\le\sqrt m,&\qquad\sum_{i\in E}a_iJ_i&\le wc,\\
 \sum_{i\in E}\EE H_i|X_i|&\le1.4\,\sqrt m\,wc,&\sum_{i\in E}a_i\,\EE H_i|X_i|&\le2\,w^2c^2 .
\end{aligned}
\end{equation}
The first two follow from Lemma~\ref{lem:signs}, since
\begin{equation}\label{WE:eq:shiftedmean}
 \sum_{i\in E}a_iJ_i=\EE X\sgn(A+X)=\EE\bigl[|X|;|X|>|A|\bigr]\in[0,wc].
\end{equation}
For the third one average $\eps_i\sgn(A+X)X_i^2$ over $\eps_i$. As in the proof of Lemma~\ref{lem:signs} the result is $H_iX_i^2$. Insert $X_i^2=X^2-2\eps_ia_iX+a_i^2$. This gives
\[
 \sum_{i\in E}\EE H_iX_i^2=\EE\Bigl[\sgn(A+X)\,X^2\sum_{i\in E}\eps_i\Bigr]-2\sum_{i\in E}a_i\,\EE X\sgn(A+X)+\sum_{i\in E}a_i^2J_i .
\]
By the Cauchy--Schwarz inequality and $\EE X^4\le3w^4c^4$ the first term is at most $\sqrt{3m}\,w^2c^2$. The second term is at most $0$ by~\eqref{WE:eq:shiftedmean}, and the last one is at most $\sum a_i^2=w^2c^2$. Hence
\[
 \sum_{i\in E}\EE H_i|X_i|\le\Bigl(\sum_{i\in E}J_i\Bigr)^{1/2}\Bigl(\sum_{i\in E}\EE H_iX_i^2\Bigr)^{1/2}\le\sqrt m\,wc\,\Bigl(\sqrt3+\frac1{\sqrt m}\Bigr)^{1/2}\le1.4\,\sqrt m\,wc\ck ,
\]
since $\sqrt m>10$. If $H_i=1$, then $|X_i|\le|A|+a_i$. So the fourth sum is at most $|A|\,\EE[|X|;|X|>|A|]+\sum a_i^2\le\EE X^2+w^2c^2=2w^2c^2$.

\emph{Summation.} Insert~\eqref{WE:eq:Nmean} into~\eqref{WE:eq:Qproduct} and sum over $i\in E$ for fixed $\eps_c$. The term $1$ in the bracket of~\eqref{WE:eq:Qproduct} gives at most
\[
 M\bigl(wc+0.75\,c\sqrt m+0.27\cdot1.4\,\sqrt m\,wc+0.58\,\sqrt m\,wc\bigr)\le z\,\bigl(w+(0.75+0.96\,w)\sqrt m\bigr)\ck .
\]
The other term gives at most
\[
 \frac{M^2}{c(1-w)}\bigl(1+0.27\cdot2+0.58\bigr)w^2c^2+\frac{M^2}{c(1-w)}\cdot0.75\,wc^2=z\cdot\frac M{1-w}\bigl(0.75\,w+2.12\,w^2\bigr)\ck .
\]
Here we used $\sum a_i^2J_i\le w^2c^2$ and~\eqref{WE:eq:foursums}. The bounds do not depend on $\eps_c$. This proves~\eqref{WE:eq:QE}.
\end{proof}

\begin{lemma}\label{WE:lem:cost}
Let $w\le0.20$. Then
\begin{align}
 \Xi+\Lambda&\le10^{-20}\sqrt m+\mathcal B_m(w)\,z+\frac{I_cz}{2a}-\frac z{2M},\label{WE:eq:cost}\\
 \Xi&\le10^{-20}\sqrt m+\mathcal B_m(w)\,z+\min\bigl(0.5\,z,\ 2-0.459\,z\bigr).\label{WE:eq:Efirst}
\end{align}
\end{lemma}

\begin{proof}
We have $s=c\sqrt{1+w^2}\le1.02\,c\ck$, so $10^{-20}Ms\le2\cdot10^{-20}z$. Insert~\eqref{WE:eq:Qc} and~\eqref{WE:eq:QE} into~\eqref{WE:eq:start}, and use $a\ge1$ and $I_c\le1$. We have $\frac{m+1}m(0.205+\frac4M)<0.25\ck$ and $\frac{m+1}m\cdot\frac{I_cz}{2a}\le\frac{I_cz}{2a}+\frac z{2m}$. Since $\frac1{2m}+\frac1{2M}+2\cdot10^{-20}<0.010\ck$, this proves~\eqref{WE:eq:cost}. (Both comparisons are for $m=110$, and the left sides decrease in $m$.)

The first bound in~\eqref{WE:eq:Efirst} follows from $\Lambda\ge0$. For the second one use~\eqref{WE:eq:firstloss}. By Jensen's inequality for given $\eps_c$ we have $\mu\ge c$, and $\mu_u\ge cI_c$ by~\eqref{WE:eq:muu}. With $(M-1)c=z-c$ and $c=\frac zM$ we get
\[
 \Lambda\ge\frac z2-\frac z{2M}+\frac{I_cz}{2a}-\frac{I_cc}{2a}-3.26\,Ms^4-2-2s,\qquad\frac{I_cc}{2a}\le\frac z{2M} .
\]
Moreover $s^4\le\frac{1.02\,c}{512}$, so $3.26\,Ms^4\le0.0065\,z\ck$, and $2s\le\frac{2.04}Mz$. Insert this into~\eqref{WE:eq:cost}. The terms with $I_cz$ cancel, and
\[
 \Xi\le10^{-20}\sqrt m+\mathcal B_m(w)\,z+2-z\Bigl(\frac12-\frac{0.5+2.04}M-0.0065\Bigr).
\]
The last bracket is greater than $0.459\ck$ for $M\ge112$.
\end{proof}

\subsection*{Better losses for \texorpdfstring{$w\le0.20$}{w at most 0.20}}

\begin{lemma}\label{WE:lem:profile}
For $0\le t\le1$ let $\gamma(t)=\min\bigl(\frac12,\frac{1-t}{1.2}\bigr)$, and for $y>0$ let $\varsigma(y)=\sum_{1\le l<y}\gamma(\frac ly)$, where the sum is over integers. Then $\varsigma(y)\ge0.35\,(y-1)^+$.
\end{lemma}

\begin{proof}
For $y\le1$ both sides are $0$. Let $j\ge1$ be an integer. For $j\le y\le j+1$ we have $\varsigma(y)=\sum_{l=1}^j\gamma(\frac ly)$. (At $y=j$ the last term is $\gamma(1)=0$, and at $y=j+1$ the term with $l=j+1$ would be $0$.) Each term is a concave function of $y$, because $-\frac ly$ is concave and the minimum of concave functions is concave. So it suffices to prove the claim for integers $y=j$. For $j=1$ it is clear. Let $j\ge2$. Since $\gamma(0)=\frac12$ and $\gamma(1)=0$, the sum $\varsigma(j)+\frac14$ is $j$ times the trapezoidal sum of $\gamma$ with $j$ equal intervals. The integral of $\gamma$ over $[0,1]$ is $0.4\cdot\frac12+\frac12\cdot0.6\cdot\frac12=0.35\ck$. The function $\gamma$ is linear except for one corner at $t=0.4$, where its slope changes by $\frac1{1.2}<1$. So the trapezoidal sum differs from the integral only by the area of a triangle in the interval that contains the corner. If the corner divides this interval into parts of the lengths $\alpha$ and $\alpha'$, the area is at most $\frac12\alpha\alpha'\le\frac1{8j^2}$. Hence $\varsigma(j)\ge0.35j-\frac1{8j}-\frac14\ge0.35j-0.35$, because $\frac14+\frac1{16}<0.35\ck$.
\end{proof}

\begin{lemma}\label{WE:lem:secondloss}
Let $w\le0.20$. Then
\begin{equation}\label{WE:eq:secondloss}
 \Lambda\ge0.35\,(z-1)^++0.35\,I_c\Bigl(\frac za-1\Bigr)^+-0.037\,z .
\end{equation}
\end{lemma}

\begin{proof}
We use~\eqref{WE:eq:lossevent}. Let $(A,h_0)$ be one of the two pairs, and keep only the signs with $\eps_c=+1$. They have probability $\frac12$. So, with $\eps_c=+1$ and fair signs in $E$,
\[
 2(M-1)\,\PP\bigl(h_0<X<1,\ W^{(A)}>0\bigr)\ge(M-1)\,\PP\Bigl(h_0<c+S_E<1,\ hc+\sum_{j\in E}t_jy_j>lA\Bigr).
\]
Here $l$, $h$ and $t_j$ are the ages of $A$, $c$ and $j\in E$, and $y_j=\eps_ja_j$. The age $l$ is uniform on $\{1,\dots,M-1\}$. So the right side is the sum over $l=1,\dots,M-1$ of the conditional probabilities given $l$. Let $y=\frac zA=\frac{Mc}A$. Since $A\ge1$ and $c\le\frac18$, we have $y<M-1$. We use only the ages $l$ with $1\le l<y$.

\step{Pairs of configurations} Fix $l<y$. Let $V=hc+\sum_{j\in E}t_jy_j-lA$. The age $h$ of $c$ is uniform on the $m$ ages other than $l$. Let $0\le k\le m$, and let $h$ be one of the $k$ greatest of these ages. This has probability $\frac km$. Let $h'$ be its mirror image in this set of $k$ ages: if $h$ is the $i$-th greatest, then $h'$ is the $(k+1-i)$-th greatest. The $i$-th greatest age is $M-i$ or $M-i-1$, because only $l$ is left out. So
\[
 h+h'\ge2M-k-3,\qquad|h-h'|\le k .
\]
Now exchange $c$ with the label at $h'$ (if $h'\ne h$), and change all signs in $E$. This maps the configurations with $h$ in the set of $k$ ages one-to-one onto themselves, and it preserves their law. Let $V'$ be the new value of $V$. In $V+V'$ all labels of $E$ cancel except the one that was exchanged with $c$. It contributes at most $|h-h'|\,wc\le kwc$ in absolute value. So
\[
 V+V'\ge(2M-k-3)\,c-kwc-2lA=c\Bigl(2M\Bigl(1-\frac ly\Bigr)-3-(1+w)k\Bigr).
\]
Suppose that $(1+w)k\le2M(1-\frac ly)-3$. Then $V+V'\ge0$. Since $B$ is generic, $V\ne0$ and $V'\ne0$. So at least one of the two is positive, and $V>0$ has conditional probability at least $\frac12$. Hence $\PP(V>0\mid l)\ge\frac k{2m}$. If $2M(1-\frac ly)-3\ge0$, let $k$ be the integer part of this number divided by $1+w$, or $m$ if this is smaller. Otherwise let $k=0$. We claim
\begin{equation}\label{WE:eq:halfcount}
 \PP(V>0\mid l)\ge\frac k{2m}\ge\gamma\Bigl(\frac ly\Bigr)-\frac2m .
\end{equation}
For $k=m$ this is clear. If $k$ is the integer part, then $w\le0.2$ and $M>m$ give $\frac k{2m}\ge\frac{2M(1-l/y)-3}{2.4\,m}-\frac1{2m}\ge\frac{1-l/y}{1.2}-\frac{1.75}m$. If $2M(1-\frac ly)<3$, then $\gamma(\frac ly)<\frac{1.5}{1.2M}<\frac2m$.

\step{The condition on the total} For given ages $\one[V>0]$ and $\one[c+S_E>h_0]$ are functions of the signs in $E$ that do not decrease in any sign. So by Lemma~\ref{WE:lem:assoc}
\[
 \PP(V>0,\ c+S_E>h_0\mid l)\ge\PP(V>0\mid l)\,\varpi,\qquad\varpi=\PP(c+S_E>h_0).
\]
For $h_0=0$ Lemma~\ref{WE:lem:shift} gives $\varpi\ge1-e^{-1/(2w^2)}\ge1-e^{-12.5}$. For $h_0=u$ we have $\varpi=\PP(S_E>u-c)=\PP(u+S_E<c)\ge I_c$. Finally $c\le\frac18$ and $\norm E\le\frac c5\le\frac1{40}$. So $c+S_E\ge1$ implies $S_E\ge\frac78$, and this has probability at most $e^{-\frac12\cdot35^2}<10^{-20}\ck$. Hence for each $l<y$ the conditional probability of $h_0<c+S_E<1$ and $V>0$ is at least
\[
 \varpi\,\gamma\Bigl(\frac ly\Bigr)-\frac2m-10^{-20} .
\]

\step{Summation} There are at most $y\le z$ integers $l$ with $1\le l<y$. For $(A,h_0)=(1,0)$ we have $y=z$, and the sum over $l$ is at least $\varsigma(z)-(e^{-12.5}+\frac2m+10^{-20})z$. For $(A,h_0)=(a,u)$ we have $y=\frac za$, and the sum is at least $I_c\,\varsigma(\frac za)-(\frac2m+10^{-20})z$. Add both and use Lemma~\ref{WE:lem:profile}. Since $\frac4m+e^{-12.5}+2\cdot10^{-20}<0.037\ck$ for $m\ge110$, this proves~\eqref{WE:eq:secondloss}.
\end{proof}

\begin{proposition}[Bounds for $w\le0.20$]\label{WE:prop:small}
Put
\begin{equation}\label{WE:eq:Cw}
 \xi(w)=\begin{cases}0.780&(w\le0.07),\\1.001&(w\le0.10),\\2.001&(w\le0.20).\end{cases}
\end{equation}
In each of the three cases
\begin{equation}\label{WE:eq:Efinal}
 \Xi\le\xi(w)+10^{-20}\sqrt m,\qquad\text{and}\quad\Xi\le\xi(w)\quad\text{for }m\le1535 .
\end{equation}
\end{proposition}

\begin{proof}
Insert~\eqref{WE:eq:secondloss} into~\eqref{WE:eq:cost}. The function $\frac x2-0.35\,(x-1)^+$ is nonnegative and does not decrease for $x\ge0$. So $I_c$ times its value at $\frac za$ is at most its value at $z$, and
\begin{equation}\label{WE:eq:Esecond}
 \Xi-10^{-20}\sqrt m\le\mathcal B_m(w)\,z+0.537\,z-0.70\,(z-1)^+ .
\end{equation}
The number $\mathcal B_m(w)$ increases in $w$. It decreases in $m$, because $\frac{m+1}{m(m-1)}$, $\frac{m+1}{m-1}\cdot\frac1{\sqrt m}$ and $\frac{(m+1)(m+2)}{m(m-1)}$ decrease. At $w=0.20$ and $m=110$ it is less than $0.458\ck$. So the bound $\mathcal B_m(w)\,z+2-0.459\,z$ from~\eqref{WE:eq:Efirst} decreases in $z$. For $z\ge1$ the right side of~\eqref{WE:eq:Esecond} is $0.70+(\mathcal B_m(w)-0.163)\,z$. This is equal to $\mathcal B_m(w)\,z+2-0.459\,z$ for $z=z_0=\frac{1.30}{0.296}\ck$. For $z\le1$ the right side of~\eqref{WE:eq:Esecond} is at most its value $0.537+\mathcal B_m(w)$ at $z=1$. For $1\le z\le z_0$ it is linear, and so it is at most the greater one of its values at $1$ and $z_0$. For $z\ge z_0$ use~\eqref{WE:eq:Efirst}. In all cases
\[
 \Xi-10^{-20}\sqrt m\le\max\Bigl(0.537+\mathcal B_m(w),\ 0.70+\bigl(\mathcal B_m(w)-0.163\bigr)\frac{1.30}{0.296}\Bigr).
\]
The right side increases in $w$ and decreases in $m$. At $m=110$ and $w=0.07$, $0.10$, $0.20$ it is less than $\xi(w)-40\cdot10^{-20}\ck$. Since $\sqrt{1535}<40$, this proves both claims.
\end{proof}

\subsection*{Lower bounds for the gain}

We use sublists $F_q$ in two disjoint events. The event $0$ is $c\in F_q$. The event $1$ is $c\notin F_q$ and $d\in F_q$. Their probabilities are
\begin{equation}\label{WE:eq:pj}
 p_0=\frac qm\quad(1\le q\le m),\qquad p_1=\frac{q\,(m-q)}{m(m-1)}\quad(1\le q\le m-1).
\end{equation}
Put $V_0=w$ and $V_1=w'$. In the event $j$ the largest member of $F_q$ is $c$, respectively $d$. The other $q-1$ members are a uniformly random sublist of $E$, respectively $E\setminus d$, which has $m-1-j$ members. Let $\tau\in[0,1]$ be the sum of the squares of these $q-1$ members, divided by the sum of the squares of all members of $E$, respectively $E\setminus d$. Its conditional mean is
\begin{equation}\label{WE:eq:tau}
 \overline\tau=\frac{q-1}{m-1-j} .
\end{equation}
For $g\in\{a,b\}$ Theorem~\ref{WE:oneleader} applies to the list $\{g\}\cup F_q$, since $g\ge8\norm D$. The number $w$ of this theorem is $V_j\sqrt\tau$. For $\alpha>\beta>0$, $\eta>0$ and $0\le\overline\tau\le1$ put
\begin{equation}\label{WE:eq:chord}
 \mathcal H(\alpha,\beta,\eta)=\eta\,\Bigl(\frac{\overline\tau-(\beta/\alpha)^2}{1-(\beta/\alpha)^2}\Bigr)^+,
\end{equation}
and let $\mathcal H(\alpha,\beta,\eta)=0$ if $\alpha\le\beta$ or $\eta\le0$.

\begin{lemma}\label{WE:lem:gainq}
Let $12\le q\le m-j$ and $g\in\{a,b\}$. The conditional mean of $\psi(\{g\}\cup F_q)$ given the event $j$ is at least
\begin{align*}
 &\mathcal H\bigl(\phi_q(x),\tfrac1q,\phi_q(x)-\tfrac1q\bigr)&&\text{if }x\le V_j\le\tfrac12\text{ for a number }x\in[0,0.26],\\
 &\mathcal H\bigl(\phi_q(\tfrac12),\tfrac1q,\min(\phi_q(\tfrac12)-\tfrac1q,\phi_q^*)\bigr)&&\text{if }V_j\ge\tfrac12 .
\end{align*}
\end{lemma}

\begin{proof}
\emph{The function $\phi_q$ for $q\ge12$.} It is concave on $[0,\infty)$, and $\phi_q(0)=0$. Its derivative at $0.26$ is positive, and $\phi_q(\frac12)>\phi_q(0.26)\ck$. (Both comparisons are affine in $\frac1q$. So it suffices to check them for $\frac1q=0$ and $\frac1q=\frac1{12}$.) So $\phi_q$ increases on $[0,0.26]$, and $\phi_q(V)\ge\phi_q(x)\ge0$ for $0\le x\le0.26$ and $x\le V\le\frac12$. Moreover $\phi_q(\lambda y)\ge\lambda\phi_q(y)$ for $0\le\lambda\le1$.

\emph{Lower bounds for given $\tau$.} Let $x\le V_j\le\frac12$ with $x\le0.26$. By~\eqref{WE:eq:oneleader} and~\eqref{WE:eq:nogain}
\[
 \psi(\{g\}\cup F_q)\ge\Bigl(\phi_q(V_j\sqrt\tau)-\frac1q\Bigr)^+\ge\Bigl(\alpha\sqrt\tau-\frac1q\Bigr)^+,\qquad\alpha=\phi_q(x).
\]
Let $V_j\ge\frac12$ and $\alpha=\phi_q(\frac12)$. If $V_j\sqrt\tau\le\frac12$, then $\phi_q(V_j\sqrt\tau)\ge2V_j\sqrt\tau\,\phi_q(\frac12)\ge\alpha\sqrt\tau$. If $V_j\sqrt\tau\ge\frac12$, then $\psi(\{g\}\cup F_q)\ge\phi_q^*$. In both cases
\[
 \psi(\{g\}\cup F_q)\ge\min\Bigl(\alpha\sqrt\tau-\frac1q,\ \phi_q^*\Bigr),\qquad\psi(\{g\}\cup F_q)\ge0 .
\]

\emph{A chord.} Let $\beta=\frac1q$, and let $\eta$ be the third argument of $\mathcal H$ in the lemma. If $\alpha\le\beta$ or $\eta\le0$, there is nothing to prove, because $\psi\ge0$. Otherwise let $\tau_0=(\beta/\alpha)^2<1$. The function $\alpha\sqrt\tau-\beta$ is concave in $\tau$, and so is its minimum with $\phi_q^*$. At $\tau_0$ it is $0$ (in the second case $\phi_q^*\ge\eta>0$), and at $1$ it is $\eta$. So for $\tau_0\le\tau\le1$ it is at least $\eta\,\frac{\tau-\tau_0}{1-\tau_0}$. For $\tau\le\tau_0$ use $\psi\ge0$. Hence $\psi(\{g\}\cup F_q)\ge\eta\bigl(\frac{\tau-\tau_0}{1-\tau_0}\bigr)^+$ for all $\tau$. The right side is convex in $\tau$, and the claim follows from Jensen's inequality.
\end{proof}

For $j\in\{0,1\}$ and $0\le x\le0.26$ put
\begin{align*}
 \mathcal L_j(x)&=\sum_{q=12}^{m-j}2p_j\,\mathcal H\bigl(\phi_q(x),\tfrac1q,\phi_q(x)-\tfrac1q\bigr),\\
 \mathcal L_j^*&=\sum_{q=12}^{m-j}2p_j\,\mathcal H\bigl(\phi_q(\tfrac12),\tfrac1q,\min(\phi_q(\tfrac12)-\tfrac1q,\phi_q^*)\bigr).
\end{align*}
The factor $2$ stands for $g=a$ and $g=b$. The two events are disjoint, and by Lemma~\ref{WE:lem:excess} all other contributions to $\Gamma$ are at least $0$. The numbers $V_0$ and $V_1$ do not depend on $q$. So
\begin{equation}\label{WE:eq:gainsum}
 \Gamma\ge\sum_{j=0,1}\begin{cases}\mathcal L_j(x_j)&\text{if }V_j\le\frac12,\\\mathcal L_j^*&\text{if }V_j\ge\frac12\end{cases}\qquad\text{for all }x_j\in[0,0.26]\text{ with }x_j\le V_j .
\end{equation}
In particular, if we only know $V_j\ge x_j$, then the event $j$ contributes at least $\min(\mathcal L_j(x_j),\mathcal L_j^*)$.

\subsection*{The comparison for \texorpdfstring{$110\le m\le1535$}{110 <= m <= 1535}}

\begin{lemma}[computer-assisted]\label{WE:lem:finite}
Let $110\le m\le1535$. In each row of the following table the number in the second column is greater than the number in the third column. In the last row $i$ is any integer with $0\le i<70$, and
\begin{equation}\label{WE:eq:yi}
 x_i'=\min\Bigl(0.20,\ \frac{1}{\sqrt{m-2}}\Bigl(\frac{100}{i+1}-1\Bigr)\Bigr).
\end{equation}
\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
range of $w$ & lower bound for $\Gamma$ & upper bound for $\Xi$\\
\midrule
$w\ge0.26$ & $\min\bigl(\mathcal L_0(0.26),\mathcal L_0^*\bigr)$ & $2.001+0.402\sqrt m$\\
$0.20\le w\le0.26$ & $\mathcal L_0(0.20)$ & $2.501+0.215\sqrt m$\\
$0.10\le w\le0.20$ & $\mathcal L_0(0.10)$ & $2.001$\\
$0.07\le w\le0.10$ & $\mathcal L_0(0.07)$ & $1.001$\\
$\frac i{1000}\le w\le\frac{i+1}{1000}$ & $\mathcal L_0(\frac i{1000})+\min\bigl(\mathcal L_1(x_i'),\mathcal L_1^*\bigr)$ & $0.780$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

The second column is a lower bound for $\Gamma$ by~\eqref{WE:eq:gainsum}. In the last row this uses $w'\ge x_i'$. Indeed $w\le\frac{i+1}{1000}$ and~\eqref{WE:eq:tail} give $1+w'\sqrt{m-2}>\frac{100}{i+1}$. The third column is an upper bound for $\Xi$ by~\eqref{WE:eq:general}, \eqref{WE:eq:general2} and~\eqref{WE:eq:Efinal}. The ranges of $w$ cover all $w>0$. So for $110\le m\le1535$ the lemma contradicts $\Xi>\Gamma$ in Lemma~\ref{WE:lem:excess}.

\begin{proof}
The program \texttt{pair3check.cpp} proves this with integers in units of $10^{-9}$. It treats the $m$ in blocks $m_0\le m\le m_1$. The first block starts at $m_0=110$, and each later block starts at $m_1+1$ for the block before it. A block has one member for $m_0<190$, three members for $190\le m_0<250$, and $1+\lfloor\frac{m_0}{14}\rfloor$ members for $m_0\ge250$. The last block ends at $1535$. These are $126$ blocks. For each block the program checks the $4+70$ rows of the table. These are $9324$ comparisons.

\emph{One comparison for all $m$ in a block.} All summands of $\mathcal L_j$ and $\mathcal L_j^*$ are nonnegative. So the sums may be stopped at $q=m_0-j$. The factors $p_j$ are at least $\frac q{m_1}$ and $\frac q{m_1}\cdot\frac{m_0-q}{m_1-1}$. The number $\mathcal H$ does not decrease in $\overline\tau$, and $\overline\tau\ge\frac{q-1}{m_1-1-j}$. In~\eqref{WE:eq:yi} $\sqrt{m-2}$ is replaced by $\sqrt{m_1-2}$. This makes $x_i'$ smaller, and this is allowed, because the last row only uses $w'\ge x_i'$. In the third column $\sqrt m$ is replaced by $\sqrt{m_1}$.

\emph{Rounding.} The program finds the least integer that is an upper bound for a square root in units of $10^{-9}$, by bisection and exact comparison of squares. If it needs a lower bound, it subtracts $1$. It rounds $x_i'$ down. It rounds $x^4$ up, in two successive squarings. For $\alpha=\phi_q(x)$ it computes $0.459x-0.697x^4$ and rounds down, and it subtracts $\frac1q(2.354x+3.64x^4)$, rounded up. So its $\alpha$ is too small. It rounds $\beta=\frac1q$ up and $\phi_q^*$ down. The number $\mathcal H$ increases in $\alpha$ and in $\eta$, and it decreases in $\beta$. So all these roundings make $\mathcal H$ smaller. The program computes
\[
 \mathcal H=\eta\cdot\frac{(q-1)\,\alpha^2-(m_1-1-j)\,\beta^2}{(m_1-1-j)(\alpha^2-\beta^2)}
\]
if the numerator is positive, and $0$ otherwise. It rounds the product down, and after the multiplication by each factor of $p_j$ it rounds down again. The numbers in the third column are rounded up. Large products are formed with $128$-bit integers, and all other numbers are less than $2^{63}$. The program ends with \texttt{PASS} only if the difference of the two columns is positive in all $9324$ comparisons. The smallest difference that it finds is $0.03873114$.
\end{proof}

\subsection*{The comparison for \texorpdfstring{$m\ge1536$}{m >= 1536}}

Let $m\ge1536$. We use only $q\ge\frac m2$. So $q\ge768$, and $\overline\tau>0.49\ck$ in both events. The numbers $\phi_q(y)$, for fixed $y$, and $\phi_q^*$ increase in $q$. Hence~\eqref{WE:eq:phi} at $q=768$ gives
\begin{equation}\label{WE:eq:largeq}
 \phi_q(0.20)>0.09\ck,\qquad\phi_q(\tfrac12)>0.09\ck,\qquad\phi_q(0.03)>0.45\cdot0.03\ck,\qquad\phi_q^*>0.15\ck .
\end{equation}
We claim: \emph{let $0<x\le0.20$, let $\vartheta\le0.09$ be a number with $\phi_q(x)\ge\vartheta$, and let $V_j\ge x$. Then the conditional mean of $\psi(\{g\}\cup F_q)$ given the event $j$ is at least $0.49\,\vartheta-\frac2m$.} Indeed $\phi_q\ge\vartheta$ on $[x,\frac12]$, because $\phi_q$ is concave and $\phi_q(\frac12)>0.09\ge\vartheta$. So for $V_j\le\frac12$ we have $\psi(\{g\}\cup F_q)\ge\phi_q(V_j)\sqrt\tau-\frac1q\ge\vartheta\sqrt\tau-\frac1q$. For $V_j\ge\frac12$ the proof of Lemma~\ref{WE:lem:gainq} gives the lower bound $\min(\phi_q(\frac12)\sqrt\tau-\frac1q,\phi_q^*)$, which is also at least $\vartheta\sqrt\tau-\frac1q$. Finally $\sqrt\tau\ge\tau$, $\frac1q\le\frac2m$ and $\overline\tau>0.49$.

\step{The case $w\ge0.20$} Use the event $0$ with $x=0.20$ and $\vartheta=0.09$. There are at least $\frac m2$ integers $q$ with $\frac m2\le q\le m$, and $p_0\ge\frac12$. The lower bound $0.49\cdot0.09-\frac2m$ is positive. With the factor $2$ for $a$ and $b$ we get
\[
 \Gamma\ge\frac m2\Bigl(0.49\cdot0.09-\frac2m\Bigr)=0.02205\,m-1>2.001+0.402\,\sqrt m\ck .
\]
The last inequality holds at $m=1536$. It holds for all larger $m$, since $0.02205\sqrt m-\frac{3.001}{\sqrt m}$ increases. By~\eqref{WE:eq:general} $\Gamma>\Xi$.

\step{The case $0.03\le w\le0.20$} Use the event $0$ with $x=0.03$ and $\vartheta=0.45\cdot0.03$. In the same way
\[
 \Gamma\ge\frac m2\Bigl(0.49\cdot0.45\cdot0.03-\frac2m\Bigr)>2.001+10^{-20}\sqrt m\ck .
\]
Again the inequality holds at $m=1536$, and after division by $\sqrt m$ the left side increases and the right side decreases. By~\eqref{WE:eq:Efinal} $\Gamma>\Xi$.

\step{The case $w<0.03$} By~\eqref{WE:eq:tail} $w'\sqrt{m-2}>\frac{0.1}{0.03}-1=\frac73$. So $w'>x$ with $x=\frac7{3\sqrt m}$, and $x<0.20\ck$. Since $\phi_q$ is concave and $\phi_q(0)=0$, we have $\frac{\phi_q(x)}x\ge\frac{\phi_q(0.20)}{0.20}>0.45$. Use the event $1$ with this $x$ and $\vartheta=0.45x<0.09$, for $\frac m2\le q\le\frac34m$. There are more than $\frac m4-1\ge0.249\,m\ck$ such integers $q$, and $p_1\ge\frac qm(1-\frac qm)\ge\frac3{16}=0.1875$. The lower bound $0.49\,\vartheta-\frac2m$ is positive. So
\[
 \Gamma\ge2\cdot0.1875\cdot0.249\,m\Bigl(0.49\cdot0.45\cdot\frac7{3\sqrt m}-\frac2m\Bigr)>0.780+10^{-20}\sqrt m\ck .
\]
The left side is a multiple of $\sqrt m$ minus a constant, and the multiple is greater than $10^{-20}\sqrt m$. So it suffices to check this at $m=1536$. By~\eqref{WE:eq:Efinal} $\Gamma>\Xi$.

In all cases $\Gamma>\Xi$. This contradicts Lemma~\ref{WE:lem:excess} and proves Theorem~\ref{WE:thmE}. \qed

%------------------------------------------------------------------ PART V
\Part{V}{Rows of long lists, and comparison functions}

In this part $B$ is a generic list of $k\ge2$ magnitudes, $a$ is its largest member, $C=B\setminus a$ and $b=\max C$. We write
\[
 t=\frac a{\norm C},\qquad e(B)=\Theta(B)-F(B).
\]
We call $e(B)$ the \emph{error} of $B$. The numbers $\Theta(B)$, $F(B)$, $L(B)$, $q(B)$, $\rho(B)$ and $\delta(B)$ do not change if all magnitudes are multiplied by the same number. So we may choose the scale. Section~\ref{W3:sec:cost} bounds the rows of the error for lists of at least $2049$ magnitudes. Section~\ref{W3:sec:compare} contains bounds for sums of uniform variables and the functions $\Psi$ that we use in all computations with an unknown law. Section~\ref{W3:sec:outer} contains two formulas in which the two largest magnitudes are singled out. The statements of the last two sections are not restricted to long lists.

\section{The error for integer times}\label{W3:sec:cost}

In this section $k\ge2049$, $m=k-1\ge2048$, and the scale is $\norm C=1$. So $a=t$ and $\norm B=\sqrt{1+t^2}$. The rows are those of~\eqref{eq:rowdiff} with $n=k$. No member of a row is $0$. Let $I_i$ be the pivotal probabilities of Lemma~\ref{lem:signs} for $B$ and $c=0$. Put
\begin{equation}\label{W3:eq:hc}
\begin{gathered}
 h_0(t)=1+\frac{2.273}t+0.44\,t,\qquad c_0(t)=\frac{2+0.44\,\bigl(2t+2+\frac{25}{24}(t+1)^2\bigr)}t,\\
 h_1(t)=\min\bigl(2.55,\ 2+0.64\,t^2\bigr),\qquad c_1(t)=1+\frac{2\min(1,t)+2.713+t}{0.15-t/2048} .
\end{gathered}
\end{equation}

\begin{lemma}[Rows]\label{W3:lem:rows}
Let $k\ge2049$. The rows $i\in C$ contribute together at most
\begin{equation}\label{W3:eq:weak}
 \frac{h_0(t)\sum_{i\in C}I_i+c_0(t)}m,\qquad\text{where}\quad\sum_{i\in C}I_i\le\min\Bigl(0.8\,\sqrt k,\ \frac{\sqrt k}t\Bigr),
\end{equation}
to $e(B)$ in~\eqref{eq:rowdiff}. The row of $a$ contributes at most $h_1(t)/\sqrt k$. If $t\le\frac52$ and $b\ge0.15$, it also contributes at most $c_1(t)/m$.
\end{lemma}

\begin{proof}
\emph{The rows $i\in C$.} The conditional probabilities in~\eqref{eq:rowdiff} do not change if all signs change. So we may assume $\eps_a=+1$. Let $S_i=S_{C\setminus i}$. In the row of $i$ we have $T=t+S_i$, and $i$ is pivotal if $|t+S_i|<a_i$. Let $H_i$ be the indicator of this event, so $\EE H_i=I_i$. On the event $|T|<a_i\le t$. The number $+t$ is a member of the row of largest absolute value. The sum of the others is $T_0=S_i$, and their norm is $d_0=\sqrt{1-a_i^2}$. This is positive, because $C$ has more than one member. So~\eqref{W3:eq:D4} with $A=t$ applies, and with $|T|\le a_i$ and $d_0\le1$ the row contributes at most
\[
 \frac1m\Bigl(I_i+\frac1t\Bigl(2a_iI_i+2.273\,I_i+0.44\,\EE H_i\frac{S_i^2}{d_0}\Bigr)\Bigr).
\]
If $a_i\le0.8$, then $d_0\ge0.6$ and $\frac1{d_0}=1+\frac{a_i^2}{d_0(1+d_0)}\le1+\frac{25}{24}a_i^2\ck$. If $H_i=1$, then $|S_i|<t+a_i$, and $a_i\le1$. So
\[
 H_i\frac{S_i^2}{d_0}\le H_i\Bigl(t^2+2ta_i+a_i^2+\frac{25}{24}(t+1)^2a_i^2\Bigr).
\]
At most one $i\in C$ has $a_i>0.8$, because $2\cdot0.64>1$. For this one $\EE H_iS_i^2/d_0\le\EE S_i^2/d_0=d_0\le1$. By Lemma~\ref{lem:signs} for the list $C$ and $c=t$ we have $\sum_{i\in C}a_iI_i=\EE S_C\sgn(t+S_C)\le\EE|S_C|\le1$. Since $a_i\le1$, also $\sum_{i\in C}a_i^2I_i\le1$. Hence
\[
 \sum_{i\in C}\EE H_i\frac{S_i^2}{d_0}\le t^2\sum_{i\in C}I_i+2t+1+\frac{25}{24}(t+1)^2+1 .
\]
Add all terms. This gives the first expression in~\eqref{W3:eq:weak}.

\emph{The sum of the $I_i$.} The bound $0.8\sqrt k$ is Lemma~\ref{lem:sumI} with $n=k$. For the second bound start from $I_i=\EE\eps_i\sgn(\eps_at+S_C)$. The mean of $\sgn(\eps_at+S_C)$ over $\eps_a$ is $\sgn(S_C)\one[|S_C|>t]$. So by the Cauchy--Schwarz inequality
\begin{equation}\label{W3:eq:rare}
 \sum_{i\in C}I_i=\EE\Bigl[\one[|S_C|>t]\sgn(S_C)\sum_{i\in C}\eps_i\Bigr]\le\bigl(\PP(|S_C|>t)\,(k-1)\bigr)^{1/2}\le\frac{\sqrt k}t,
\end{equation}
because $\EE S_C^2=1$.

\emph{The row of $a$.} Its numbers $v_j=\eps_ja_j$, $j\in C$, have $d=1$ and $T=S_C$, and $a$ is pivotal if $|T|<t$. The bound $2.55/\sqrt k$ is~\eqref{W3:eq:D3avg}. If $|T|<t$, the right side of~\eqref{W3:eq:D3} is at most $2\bigl(2\sqrt2(0.35+0.22t^2)\bigr)^{1/2}/\sqrt k$. Since $8\sqrt2\cdot0.35<4$ and $8\sqrt2\cdot0.22<4\cdot0.64\ck$, the numerator is at most $(4+2.56\,t^2)^{1/2}\le2+0.64\,t^2$.

Let $t\le\frac52$ and $b\ge0.15$. By symmetry we may assume $\eps_b=+1$. Then $+b$ is a member of largest absolute value of the row, $T_0=S_{C\setminus b}$ and $0<d_0^2=1-b^2\le1$. If $|T|<t$, then $T<\frac52<0.15\,m\le mb$ and $b-\frac Tm\ge0.15-\frac t{2048}>0$. So~\eqref{W3:eq:D4gen} applies with $A=b$. Moreover $(T-b)^+\le t$. The mean of $2|T|\one[|T|<t]$ is at most $2\min(1,t)$, and $\EE T_0^2/d_0=d_0$. (Given $\eps_b$, the other signs are still fair. The numbers $|S_C|$ and $S_{C\setminus b}^2$ have the same means as without the condition, because the first one does not change if all signs change.) With $2.273+0.44=2.713$ this gives $c_1(t)/m$.
\end{proof}

\section{Bounds for sums of uniform variables, and comparison functions}\label{W3:sec:compare}

\begin{lemma}\label{W3:lem:169}
Let $B$ be a list whose members are all at most $\norm B/\sqrt3$. Then
\begin{equation}\label{W3:eq:169}
 f_B(0)\le\frac{0.691}{\norm B} .
\end{equation}
\end{lemma}

\begin{proof}
Let $\norm B=1$ and $I(p)=\int_0^\infty|\sinc y|^p\,dy$. The list has at least three members, and $p_i=a_i^{-2}\ge3$. By Fourier inversion and H\"older's inequality with the exponents $p_i$, whose reciprocals have the sum $1$,
\[
 f_B(0)=\frac1\pi\int_0^\infty\prod_i\sinc(a_iy)\,dy\le\frac1\pi\prod_i\Bigl(\int_0^\infty|\sinc(a_iy)|^{p_i}dy\Bigr)^{1/p_i}=\prod_i\Bigl(\frac{\sqrt{p_i}\,I(p_i)}\pi\Bigr)^{1/p_i}.
\]
So it suffices to show $\frac1\pi\sqrt p\,I(p)\le0.691$ for $p\ge3$.

\emph{Let $3\le p\le4$.} By~\eqref{eq:I3} $I(2)=\frac\pi2$, $I(3)<0.778\,I(2)$ and $I(4)=\frac23I(2)$, and $\log I$ is convex by H\"older's inequality. We have $\frac23\le0.778\,e^{-0.15}\ck$, because $e^{-0.15}\ge1-0.15+\frac{0.15^2}2-\frac{0.15^3}6$. So $I(p)\le0.778\,e^{-0.15(p-3)}I(2)$. With $\sqrt{p/3}\le e^{(p-3)/6}$ and $e^{1/60}\le\frac{60}{59}$ we get
\[
 \frac{\sqrt p\,I(p)}\pi\le\frac{\sqrt3}2\cdot0.778\,e^{(p-3)/60}\le\frac{\sqrt3}2\cdot0.778\cdot\frac{60}{59}<0.691\ck .
\]

\emph{Let $p\ge4$.} For $0\le y<\pi$ the product formula $\sinc y=\prod_{j\ge1}(1-\frac{y^2}{j^2\pi^2})$ and $\log(1-z)\le-z-\frac{z^2}2$ give
\[
 0\le\sinc y\le\exp\Bigl(-\frac{y^2}6-\frac{y^4}{180}\Bigr),
\]
because $\sum j^{-2}=\frac{\pi^2}6$ and $\sum j^{-4}=\frac{\pi^4}{90}$. We have $e^{-z}\le1-z+\frac{z^2}2$ for $z\ge0$, and the right side is positive. Use this for $z=\frac{py^4}{180}$, and extend the integral to $[0,\infty)$. For $y\ge\pi$ use $|\sinc y|\le\frac1y$. The fourth and the eighth moment of a normal variable with variance $\frac3p$ are $\frac{27}{p^2}$ and $\frac{8505}{p^4}$. So
\[
 \frac{\sqrt p\,I(p)}\pi\le\sqrt{\frac3{2\pi}}\Bigl(1-\frac{0.15}p+\frac{0.13125}{p^2}\Bigr)+\frac{\sqrt p}{(p-1)\pi^p} .
\]
Here $\sqrt{3/(2\pi)}=g_0<0.691\ck$. So the right side is at most $0.691$ if $\frac{p^{3/2}}{(p-1)\pi^p}\le g_0(0.15-\frac{0.13125}p)$. The left side decreases, since its logarithmic derivative is $\frac3{2p}-\frac1{p-1}-\log\pi<0$. At $p=4$ it is less than $0.028\ck$. The right side increases, and at $p=4$ it is greater than $0.08$.
\end{proof}

For real $y$ let
\begin{equation}\label{W3:eq:pbar}
 \overline p(y)=\begin{cases}\min\bigl(1,\ \frac12-0.70711\,y\bigr)&(y<0),\\[1pt]\frac12(1-y)&(0\le y\le\frac23),\\[2pt]\displaystyle\min_{1\le j\le8}\frac{m_j}{2(2j+1)\,y^{2j}}\Bigl(\frac{2j}{2j+1}\Bigr)^{2j}&(y>\frac23),\end{cases}\qquad m_j=\frac{1\cdot3\cdots(2j+1)}{3^j},
\end{equation}
and for $y\ge0$ let $\underline p(y)=(\frac12-0.70711\,y)^+$.

\begin{lemma}\label{W3:lem:tail}
Let $E$ be a list with $\norm E=1$. Then $\PP(Z_E>y)\le\overline p(y)$ for all real $y$, and $\PP(Z_E>y)\ge\underline p(y)$ for $y\ge0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:ball} $f_E\le\frac1{\sqrt2}<0.70711$. This gives the bound for $y<0$ and the lower bound. For $0\le y\le\frac23$ use~\eqref{eq:pell}. Let $y>\frac23$ and $1\le j\le8$. By Lemma~\ref{lem:flight} $2\,\PP(Z_E>y)=\EE(1-y/R_E)^+$. The maximum of $(1-z)z^{2j}$ on $[0,1]$ is $\frac1{2j+1}(\frac{2j}{2j+1})^{2j}$. With $z=y/R_E$ we get
\[
 2\,\PP(Z_E>y)\le\frac{\EE R_E^{2j}}{(2j+1)\,y^{2j}}\Bigl(\frac{2j}{2j+1}\Bigr)^{2j}.
\]
It remains to show $\EE R_E^{2j}\le m_j$. By Lemma~\ref{lem:flight} $\EE Z_E^{2j}=\frac1{2j+1}\EE R_E^{2j}$. We have $\EE U_i^{2l}=\frac1{2l+1}$, and the moment of order $2l$ of a normal variable with variance $\frac13$ is $1\cdot3\cdots(2l-1)/3^l$. For $l=1$ both are $\frac13$. From $l$ to $l+1$ the first one is multiplied by $\frac{2l+1}{2l+3}<1$ and the second one by $\frac{2l+1}3\ge1$. So the first one is never larger. Expand $Z_E^{2j}$. Odd moments vanish, and in the other terms we may replace the moments of the $U_i$ by those of the normal variables. So $\EE Z_E^{2j}\le1\cdot3\cdots(2j-1)/3^j$, because $\norm E=1$.
\end{proof}

\subsection*{Comparison functions}

\begin{lemma}[Moments and cosines]\label{W3:lem:cos}
Let $E$ be a list with $\norm E=1$ whose members are all at most $\beta$, and let $x=|S_E|$. Then
\begin{equation}\label{W3:eq:moments}
 \EE x^2=1,\qquad0.707<\EE x\le1,\qquad\EE x^4\le3,\qquad\EE x^6\le15 .
\end{equation}
Let $\omega\ge0$. If $\omega\beta\le1.57079$, then with $l=\lfloor\beta^{-2}\rfloor$
\begin{equation}\label{W3:eq:cos1}
 \cos(\omega\beta)^l\,\cos\bigl(\omega\sqrt{1-l\beta^2}\bigr)\le\EE\cos(\omega x)\le e^{-\omega^2/2} .
\end{equation}
In all cases
\begin{equation}\label{W3:eq:cos2}
 |\EE\cos(\omega x)|\le e^{-y^2/2},\qquad y=\Bigl(\min\Bigl(\omega,\frac{3.14158}\beta-\omega\Bigr)\Bigr)^+ .
\end{equation}
\end{lemma}

\begin{proof}
The first four claims are~\eqref{eq:signmoments}. For the last one expand $S_E^6$. The even moments of a fair sign are $1$ and not larger than those of a standard normal variable, and odd moments vanish. So $\EE S_E^6$ is at most the sixth moment $15$ of a standard normal variable.

Let $w_i$ be the squares of the members of $E$. We have $\EE\cos(\omega x)=\prod_i\cos(\omega\sqrt{w_i})$. Since $\tan z\ge z$, we have $\cos z\le e^{-z^2/2}$ on $[0,\frac\pi2]$. This gives the upper bound in~\eqref{W3:eq:cos1}. For the lower bound note that $\phi(w)=\log\cos(\omega\sqrt w)$ is concave on $[0,\beta^2]$, because $\phi'(w)=-\frac{\omega^2}2\cdot\frac{\tan z}z$ with $z=\omega\sqrt w$, and $\frac{\tan z}z$ increases on $(0,\frac\pi2)$. So $\sum_i\phi(w_i)$ is a concave function on the polytope of all $(w_i)$ with $0\le w_i\le\beta^2$ and $\sum w_i=1$, and it is smallest at a vertex. At a vertex at most one $w_i$ is different from $0$ and $\beta^2$. So $l$ of them are $\beta^2$, one is $1-l\beta^2$, and the others are $0$. (This includes $\beta>1$, where $l=0$.)

For~\eqref{W3:eq:cos2} let $y>0$. Then $0\le\omega\sqrt{w_i}\le\omega\beta<\pi$. The distance of $\omega\sqrt{w_i}$ from $0$ is at least $y\sqrt{w_i}$. Since $\sqrt{w_i}\le\beta$, its distance from $\pi$ is at least $(\frac\pi\beta-\omega)\sqrt{w_i}\ge y\sqrt{w_i}$. So $|\cos(\omega\sqrt{w_i})|\le e^{-y^2w_i/2}$. Multiply.
\end{proof}

We use functions of the form
\begin{multline}\label{W3:eq:majorant}
 \Psi(x)=-\kappa_0+k_2(x^2-1)+k_1(0.707-x)+k_1'(x-1)+k_4(x^4-3)+k_6(x^6-15)\\+\sum_ig_i\bigl(\cos(\omega_ix)-b_i\bigr)
\end{multline}
with $k_1,k_1',k_4,k_6\ge0$ and real $k_2$ and $g_i$. Here $b_i$ is the upper bound of Lemma~\ref{W3:lem:cos} for $\EE\cos(\omega_ix)$ if $g_i>0$, and the lower bound if $g_i<0$. For $\omega_i\beta>1.57079$ both come from~\eqref{W3:eq:cos2}. By Lemma~\ref{W3:lem:cos} $\EE\Psi(|S_E|)\le-\kappa_0$. So $\Phi\le\Psi$ on $[0,\infty)$ implies $\EE\Phi(|S_E|)\le-\kappa_0$. On an interval $[x_0,x_1]$ with $x_0\ge0$
\begin{equation}\label{W3:eq:chord}
 \Psi(x)\ge\min\bigl(\Psi(x_0),\Psi(x_1)\bigr)-\frac{(x_1-x_0)^2}8\Bigl(2k_2^++12k_4x_1^2+30k_6x_1^4+\sum_i|g_i|\omega_i^2\Bigr),
\end{equation}
because the last bracket is an upper bound for $\Psi''$, and a function with $\Psi''\le M_2$ lies above its chord minus $\frac{M_2}8(x_1-x_0)^2$.

In most computations the coefficients are in the ranges
\begin{equation}\label{W3:eq:ranges}
 -0.35\le k_2\le3,\quad0\le k_1,k_1'\le1,\quad0\le k_4\le0.5,\quad10^{-5}\le k_6\le0.02,\quad0\le\omega_i\le22,\quad\sum|g_i|\le9 .
\end{equation}
If moreover $\kappa_0\le0.155$, then we have, since $|b_i|\le1$,
\begin{equation}\label{W3:eq:psilarge}
 \Psi(x)\ge-0.155-0.35\,x^2-x-18+10^{-5}(x^6-15)>2+x\ck\qquad(x\ge20).
\end{equation}
The last inequality holds at $x=20$, and it holds for all larger $x$, as one sees after division by $x^6$.

\section{Two formulas for the two largest magnitudes}\label{W3:sec:outer}

Let $B$ be as in~\eqref{eq:abD}, that is, $B=\{a,b\}\cup D$ with $a>b>\max D$ and $D\ne\varnothing$. Recall $u=a-b$, $v=a+b$, $\xi=|S_D|$, $\kappa=f_B(0)$ and the function $R$ of~\eqref{eq:H}. Given $\xi=x$, the number $|S_C|$ is $x+b$ or $|x-b|$ with probability $\frac12$ each, and $(x+b-a)^+=(x-u)^+$, $(|x-b|-a)^+=(x-v)^+$. So~\eqref{eq:Lcond} gives
\begin{equation}\label{W3:eq:Lformula}
 L(B)=\tfrac12\,\EE\bigl[G_B((\xi-u)^+)+G_B((\xi-v)^+)\bigr].
\end{equation}

\begin{lemma}\label{W3:lem:Rone}
Let $b=1$. Then
\begin{equation}\label{W3:eq:Rone}
 R(x)-1\le-\frac x2+2(x-1)^+\qquad(x\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Use $G_{bD}(y)\le\min(1,y)$, $G_{aD}(y)\le\frac ya$ and $\kappa\le\frac1{2a}$. Let first $x\le a$. For $x\le u$ we get $R(x)\le\frac12(1+\min(1,|1-x|))$. For $u\le x\le a$ we get $R(x)\le\frac12(\min(1,|1-x|)+1-\frac xa)+\frac x{2a}$, which is the same. For $x\le1$ this is $1-\frac x2$. For $1\le x\le2$ it is $\frac x2\le\frac{3x}2-1$, and for $x\ge2$ it is $1\le\frac{3x}2-1$. Let $a\le x\le v$. Then $x\ge1$ and $R(x)\le\frac12(\min(1,x-1)+\frac xa-1)+\frac x{2a}\le\frac12\min(1,x-1)-\frac12+x$. For $x\le2$ this is $\frac{3x}2-1$, and for $x\ge2$ it is $x\le\frac{3x}2-1$. Let $x\ge v$. Then $x\ge2$ and $R(x)=2\kappa x\le x\le\frac{3x}2-1$. Since $\frac{3x}2-1=1-\frac x2+2(x-1)$, this proves~\eqref{W3:eq:Rone}.
\end{proof}

%------------------------------------------------------------------ PART VI
\Part{VI}{The induction}

\section{The schedule}\label{X:sec:schedule}

In this part we prove Theorem~\ref{thm:main}: A first counterexample to K has at most $\Mlast$ kicks. K implies the Chad conjecture; this does not reduce the Chad conjecture to finitely many degrees. The method is an induction with a reserve. This section and the next one contain the induction. It rests on Theorem~\ref{WE:thmE} and on five more statements, which are proved in the rest of this part and in Part~VII.

\step{The lists} Let $B$ be a generic list of $n\ge3$ magnitudes, and $m=n-1$. Let $a>b$ be its two largest members, $D=B\setminus\{a,b\}$ and $C=B\setminus a=\{b\}\cup D$. These letters keep their meaning through the whole part. So $n$ is the number of kicks.

\step{The reserve} Let $\tau_{196}=0.70$ and $\sigma_{196}=1$, and for $k\ge197$
\begin{equation}\label{X:eq:tau}
 \tau_k=\max\Bigl(0.22,\ \tau_{k-1}-\frac{\varkappa_k}k\Bigr),\qquad W_k(B)=\sigma_k\bigl(L(B)-\tau_k\,q(B)\bigr)^+ .
\end{equation}
We use the second formula for $k=196$, too. We call $W_k(B)$ the \emph{reserve} of a list $B$ of $k$ magnitudes. The list is \emph{active} if $W_k(B)>0$, and \emph{inactive} otherwise. The threshold $\tau_k$ does not increase in $k$. So the condition $L(B)>\tau_k\,q(B)$ for a positive reserve becomes weaker when $k$ grows.

The rates $\varkappa_k$ and the slopes $\sigma_k$ are constant on six \emph{bands} of sizes. The table gives them. It also gives an integer $N\le\sqrt{k-1}$ and an interval $[\tau_-,\tau_+]$. Apart from Lemma~\ref{X:lem:schedule} we need them only from Section~\ref{X:sec:active} on.
\begin{equation}\label{X:eq:bands}
\begin{array}{@{}cccccc@{}}
\toprule
k&N&\sigma_k&\varkappa_k&\tau_-&\tau_+\\
\midrule
197\text{--}300&14&0.87&0.260&0.589&0.700\\
301\text{--}432&17&0.75&0.190&0.520&0.590\\
433\text{--}620&20&0.73&0.192&0.451&0.521\\
621\text{--}960&24&0.73&0.190&0.368&0.452\\
961\text{--}1344&30&0.70&0.200&0.300&0.369\\
1345\text{--}2048&36&0.69&0.200&0.220&0.301\\
\bottomrule
\end{array}
\end{equation}
For $k\ge2049$ let $\sigma_k=0.69$ and $\varkappa_k=0$. We start at $196$, because the estimates for short rows in Part~VII are made for rows of at least $196$ numbers. Up to $2048$ the thresholds change, and the computations are made for the six bands. From $2049$ on nothing changes any more, and one computation covers all sizes.

\begin{lemma}[Schedule; computer-assisted]\label{X:lem:schedule}
For $197\le k\le2048$ we have $\sigma_k\le\sigma_{k-1}$, $\tau_-\le\tau_{k-1}\le\tau_+$ with the numbers of the band of $k$, $k(\tau_{k-1}-\tau_k)\le\varkappa_k$ and $0\le\tau_{k-1}-\tau_k\le0.002$. Moreover $\tau_k=0.22$ for all $k\ge2048$, and
\begin{equation}\label{X:eq:tauvalue}
 0.301981<\tau_{1336}<0.301982 .
\end{equation}
\end{lemma}

\begin{proof}
The slopes in the table do not increase. The second inequality for the difference follows from $\tau_{k-1}\ge0.22$ and~\eqref{X:eq:tau}, and $0.26/197<0.002$. The other claims are comparisons of rational numbers. The program \texttt{check\_prices11.py} (function \texttt{schedule}) follows the recursion with fractions and checks them for every $k$\ck. The value~\eqref{X:eq:tauvalue} is checked in \texttt{check\_cut16.py}\ck.
\end{proof}

We have $\tau_{1335}=\tau_{1336}+\frac{0.2}{1336}>0.302$. So $1336$ is the first size $k$ with $\tau_k<0.302$. The proof of Proposition~\ref{X:prop:last} needs this inequality for $k=n-1$, where $n$ is the size of the counterexample. This is the origin of the bound.

\section{The induction}\label{X:sec:induction}

The proof consists of a start, an inequality for lists with a positive reserve, and an inequality for the last list. We state them now.

\begin{lemma}[Start; computer-assisted]\label{X:lem:start}
For every generic list $B$ with at least two members $L(B)\le0.70\,q(B)$. So $W_{196}(B)=0$ for all generic lists of $196$ magnitudes.
\end{lemma}

\begin{proposition}[Active lists up to $2048$; computer-assisted]\label{X:prop:active}
Let $B$ be a generic list of $n$ magnitudes, $197\le n\le2048$, with $W_n(B)>0$. Then
\begin{equation}\label{X:eq:active}
 \Theta(B)-1+n\,W_n(B)-\sum_{i\in B}W_{n-1}(B\setminus i)\le0 .
\end{equation}
\end{proposition}

\begin{proposition}[Active lists from $2049$ on; computer-assisted]\label{X:prop:hybridone}
Let $B$ be a generic list of $n\ge2049$ magnitudes, and let $U=L-0.22\,q$. If $U(B)>0$, then
\begin{equation}\label{X:eq:hybridone}
 1-\Theta(B)\ge0.69\,\nabla U(B) .
\end{equation}
\end{proposition}

\begin{proposition}[Inactive lists from $2049$ on; computer-assisted]\label{X:prop:hybridtwo}
Let $B$ be a generic list of $n\ge2049$ magnitudes with $L(B)\le0.22\,q(B)$ and $\norm D\ge\frac18b$. Then $\Theta(B)\le1$.
\end{proposition}

\begin{proposition}[The last list; computer-assisted]\label{X:prop:last}
Let $1337\le n\le2048$, and let $B$ be a smallest counterexample with $n$ magnitudes. If $L(B)\le\tau_n\,q(B)$, then
\begin{equation}\label{X:eq:last}
 \Theta(B)-1\le W_{n-1}(C) .
\end{equation}
\end{proposition}

Proposition~\ref{X:prop:last} is the only one of the five statements that is about a counterexample. We need this hypothesis for Theorem~\ref{WE:thmE} and for $\Theta(B)>1$. Theorem~\ref{WE:thmE} is used inside its proof.

Lemma~\ref{X:lem:start} is proved in Section~\ref{X:sec:ratios}, Proposition~\ref{X:prop:active} in Section~\ref{X:sec:active}, Proposition~\ref{X:prop:hybridone} in Section~\ref{X:sec:hybrid}, Proposition~\ref{X:prop:hybridtwo} in Section~\ref{X:sec:inactive} and Proposition~\ref{X:prop:last} in Section~\ref{X:sec:last}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $B$ be a smallest counterexample (Lemma~\ref{lem:smallest}) with $n$ magnitudes, and suppose $n\ge1337$. All its sublists are generic, and all its proper nonempty sublists have margin at least $0$.

\step{The reserve on proper sublists} We claim that
\begin{equation}\label{X:eq:reserve}
 \mar(A)\ge W_k(A)\qquad\text{for all proper sublists $A$ of $B$ with $k\ge196$ members.}
\end{equation}
For $k=196$ the right side is $0$ by Lemma~\ref{X:lem:start}. Let $k\ge197$, and suppose that the claim holds for $k-1$. If $W_k(A)=0$, it holds because $\mar(A)\ge0$. Let $W_k(A)>0$. We show
\begin{equation}\label{X:eq:gain}
 1-\Theta(A)+\sum_{i\in A}W_{k-1}(A\setminus i)\ge k\,W_k(A) .
\end{equation}
For $k\le2048$ this is~\eqref{X:eq:active}. For $k\ge2049$ we have $\tau_k=\tau_{k-1}=0.22$ and $\sigma_k=\sigma_{k-1}=0.69$ by Lemma~\ref{X:lem:schedule}. So $W_k(A)=0.69\,U(A)$ and $W_{k-1}(A\setminus i)\ge0.69\,U(A\setminus i)$, and~\eqref{X:eq:gain} follows from~\eqref{X:eq:hybridone}. By~\eqref{eq:recursion} and the claim for $k-1$
\[
 k\,\mar(A)=1-\Theta(A)+\sum_{i\in A}\mar(A\setminus i)\ge1-\Theta(A)+\sum_{i\in A}W_{k-1}(A\setminus i)\ge k\,W_k(A) .
\]
This proves~\eqref{X:eq:reserve}.

\step{The last list} The induction step uses the claim only for the sublists $A\setminus i$. So it also applies to $A=B$ and $k=n$, if $W_n(B)>0$, and it gives $\mar(B)\ge W_n(B)>0$. This is false. So $W_n(B)=0$, that is, $L(B)\le\tau_n\,q(B)$.

Let $n\ge2049$. Then $L(B)\le0.22\,q(B)$. By Theorem~\ref{WE:thmE} $\norm D>\frac18b$, since $n\ge112$. So $\Theta(B)\le1$ by Proposition~\ref{X:prop:hybridtwo}. But $\Theta(B)>1$ by~\eqref{eq:smallest}. This is a contradiction.

Let $1337\le n\le2048$. By~\eqref{eq:recursion}, \eqref{X:eq:last} and~\eqref{X:eq:reserve} for $C$, and since the other sublists $B\setminus i$ have margin at least $0$,
\[
 n\,\mar(B)=1-\Theta(B)+\sum_{i\in B}\mar(B\setminus i)\ge1-\Theta(B)+\mar(C)\ge1-\Theta(B)+W_{n-1}(C)\ge0 .
\]
This contradicts $\mar(B)<0$.
\end{proof}

\section{The tools}\label{X:sec:toollist}

\step{Notation} From now on we choose the scale $\norm C=1$, and we write $t$ for the largest magnitude $a$. So $B=\{t,b\}\cup D$. Put
\begin{equation}\label{X:eq:shape}
 r=\norm D=\sqrt{1-b^2},\quad \norm B=\sqrt{1+t^2},\quad d_b=\sqrt{t^2+r^2},\quad u=t-b,\quad v=t+b,\quad\beta=\min(b,r).
\end{equation}
All members of $D$ are at most $\beta$. Let $y=|S_D|$ and $x=y/r$. Then $0\le x\le\sqrt{n-2}$, because $D$ has $n-2$ members.
We write $tD$ for $\{t\}\cup D$, and for $j\in\{t,b\}$ we write $jD$ for $\{j\}\cup D$. So $bD=C$. Let $\mathfrak f(z)=2f_B(z)$ and $\mathfrak f_0=\mathfrak f(0)$. The function $h(z)=\EE(|Z_D|-z)^+$ is that of~\eqref{eq:h}.
\begin{center}\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
$n$, $m$ & number of kicks, and $m=n-1$ & Section~\ref{X:sec:schedule}\\
$t>b$, $D$, $C$ & the two largest magnitudes, the others, and $\{b\}\cup D$ with $\norm C=1$ & \\
$r$, $\norm B$, $d_b$, $u$, $v$, $\beta$ & $\norm D$, $\sqrt{1+t^2}$, $\norm{tD}$, $t-b$, $t+b$, $\min(b,r)$ & \eqref{X:eq:shape}\\
$y$, $x$ & $|S_D|$ and $|S_D|/r$ & \\
$\mathfrak f(z)$, $\mathfrak f_0$ & $2f_B(z)$ and $2f_B(0)$ & \\
$T_i$, $\Delta_i$ & $S_{B\setminus i}$, and the excess of the row $i$ & \eqref{X:eq:excess}\\
$\tau$, $\sigma$, $\overline\sigma$, $\varkappa$ & $\tau_{n-1}$, $\sigma_n$, $1-\sigma_n$, $\varkappa_n$ (in Section~\ref{X:sec:active}) & \eqref{X:eq:tau}\\
$N$, $\tau_-$, $\tau_+$ & numbers of the band of $n$ & \eqref{X:eq:bands}\\
$\mathcal N(z)$, $\pi_4(z)$ & $\PP(|\mathcal G|<z)$ for the normal law of variance $\frac13$, and a polynomial & \eqref{X:eq:N}\\
$\Psi$ & a function with $\EE\Psi(x)\le0$ & \eqref{W3:eq:majorant}\\
\bottomrule
\end{tabular}
\end{center}

The lemmas of this section are proved in Part~VII. The tools of Part~III for hinge functions and intervals need lists of at least $1024$ numbers. Here we need rows with $m\ge196$ numbers, so we need other versions.

\subsection*{Rows}

Let $i\in B$ and fix the signs of the other labels. Let $T_i=S_{B\setminus i}$. If $|T_i|<a_i$, we call
\begin{equation}\label{X:eq:excess}
 \Delta_i=\PP(Y\in J_{T_i}\mid\eps)-\PP(\Yc\in J_{T_i}\mid\eps)=\PP(Y\in J_{T_i}\mid\eps)-G_{B\setminus i}(|T_i|)
\end{equation}
the \emph{excess} of the row. Here $Y$ and $\Yc$ are the variables~\eqref{eq:XY} with $n=|B|$ for the row $i$. By~\eqref{eq:rowdiff} and~\eqref{eq:F}, for every real $\overline\sigma$,
\begin{equation}\label{X:eq:erows}
 e(B)+\overline\sigma F(B)=\sum_{i\in B}\EE\Bigl[\one[|T_i|<a_i]\bigl(\Delta_i+\overline\sigma\,G_{B\setminus i}(|T_i|)\bigr)\Bigr].
\end{equation}

\begin{lemma}[Range]\label{X:lem:range}
Let $R$ be the range of the partial sums of a centred list of $\mu\ge1$ numbers in random order, as in Lemma~\textup{\ref{lem:range}}, and let $d'$ be its norm. Then $\EE R\le\frac{11}7d'$. Let $m\ge196$ and
\begin{equation}\label{X:eq:cm}
 c_m=1.572-\frac{1.33}{\sqrt m} .
\end{equation}
If $\mu=m-1$ or $\mu=m-2$, then $\EE R\le c_md'$. For $m\ge196$ the numbers $c_m/\sqrt m$ and $c_m/m$ decrease in $m$.
\end{lemma}

\begin{lemma}[Hinge functions; computer-assisted]\label{X:lem:hinge}
Let $m=n-1\ge78$, and let $Y$, $\Yc$, $T$, $d$ be as in~\eqref{eq:XY}. Then for all real $c$
\begin{equation}\label{X:eq:hinge}
 0\le n\bigl(\EE(\Yc-c)^+-\EE(Y-c)^+\bigr)\le0.218\,d+0.155\,\frac{T^2}d .
\end{equation}
If a member $v_j$ of largest absolute value satisfies $v_jT\ge0$, the numbers $0.218$ and $0.155$ may be replaced by $0.193$ and $0.150$. For every interval $J$
\begin{equation}\label{X:eq:ramp}
 \PP(Y\in J)-\PP(\Yc\in J)\le2\Bigl(\frac{2\sqrt2\,(0.218+0.155\,T^2/d^2)}n\Bigr)^{1/2} .
\end{equation}
For the last bound $m\ge4$ is enough. Let some member be $+A$ with $A>0$, not necessarily of largest absolute value, and let $d_1$ be the centred norm of the list of the others. Then the difference in~\eqref{X:eq:hinge} is at most
\begin{equation}\label{X:eq:hingeA}
 \frac{n(d^2+T^2)}{24mA}-\frac{nT}{12m}+\frac{mT^+}{8(m-1)}+\frac A{8(m-1)}+\frac{|T|}{8m(m-1)}+\frac{d_1}{12}\sqrt{\frac{m-1}{m-2}} .
\end{equation}
\end{lemma}

\begin{lemma}[Insertion]\label{X:lem:insert}
Let $m=n-1\ge79$, and let $Y$, $\Yc$, $T$, $d$ be as in~\eqref{eq:XY}. Suppose that a member of largest absolute value of the list $(v_i)$ is $+A$ with $A>0$. Let $z_1,\dots,z_{m-1}$ be the other members, not all $0$, $T_0=T-A$ and $d_0^2=d^2-A^2$. Let $h_z$ be an upper bound for the difference in~\eqref{X:eq:hinge} for all $c$ and for the list $(z_j)$, with $m$ in place of $n$. Let $c$ be a number such that the range of Lemma~\textup{\ref{X:lem:range}} for the list $(z_j)$ has a mean of at most $c\,d_0$. Then, for all real $T$,
\begin{equation}\label{X:eq:insert}
 m\bigl(\PP(Y\in J_T)-\PP(\Yc\in J_T)\bigr)\le1+\frac{|T|+c\,d_0+2h_z}A .
\end{equation}
If $T\le A$ and $z_j=-b<0$ for some $j$, then $c\,d_0$ may be replaced by $c'\sqrt{d_0^2-b^2}+(T_0+b)^+$, where $c'$ has the property of $c$ for the $m-2$ other members.
\end{lemma}

From these lemmas we get bounds for the excess of all rows. For a row $i\in D$ we orient the signs so that $\eps_t=+1$. This is possible because $\Delta_i$ does not change if all signs change. We say that the row has the \emph{shift} $u$ if $\eps_b=-1$ and the shift $v$ if $\eps_b=+1$.

\begin{proposition}[Excess by insertion]\label{X:prop:rowins}
Let $n\ge197$, $0<b<t$, let $N\ge14$ be a number with $N^2\le n-1$, and let $c_N=1.572-1.33/N$.\\
\textup{(a)} Let $j\in\{t,b\}$ and let $i\in\{t,b\}$ be the other one. In the row $i$ the remaining list is $jD$ and $|T_i|=|j\pm y|$. For $z=|T_i|$
\begin{equation}\label{X:eq:Elead}
 \Delta_i\le E_j(z,x)=\frac1{N^2}\Bigl(1+\frac{z+r(c_N+0.436+0.31\,x^2)}j\Bigr).
\end{equation}
For $j=b$, that is, for the row of $t$, also
\begin{equation}\label{X:eq:Eramp}
 \Delta_t\le E_b'(z)=\frac2N\sqrt{2\cdot1.41422\,(0.218+0.155\,z^2)} .
\end{equation}
\textup{(b)} Let $i\in D$ and $|T_i|<a_i$. If the row has the shift $j\in\{u,v\}$, then
\begin{equation}\label{X:eq:weakins}
 \Delta_i\le\frac{A_j}{\sqrt{n-1}}+H_ja_i,\quad A_u=\frac1N\Bigl(1+\frac{c_Nr+P_u}t\Bigr),\quad A_v=\frac1N\Bigl(1+\frac{c_N+P_v}t\Bigr),\quad H_j=\frac{g_j}{tN^2}
\end{equation}
with the numbers
\begin{equation}\label{X:eq:P1}
 \begin{gathered}
 P_u=0.386+0.30\,t^2,\quad P_v=0.436+0.31\,t^2,\quad g_u=2+R',\quad g_v=1+R',\\
 R'=0.31\Bigl(2t+\beta+\frac{(t+\beta)^2\beta}{d_*(1+d_*)}\Bigr),\quad d_*=\sqrt{1-\beta^2},
 \end{gathered}
\end{equation}
and also with the numbers
\begin{equation}\label{X:eq:P2}
 \begin{gathered}
 P_0=0.084\,\frac{1+t^2}b+0.168\,r+0.002,\quad P_u=P_0+0.085\,t,\quad P_v=P_0+0.169\,t,\\
 g_u=2.085+0.168\,\frac tb,\quad g_v=1.169+0.168\,\frac tb .
 \end{gathered}
\end{equation}
\end{proposition}

For $t<0.635$ these bounds are too large if $n$ is small. There we use Fourier analysis.

\begin{proposition}[Excess by Fourier analysis; computer-assisted]\label{X:prop:fourier}
Let $197\le n\le2048$, and let $v_1,\dots,v_{n-1}$ be real numbers with $\sum v_i^2=1$. Let $\alpha\in\{0.50,\,0.55,\,0.577\}$, and suppose $|v_i|\le\alpha$ for all $i$ and $|T|\le\alpha$, in the notation of~\eqref{eq:XY}. Let $\Delta=\PP(Y\in J_T)-\PP(\Yc\in J_T)$. Then, with the numbers of the table for the band of $n$,
\begin{equation}\label{X:eq:fourier}
 \Delta\le\frac{a_\alpha}{\sqrt{n-1}}+s_\alpha|T|,\qquad s_{0.50}=s_{0.55}=s_1,\quad s_{0.577}=s_2,\qquad\Delta\le h_\alpha\quad(\alpha\ne0.55).
\end{equation}
\begin{equation}\label{X:eq:fouriertable}
\begin{array}{@{}ccccccccc@{}}
\toprule
n&a_{0.50}&h_{0.50}&a_{0.55}&a_{0.577}&h_{0.577}&s_1&s_2\\
\midrule
197\text{--}300&0.090&0.0123&0.153&0.180&0.0204&0.045&0.055\\
301\text{--}432&0.064&0.0086&0.111&0.141&0.0152&0.045&0.055\\
433\text{--}620&0.050&0.0059&0.081&0.124&0.0110&0.045&0.055\\
621\text{--}960&0.041&0.0046&0.072&0.115&0.0090&0.035&0.035\\
961\text{--}1344&0.032&0.0033&0.059&0.098&0.0067&0.030&0.030\\
1345\text{--}2048&0.029&0.0029&0.050&0.086&0.0059&0.030&0.030\\
\bottomrule
\end{array}
\end{equation}
\end{proposition}

\subsection*{Sums over the rows in $D$}

\begin{lemma}\label{X:lem:weak}
Let $\Sigma=\sum_{i\in D}\eps_i$. For $j\in\{u,v\}$ and $i\in D$ let $I_i^j=\PP(|j+S_{D\setminus i}|<a_i)$. Then
\begin{equation}\label{X:eq:weaksum}
 \sum_{i\in D}I_i^j=\EE\bigl[\Sigma\sgn(S_D);\,y>j\bigr],\qquad\sum_{i\in D}a_iI_i^j=\EE[y;\,y>j],
\end{equation}
\begin{equation}\label{X:eq:weakcubic}
 \sum_{i\in D}a_i\,\EE\bigl(a_i^2-T_i^2\bigr)^+=r^3\,\EE\,C_3(x),\qquad C_3(x)=\tfrac12\bigl(P_{u/r}(x)+P_{v/r}(x)\bigr),
\end{equation}
with
\begin{equation}\label{X:eq:Pz}
 P_z(x)=\begin{cases}2z(1-x^2)&(0\le x\le z),\\x(2-x^2-z^2)&(x\ge z).\end{cases}
\end{equation}
\end{lemma}

\begin{lemma}[Binomial means; computer-assisted]\label{X:lem:binom}
Let $196\le m\le2047$, and let $\Sigma$ be the sum of $m-1$ fair signs. Then $\EE|\Sigma|\le0.802\sqrt m$, and $\EE(|\Sigma|-\ell\sqrt m)^+\le p_\ell\sqrt m$ for
\begin{equation}\label{X:eq:binom}
\begin{array}{@{}ccccccc@{}}
\toprule
\ell&0.625&0.875&1.125&1.5&2&2.75\\
p_\ell&0.328&0.214&0.135&0.062&0.020&0.005\\
\bottomrule
\end{array}
\end{equation}
\end{lemma}

\subsection*{Sums of uniform variables}

Let $g(z)=g_0e^{-3z^2/2}$ with $g_0=\sqrt{3/(2\pi)}$ as before, and
\begin{equation}\label{X:eq:N}
 \mathcal N(z)=2\int_0^zg(s)\,ds,\qquad\pi_4(z)=-0.15\,(3z^4-6z^2+1) .
\end{equation}

\begin{lemma}[Stop loss]\label{X:lem:stop}
Let $E$ be a nonempty list with $\norm E=1$ and $h_E(z)=\EE(|Z_E|-z)^+$ for $z\ge0$. Then
\begin{equation}\label{X:eq:stop}
 \frac{((0.92-z)^+)^2}{1.84}\le h_E(z)\le\min\Bigl(\overline h(z),\ \frac9{256z^3}\Bigr),\qquad
 \overline h(z)=\begin{cases}\frac12(1-z)^2&(z\le\frac13),\\\frac2{27z}&(z\ge\frac13).\end{cases}
\end{equation}
Let $G_2(z)=\EE\bigl((|Z_E|-z)^+\bigr)^2$. Then $G_2$ does not increase, and
\begin{equation}\label{X:eq:secondstop}
\begin{aligned}
 G_2(z)&\ge\max\bigl(((0.57735-z)^+)^2,\ \tfrac13-z+z^2-0.47141\,z^3\bigr),\\
 G_2(z)&\le\min\bigl(\tfrac13,\ \tfrac13-0.92z+z^2,\ \tfrac1{48z^2}\bigr),\qquad G_2(z)\le\tfrac13-0.92z+z^2-\tfrac13z^3\quad(z\le\tfrac23).
\end{aligned}
\end{equation}
\end{lemma}

\begin{lemma}[The clipped mean; computer-assisted]\label{X:lem:clip}
Let $E$ be a nonempty list with $\norm E=1$, and for $z>0$ let $q_E(z)=\EE\min(1,|Z_E|/z)$. This function does not increase. We have $q_E(z)\le\overline q(z)$ with $\overline q(z)=1-\frac z2$ for $z\le1$ and $\overline q(z)=\frac1{2z}$ for $z\ge1$. Moreover $q_E(z)\ge1-0.70711z$ and $q_E(z)\ge\frac1z(0.46-h_E(z))$. For $0<d<z$
\begin{equation}\label{X:eq:qflight}
 q_E(z)\ge\frac{0.92-c\,(1-1.84d+d^2)}{2z},\quad c=\frac{(R_*-z)^2}{R_*(R_*-d)^2},\quad R_*=\frac{3z-d+\sqrt{(3z-d)^2-4zd}}2 .
\end{equation}
If all members of $E$ are at most $z$, then
\begin{equation}\label{X:eq:qtriangle}
 q_E(z)\ge1-0.691z\bigl(1-\tfrac14z^2+0.075z^4\bigr)-\begin{cases}0.0017&(z\le0.57735),\\0.0086&(z\le0.70710).\end{cases}
\end{equation}
\end{lemma}

We have $q(B)=q_C(t)$, $q(C)=q_{D/r}(b/r)$ and $q(tD)=q_{D/r}(t/r)$ by~\eqref{eq:q}.

\begin{lemma}[The list $B$]\label{X:lem:full}
Let $h(z)=r\,h_{D/r}(z/r)$, $G(z)=r^2G_2(z/r)$ with $E=D/r$, and for real $z$ let $K(z)=\sgn(z)\bigl(z^2+\frac13r^2-G(|z|)\bigr)$. Then
\begin{align}
 4tb\,q(B)&=2b^2+\tfrac23r^2-2G(b)-G(u)+G(v),\label{X:eq:T3}\\
 8tb\,G_B(z)&=K(z+v)+K(z-v)+K(-z-u)+K(-z+u)\qquad(z\ge0).\label{X:eq:J5}
\end{align}
For fixed $D/r$ the right side of~\eqref{X:eq:J5}, divided by $8tb$, is a function of $(t,b,r,z)\in(0,\infty)^3\times[0,\infty)$ that does not decrease in $z$ and does not increase in $t$, in $b$ and in $r$.
\end{lemma}

\begin{lemma}[Densities; computer-assisted]\label{X:lem:density}
Let $E$ be a list with $\norm E=1$ and $V_4=\sum_{i\in E}a_i^4$. Let $\mathsf p\in\{3,4,5\}$, and let all members of $E$ be at most $1/\sqrt{\mathsf p}$. Then for all real $z$
\begin{equation}\label{X:eq:density}
 \bigl|f_E(z)-g(z)\bigl(1+\pi_4(z)V_4\bigr)\bigr|\le\epsilon_{\mathsf p},\qquad\epsilon_5=0.0041,\quad\epsilon_4=0.0094,\quad\epsilon_3=0.0315,
\end{equation}
and for $z\ge0$
\begin{equation}\label{X:eq:central}
 |G_E(z)-\mathcal N(z)|\le\epsilon'_{\mathsf p},\qquad\epsilon_5'=\epsilon_4'=0.018,\quad\epsilon_3'=0.028 .
\end{equation}
Let $E$ be a list of norm at least $1$ whose members are at most $\frac12\norm E$. Then the function $2f_E$ is twice differentiable and
\begin{equation}\label{X:eq:smooth}
 |2f_E'|\le2.05,\qquad|2f_E''|\le5.8 .
\end{equation}
\end{lemma}

\section{Lists with a positive reserve}\label{X:sec:active}

In this section $197\le n\le2048$, $W_n(B)>0$, and $\sigma=\sigma_n$, $\varkappa=\varkappa_n$, $N$, $\tau_\pm$ belong to the band of $n$. Let $\tau=\tau_{n-1}$ and $\overline\sigma=1-\sigma$. We prove Proposition~\ref{X:prop:active}. The Lemmas~\ref{X:lem:rows}, \ref{X:lem:fstar} and~\ref{X:lem:curve} and the bounds for the functions do not use $W_n(B)>0$. We need them again in Section~\ref{X:sec:last}, for a list with $W_n(B)=0$.

\subsection*{Reduction to one mean}

\step{The shape} We have $b>0.022$, because $C$ has at most $2047$ members and norm $1$, and $2047\cdot0.022^2<1\ck$. Since $W_n(B)>0$,
\begin{equation}\label{X:eq:ratio}
 L(B)>\tau_n\,q(B)\ge(\tau-0.002)\,q(B),\qquad\tau_n\ge0.22 .
\end{equation}
\emph{We have $t<1.50$.} By~\eqref{eq:Lcond} and $G_B(z)\le\frac zt$, by~\eqref{eq:plus} and by $\EE S_C^4\le3$
\[
 t\,L(B)\le\EE(|S_C|-t)^+\le\frac{81}{256t^3},
\]
and $t\,q(B)\ge0.46-\frac9{256t^3}$ by~\eqref{eq:qdown} with its $r=\frac1t$. For $t\ge1.50$ we would get $t\,L(B)\le\frac{81}{256\cdot1.5^3}<0.22\bigl(0.46-\frac9{256\cdot1.5^3}\bigr)\le0.22\,t\,q(B)\ck$, against~\eqref{X:eq:ratio}.

\emph{We have $b<0.986$.} Suppose $b\ge0.986$. Then $t>0.986$ and $r<0.1668$. By~\eqref{W3:eq:Lformula} and $G_B(z)\le\frac zt$ we get $2t\,L(B)\le\EE(y-u)^++\EE(y-v)^+$. Here $\EE(y-u)^+\le\EE y\le r$, and $\EE(y-v)^+\le\frac{r^2}{4v}\le\frac{r^2}{8b}$ by~\eqref{eq:plus}. So $2t\,L(B)<0.1668+\frac{0.1668^2}{8\cdot0.986}<0.171$. But $2\cdot0.22\,t\,q(B)\ge0.44\,(0.46-\frac9{256\cdot0.986^3})>0.186$. This is again false.

So we may assume
\begin{equation}\label{X:eq:box}
 0.022\le b\le\min(t,0.986),\qquad0.022\le t\le1.50 .
\end{equation}

\step{The drift} Let $U=L-\tau q$ with the fixed number $\tau=\tau_{n-1}$. Since $\sigma_{n-1}\ge\sigma$, we have $W_{n-1}(B\setminus i)\ge\sigma\,U(B\setminus i)^+=\sigma\,U(B\setminus i)+\sigma\,(-U(B\setminus i))^+$. Since $W_n(B)=\sigma(L-\tau_nq)(B)$ and $n(\tau-\tau_n)\le\varkappa$,
\begin{equation}\label{X:eq:drift}
 n\,W_n(B)-\sum_iW_{n-1}(B\setminus i)\le\sigma\,\nabla U(B)+\sigma\varkappa\,q(B)-\sigma\sum_i\bigl(-U(B\setminus i)\bigr)^+ .
\end{equation}
Let $c_t,c_b\in[0,\sigma]$. For every real $z$ we have $-\sigma(-z)^+\le c_jz$. Use this for the two sublists $B\setminus b=tD$ and $B\setminus t=C=bD$, and leave out the other terms of the last sum, which are at most $0$. By~\eqref{eq:id1}, \eqref{eq:id2} and $q=\rho+L$
\[
 \nabla q(B)=\delta(B)-q(C)+J(B),\qquad\nabla U(B)=1-F(B)+(1-\tau)\bigl(J(B)-q(C)\bigr)-\tau\,\delta(B) .
\]
Since $\Theta(B)-1=e(B)+F(B)-1$, the left side of~\eqref{X:eq:active} is at most
\begin{equation}\label{X:eq:target}
 e(B)+\overline\sigma\bigl(F(B)-1\bigr)+\sigma\Bigl[(1-\tau)\bigl(J(B)-q(C)\bigr)-\tau\,\delta(B)+\varkappa\,q(B)\Bigr]+\sum_{j=t,b}c_j\,U(jD) .
\end{equation}

\step{Two test functions} For $y\ge0$ let
\begin{equation}\label{X:eq:ellA}
 \ell(y)=\tfrac12\bigl[G_B((y-u)^+)+G_B((y-v)^+)\bigr],\qquad A(y)=\tfrac14\sum_{w\in\{u,-u,v,-v\}}G_B(|y+w|) .
\end{equation}
By~\eqref{W3:eq:Lformula} $\EE\,\ell(|S_D|)=L(B)$. Given $|S_D|=y$, the number $|S_B|$ takes the four values $|y+w|$ with probability $\frac14$ each. So $\EE A(|S_D|)=\EE G_B(|S_B|)=1-\rho(B)=1+L(B)-q(B)$. By~\eqref{X:eq:ratio} the numbers
\begin{equation}\label{X:eq:tests}
 \EE\bigl[\ell-(\tau-0.002)\,q(B)\bigr],\qquad\EE\bigl[A-1+(1-\tau+0.002)\,q(B)\bigr]
\end{equation}
are both $L(B)-(\tau-0.002)\,q(B)>0$. We may add nonnegative multiples of them to~\eqref{X:eq:target}.

\step{The rows} Let $E_t,E_b$ be functions and $A_u,A_v,H_u,H_v\ge0$ numbers such that
\begin{equation}\label{X:eq:rowhyp}
 \begin{aligned}
 &\Delta_i\le E_j(|T_i|,x)\ \text{ for }\{i,j\}=\{t,b\}\text{ and }|T_i|<a_i,\\
 &\Delta_i\le\frac{A_j}{\sqrt m}+H_ja_i\ \text{ for $i\in D$, the shift $j\in\{u,v\}$ and }|T_i|<a_i .
 \end{aligned}
\end{equation}
Let $f_*>0$ be a number with
\begin{equation}\label{X:eq:fstar}
 2f_{B\setminus i}(a_i)\ge f_*\quad(i\in D),\qquad\text{and let}\quad0\le\eta\le\frac{\overline\sigma f_*r^3}{2\beta^2} .
\end{equation}
Let $\ell_0$ and $p_\ell$ be one of the six pairs in~\eqref{X:eq:binom}. Put $K_j=\overline\sigma \mathfrak f_0+H_j$ for $j\in\{u,v\}$,
\begin{equation}\label{X:eq:leads}
 \mathcal R_j(z,x)=\overline\sigma\,G_{jD}(z)+E_j(z,x)\quad(j\in\{t,b\}),\qquad O=\tfrac12(0.802A_u+p_\ell A_v),\qquad O_1=\tfrac12\ell_0A_v,
\end{equation}
and
\begin{equation}\label{X:eq:B1}
 \mathcal B(x)=\begin{cases}
 \frac12\bigl[\mathcal R_b(|y-b|,x)+\mathcal R_b(y+b,x)\bigr]&(y<u),\\[2pt]
 \frac12\bigl[\mathcal R_b(|y-b|,x)+\mathcal R_t(|y-t|,x)+K_uy\bigr]&(u<y<v),\\[2pt]
 \frac12(K_u+K_v)y+O_1&(y>v),
 \end{cases}\qquad y=rx .
\end{equation}

\begin{lemma}\label{X:lem:rows}
Let $n\ge197$, $n\le2048$ and $0\le\overline\sigma\le1$. Under the hypotheses~\eqref{X:eq:rowhyp} and~\eqref{X:eq:fstar}
\begin{equation}\label{X:eq:rows}
 e(B)+\overline\sigma F(B)\le\EE\bigl[O+\mathcal B(x)-\eta\,C_3(x)\bigr],\qquad x=\frac{|S_D|}r .
\end{equation}
\end{lemma}

\begin{proof}
We use~\eqref{X:eq:erows}.

\emph{The rows of $t$ and $b$.} In the row of $t$ the number $|T_t|=|S_C|$ is $y+b$ or $|y-b|$ with probability $\frac12$ each. It is less than $t$ if $y<u$, respectively if $y<v$. In the row of $b$ the number $|T_b|$ is $y+t>b$ or $|y-t|$, and $|y-t|<b$ if and only if $u<y<v$. This gives the terms with $\mathcal R_b$ and $\mathcal R_t$.

\emph{The rows in $D$.} Let $i\in D$, $z=|T_i|<a_i$, and let $j$ be the shift. By~\eqref{eq:heights} $G_{B\setminus i}(a_i)=a_i\mathfrak f_0$. The density $f_{B\setminus i}$ does not increase on $[0,\infty)$. So
\[
 G_{B\setminus i}(z)=G_{B\setminus i}(a_i)-\int_z^{a_i}2f_{B\setminus i}\le a_i\mathfrak f_0-(a_i-z)f_*,\qquad a_i-z=\frac{a_i(a_i^2-z^2)}{a_i(a_i+z)}\ge\frac{a_i(a_i^2-z^2)}{2\beta^2} .
\]
With~\eqref{X:eq:rowhyp} and~\eqref{X:eq:fstar}
\[
 \Delta_i+\overline\sigma\,G_{B\setminus i}(z)\le\frac{A_j}{\sqrt m}+K_ja_i-\frac\eta{r^3}\,a_i\bigl(a_i^2-z^2\bigr) .
\]
Each shift has probability $\frac12$, and given the shift $j$ the row is pivotal with the probability $I_i^j$ of Lemma~\ref{X:lem:weak}. (For $\eps_t=-1$ change all signs.) So the three terms contribute as follows. The last one gives $-\eta\,\EE C_3(x)$ by~\eqref{X:eq:weakcubic}. The second one gives $\frac12\sum_jK_j\EE[y;y>j]$ by~\eqref{X:eq:weaksum}. For the first one let $\Sigma$ be the sum of the $m-1$ signs in $D$. By~\eqref{X:eq:weaksum} and Lemma~\ref{X:lem:binom}
\[
 \sum_{i\in D}I_i^u\le\EE|\Sigma|\le0.802\sqrt m,\qquad
 \sum_{i\in D}I_i^v\le\EE\bigl[|\Sigma|;y>v\bigr]\le\ell_0\sqrt m\,\PP(y>v)+p_\ell\sqrt m .
\]
So the first term gives at most $O+O_1\PP(y>v)$. The sum is~\eqref{X:eq:rows}. The values $y=u$ and $y=v$ do not occur, since $B$ is generic.
\end{proof}

\begin{lemma}\label{X:lem:fstar}
For $0.022\le t\le0.50$ the number $f_*=\frac{0.85}{\norm B}$ satisfies~\eqref{X:eq:fstar}. For $27t^2>1$ also $f_*=\frac1{2t}\bigl(1-\frac1{27t^2}\bigr)$ does.
\end{lemma}

\begin{proof}
Let $i\in D$, and let $\sigma_i=\norm{B\setminus i}$. So $1\le\sigma_i\le \norm B$, because $a_i\le t$. Let $t\le\frac12$. The members of $B\setminus i$, divided by $\sigma_i$, are at most $\frac12$, and $a_i/\sigma_i\le\frac12$. The density of the divided sum does not increase on $[0,\infty)$, and $\pi_4(\frac12)>0$. So~\eqref{X:eq:density} with $\mathsf p=4$ gives $2\sigma_if_{B\setminus i}(a_i)\ge2\,(g(\frac12)-0.0094)\ge2\,(0.6909\,e^{-3/8}-0.0094)>0.85$.

In general the convolution with the uniform density of $t$ gives, with $E=C\setminus i$,
\[
 2f_{B\setminus i}(a_i)=\frac1t\,\PP(|Z_E-a_i|<t)=\frac{G_E(t-a_i)+G_E(t+a_i)}{2t}\ge\frac{G_E(2t)}{2t} .
\]
The last step holds because $G_E$ is concave on $[0,\infty)$ and $G_E(0)=0$. Since $\norm E\le1$, Lemma~\ref{lem:flight} and $(1-w)^+w^2\le\frac4{27}$ for $w=2t/R_E$ give $1-G_E(2t)=\EE(1-2t/R_E)^+\le\frac4{27\cdot4t^2}$.
\end{proof}

\step{The other terms} For $z\ge0$ and $0\le\tau\le1$ let
\begin{equation}\label{X:eq:PT}
 \begin{aligned}
 \mathcal P_\tau(z)&=2(1-\tau)(z-t)^+\mathfrak f(|z-t|)+\tau\bigl[|z-t|\,\mathfrak f(|z-t|)+(z+t)\,\mathfrak f(z+t)\bigr],\\
 \mathcal T_\tau(x)&=\tfrac12\bigl[\mathcal P_\tau(|y-b|)+\mathcal P_\tau(y+b)\bigr]-(1-\tau)\,q(C)-\tau .
 \end{aligned}
\end{equation}
Given $|S_C|=z$, the conditional mean of $4|S_B|f_B(S_B)$ is $|z-t|\mathfrak f(|z-t|)+(z+t)\mathfrak f(z+t)$, and $J(B)$ is the mean of $2(|S_C|-t)^+\mathfrak f(|S_C|-t)$ by~\eqref{eq:Jabs}. So
\begin{equation}\label{X:eq:Tmean}
 \EE\,\mathcal T_\tau(x)=(1-\tau)\bigl(J(B)-q(C)\bigr)-\tau\,\delta(B).
\end{equation}
Since $j$ is the largest member of $jD$, \eqref{eq:Lcond} gives $L(jD)=\EE\,G_{jD}((y-j)^+)$.

\step{The mean} Let $\lambda_1,\lambda_2\ge0$. For $\tau_-\le\tau\le\tau_+$ and with $\overline\tau=\tau-0.002$ let
\begin{equation}\label{X:eq:calT}
\begin{split}
 \Phi_\tau(x)={}&O+\mathcal B(x)-\eta\,C_3(x)-\overline\sigma+\sigma\varkappa\,q(B)+\sigma\,\mathcal T_\tau(x)
 +\sum_{j=t,b}c_j\bigl[G_{jD}((y-j)^+)-\tau\,q(jD)\bigr]\\
 &+\lambda_1\bigl[\ell(y)-\overline\tau\,q(B)\bigr]+\lambda_2\bigl[A(y)-1+(1-\overline\tau)\,q(B)\bigr],\qquad y=rx .
\end{split}
\end{equation}
We have shown that the left side of~\eqref{X:eq:active} is at most $\EE\,\Phi_\tau(x)$ for $\tau=\tau_{n-1}$ and $x=|S_D|/r$. For fixed $x$ the number $\Phi_\tau(x)$ is an affine function of $\tau$. So Proposition~\ref{X:prop:active} follows from
\begin{equation}\label{X:eq:goal}
 \EE\max\bigl(\Phi_{\tau_-}(x),\Phi_{\tau_+}(x)\bigr)\le0 .
\end{equation}

\subsection*{The choice of the row bounds}

We divide the range of $t$ into four intervals, the \emph{modes}. The numbers $a_\alpha$, $h_\alpha$, $s_1$, $s_2$ are those of~\eqref{X:eq:fouriertable} for the band of $n$, and $N$ is that of~\eqref{X:eq:bands}.
\begin{equation}\label{X:eq:modes}
\begin{array}{@{}clllll@{}}
\toprule
\text{mode}&t&E_t,\ E_b&A_u=A_v&H_u=H_v&f_*\\
\midrule
0&[0.022,0.50]&h_{0.50}&a_{0.50}&s_1/d_b&0.85/\norm B\\
1&[0.50,0.577]&\text{\eqref{X:eq:Elead}; see below}&a_{0.55}&s_1/d_b&\frac1{2t}(1-\frac1{27t^2})\\
2&[0.577,0.635]&\text{\eqref{X:eq:Elead}; see below}&a_{0.577}&s_2/d_b&\frac1{2t}(1-\frac1{27t^2})\\
3&[0.635,1.50]&\text{\eqref{X:eq:Elead}; see below}&\text{\eqref{X:eq:weakins}}&\text{\eqref{X:eq:weakins}}&\frac1{2t}(1-\frac1{27t^2})\\
\bottomrule
\end{array}
\end{equation}
In the modes $1$, $2$, $3$ we may take $E_b'$ of~\eqref{X:eq:Eramp} instead of $E_b$. In mode~$1$ we may take $E_b=h_{0.577}$ (the program does so if $b\le0.35$). In mode~$3$ we may take~\eqref{X:eq:P1} or~\eqref{X:eq:P2}. Each choice is made for the list $B$ and does not depend on $x$.

\begin{lemma}\label{X:lem:modes}
All these choices satisfy~\eqref{X:eq:rowhyp}.
\end{lemma}

\begin{proof}
For $i\in B$ let $\sigma_i=\norm{B\setminus i}=\sqrt{1+t^2-a_i^2}$. So $\sigma_i\ge1$. Divide the row by $\sigma_i$, and let $T_*=|T_i|/\sigma_i$. On the event $|T_i|<a_i$ we have $T_*<a_i/\sigma_i\le t$. The members of the divided row are at most $b\le t$ for $i=t$ and at most $t/\sigma_i\le t$ for $i\ne t$. Neither the multiplication by a positive number nor a common change of all signs changes $\Delta_i$. For $i\in D$ we have $\sigma_i\ge d_b$.

\emph{Mode $0$.} All members of the row and $T_*$ are at most $0.50$. So~\eqref{X:eq:fourier} with $\alpha=0.50$ gives $\Delta_i\le h_{0.50}$ for all $i$, and for $i\in D$, because $T_*\le a_i/d_b$, it gives $\Delta_i\le a_{0.50}/\sqrt m+s_1a_i/d_b$.

\emph{The rows of $t$ and $b$ in the other modes.} The bounds~\eqref{X:eq:Elead} and~\eqref{X:eq:Eramp} are Proposition~\ref{X:prop:rowins}. In mode~$1$ the row of $t$ has norm $1$, and its members and $T_*$ are at most $0.577$. So $\Delta_t\le h_{0.577}$.

\emph{Mode $1$, $i\in D$.} If $t/\sigma_i\le0.55$, then~\eqref{X:eq:fourier} with $\alpha=0.55$ gives the claim. Let $t/\sigma_i>0.55$. Then
\[
 a_i^2=1+t^2-\sigma_i^2>1+t^2-\frac{t^2}{0.55^2}\ge1+0.577^2-\frac{0.577^2}{0.55^2},\qquad d_b\le\sigma_i<\frac{0.577}{0.55} ,
\]
and therefore $s_1a_i/d_b\ge h_{0.577}\ck$. Since all numbers of the row are at most $t\le0.577$, we have $\Delta_i\le h_{0.577}$. (In the first band the comparison is close. It says $0.0206\ge0.0204$, and the program checks it with fractions.)

\emph{Mode $2$, $i\in D$.} If $t/\sigma_i\le0.577$, use~\eqref{X:eq:fourier} with $\alpha=0.577$. Let $t/\sigma_i>0.577$. Then $a_i^2>1+0.635^2-(0.635/0.577)^2>0.435^2$ and $d_b\le\sigma_i<0.635/0.577<1.11\ck$. Orient $t$ positively and use~\eqref{X:eq:insert} with $A=t$, $d_0^2=1-a_i^2$ and $T_0=T_i-t$. By Lemma~\ref{X:lem:range} we may take $c=1.572$. By~\eqref{X:eq:hinge} $2h_z=0.436\,d_0+0.31\,T_0^2/d_0$. Here $d_0\le1$, $|T_i|<a_i$, $|T_0|<t+a_i$ and $a_i\le\beta\le0.635$. With $\frac1{d_0}=1+\frac{a_i^2}{d_0(1+d_0)}$ and $d_0>0.772\ck$
\[
 \frac{T_0^2}{d_0}\le t^2+a_i\Bigl(2t+a_i+\frac{(t+a_i)^2a_i}{d_0(1+d_0)}\Bigr)\le0.635^2+a_i\Bigl(3\cdot0.635+\frac{4\cdot0.635^3}{0.772\cdot1.772}\Bigr).
\]
So $m\Delta_i\le\mathsf B+\mathsf G\,a_i$ with
\[
 \mathsf B=1+\frac{1.572+0.436+0.31\cdot0.635^2}{0.577},\qquad\mathsf G=\frac1{0.577}\Bigl(1+0.31\Bigl(3\cdot0.635+\frac{4\cdot0.635^3}{0.772\cdot1.772}\Bigr)\Bigr).
\]
The program checks $\mathsf B+\mathsf Ga_i\le a_{0.577}N+s_2ma_i/1.11$ for $a_i\ge0.435$ in each band: it compares the slopes and the values at $a_i=0.435$ for the smallest $m$ of the band\ck. For larger $m$ the right side is larger. Since $N\le\sqrt m$ and $d_b<1.11$, division by $m$ gives $\Delta_i\le a_{0.577}/\sqrt m+s_2a_i/d_b$.

\emph{Mode $3$, $i\in D$.} This is~\eqref{X:eq:weakins}.
\end{proof}

\subsection*{Bounds for the functions}

The program never sees the list $D$. It uses bounds that hold for all lists with given $t$ and $b$. Let $h$ and $G$ be as in Lemma~\ref{X:lem:full}. We enclose $h(z)=r\,h_{D/r}(z/r)$ and $G(z)=r^2G_2(z/r)$ with Lemma~\ref{X:lem:stop}. Both functions do not increase.

\step{The density} By~\eqref{eq:L3} and~\eqref{eq:L2}
\begin{equation}\label{X:eq:M}
 \mathfrak f(z)=\frac1{2tb}\Bigl[\min\bigl(2b,(v-z)^+\bigr)+\tfrac12\bigl(h(z+v)+h(|z-v|)-h(z+u)-h(|z-u|)\bigr)\Bigr],\qquad \mathfrak f_0=\frac{2b-h(u)+h(v)}{2tb} .
\end{equation}
Moreover $\mathfrak f(z)\le \mathfrak f_0\le\min(\frac1t,\frac{\kappa_t}{\norm B})$, where $\kappa_t=1.382$ if $2t^2\le1$ and $\kappa_t=1.41422$ otherwise. This is Lemma~\ref{W3:lem:169} for $2t^2\le1$, because then $3t^2\le \norm B^2$, and Lemma~\ref{lem:ball} otherwise. Let $t\le0.70710$. We apply~\eqref{X:eq:density} to the list $B/\norm B$, whose largest member is $t/\norm B$. We take $\mathsf p=5$ in mode~$0$, $\mathsf p=4$ in mode~$1$, and $\mathsf p=3$ in the modes $2$ and $3$. This is allowed, because $\frac{t^2}{1+t^2}\le\frac1{\mathsf p}$ means $t^2\le\frac1{\mathsf p-1}$. The number $V_4$ of the list $B/\norm B$ satisfies
\begin{equation}\label{X:eq:V4}
 V_-\le V_4\le\min\Bigl(\frac{t^2}{\norm B^2},\ V_-+\frac{r^2b^2}{\norm B^4}\Bigr),\qquad V_-=\frac{t^4+b^4}{\norm B^4},
\end{equation}
because $\sum_{i\in D}a_i^4\le b^2r^2$ and $\sum_{i\in B}a_i^4\le t^2\norm B^2$. So for $w=z/\norm B$
\begin{equation}\label{X:eq:Mtop}
 \mathfrak f(z)\le\frac2{\norm B}\Bigl(0.691\,e^{-3w^2/2}\bigl(1+\pi_4(w)V_4\bigr)^++\epsilon_{\mathsf p}\Bigr).
\end{equation}
For $w\ge4$ we have $\pi_4(w)<0$ and $0.691\,e^{-24}<10^{-6}\ck$. Finally $z\mathfrak f(z)\le1$ by~\eqref{eq:extras}.

\step{Central probabilities} For $j\in\{t,b\}$ and $z\ge0$ we use~\eqref{eq:L1},
\begin{equation}\label{X:eq:overlap}
 G_{jD}(z)=\min\Bigl(1,\frac zj\Bigr)-\frac{h(|j-z|)-h(j+z)}{2j}\le\min\Bigl(1,\frac zj\Bigr),\qquad G_{jD}(z)\le\frac{1.41422\,z}{\norm{jD}},
\end{equation}
and~\eqref{X:eq:central}. So $G_{jD}(z)\le\mathcal N(z/\norm{jD})+0.018$ if $2j\le\norm{jD}$, and $+0.028$ if $3j^2\le\norm{jD}^2$. For the full list $G_B(z)\le\min(1,\frac zt,\frac{1.41422z}{\norm B})$, $G_B(z)\le\mathcal N(\frac z{\norm B})+0.018$ for $t\le0.57735$ and $G_B(z)\le\mathcal N(\frac z{\norm B})+0.028$ for $t\le0.70710$. Moreover we use~\eqref{X:eq:J5}. By the monotonicity in Lemma~\ref{X:lem:full}, for an \emph{upper} bound on a box we may insert the \emph{lower} ends of $t$, $b$, $r$ and the upper end of $z$. Here $u$ and $v$ are computed from the inserted $t$ and $b$. The function $K$ increases, so an upper bound for $K$ is computed at the upper end of its argument.

\step{The terms of $\mathcal T_\tau$} Let $\mathsf p(w)=\PP(Z_C>w)$. By~\eqref{eq:conv} and~\eqref{eq:w}
\begin{equation}\label{X:eq:altJw}
\begin{aligned}
 2(z-t)^+\mathfrak f(|z-t|)&=\frac{2(z-t)^+}t\bigl[\mathsf p(z-2t)-\mathsf p(z)\bigr],\\
 |z-t|\,\mathfrak f(|z-t|)+(z+t)\mathfrak f(z+t)&=\frac1t\bigl[2\min(z,t)\,\mathsf p(z)-(z+t)\,\mathsf p(z+2t)+|z-t|\,\mathsf p(z-2t)\bigr].
\end{aligned}
\end{equation}
For $b\le0.57735$ the largest member of $C$ is at most $1/\sqrt3$, and~\eqref{X:eq:central} gives $|\mathsf p(w)-\frac12(1-\sgn(w)\,\mathcal N(|w|))|\le0.014$, and $\le0.009$ for $b\le0.50$. The program takes the smaller one of the bounds from~\eqref{X:eq:altJw} and from~\eqref{X:eq:M} with~\eqref{X:eq:Mtop}. The left sides are at most $2$.

\step{The numbers $q$} Lower bounds for $q(B)$, $q(C)$ and $q(tD)$ come from Lemma~\ref{X:lem:clip} with $z=t$, $\frac br$ and $\frac tr$. The hypothesis on the members holds in all three cases. In~\eqref{X:eq:qflight} the program tries the values
\[
 d\in\{0.18,\,0.25,\,0.35,\,0.45,\,0.50,\,0.55,\,0.60,\,0.65,\,0.70,\,0.75,\,0.80\}
\]
that are less than $z-0.0001$. A lower bound at the upper end of an interval for $z$ holds on the whole interval, because $q_E$ does not increase. For $q(B)$ both bounds are improved by~\eqref{X:eq:T3}, and the upper bound is also at most $\overline q(t)$.

\subsection*{Interpolation in $x$}

Fix $B$, $\tau$ and an interval $[x_0,x_1]$ with $0\le x_0<x_1$. Each of the three formulas in~\eqref{X:eq:B1}, and each formula in~\eqref{X:eq:Pz}, makes sense for all $x\ge0$. We choose one branch of $\mathcal B$ and the branches of $P_{u/r}$ and $P_{v/r}$ that belong to it ($x\le\frac ur$, $\frac ur\le x\le\frac vr$ or $x\ge\frac vr$), and we use these formulas on the whole interval. We call the result a \emph{continued branch} $\Phi^*_\tau$ of $\Phi_\tau$.

\begin{lemma}[Curvature]\label{X:lem:curve}
Let $\kappa_*=0.70711$, $\omega=\overline\sigma+c_t+c_b$ and
\begin{equation}\label{X:eq:curve}
 Q_1=\frac{\kappa_*r}b,\quad Q_2=\frac1{2tb},\quad Q_3=\frac1{tb}+\frac{\kappa_*(rx_1+v)}{tbr},\qquad\mathsf C=\omega Q_1+r^2\bigl[2\sigma Q_3+(\lambda_1+\lambda_2)Q_2\bigr].
\end{equation}
Then $\Phi^*_\tau(x)+\frac12\mathsf Cx^2$ is convex on $[x_0,x_1]$. For $t\le0.50$ this remains true if $Q_1$ is replaced by $2.05\,r^2$, and for $t\le0.577$ if $Q_2$ is replaced by $2.05$ and $Q_3$ by $4.10+5.8\,(rx_1+v)$.
\end{lemma}

\begin{proof}
We say that a function has curvature at least $-c$ if it becomes convex when $\frac c2x^2$ is added. For a function with Lipschitz derivative this means that the second derivative is at least $-c$ almost everywhere. A jump of the derivative upwards does no harm.

\emph{Terms $G_{jD}$.} For $z>0$ we have $G_{jD}'(z)=2f_{jD}(z)=\frac1j\PP(|Z_D-z|<j)$, and its derivative is $\frac1j(f_D(z+j)-f_D(z-j))$ almost everywhere. By Lemma~\ref{lem:ball} $0\le f_D\le\kappa_*/r$. So $|G_{jD}''|\le\frac{\kappa_*}{jr}\le\frac{\kappa_*}{br}$. The arguments are $|y-j|$, $y+b$ and $(y-j)^+$ with $y=rx$. At $0$ the function $G_{jD}$ increases, so the derivative of the composition jumps upwards. So $G_{jD}$ of such an argument has curvature at least $-r^2\frac{\kappa_*}{br}=-Q_1$ in $x$. In $\mathcal B$ these functions occur with the total weight at most $\overline\sigma$, and in the sum over $j$ with the weights $c_t$ and $c_b$.

\emph{The rest of the first line of~\eqref{X:eq:calT} without $\mathcal T_\tau$.} The terms with $K_j$ are affine. The functions $E_j$ are constant, or they are the convex functions~\eqref{X:eq:Elead} and~\eqref{X:eq:Eramp} at $|y-b|$, $y+b$ or $|y-t|$. Indeed~\eqref{X:eq:Eramp} is the norm of a vector with one constant entry and one entry proportional to $z$, and it is even in $z$. In~\eqref{X:eq:Elead} the terms with $z$ and with $x^2$ are convex. The polynomials in~\eqref{X:eq:Pz} are concave for $x\ge0$, and $\eta\ge0$. So $-\eta C_3$ is convex on each branch.

\emph{Terms with $\mathfrak f$.} Twice the density of $tU+bU'$ is $\frac1{2tb}l(z)$ with the function $l(z)=\min(2b,(v-|z|)^+)$ of the proof of Lemma~\ref{lem:KL}. This function has Lipschitz constant $1$, and its second derivative is the measure $\delta_v+\delta_{-v}-\delta_u-\delta_{-u}$ of unit point masses. The convolution with the law of $Z_D$ gives $|\mathfrak f'|\le\frac1{2tb}=Q_2$ and
\[
 |\mathfrak f''(z)|=\frac1{2tb}\bigl|f_D(z-v)+f_D(z+v)-f_D(z-u)-f_D(z+u)\bigr|\le\frac{\kappa_*}{tbr} .
\]
So for $z\ne0$ the functions $z\mapsto|z|\mathfrak f(z)$ and $z\mapsto z^+\mathfrak f(z)$ have second derivatives at least $-2|\mathfrak f'(z)|-|z||\mathfrak f''(z)|$. At $z=0$ their derivatives jump upwards. All arguments of $\mathfrak f$ in $\mathcal T_\tau$ are at most $rx_1+v$ in absolute value. So each of the three terms of $\mathcal P_\tau$ in~\eqref{X:eq:PT}, without its coefficient, has curvature at least $-Q_3$ in its argument, and the coefficients $2(1-\tau)$, $\tau$, $\tau$ add up to $2$. In $\mathcal P_\tau(|y-b|)$ there is one more point where the derivative could jump, $y=b$. For $z<t$ we have $\mathcal P_\tau(z)=\tau[(t-z)\mathfrak f(t-z)+(t+z)\mathfrak f(t+z)]$. This is an even function of $z$ that is differentiable at $0$. So there is no jump. Hence $\mathcal T_\tau$ has curvature at least $-2r^2Q_3$ in $x$.

\emph{Terms with $\lambda_1$ and $\lambda_2$.} $G_B'=\mathfrak f$ and $|G_B''|=|\mathfrak f'|\le Q_2$ on $(0,\infty)$. As before the positive part and the absolute value only cause jumps upwards. The weights in $\ell$ and in $A$ add up to $1$. So the two terms have curvature at least $-r^2Q_2\lambda_1$ and $-r^2Q_2\lambda_2$.

\emph{The smaller constants.} The lists $tD$ and $C$ have norm at least $1$. For $t\le0.50$ their members are at most half of their norms, and~\eqref{X:eq:smooth} gives $|G_{jD}''|=|2f_{jD}'|\le2.05$. For $t\le0.577$ we have $4t^2\le1+t^2$, so~\eqref{X:eq:smooth} applies to $B$. It gives $|\mathfrak f'|\le2.05$ and $2|\mathfrak f'|+|z||\mathfrak f''|\le4.10+5.8|z|$.
\end{proof}

\step{The majorant} We compare with a function $\Psi$ of the form~\eqref{W3:eq:majorant} with $\kappa_0=0$, for the list $E=D/r$. All members of $D/r$ are at most $\min(1,\frac br)$. By Lemma~\ref{W3:lem:cos} $\EE\Psi(x)\le0$. The coefficients are in the ranges
\begin{equation}\label{X:eq:Psirange}
 -1\le k_2\le3,\quad0\le k_1,k_1'\le1,\quad0\le k_4\le0.5,\quad10^{-5}\le k_6\le0.02,\quad0\le\omega_i\le22,\quad\sum|g_i|\le9 .
\end{equation}
Let $\mathsf B=\mathsf C+2k_2^++12k_4x_1^2+30k_6x_1^4+\sum_i|g_i|\omega_i^2$. By Lemma~\ref{X:lem:curve} and the bound for $\Psi''$ in~\eqref{W3:eq:chord} the function $\Phi_\tau^*-\Psi+\frac12\mathsf Bx^2$ is convex on $[x_0,x_1]$. A convex function lies below its chord, and the chord of $\frac12\mathsf Bx^2$ lies above it by at most $\frac18\mathsf B(x_1-x_0)^2$. So for $x_0\le x\le x_1$
\begin{equation}\label{X:eq:interpol}
 \Phi_\tau^*(x)-\Psi(x)\le\max_{i=0,1}\bigl(\Phi_\tau^*(x_i)-\Psi(x_i)\bigr)+\tfrac18\mathsf B\,(x_1-x_0)^2 .
\end{equation}
The same is true for the maximum of two such functions. If the right side is at most $0$ for every branch that occurs somewhere in the interval, then $\max(\Phi_{\tau_-},\Phi_{\tau_+})\le\Psi$ there.

\begin{proof}[End of the proof of Proposition~\ref{X:prop:active}]
\step{The program} \texttt{track11.cpp} reads the file \texttt{track11\_data.txt}. This file contains $24$ binary trees, one for each band and each mode. The tree divides the rectangle
\[
 0.022\le b\le\min(0.986,t_{\max}),\qquad0\le u\le t_{\max}-0.022
\]
by repeated bisection in $b$ or in $u$. Here $[t_{\min},t_{\max}]$ is the interval of the mode in~\eqref{X:eq:modes}. The two halves contain the common edge. Only lists with $t=b+u$ in $[t_{\min},t_{\max}]$ matter. For each end rectangle, which we call an \emph{outer rectangle}, the file contains the number of a pair $(\ell_0,p_\ell)$ in~\eqref{X:eq:binom}, the numbers $\eta$, $c_t$, $c_b$, $\lambda_1$, $\lambda_2$ and the coefficients of a function $\Psi$. All of them are constant on the rectangle. They do not depend on $x$ or on $n$. The program checks
\[
 0\le\eta\le1,\quad0\le c_t,c_b\le\sigma,\quad0\le\lambda_1,\lambda_2\le5
\]
and~\eqref{X:eq:Psirange} with $|g_i|\le3$, and it computes the numbers $b_i$ of~\eqref{W3:eq:majorant} with~\eqref{W3:eq:cos1} and~\eqref{W3:eq:cos2}. The bound for the members of $D/r$ is taken at the largest $b$ of the outer rectangle, and it is raised to $0.05$ if it is smaller. The choices that~\eqref{X:eq:modes} leaves open are made from the outer rectangle, too: \eqref{X:eq:Eramp} if $b\le0.115$ on it, $E_b=h_{0.577}$ in mode~$1$ if $b\le0.35$ on it, and~\eqref{X:eq:P2} if $b\ge0.40$ on it, otherwise~\eqref{X:eq:P1}.

\step{Boxes} The program starts with the three boxes outer rectangle times $[0,12]$, $[12,24]$ and $[24,46]$. This covers all $x$, because $x\le\sqrt{n-2}\le\sqrt{2046}<46\ck$. On a box it computes $r,\norm B,d_b,u,v$ with intervals, and it cuts the interval for $t$ to $[t_{\min},t_{\max}]$. A box on which $t$ is outside this interval is finished. Otherwise the program verifies the upper bound for $\eta$ in~\eqref{X:eq:fstar} on the whole box, and it bounds the right side of~\eqref{X:eq:interpol} for both values $\tau_\pm$ from above, with the bounds for the functions given before. It uses every branch whose condition holds somewhere in the box, at both ends $x_0$ and $x_1$. If one of the tests fails, the box is bisected and both halves are kept. The program divides the edge for which the following number is largest: six times the width in $b$, three times the width in $u$, the smaller one of $x_1-x_0$ and $4(x_1-x_0)^2$, or $0$ if the test for $\eta$ failed. This choice has no influence on the validity. If all three numbers are less than $10^{-6}$, or if there are more than $5\cdot10^6$ boxes for one outer rectangle, the program stops with an error.

\step{Arithmetic} The arithmetic is that of Section~\ref{sec:programs}, with integer ends in units of $10^{-8}$ and outward rounding. Products are formed with $128$ bits, and every result is checked to be less than $2^{56}$. The exponential function in the $b_i$ and in~\eqref{X:eq:Mtop} is bounded as described there. The function $\mathcal N$ is bounded with a table of step $\frac1{8192}$ on $[0,3]$: the lower table adds the right ends and uses the factor $1.38196<2g_0$, the upper one adds the left ends and uses the factor $1.382>2g_0\ck$. Beyond $3$ the upper bound is $1$, and the lower one is the last value of the table. For the lower table $e^{-z}\ge(1-w+\frac{w^2}2-\frac{w^3}6)^{1024}$ with $w=\frac z{1024}$ is used. Cosines are enclosed by a Taylor polynomial for an argument in $[0,1]$ and the duplication formula. Square roots are enclosed between the integer square root and this number plus one unit.

\step{Result} The program ends with \texttt{PASS} only if the file has been read to its end and no box is left. The driver \texttt{check\_track11.py} compares the table in the program with the tables~\eqref{X:eq:bands} and~\eqref{X:eq:fouriertable}. The $24$ trees have $968$ outer rectangles and $3\,811\,746$ boxes, where boxes that were divided are counted, too. This proves~\eqref{X:eq:goal}, and with it Proposition~\ref{X:prop:active}.
\end{proof}

\section{The last list}\label{X:sec:last}

In this section $1337\le n\le2048$, $m=n-1$, $\zeta=0.302$, and $B$ is a smallest counterexample with $n$ magnitudes and $L(B)\le\tau_n\,q(B)$. By~\eqref{X:eq:tauvalue} and since $\tau_k$ does not increase and $\sigma_k\ge0.69$,
\begin{equation}\label{X:eq:lasthyp}
 L(B)\le\tau_n\,q(B)<\zeta\,q(B),\qquad W_{n-1}(C)\ge0.69\,\bigl(L(C)-\zeta\,q(C)\bigr)^+ .
\end{equation}
Here we use $n-1\ge1336$ for $C$.

\subsection*{The shape}

Let $s=\norm D/b=r/b$.

\begin{proposition}[Outer shapes]\label{X:prop:outer}
Let $B$ be a generic list of $n$ magnitudes.\\
\textup{(a)} If $n\ge257$ and $\frac18\le s\le0.52$, then $\Theta(B)\le1$.\\
\textup{(b)} If $s\ge\frac12$ and $t\ge2.15$ and $n\ge1025$, then $\Theta(B)\le1$.
\end{proposition}

\begin{lemma}[computer-assisted]\label{X:lem:ratio}
If $B$ is a generic list with $t\le0.52$, then $L(B)\ge0.302\,q(B)$.
\end{lemma}

The proposition is proved in Section~\ref{X:sec:outer} and the lemma in Section~\ref{X:sec:ratios}. For our list $B$ they give
\begin{equation}\label{X:eq:lastbox}
 0.022\le b\le0.89,\qquad0.52\le t\le2.15 .
\end{equation}
Indeed $b>0.022$ holds as in Section~\ref{X:sec:active}. By Theorem~\ref{WE:thmE} $s>\frac18$, since $n\ge112$. By~\eqref{eq:smallest} $\Theta(B)>1$. Suppose $b\ge0.89$. Then $s^2=\frac1{b^2}-1\le0.52^2\ck$, against~(a). So $b<0.89$ and $s^2>\frac1{0.89^2}-1>\frac14\ck$. Hence $t<2.15$ by~(b). If $t\le0.52$, Lemma~\ref{X:lem:ratio} contradicts~\eqref{X:eq:lasthyp}, since $q(B)>0$.

\subsection*{The reserve of one sublist}

Let $0\le c\le0.69$. By~\eqref{X:eq:lasthyp} $c\,(L(C)-\zeta q(C))\le W_{n-1}(C)$, whatever the sign of the left side is. The largest member of $C$ is $b$, so $L(C)=\EE\,G_C((y-b)^+)$ by~\eqref{eq:Lcond}. Let $\ell$ and $A$ be the functions~\eqref{X:eq:ellA}. By~\eqref{X:eq:lasthyp} the means
\[
 \EE\bigl[\zeta q(B)-\ell(y)\bigr]=\EE\bigl[1-(1-\zeta)\,q(B)-A(y)\bigr]=\zeta q(B)-L(B)
\]
are positive. We use Lemma~\ref{X:lem:rows} with $\overline\sigma=1$, with $N=36$ and the bounds of Proposition~\ref{X:prop:rowins} in all rows. This is allowed since $36^2\le1336\le m$. We take $f_*=\frac1{2t}(1-\frac1{27t^2})$. This is allowed by Lemma~\ref{X:lem:fstar}, since $27\cdot0.52^2>1$. For $\lambda_1,\lambda_2\ge0$ let
\begin{equation}\label{X:eq:Phiend}
\begin{split}
 \Phi(x)={}&O+\mathcal B(x)-\eta\,C_3(x)-1-c\,\bigl[G_C((y-b)^+)-\zeta q(C)\bigr]\\
 &+\lambda_1\bigl[\zeta q(B)-\ell(y)\bigr]+\lambda_2\bigl[1-(1-\zeta)\,q(B)-A(y)\bigr],\qquad y=rx .
\end{split}
\end{equation}
Since $\Theta(B)-1=e(B)+F(B)-1$, we get
\begin{equation}\label{X:eq:lastmean}
 \Theta(B)-1-W_{n-1}(C)\le\EE\,\Phi(x),\qquad x=\frac{|S_D|}r .
\end{equation}
So Proposition~\ref{X:prop:last} follows if $\EE\Phi(x)\le0$.

\subsection*{Lower bounds for central probabilities}

In~\eqref{X:eq:Phiend} the functions $G_C$ and $G_B$ have negative signs. So we need lower bounds. For $z\ge0$ let $\phi(z)=z$ for $z\le\frac23$ and $\phi(z)=1-\frac4{27z^2}$ for $z\ge\frac23$. By Lemma~\ref{lem:tangent} $G_E(z)=1-2\PP(Z_E>z)\ge\phi(z/\norm E)$ for every nonempty list $E$. So
\begin{equation}\label{X:eq:J6}
 G_B(z)\ge\phi\Bigl(\frac z{\norm B}\Bigr),\qquad G_B(z)\ge \mathfrak f_0z-\frac{\kappa_*z^3}{6tbr},\qquad G_C(z)\ge\phi(z).
\end{equation}
For the second bound note that $\mathfrak f$ is even and differentiable. So $\mathfrak f'(0)=0$, and $|\mathfrak f''|\le\frac{\kappa_*}{tbr}$ by the proof of Lemma~\ref{X:lem:curve}. Integrate twice. We also use~\eqref{X:eq:J5}. By the monotonicity in Lemma~\ref{X:lem:full}, for a lower bound on a box we may insert the \emph{upper} ends of $t$, $b$ and $r$ and the lower end of $z$. The inserted numbers need not satisfy $r^2+b^2=1$. For $G_C$ we use~\eqref{X:eq:overlap} with $j=b$, and for $b\le0.50$ also $G_C(z)\ge\mathcal N(z)-0.018$. For $\mathfrak f_0$ the formula~\eqref{X:eq:M} and Lemma~\ref{X:lem:stop} give a lower bound. For $q(B)$ we use the lower and upper bounds of Section~\ref{X:sec:active}, and $q(C)\le\overline q(\frac br)$.

\subsection*{Interpolation}

Continued branches are defined as in Section~\ref{X:sec:active}.

\begin{lemma}\label{X:lem:jumps}
Let $\Phi^*$ be a continued branch of $\Phi$ on $[x_0,x_1]$, and let $\Psi$ and its curvature bound be as in~\eqref{X:eq:interpol}. Put $\mathsf B=\frac{\kappa_*r}b+2k_2^++12k_4x_1^2+30k_6x_1^4+\sum_i|g_i|\omega_i^2$, and let $\mathsf J$ be the sum of those of the three numbers
\[
 1.41422\,c\,r\ \ (\text{for the point }y=b),\qquad\tfrac12(\lambda_1+\lambda_2)\,r\mathfrak f_0\ \ (y=u),\qquad\tfrac12(\lambda_1+\lambda_2)\,r\mathfrak f_0\ \ (y=v)
\]
whose point $y=rx$ lies in the interval, $x_0\le x\le x_1$. Then for $x_0\le x\le x_1$
\begin{equation}\label{X:eq:J7}
 \Phi^*(x)-\Psi(x)\le\max_{i=0,1}\bigl(\Phi^*(x_i)-\Psi(x_i)\bigr)+\tfrac18\mathsf B(x_1-x_0)^2+\tfrac14\mathsf J(x_1-x_0) .
\end{equation}
\end{lemma}

\begin{proof}
The terms $O+\mathcal B-\eta C_3$ have curvature at least $-\frac{\kappa_*r}b$, by the proof of Lemma~\ref{X:lem:curve} with $\overline\sigma=1$. The functions $G_B$ and $G_C$ are concave on $[0,\infty)$, because the densities do not increase there. So the terms with $c$, $\lambda_1$ and $\lambda_2$ are convex in $x$ between the points where the arguments $(y-b)^+$, $(y-u)^+$, $(y-v)^+$, $|y-u|$ and $|y-v|$ have a corner. The arguments $y+u$ and $y+v$ have no corner for $x\ge0$. At a corner the derivative can jump downwards. At $y=b$ the function $-c\,G_C((y-b)^+)$ jumps from slope $0$ to slope $-2cr f_C(0)\ge-1.41422\,cr$. At $y=u$ the function $-\frac{\lambda_1}2G_B((y-u)^+)$ jumps by $-\frac{\lambda_1}2r\mathfrak f_0$, and $-\frac{\lambda_2}4G_B(|y-u|)$ jumps from slope $\frac{\lambda_2}4r\mathfrak f_0$ to $-\frac{\lambda_2}4r\mathfrak f_0$. The same holds at $y=v$.

Let $\chi=\Phi^*-\Psi$, let $w_i\in[x_0,x_1]$ be the corners and $J_i$ the bounds for the jumps. Then $\chi_1(x)=\chi(x)+\frac12\mathsf Bx^2+\sum_iJ_i(x-w_i)^+$ is convex, so it lies below its chord. The chord of $\frac12\mathsf Bx^2$ exceeds this function by at most $\frac18\mathsf B(x_1-x_0)^2$. The chord of $(x-w)^+$ exceeds this function by at most $\frac{(w-x_0)(x_1-w)}{x_1-x_0}\le\frac14(x_1-x_0)$. This gives~\eqref{X:eq:J7}.
\end{proof}

\begin{proof}[End of the proof of Proposition~\ref{X:prop:last}]
The program \texttt{end16.cpp} reads the file \texttt{end16\_data.txt}. It works like the program \texttt{track11.cpp} for Proposition~\ref{X:prop:active}, and we describe the differences. There is one tree. It divides the rectangle $0.022\le b\le0.89$, $0\le u\le2.128$, and only lists with $0.52\le t=b+u\le2.15$ matter. For each outer rectangle the file contains the number of a pair $(\ell_0,p_\ell)$, the numbers $\eta$, $\lambda_1$, $\lambda_2$, $c$ and the coefficients of $\Psi$, in the ranges
\[
 0\le\eta\le1,\qquad0\le\lambda_1,\lambda_2\le5,\qquad0\le c\le0.69
\]
and~\eqref{X:eq:Psirange}. (The file also contains three numbers for terms that are not used here. The program checks that they are $0$.) From the outer rectangle the program chooses~\eqref{X:eq:Eramp} if $b\le0.115$ on it, and~\eqref{X:eq:P2} if $b\ge0.40$ on it, otherwise~\eqref{X:eq:P1}. On each box it verifies the bound for $\eta$ in~\eqref{X:eq:fstar} and shows that the right side of~\eqref{X:eq:J7} is at most $0$, for every branch that occurs in the box. A corner counts as soon as the intervals for $y$ and for $b$, $u$ or $v$ meet. The variable $x$ runs through $[0,46]$, which is enough for $n\le2048$. The tree has $232$ outer rectangles and $252\,588$ boxes, and the program ends with \texttt{PASS}. So $\Phi\le\Psi$ for $0\le x\le46$, and $\EE\Phi(x)\le\EE\Psi(x)\le0$.
\end{proof}

%------------------------------------------------------------------ PART VII
\Part{VII}{Proofs of the tools}

\section{Sums of uniform variables}\label{X:sec:uniform}

This section contains the proofs of the Lemmas~\ref{X:lem:stop}, \ref{X:lem:clip}, \ref{X:lem:full} and~\ref{X:lem:density}. No statement in it has a condition on the number of magnitudes.

\begin{lemma}[computer-assisted]\label{X:lem:sinc}
We have $|\sinc x|\le e^{-x^2/6}$ for $|x|\le3.5$ and $|\sinc x|\le e^{-1.52}$ for $|x|\ge\pi$. Let $E$ be a list with $\norm E=1$, and let $\phi_E(w)=\prod_{i\in E}\sinc(wa_i)$ be the characteristic function of $Z_E$. If all members of $E$ are at most $1/\sqrt{\mathsf p}$ with a real number $\mathsf p\ge1$, and if $w>0$ and $w^2\ge9.12\,\mathsf p$, then
\begin{equation}\label{X:eq:P8}
 |\phi_E(w)|\le\min\Bigl(e^{-1.52\mathsf p},\ \Bigl(\frac w{\sqrt{\mathsf p}}\Bigr)^{-\mathsf p}\Bigr).
\end{equation}
More precisely, for every real $a_i$ with $|a_i|\le1/\sqrt{\mathsf p}$ and every such $w$ the number $|\sinc(wa_i)|$ is at most the right side of~\eqref{X:eq:P8} to the power $a_i^2$.
\end{lemma}

\begin{proof}
For $0\le x\le\pi$ the first claim is~\eqref{eq:sincgauss}. For $\pi\le x\le3.5$ we have $|\sinc x|\le\frac{x-\pi}x\le1-\frac\pi{3.5}<e^{-3.5^2/6}\ck$. This is also less than $e^{-1.52}$. For $3.5\le x\le4.6$ the function \texttt{scalar\_flow} in \texttt{check\_fl7.py} checks $|\sin x|\le x\,e^{-1.52}$: on each interval $[x_0,x_0+0.001]$ with $1000x_0\in\{3500,\dots,4599\}$ it bounds $|\sin|$ by a Taylor polynomial at $x_0$ plus $0.00101$. For $x\ge4.6$ we have $|\sinc x|\le\frac1x\le\frac1{4.6}<e^{-1.52}\ck$.

Let $w^2=s\mathsf p$, so $s\ge9.12$. Then $\frac s6\ge1.52$ and $\frac s6\ge\frac12\log s$, because this holds at $s=9.12\ck$ and $\frac1{2s}<\frac16$. Consider a factor with $x=wa_i\le\pi$. It is at most $e^{-w^2a_i^2/6}$, and $\frac{w^2}6=\frac{s\mathsf p}6\ge\mathsf p\max(1.52,\log\sqrt s)$. Consider a factor with $x=wa_i>\pi$. Since $\mathsf pa_i^2\le1$, it is at most $e^{-1.52}\le e^{-1.52\mathsf pa_i^2}$. The function $s'\mapsto s'^{-2}\log s'$ decreases for $s'\ge\pi$, and $x\le\sqrt s$. So $\log x\ge\frac{x^2}s\log\sqrt s=\mathsf pa_i^2\log\sqrt s$, and the factor is at most $\frac1x\le s^{-\mathsf pa_i^2/2}$. In both cases it is at most the right side of~\eqref{X:eq:P8} to the power $a_i^2$. Multiply.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{X:lem:stop}]
Let $R=R_E$ as in Lemma~\ref{lem:flight}. So $\EE R^2=1$ and $0.92\le\EE R\le1$ by~\eqref{eq:Zmoments}. Given $R$, $|Z_E|$ is uniform on $[0,R]$. So
\[
 h_E(z)=\EE\,\varphi(R),\qquad\varphi(R)=\frac{((R-z)^+)^2}{2R} .
\]
For $R\ge z$ we have $\varphi(R)=\frac12(R-2z+\frac{z^2}R)$. This function is convex and increases, and at $R=z$ its value and its derivative are $0$. So $\varphi$ is convex and does not decrease on $(0,\infty)$, and Jensen's inequality gives $h_E(z)\ge\varphi(0.92)$. This is the lower bound.

For the upper bound let $z>0$ and consider $\varphi$ as a function of $w=R^2$. For $R\ge z$ its derivative with respect to $w$ is $\frac{R^2-z^2}{4R^3}$. This decreases for $R^2\ge3z^2$. The quotient $\varphi(R)/R^2=\frac{(R-z)^2}{2R^3}$ is largest for $R=3z$, and there it is $\frac2{27z}$. At $R=3z$ the derivative with respect to $w$ is also $\frac8{108z}=\frac2{27z}$. So the function that is $\frac{2w}{27z}$ for $w\le9z^2$ and $\varphi(\sqrt w)$ for $w\ge9z^2$ is a concave function of $w$, and it is at least $\varphi(\sqrt w)$. Its value at $w=\EE R^2=1$ is $\overline h(z)$, and Jensen's inequality gives $h_E(z)\le\overline h(z)$. For $z=0$ use $\EE|Z_E|\le\frac12$. The bound $\frac9{256z^3}$ is in~\eqref{eq:K}.

It is clear that $G_2$ does not increase. By the triangle inequality in $L^2$ we have $G_2(z)^{1/2}\ge(\EE Z_E^2)^{1/2}-z=\frac1{\sqrt3}-z$, and $0.57735<\frac1{\sqrt3}$. From $((|Z|-z)^+)^2=(|Z|-z)^2-((z-|Z|)^+)^2$ we get
\[
 G_2(z)=\tfrac13-2z\,\EE|Z_E|+z^2-\int_0^z2(z-s)\,G_E(s)\,ds .
\]
We have $0.46\le\EE|Z_E|\le\frac12$. By Lemma~\ref{lem:ball} $0\le G_E(s)\le\sqrt2\,s$, and $\frac{\sqrt2}3<0.47141$. For $s\le\frac23$ we have $G_E(s)\ge s$ by Lemma~\ref{lem:tangent}. The integral of $2(z-s)s$ is $\frac13z^3$. This gives four of the bounds. Finally $G_2(z)\le G_2(0)=\frac13$, and $((y-z)^+)^2\le\frac{y^4}{16z^2}$ by the first part of~\eqref{eq:plus}. With $\EE Z_E^4\le\frac13$ we get $\frac1{48z^2}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{X:lem:clip}]
The monotonicity is clear. The bounds $\overline q(z)$, $1-0.70711z$ and $\frac1z(0.46-h_E(z))$ are proved like~\eqref{eq:qup} and~\eqref{eq:qdown}. (There $E=C/r$ and $z=\frac1r$, and the member $a$ does not matter.)

\emph{Proof of~\eqref{X:eq:qflight}.} Let $R=R_E$. Given $R$, the mean of $\min(1,|Z_E|/z)$ is $\frac R{2z}$ for $R\le z$ and $1-\frac z{2R}$ for $R\ge z$. So $2z\,q_E(z)=\EE R-\EE\frac{((R-z)^+)^2}R$. For $R>z$ the logarithmic derivative of $\frac{(R-z)^2}{R(R-d)^2}$ is
\[
 \frac2{R-z}-\frac1R-\frac2{R-d}=-\frac{R^2-(3z-d)R+zd}{R(R-z)(R-d)} .
\]
The discriminant of the numerator is $(9z-d)(z-d)>0$, and at $R=z$ the numerator is $-2z(z-d)<0$. So $z$ lies between the two roots, and the quotient is largest at the larger root $R_*$. Hence $\frac{((R-z)^+)^2}R\le c\,(R-d)^2$ for all $R>0$, and $\EE(R-d)^2\le1-1.84d+d^2$.

\emph{Proof of~\eqref{X:eq:qtriangle}.} We have $q_E(z)=1-\EE(1-|Z_E|/z)^+$. The Fourier transform of the function $(1-|s|/z)^+$ is $\frac{2(1-\cos wz)}{zw^2}\ge0$. It is integrable. So with $y=wz$
\[
 \EE\Bigl(1-\frac{|Z_E|}z\Bigr)^+=\frac2\pi\int_0^\infty\frac{1-\cos y}{y^2}\,\phi_E\Bigl(\frac yz\Bigr)dy .
\]
The same formula holds for a centred normal variable of variance $\frac13$, with $e^{-w^2/6}$ in place of $\phi_E(w)$. For $y\le3.5$ all numbers $\frac yza_i$ are at most $3.5$, and Lemma~\ref{X:lem:sinc} gives $\phi_E(w)\le e^{-w^2/6}$. For $y\ge3.5$ use~\eqref{X:eq:P8} with $\mathsf p=z^{-2}$. Here $w^2=y^2\mathsf p\ge12.25\,\mathsf p$. For $z\le0.57735$ we have $\mathsf p\ge3$ and $|\phi_E(w)|\le\min(e^{-4.56},y^{-3})$. For $z\le0.70710$ we have $\mathsf p\ge2$ and $|\phi_E(w)|\le\min(e^{-3.04},y^{-2})$. Since $1-\cos y\le2$, the mean is larger than the mean for the normal variable by at most
\[
 \frac4\pi\Bigl[e^{-4.56}\Bigl(\frac1{3.5}-\frac1{4.6}\Bigr)+\frac1{4\cdot4.6^4}\Bigr]<0.0017\ck,\qquad\frac4\pi\Bigl[e^{-3.04}\Bigl(\frac1{3.5}-\frac1{4.6}\Bigr)+\frac1{3\cdot4.6^3}\Bigr]<0.0086\ck,
\]
respectively. (Programs \texttt{density8.cpp} and \texttt{density11.cpp}.) For the normal variable use $g(s)\le0.691\,(1-\frac32s^2+\frac98s^4)$. Then $2\int_0^z(1-\frac sz)g(s)\,ds\le0.691\,(z-\frac14z^3+0.075z^5)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{X:lem:full}]
We have $Z_C=bU+Z_D$, $\EE Z_D^2=\frac13r^2$ and $G(z)=\EE((|Z_D|-z)^+)^2$. Fix $Z_D=z$. Then
\[
 \EE|bU+z|=\frac b2+\frac{z^2-((|z|-b)^+)^2}{2b},\qquad\EE(|bU+z|-t)^+=\frac{((|z|-u)^+)^2-((|z|-v)^+)^2}{4b} .
\]
The first formula is checked for $|z|\le b$ and for $|z|\ge b$. In the second one we may assume $z\ge0$. Then $bU+z\ge-b\ge-t$, so only $bU+z>t$ contributes. Now $t\,q(B)=\EE\min(t,|Z_C|)$ is the mean of the difference. This gives~\eqref{X:eq:T3}.

For $z\ge0$ we have $K(z)=\EE(z+Z_D)|z+Z_D|$. Indeed this mean is $\EE(z+Z_D)^2-2\EE((-Z_D-z)^+)^2$, and the last mean is $\frac12G(z)$ by symmetry. The function $\EE(z+Z_D)|z+Z_D|$ is odd and increases. So it is $K(z)$ for all real $z$. Let $z\ge0$. By symmetry $G_B(z)=\EE\sgn(z+tU+bU'+Z_D)$ with independent $U,U'$. The function $\frac12s|s|$ has the second derivative $\sgn s$ for $s\ne0$. So the mean of $\sgn(w+tU+bU')$ is
\[
 \frac1{8tb}\bigl[(w+v)|w+v|-(w+u)|w+u|-(w-u)|w-u|+(w-v)|w-v|\bigr] .
\]
Insert $w=z+Z_D$ and use that $K$ is odd. This is~\eqref{X:eq:J5}, for all $t,b,r>0$. (It is not necessary that $t\ge b$ or $r^2+b^2=1$.)

So for fixed $D/r$ the right side of~\eqref{X:eq:J5}, divided by $8tb$, is the probability $\PP(|tU+bU'+rZ_{D/r}|<z)$. It does not decrease in $z$. Let $X$ be the sum of two of the three terms. Its density is even and does not increase on $[0,\infty)$, so $\PP(|X+w|<z)$ does not increase in $|w|$. If the coefficient of the third term becomes larger, with the same value of $U$, $U'$ or $Z_{D/r}$, its absolute value does not become smaller. This proves the last claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{X:lem:density}]
Let $\phi=\phi_E$ and $\widehat g(w)=e^{-w^2/6}$. For $\mathsf p=5,4,3$ let $m_*=7$, $6.25$, $5.4$. Then $m_*^2/\mathsf p$ is $9.8$, $9.765\dots$ and $9.72$. So $9.12\,\mathsf p\le m_*^2<\pi^2\mathsf p$.

\step{Frequencies up to $m_*$} For $|x|<\pi$ the product formula~\eqref{eq:sincgauss} gives $-\log\sinc x=\sum_{j\ge1}\gamma_jx^{2j}$ with $\gamma_j=\sum_{l\ge1}\frac1{j(l\pi)^{2j}}>0$, $\gamma_1=\frac16$ and $\gamma_2=\frac1{180}$. For $j\ge2$ we have $\sum_ia_i^{2j}\le V_4\mathsf p^{2-j}$. So for $0\le w\le m_*$
\[
 \widehat g(w)\,e^{-\mathcal R(w)V_4}\le\phi(w)\le\widehat g(w)\,e^{-w^4V_4/180},\qquad\mathcal R(w)=\mathsf p^2\Bigl[-\log\sinc\frac w{\sqrt{\mathsf p}}-\frac{w^2}{6\mathsf p}\Bigr].
\]
Here $\mathcal R$ increases, $\mathcal R(w)\ge\frac{w^4}{180}$, and $V_4\le\frac1{\mathsf p}$. The fourth derivative of $g$ is $27(3z^4-6z^2+1)g=-180\,\pi_4g$. So the Fourier transform of $g\,(1+\pi_4V_4)$ is $\widehat g(w)(1-\frac{w^4V_4}{180})$. On an interval $[w_0,w_1]$ the absolute difference of the two transforms is at most $\widehat g(w_0)$ times
\begin{equation}\label{X:eq:P9}
 \max\Bigl\{e^{-c}-1+c,\ \max_{0\le V\le1/\mathsf p}\Bigl(1-\frac{w_0^4V}{180}-e^{-\mathcal R(w_1)V}\Bigr)\Bigr\},\qquad c=\frac{w_1^4}{180\mathsf p} .
\end{equation}

\step{Frequencies above $m_*$} By~\eqref{X:eq:P8}, with the first bound up to $4.6\sqrt{\mathsf p}$ and the second one from there on (for $\mathsf p=5$ the program changes at $10.3$ instead of $4.6\sqrt5$, which is an upper bound as well),
\[
 \int_{m_*}^\infty|\phi|\,dw\le(4.6\sqrt{\mathsf p}-m_*)\,e^{-1.52\mathsf p}+\frac{\sqrt{\mathsf p}}{(\mathsf p-1)\,4.6^{\mathsf p-1}} .
\]
For $w\ge m_*$ we have $\frac{w^4}{180\mathsf p}\ge1$ for $\mathsf p=3$ and $\mathsf p=4\ck$, and so $|1-\frac{w^4V_4}{180}|\le\frac{w^4}{180\mathsf p}$. For $\mathsf p=5$ use $1+\frac{w^4}{900}$ instead. Let $J_l=\int_{m_*}^\infty w^l\widehat g(w)\,dw$. Integration by parts gives $J_4=3m_*^3\widehat g(m_*)+9J_2$, $J_2=3m_*\widehat g(m_*)+3J_0$, and $J_0\le\frac3{m_*}\widehat g(m_*)$. So
\begin{equation}\label{X:eq:J4}
 J_4\le\widehat g(m_*)\Bigl(3m_*^3+27m_*+\frac{81}{m_*}\Bigr).
\end{equation}

\step{The density} By Fourier inversion the left side of~\eqref{X:eq:density} is at most $\frac1\pi$ times the integral over $w>0$ of the absolute difference of the transforms. The program \texttt{density8.cpp} for $\mathsf p=5$ and the program \texttt{density11.cpp} for $\mathsf p=3,4$ add the bounds~\eqref{X:eq:P9} over the intervals of length $\frac1{5000}$ up to $m_*$. The expression in the inner maximum is a concave function of $V$. The programs bound it by the larger end value of a tangent on $[0,\frac1{\mathsf p}]$. The tangent point is found by bisection, and any tangent is valid. The programs add the two tails and divide by $\pi$. The results are at most
\[
 0.00408669\ (\mathsf p=5),\qquad0.00917100\ (\mathsf p=4),\qquad0.03050679\ (\mathsf p=3).
\]

\step{The central probability} We have $G_E(z)=\frac2\pi\int_0^\infty\frac{\sin wz}w\phi(w)\,dw$, and the same for $\mathcal N$ and $\widehat g$. So $|G_E(z)-\mathcal N(z)|\le\frac2\pi\int_0^\infty|\phi-\widehat g|\,\frac{dw}w$. Let $\mathsf p=4$. This also covers $\mathsf p=5$. For $w\le m_*$ the series with $\sum_ia_i^{2j}\le\mathsf p^{1-j}$ gives $\sinc(w/\sqrt{\mathsf p})^{\mathsf p}\le\phi(w)\le\widehat g(w)$. For $w\le\frac15$ we have $\sinc(w/\sqrt{\mathsf p})^{\mathsf p}\ge(1-\frac{w^2}{6\mathsf p})^{\mathsf p}\ge1-\frac{w^2}6$. So there the difference is at most $\frac{w^4}{72}$, and this part of the integral is at most $\frac1{288\cdot5^4}$. For $\frac15\le w\le m_*$ the program adds bounds on the intervals of length $\frac1{5000}$: $\widehat g$ at the left end minus the power of $\sinc$ at the right end, divided by the left end. For the rest, \eqref{X:eq:P8} and $\int_{m_*}^\infty\widehat g(w)\frac{dw}w\le\frac3{m_*^2}\widehat g(m_*)$ give at most
\[
 \frac{(4.6\sqrt{\mathsf p}-m_*)\,e^{-1.52\mathsf p}}{m_*}+\frac1{\mathsf p\,4.6^{\mathsf p}}+\frac{3\,\widehat g(m_*)}{m_*^2} .
\]
The same is done for $\mathsf p=3$. The results are at most $0.01768329$ for $\mathsf p=4$ and $0.02782454$ for $\mathsf p=3$.

\emph{Arithmetic.} Both programs use the arithmetic of Section~\ref{sec:programs}. The functions $e^{-x}$, $\sinc\sqrt x$ and $-\log x$ are enclosed by partial sums of their series, with a last term multiplied by the interval $[0,1]$ or with a bound for the rest.

\step{The derivatives} Let first $\norm E=1$. By~\eqref{X:eq:P8} with $\mathsf p=4$ and by~\eqref{eq:sincgauss} we have $|\phi(w)|\le e^{-w^2/6}$ for $w\le6.25$ and $|\phi(w)|\le16w^{-4}$ for $w\ge6.25$. So $w^2\phi$ is integrable, $f_E$ is twice differentiable, and
\[
 |2f_E'|\le\frac2\pi\Bigl(\int_0^\infty we^{-w^2/6}dw+\int_{6.25}^\infty\frac{16}{w^3}dw\Bigr)=\frac2\pi\Bigl(3+\frac8{6.25^2}\Bigr)<2.05\ck,
\]
\[
 |2f_E''|\le\frac2\pi\Bigl(\int_0^\infty w^2e^{-w^2/6}dw+\int_{6.25}^\infty\frac{16}{w^2}dw\Bigr)=\frac2\pi\Bigl(\frac32\sqrt{6\pi}+\frac{16}{6.25}\Bigr)<5.8\ck .
\]
If $\norm E=\sigma_0\ge1$, then $f_E(z)=\frac1{\sigma_0}f_{E/\sigma_0}(z/\sigma_0)$, and the derivatives are multiplied by $\sigma_0^{-2}$ and $\sigma_0^{-3}$.
\end{proof}

\section{Signs}\label{X:sec:signs}

\begin{proof}[Proof of Lemma~\ref{X:lem:weak}]
By Lemma~\ref{lem:signs} for the list $D$ and the shift $j>0$ we have $I_i^j=\EE\eps_i\sgn(j+S_D)$. So $\sum_{i\in D}I_i^j=\EE\Sigma\sgn(j+S_D)$. Change all signs and take the mean of the two expressions. The function $\frac12[\sgn(j+w)-\sgn(j-w)]$ is $\sgn(w)$ for $|w|>j$ and $0$ for $|w|<j$. This gives the first formula in~\eqref{X:eq:weaksum}. The second one follows in the same way with the weights $a_i$.

By the proof of Lemma~\ref{lem:cubic}, for every $i\in B$ the mean of $\eps_iS_B|S_B|$ over $\eps_i$ is $2a_i\max(|T_i|,a_i)-(a_i^2-T_i^2)^+$, and $\EE\max(|T_i|,a_i)=\EE|S_B|$. (These two facts do not use $\norm B=1$.) Multiply by $a_i$ and add over $i\in D$:
\[
 \sum_{i\in D}a_i\,\EE(a_i^2-T_i^2)^+=2r^2\,\EE|S_B|-\EE\,S_DS_B|S_B| .
\]
By symmetry we may take $S_D=y\ge0$. Then $S_B=y+w$, where $w$ is $u$, $-u$, $v$ or $-v$ with probability $\frac14$ each. So the right side is the mean of $\frac14\sum_w|y+w|\,\bigl(2r^2-y(y+w)\bigr)$. With $y=rx$ this is $r^3$ times $\frac14\sum_w|x+\frac wr|\bigl(2-x(x+\frac wr)\bigr)$. For $z\ge0$ let $P_z(x)=\frac12\sum_\pm|x\pm z|(2-x(x\pm z))$. For $x\le z$ this is
\[
 \tfrac12\bigl[(z+x)(2-x^2-xz)+(z-x)(2-x^2+xz)\bigr]=(2-x^2)z-x^2z ,
\]
and for $x\ge z$ it is $\frac12[(x+z)(2-x^2-xz)+(x-z)(2-x^2+xz)]=(2-x^2)x-xz^2$. This is~\eqref{X:eq:Pz}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{X:lem:binom}]
The function \texttt{binomial} in \texttt{check\_active9.py} checks the seven inequalities for every $m$ with integers. Let $l=m-1$ and $\mathsf d=\lfloor10^6\sqrt m\rfloor$. We have $\PP(\Sigma=l-2i)=2^{-l}\binom li$. So $\EE(|\Sigma|-\ell\sqrt m)^+/\sqrt m$ is twice the sum over $l-2i>\ell\sqrt m$ of $2^{-l}\binom li\bigl(\frac{l-2i}{\sqrt m}-\ell\bigr)$. The program replaces $\sqrt m$ by the smaller number $10^{-6}\mathsf d$. This makes the sum larger. For $\ell=0$ it gets the bound $0.802$. There are $1852$ values of $m$.
\end{proof}

\section{Ranks and hinge functions for short lists}\label{X:sec:hinge}

We prove the Lemmas~\ref{X:lem:range}, \ref{X:lem:hinge} and~\ref{X:lem:insert} and Proposition~\ref{X:prop:rowins}. The smallest list for which they are used has $m=196$ numbers.

\begin{proof}[Proof of Lemma~\ref{X:lem:range}]
For $\mu=1$ the centred list is $0$ and $R=0$. For $\mu=2$ we have $R\le\frac1{\sqrt2}d'$ by~\eqref{eq:range}. Let $\mu\ge3$. By~\eqref{eq:range} $\EE R\le\gamma^*_\mu d'$ with
\[
 \sqrt{\mu(\mu-1)}\,\gamma_\mu^*=\sum_{s=1}^{\mu-1}\sqrt{\frac{\mu-s}s} .
\]
The term with $s\ge2$ is at most the integral of $\sqrt{(\mu-w)/w}$ over $[s-1,s]$. The integral over $[0,1]$ is at least $\sqrt{\mu-1}\int_0^1w^{-1/2}dw=2\sqrt{\mu-1}$, and the first term is $\sqrt{\mu-1}$. So the sum is at most $\frac{\pi\mu}2-\sqrt{\mu-1}$, and
\[
 \gamma_\mu^*\le\frac\pi2\sqrt{\frac\mu{\mu-1}}-\frac1{\sqrt\mu}\le\frac\pi2+\frac\pi{4(\mu-1)}-\frac1{\sqrt\mu}\le\frac\pi2<\frac{11}7 .
\]
For the third step note that $\frac{\pi\sqrt\mu}{4(\mu-1)}$ decreases in $\mu$ and is less than $1$ for $\mu=3$.

Now let $m\ge196$ and $\mu\in\{m-1,m-2\}$. So $\mu\ge194$. If we add the terms for $s$ and $\mu-s$, we get $\sqrt{\frac{\mu-s}s}+\sqrt{\frac s{\mu-s}}=\frac\mu{\sqrt{s(\mu-s)}}$. So
\[
 \gamma^*_\mu=\frac12\sqrt{\frac\mu{\mu-1}}\sum_{s=1}^{\mu-1}\frac1{\sqrt{s(\mu-s)}} .
\]
The function $(w(\mu-w))^{-1/2}$ is convex on $(0,\mu)$. So the sum is at most its integral over $[\frac12,\mu-\frac12]$. The integral over $(0,\mu)$ is $\pi$, and the one over $(0,\frac12)$ is at least $\int_0^{1/2}(w\mu)^{-1/2}dw=\sqrt{2/\mu}$. So the sum is at most $\pi-2\sqrt{2/\mu}$. With $\sqrt{\mu/(\mu-1)}\le1+\frac1{2(\mu-1)}$ we get
\[
 \gamma_\mu^*\le\frac\pi2-\frac1{\sqrt\mu}\Bigl(\sqrt2-\frac{\pi\sqrt\mu}{4(\mu-1)}\Bigr)\le1.572-\frac{1.33}{\sqrt\mu}\le1.572-\frac{1.33}{\sqrt m}=c_m ,
\]
because the bracket increases in $\mu$ and is at least $1.33$ for $\mu=194\ck$. Finally $w\,(1.572-1.33w)$ increases for $0<w\le\frac{1.572}{2.66}$, and $\frac1{14}$ is less than this. With $w=1/\sqrt m$ this is the claim for $c_m/\sqrt m$, and it implies the claim for $c_m/m$.
\end{proof}

\subsection*{A periodic function}

For real $s$ let $\varsigma(s)=s-\lfloor s\rfloor-\frac12$, and let
\begin{equation}\label{X:eq:chi}
 \chi(w)=\int_0^1\varsigma(s)\,\varsigma(s-w)\,ds=\tfrac12\bigl(\{w\}^2-\{w\}+\tfrac16\bigr),\qquad\{w\}=w-\lfloor w\rfloor .
\end{equation}
The formula follows if the integral is divided at $s=\{w\}$. The function $\chi$ is even and has period $1$, $\chi(0)=\frac1{12}$, $\int_0^1\chi=0$ and $\int_0^1\chi^2=\frac1{720}$. Its Fourier series is $\chi(w)=\sum_{l\ne0}(2\pi l)^{-2}e^{2\pi ilw}$, because the coefficients of $\varsigma$ have the absolute values $\frac1{2\pi|l|}$ for $l\ne0$.

For $s,V\in[0,1)$ we have $\varsigma(s-V)-\varsigma(s)=\one[s<V]-V$. So~\eqref{W3:eq:square} gives, with an additional index $0$ and $v_0=-T$, $V_0=0$,
\begin{equation}\label{X:eq:Kchi}
 \mathcal K=\int_0^1\Bigl(\sum_{i=0}^mv_i\,\varsigma(s-V_i)\Bigr)^2ds=\frac{d^2+T^2}{12}+2\sum_{0\le i<j\le m}v_iv_j\,\chi(V_i-V_j) .
\end{equation}

\begin{lemma}\label{X:lem:chi}
Let $V,V'$ be independent and uniform on $[0,1]$. For all real $x,x'$
\begin{align}
 \int_0^1\bigl|\EE\,\varsigma(s-V)e^{ix(2V-1)}\bigr|^2ds&\le\frac{x^2}{180},\label{X:eq:N5}\\
 \bigl|\EE\,\chi(V-V')\,e^{ix(2V-1)+ix'(2V'-1)}\bigr|\le\frac{|xx'|}{180},\qquad\bigl|\EE\,\chi(V)\,e^{ix(2V-1)}\bigr|&\le\frac{x^2}{180} .\label{X:eq:chipair}
\end{align}
\end{lemma}

\begin{proof}
If we write the square with two copies of $V$, the left side of~\eqref{X:eq:N5} becomes
\[
 \EE\,\chi(V-V')\cos\bigl(2x(V-V')\bigr)=2\int_0^1(1-w)\,\chi(w)\cos(2xw)\,dw .
\]
Since $V-V'$ is uniform modulo $1$, this is at most $(\int_0^1\chi^2)^{1/2}=\frac1{\sqrt{720}}$. This is at most $\frac{x^2}{180}$ for $|x|\ge2.6\ck$. Let $|x|\le2.6$. Expand the cosine. The term of the even degree $k$ is
\[
 \frac{(-1)^{k/2}(2x)^k}{k!}\cdot\frac{k(k-5)}{6(k+1)(k+2)(k+3)(k+4)} .
\]
It is $0$ for $k=0$, $\frac{x^2}{180}$ for $k=2$, and at most $0$ for $k=4$. From $k=6$ on the signs alternate, and the first of these terms is at most $0$. The quotient of the absolute values for $k+2$ and $k\ge6$ is
\[
 \frac{4x^2(k+2)(k-3)}{k(k-5)(k+5)(k+6)}\le\frac{4\cdot2.6^2\cdot4}{11\cdot12}<1\ck ,
\]
because $\frac{k+2}k\le\frac43$ and $\frac{k-3}{k-5}\le3$. So the sum of the terms from $k=6$ on is at most $0$. This proves~\eqref{X:eq:N5}.

By~\eqref{X:eq:chi} $\chi(V-V')=\int_0^1\varsigma(s-V)\varsigma(s-V')\,ds$. So the first bound in~\eqref{X:eq:chipair} follows from the Cauchy--Schwarz inequality and~\eqref{X:eq:N5}. For the second one let $w=(2V-1)^2$. Then $\chi(V)=\frac18(w-\frac13)$ with $\EE w=\frac13$, and the sine part vanishes by symmetry. The function $w\mapsto\cos(x\sqrt w)$ has the Lipschitz constant $\frac{x^2}2$. The covariance of $w$ and a function of $w$ with Lipschitz constant $c$ is at most $c\Var w$. Here $\Var w=\frac15-\frac19=\frac4{45}$. So the bound is $\frac18\cdot\frac{x^2}2\cdot\frac4{45}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{X:lem:hinge}]
The left inequality in~\eqref{X:eq:hinge} is Jensen's inequality, since $\EE(\Yc\mid r_1,\dots,r_m)=Y$. Both sides are homogeneous. So let $d=1$. If all $v_i$ change their signs, the difference for $c$ becomes the difference for $-c$, as in the proof of Proposition~\ref{W3:hinge}. Let $A$ be the largest absolute value.

\step{Small numbers: $A\le1/\sqrt6$} We show the bound with $0.193$ and $0.150$ without a condition on signs. Let $g_\beta$ be the function that is $0$ on $(-\infty,c]$, $1$ on $[c+\beta,\infty)$ and linear between. As in the proof of Proposition~\ref{W3:hinge} the difference in~\eqref{X:eq:hinge} is at most the limit for $\beta\to0$ of $n\EE(\Yc-Y)g_\beta(\Yc)=\EE\,\mathcal Kg_\beta'(\Yc)$, see~\eqref{W3:eq:kernel}. So it is at most the supremum of the density of the measure $\EE[\mathcal K;\Yc\in dz]$. Insert~\eqref{X:eq:Kchi}. The constant $\frac1{12}(1+T^2)$ contributes at most $\frac{1.382}{12}(1+T^2)$. Indeed $2\Yc-T$ has the law of $Z_{(|v_i|)}$, and by Lemma~\ref{W3:lem:169} $\Yc$ has a density of at most $2\cdot0.691$.

For the double sum let $\psi(w)=2\sum_{i<j}v_iv_j\EE\chi(V_i-V_j)e^{iw(2\Yc-T)}$. By Fourier inversion the part of the double sum has a density with respect to $\Yc$ of at most $\frac2\pi\int_0^\infty|\psi(w)|\,dw$. A pair $1\le i<j$ contributes at most $\frac2{180}w^2v_i^2v_j^2$ times the product of $|\sinc(wv_l)|$ over $l\ne i,j$, by~\eqref{X:eq:chipair}. The sum of the squares of these $v_l$ is at least $\frac46$. A pair with $i=0$ contributes at most $\frac2{180}|T|\,|v_j|\,w^2v_j^2$ times a product over $l\ne j$, and there the sum of the squares is at least $\frac56$. We have $\sum v_j^2=1$ and $\sum|v_j|^3\le A$. For $w\le3.5\sqrt6$ use $|\sinc(wv_l)|\le e^{-w^2v_l^2/6}$, and for larger $w$ use the last claim of Lemma~\ref{X:lem:sinc} with $\mathsf p=6$. So
\[
 |\psi(w)|\le\frac{w^2}{180}\bigl[B_4(w)+2|T|A\,B_5(w)\bigr],\quad
 B_j(w)=\begin{cases}e^{-jw^2/36}&(w\le3.5\sqrt6),\\\min\bigl(e^{-1.52j},(w/\sqrt6)^{-j}\bigr)&(w>3.5\sqrt6).\end{cases}
\]
Let $M_j=\frac1{90\pi}\int_0^\infty w^2B_j(w)\,dw$. Extend the normal part to $(0,\infty)$, use the constant $e^{-1.52j}$ on $(0,4.6\sqrt6)$ and the power beyond. This gives
\[
 90\pi M_j\le\frac32\sqrt{6\pi}\Bigl(\frac6j\Bigr)^{3/2}+6\sqrt6\Bigl(\frac{4.6^3e^{-1.52j}}3+\frac{4.6^{3-j}}{j-3}\Bigr).
\]
So $\frac{1.382}{12}+M_4<0.173$ and $\frac2{\sqrt6}M_5<0.027\ck$. The difference is at most
\[
 0.173+0.027\,|T|+\frac{1.382}{12}T^2\le0.193+0.150\,T^2 ,
\]
because $0.027^2<4\cdot0.020\,(0.150-\frac{1.382}{12})\ck$.

\step{Proof of~\eqref{X:eq:hingeA}} This holds for all $m\ge4$ and all $d>0$. Let $+A$ be the given member. We follow Case~2 of the proof of Proposition~\ref{W3:hinge} and use its notation. There the condition that $A$ is the largest member and the condition on $m$ were used only at the end, for the numerical bounds, and the scale was $d=1$. The step from $Y'$ to $\Yc$ costs at most
\[
 \frac{n(d_0^2+T_0^2)}{24mA}=\frac{n(d^2+T^2)}{24mA}-\frac{nT}{12m} .
\]
In the step from $Y$ to $Y'$ the deterministic part costs at most
\[
 \frac{mT-A}{m-1}\cdot\frac{p(1-p)}2+\frac{mA-T}{m-1}\cdot\frac{\tau(1-\tau)}{2m}\le\frac{mT^+}{8(m-1)}+\frac A{8(m-1)}+\frac{|T|}{8m(m-1)} .
\]
The remaining part is the mean of $-\zeta_r\one[V>p]$. Here $r=\lceil mV\rceil$, so $j\ge r$ means $V\le\frac jm$, and $\zeta_r=\sum_j\overline z_j(\one[V\le\frac jm]-\frac jm)$. The number $p$ depends only on the order of the $z_j$. For $0\le p,w\le1$
\[
 -\int_p^1\bigl(\one[V\le w]-w\bigr)dV=\min(p,w)-pw=\chi(p-w)-\chi(w)+\tfrac12p(1-p) .
\]
The last equality is checked for $w\le p$ and for $w\ge p$. Multiply by $\overline z_j$ with $w=\frac jm$ and add. Since $\sum_j\overline z_j=0$, the last term contributes $0$. The term $\chi(\frac jm)$ contributes $0$ in the mean, because $\EE\overline z_j=0$. In the first term insert the Fourier series of $\chi$. For every $l\ne0$, and although $p$ depends on the order,
\[
 \EE\Bigl|\sum_j\overline z_je^{-2\pi ilj/m}\Bigr|\le\Bigl(\EE\Bigl|\sum_j\overline z_je^{-2\pi ilj/m}\Bigr|^2\Bigr)^{1/2}\le d_1\sqrt{\frac{m-1}{m-2}} .
\]
For the last step apply~\eqref{eq:permvar} to the real and to the imaginary part: the $m-1$ coefficients have the absolute value $1$. Since $\sum_{l\ne0}(2\pi l)^{-2}=\chi(0)=\frac1{12}$, the remaining part costs at most $\frac{d_1}{12}\sqrt{\frac{m-1}{m-2}}$. The sum is~\eqref{X:eq:hingeA}.

\step{Large numbers: $A>1/\sqrt6$} We may assume that $+A$ is a member of largest absolute value, and if $v_jT\ge0$ for such a member $v_j$, then we choose it, and $T\ge0$. We have $d_1^2\le1-A^2\le\frac56$. Let
\[
 M=\frac{79\sqrt6}{24\cdot78},\qquad C=M+\frac1{12}\sqrt{\frac{5\cdot77}{6\cdot76}}+\frac1{8\cdot77} .
\]
For $m\ge78$ the bound~\eqref{X:eq:hingeA} is at most $C+MT^2+c_1|T|$, where
\[
 c_1=\frac1{8\cdot78\cdot77}+\begin{cases}\frac{79}{12\cdot78}&(T<0),\\[2pt]\frac{78}{8\cdot77}-\frac1{12}&(T\ge0).\end{cases}
\]
Here $C<0.182$, $M<0.104$, and $c_1<0.085$ or $c_1<0.044$, respectively\ck. So $C+MT^2+c_1|T|\le0.218+0.155\,T^2$, and for $T\ge0$ it is at most $0.193+0.150\,T^2$, because
\[
 c_1^2<4(0.218-C)(0.155-M),\qquad c_1^2<4(0.193-C)(0.150-M)\ck,
\]
respectively. (These comparisons are in \texttt{check\_hinge9.py}.)

\step{Proof of~\eqref{X:eq:ramp}} This is the proof of~\eqref{W3:eq:D3}, with $0.218$ and $0.155$ in place of $0.35$ and $0.22$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{X:lem:insert}]
We follow the proof of Proposition~\ref{W3:interval}(b) and use its notation. Fix the order of the $z_j$. The numbers $\Upsilon_1\le\dots\le\Upsilon_m$ are the possible values of $nY$, the interval $[\Upsilon_1,\Upsilon_m]$ has length $mA-T\ge0$, and $\Upsilon_{r+1}-\Upsilon_r=A-z_r$. Let $N$ be the number of $r$ with $\Upsilon_r\in nJ_T$, and let $O$ be the length of $[\Upsilon_1,\Upsilon_m]\cap nJ_T$. If $N\ge1$, then
\begin{equation}\label{X:eq:steps}
 (N-1)A\le O+\sum_{j\in I}z_j
\end{equation}
for a segment $I$ of the order with $N-1$ members. The mean of the $z_j$ is $\frac{T_0}{m-1}$. So the last sum is at most $R+(T-A)^+$, where $R$ is the range of the centred partial sums.

\emph{Comparison of overlaps.} Two intervals with the lengths $s_1$, $s_2$ and the distance $w$ of their centres have an overlap of length $\max(0,\min(s_1,s_2,\frac{s_1+s_2}2-w))$. Replace the lengths $mA-T$ and $(m+1)|T|$ by $mA$ and $m|T|$ and keep the centres. Let $O'$ be the new overlap. If $T\ge0$, the sum of the lengths does not change, the first length does not decrease and the second one decreases by $T$. If $T<0$, both lengths decrease by $|T|$. So $O\le O'+|T|$ in all cases. If $T>A$, then $O\le O'$. Indeed the smaller one of the old lengths is $mA-T$, and the smaller one of the new lengths is $mA$.

So for $T\le A$ and for $T>A$
\begin{equation}\label{X:eq:count}
 (N-1)A\le O'+|T|+R .
\end{equation}
This also holds for $N=0$. As in the proof of Proposition~\ref{W3:interval} we have $O'=m\,o(Y_0-\frac12T_0)$, where $o$ is a sum of four hinge functions with the coefficients $1,-1,-1,1$. Only the two hinge functions with a negative sign can cost something if $Y_0$ is replaced by $\Yc_0$. So
\[
 \EE O'\le m\,\EE\,o(\Yc_0-\tfrac12T_0)+2h_z=mA\,\PP(\Yc\in J_T)+2h_z .
\]
Take the mean of~\eqref{X:eq:count} and use $\EE N=m\,\PP(Y\in J_T)$ and $\EE R\le c\,d_0$. This is~\eqref{X:eq:insert}.

Let $T\le A$, and let $-b<0$ be a member of $z$. If we leave it out of the sum in~\eqref{X:eq:steps}, the sum does not become smaller. What remains is the sum over a segment of the order of the $m-2$ other members, whose sum is $T_0+b$. So it is at most $R'+(T_0+b)^+$, where $R'$ is the range of the centred partial sums of these members. Their centred norm is at most $\sqrt{d_0^2-b^2}$. The rest of the proof does not change.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{X:prop:rowins}]
Let $m=n-1\ge196$. By Lemma~\ref{X:lem:range} we may use $c=c'=c_m$ in Lemma~\ref{X:lem:insert}. At the end we divide by $m$. Since $N\le\sqrt m$ and $N\ge14$, we have $\frac1m\le\frac1{N^2}$, $\frac{c_m}m\le\frac{c_N}{N^2}$, and
\begin{equation}\label{X:eq:Nstep}
 \frac1m\Bigl(1+\frac{c_mw+w'}t\Bigr)\le\frac1{\sqrt m}\cdot\frac1N\Bigl(1+\frac{c_Nw+w'}t\Bigr)\qquad(w,w'\ge0).
\end{equation}

(a) The row contains $jD$, and $j$ is its largest member. Orient the signs so that it is $+j$. Then $T_0=\pm y$, $d_0=r$ and $T_0^2/d_0=rx^2$. By~\eqref{X:eq:hinge} $2h_z=0.436\,r+0.31\,rx^2$. So~\eqref{X:eq:insert} gives $m\Delta_i\le1+\frac1j(z+c_mr+0.436\,r+0.31\,rx^2)$. This is valid also for $T>j$. This proves~\eqref{X:eq:Elead}. The row of $t$ is the list $C$ with norm $1$. So~\eqref{X:eq:Eramp} is~\eqref{X:eq:ramp} with $2\sqrt2<2\cdot1.41422$ and $n>N^2$.

(b) Let $i\in D$, $d=a_i\le\beta$ and $|T|<d$ with $T=T_i$. Orient the signs so that $\eps_t=+1$. The largest member is $A=t$, the others are $z=C\setminus i$ with signs, $d_0^2=1-d^2$ and $T_0=T-t<0$.

\emph{The range.} For the shift $u$ the list $z$ contains $-b$. By the last part of Lemma~\ref{X:lem:insert} the range costs at most $c_m\sqrt{d_0^2-b^2}+(T_0+b)^+\le c_mr+d$, since $d_0^2-b^2=r^2-d^2$ and $T_0+b=T-u<d$. For the shift $v$ it costs at most $c_md_0\le c_m$. Together with the term $|T|\le d$ we have the cost $c_mr+2d$ for $u$ and $c_m+d$ for $v$.

\emph{The hinge functions, first bound.} For the shift $u$ a member of largest absolute value of $z$ is $-b$, and $-b\,T_0>0$. So we may use the smaller numbers: $2h_z\le0.386\,d_0+0.30\,T_0^2/d_0$. For the shift $v$ use $2h_z\le0.436\,d_0+0.31\,T_0^2/d_0$. We have $d_0\le1$, $|T_0|\le t+d$ and
\[
 \frac{(t+d)^2}{d_0}=(t+d)^2\Bigl(1+\frac{d^2}{d_0(1+d_0)}\Bigr)\le t^2+d\Bigl(2t+\beta+\frac{(t+\beta)^2\beta}{d_*(1+d_*)}\Bigr),
\]
since $d\le\beta$ and $d_0\ge d_*$. With~\eqref{X:eq:Nstep} this gives~\eqref{X:eq:weakins} with~\eqref{X:eq:P1}.

\emph{The hinge functions, second bound.} The list $z$ has $m-1$ members, and one of them is $\pm b$. Use~\eqref{X:eq:hingeA} for this list, with $m-1$ in place of $m$, $m$ in place of $n$ and $b$ in place of $A$. If $b$ is oriented positively, the sum of the list is $T'=t-T>0$ for the shift $u$ and $T'=T-t<0$ for the shift $v$. The centred norm of the $m-2$ members other than $b$ is at most $r$. So $2h_z$ is at most
\[
 \frac{m(d_0^2+T'^2)}{12(m-1)b}+\frac r6\sqrt{\frac{m-2}{m-3}}+\frac b{4(m-2)}+\begin{cases}
 \Bigl(\frac{m-1}{4(m-2)}-\frac m{6(m-1)}+\frac1{4(m-1)(m-2)}\Bigr)|T'|&(\text{shift }u),\\[3pt]
 \Bigl(\frac m{6(m-1)}+\frac1{4(m-1)(m-2)}\Bigr)|T'|&(\text{shift }v).\end{cases}
\]
For $m\ge196$ the coefficients are at most $\frac{0.084}b$, $0.168$, $0.002$ for the third term, $0.085$ and $0.169\ck$. (In the first bracket $\frac m{6(m-1)}>\frac16$, and all other terms decrease in $m$.) Moreover $d_0^2+T'^2\le1-d^2+(t+d)^2=1+t^2+2td$ and $|T'|\le t+d$. So
\[
 2h_z\le P_u+d\Bigl(0.085+0.168\,\frac tb\Bigr)\quad(\text{shift }u),\qquad2h_z\le P_v+d\Bigl(0.169+0.168\,\frac tb\Bigr)\quad(\text{shift }v)
\]
with the numbers $P_u,P_v$ of~\eqref{X:eq:P2}. Add the costs of the range and use~\eqref{X:eq:Nstep}.
\end{proof}

\section{Outer shapes}\label{X:sec:outer}

\begin{lemma}[A count without the uniform variables]\label{X:lem:count}
Let $m=n-1\ge2$, let $+A$ with $A>0$ be a member of largest absolute value of the list in~\eqref{eq:XY}, let $z_1,\dots,z_{m-1}$ be the others with norm $d_0$ and sum $T_0=T-A$, and let $T\le A$. Then
\begin{equation}\label{X:eq:S2}
 m\,\PP(Y\in J_T)\le1+\frac{n|T|+\frac{11}7d_0}A .
\end{equation}
If $z_j=-b<0$ for some $j$ and $d_2$ is the norm of the $m-2$ other members of $z$, then $\frac{11}7d_0$ may be replaced by $(T_0+b)^++\frac{11}7d_2$. For $|T|\le A$ we get $\PP(Y\in J_T)\le\frac{|T|}A+\frac1m\bigl(2+\frac{11d_0}{7A}\bigr)$.
\end{lemma}

\begin{proof}
Use~\eqref{X:eq:steps}, where $O$ is at most the length $n|T|$ of $nJ_T$. The sum over the segment is at most the range $R$ of the centred partial sums, because the mean of the $z_j$ is at most $0$. So $(N-1)A\le n|T|+R$, also for $N=0$. By Lemma~\ref{X:lem:range} $\EE R\le\frac{11}7d_0$. This is~\eqref{X:eq:S2}. For the second claim leave out $-b$ as in the proof of Lemma~\ref{X:lem:insert}. The last claim follows from $\frac{n|T|}{mA}\le\frac{|T|}A+\frac1m$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{X:prop:outer}\textup{(a)}]
In this proof the scale is $b=1$. Let $a>1$ be the largest member of $B$. So $\norm D=s$. Let $u=a-1$, $v=a+1$, $y=|S_D|$ and $m=n-1\ge256$. Let $c=\frac{11}7$.

\emph{The rows of $a$ and $b$.} In the row of $a$ the rest is $bD$, in the row of $b$ it is $aD$. If the row is pivotal and $z$ is the absolute value of the sum, Lemma~\ref{X:lem:count} with $A=j\in\{b,a\}$ and $d_0=s$ gives the probability at most $\min(1,\frac zj)+\frac1m(2+cs)$ for the age test. (For $z\ge j$ this is trivial.) By Lemma~\ref{lem:toptwo} the pivotal probabilities of the two rows add up to at most $1$. So the terms $\frac1m(2+cs)$ contribute at most $\frac1m(2+cs)$.

\emph{The rows in $D$.} Let $i\in D$ with $|T_i|<a_i$, and orient $a$ positively. For the shift $u$ we have $T_0+b=T_i-u<a_i$, and Lemma~\ref{X:lem:count} gives, with $d_2\le s$, the probability at most $\frac{a_i}a+\frac1m(1+2a_i+cs)$. For the shift $v$ it gives at most $\frac{a_i}a+\frac1m(1+a_i+c\sqrt{1+s^2})$. We used $a\ge1$. Each shift has probability $\frac12$. By Lemma~\ref{X:lem:weak} the terms $\frac{a_i}a$ add up to $\frac1{2a}\EE[y;y>u]+\frac1{2a}\EE[y;y>v]$, and $\sum_{i\in D}a_iI_i^j\le\EE y\le s$. Moreover $\sum_{i\in D}I_i^u\le\EE|\Sigma|$ with the sum $\Sigma$ of $m-1\ge255$ fair signs. By the last lines of the proof of Lemma~\ref{lem:sumI} this is at most $\sqrt{m-1}\bigl(\frac{2(m-1)}{\pi(m-2)}\bigr)^{1/2}\le0.802\sqrt m\ck$. For the shift $v\ge2$ the Cauchy--Schwarz inequality and Lemma~\ref{WE:lem:shift} give
\[
 \sum_{i\in D}I_i^v\le\sqrt m\cdot2\exp\Bigl(-\frac{v^2}{4s^2}\Bigr)\le2\sqrt m\,e^{-1/s^2} .
\]

\emph{The sum.} The main terms of all rows are at most the mean of the function that we get from $R(y)$ in~\eqref{eq:H} if $G_{bD}(z)$, $G_{aD}(z)$ and $\kappa$ are replaced by $\min(1,z)$, $\min(1,\frac za)$ and $\frac1{2a}$. The proof of~\eqref{W3:eq:Rone} uses only these three bounds. So this function is at most $1-\frac y2+2(y-1)^+$. By~\eqref{eq:signmoments} and~\eqref{eq:plus} $\EE y\ge\frac s{\sqrt2}$ and $2\EE(y-1)^+\le\frac{27}{128}\cdot3s^4\le0.633\,s^4\ck$. Since $\sqrt{1+s^2}\le1.13$ for $s\le0.52$,
\begin{equation}\label{X:eq:twolead}
 \Theta(B)-1\le-0.3535\,s+0.633\,s^4+\frac{2+(c+1.5)s}m+\frac{0.401\,(1+cs)+(1+1.13\,c)\,e^{-1/s^2}}{\sqrt m} .
\end{equation}
The right side decreases in $m$. For $m=256$ it is a convex function of $s$ on $[\frac18,0.52]$. Indeed $e^{-1/s^2}$ is convex for $3s^2\le2$. At both ends it is negative\ck.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{X:prop:outer}\textup{(b)}]
The scale is $\norm C=1$. Let $m=n-1\ge1024$. In the row of $t$ the probability of the age test is $1-\rho^{\mathrm d}(C)$ in the notation of~\eqref{WE:eq:rhod}. By~\eqref{WE:eq:loss} and Proposition~\ref{WE:rho}, whose hypothesis is $s\ge\frac12$, this is at most $0.8+\frac1{\sqrt n}$.

Let $i\in C$ with $|T_i|<a_i$. The largest member of the row is $t$, and $a_i\le t$. By Lemma~\ref{X:lem:count} with $A=t$ and $d_0\le1$ the probability of the age test is at most $\frac nm\cdot\frac{a_i}t+\frac1m(1+\frac{11}{7t})$. Let $I_i$ be the pivotal probability. By Lemma~\ref{lem:signs} $I_i=\EE\eps_i\sgn S_B$, and the mean of $\sgn S_B$ over $\eps_t$ is $\sgn(S_C)\one[|S_C|>t]$. So by~\eqref{eq:signmoments}
\[
 \sum_{i\in C}I_i\le\sqrt m\,\PP(|S_C|>t)^{1/2}\le\frac{\sqrt m}t,\qquad\sum_{i\in C}a_iI_i=\EE\bigl[|S_C|;|S_C|>t\bigr]\le\frac{\EE S_C^4}{t^3}\le\frac3{t^3} .
\]
Together
\[
 \Theta(B)\le0.8+\frac1{\sqrt n}+\frac{1+\frac{11}{7t}}{t\sqrt m}+\frac{3(1+\frac1m)}{t^4} .
\]
The right side decreases in $t$ and in $m$. For $m=1024$ and $t=2.15$ it is less than $1\ck$. (The program \texttt{starouter.py} uses $\frac1{\sqrt m}$ in place of $\frac1{\sqrt n}$.)
\end{proof}

\section{Two bounds for \texorpdfstring{$L/q$}{L/q}}\label{X:sec:ratios}

Here $\norm C=1$, $x=|S_C|$, and $\nu=t/\norm B$ is the largest member of the list $B/\norm B$ of norm $1$. By~\eqref{eq:Lcond} $L(B)=\EE\,G_B((x-t)^+)$.

\begin{proof}[Proof of Lemma~\ref{X:lem:ratio}]
\emph{Let $t\le0.4$.} By Lemma~\ref{lem:rho} $\rho(B)\le\frac12$, and by Lemma~\ref{X:lem:clip} $q(B)\ge1-0.70711\cdot0.4$. Since $(1-0.302)(1-0.70711\cdot0.4)>\frac12\ck$, we get $L(B)=q(B)-\rho(B)>0.302\,q(B)$. (The two sides of the comparison are $0.50057$ and $0.5$.)

\emph{Let $0.4\le t\le0.52$.} For $w\ge0$ Lemma~\ref{W3:lem:tail} gives $G_{B/\norm B}(w)=1-2\PP(Z_{B/\norm B}>w)\ge1-2\overline p(w)$. If $\nu\le\frac25$, then Proposition~\ref{prop:normal} for the interval $(-w,w)$ gives $G_{B/\norm B}(w)\ge\mathcal N(w)-0.09\,\nu^2$. Let $\ell_-(x)$ be the larger one of these bounds at $w=(x-t)^+/\norm B$, or the first one if $\nu>\frac25$. Then $L(B)\ge\EE\ell_-(x)$ and $q(B)\le\overline q(t)=1-\frac t2$. So it suffices that
\[
 \EE\Phi(x)\le0,\qquad\Phi(x)=0.302\,\overline q(t)-\ell_-(x) .
\]
The program \texttt{ratio16.cpp} compares $\Phi$ with one function $\Psi$ of the form~\eqref{W3:eq:majorant} with $\kappa_0=0$ for the list $E=C$. All members of $C$ are at most $t$, and the program computes the numbers $b_i$ with $\beta=0.52$. The coefficients are in the ranges~\eqref{W3:eq:ranges}. The program proves $\Phi\le\Psi$ for all $t\in[0.4,0.52]$ and $x\in[0,20]$ by bisection of boxes, as described in Section~\ref{sec:programs}, with~\eqref{W3:eq:chord}. It uses $485$ boxes. For $x\ge20$ we have $\Phi(x)\le0.302$ and $\Psi(x)>2+x$ by~\eqref{W3:eq:psilarge}. So $\EE\Phi(x)\le\EE\Psi(x)\le0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{X:lem:start}]
\emph{Let $t\ge1$.} By~\eqref{eq:Lup} and~\eqref{eq:qdown}, with their $r=\frac1t$, we have $t\,L(B)\le\frac1{4t}\le\frac14$ and $t\,q(B)\ge0.46-\frac9{256t^3}\ge0.46-\frac9{256}$. Since $\frac14<0.70\,(0.46-\frac9{256})\ck$, the claim follows.

\emph{Let $t\le1$.} We need an upper bound for $G_B$. Let $h_-$, $h_+$ be the bounds of~\eqref{eq:K} for lists of norm $1$, that is,
\[
 h_-(z)=\max\Bigl(0.46-z,\ \frac{((0.707-z)^+)^2}{1.414}\Bigr),\qquad h_+(z)=\min\Bigl(\frac12,\ \frac12-z+\frac{z^2}{1.414},\ \frac1{12z},\ \frac9{256z^3}\Bigr).
\]
Let $\kappa_t=1.382$ if $2t^2\le1$ and $\kappa_t=1.41422$ otherwise. As in~\eqref{WE:eq:Ubound}, by~\eqref{eq:L1} with $c=t$ and with $C$ in place of $D$,
\[
 G_B(z)\le\min\Bigl(1,\ \frac{\kappa_tz}{\norm B},\ \min\Bigl(1,\frac zt\Bigr)-\frac{(h_-(|t-z|)-h_+(t+z))^+}{2t}\Bigr),
\]
and $G_B(z)\le\mathcal N(\frac z{\norm B})+0.09\,\nu^2$ if $\nu\le\frac25$, by Proposition~\ref{prop:normal}. Let $\ell_+(x)$ be the least of these bounds at $z=(x-t)^+$. For $q(B)$ we use
\[
 q(B)\ge q_-(t)=\max\Bigl(1-\kappa t,\ \frac{0.46-h_+(t)}t\Bigr),
\]
where $\kappa=0.691$ if $3t^2\le1$, and $\kappa=0.70711$ otherwise. Indeed $1-q(B)=\EE(1-|Z_C|/t)^+$, and the density of $|Z_C|$ is at most $2\kappa$, by Lemma~\ref{W3:lem:169} or by Lemma~\ref{lem:ball}. The second bound is that of Lemma~\ref{X:lem:clip}. So it suffices that $\EE\Phi(x)\le0$ for $\Phi(x)=\ell_+(x)-0.70\,q_-(t)$.

The program \texttt{path5check.cpp} reads the file \texttt{path5\_data.txt}. The first tree in this file divides the interval $[0,1]$ for $t$ into $15$ intervals and gives a function $\Psi$ of the form~\eqref{W3:eq:majorant} with $\kappa_0=0$ for each of them, with coefficients in the ranges~\eqref{W3:eq:ranges}. The program proves $\Phi\le\Psi$ for $0\le x\le20$ in the same way, with $30\,063$ boxes. The third term in the bound for $G_B$ is used only for $t\ge0.1$. For $x\ge20$ use $\Phi(x)\le1$ and~\eqref{W3:eq:psilarge}. The other $15$ trees of the file belong to other statements.
\end{proof}

\section{Fourier analysis in one row}\label{X:sec:fourier}

This section and the next two prove Proposition~\ref{X:prop:fourier}. Let $197\le n\le2048$, $m=n-1$, $\alpha\in\{0.50,0.55,0.577\}$, and let $v_1,\dots,v_m$ be real with $\sum v_i^2=1$, $|v_i|\le\alpha$ and $|T|\le\alpha$. Note that $3\alpha^2<1\ck$. For $T=0$ the interval $J_T$ is empty and $\Delta=0$. So let $T\ne0$. Put
\begin{equation}\label{X:eq:XX}
 \mathsf X=2\Yc-T=\sum_iv_i(2V_i-1),\qquad\mathsf Y=2Y-T=\sum_iv_i\Bigl(\frac{2r_i}n-1\Bigr).
\end{equation}
Then $\Yc\in J_T$ means $|\mathsf X|<|T|$, and $Y\in J_T$ means $|\mathsf Y|<|T|$. Both laws are symmetric (replace $V_i$ by $1-V_i$). So the characteristic functions $\phi_{\mathsf X}(\omega)=\prod_i\sinc(\omega v_i)$ and $\phi_{\mathsf Y}$ are real and even.

\subsection*{A majorant for an interval}

For $0<\xi<1$ let $\mathcal R(\xi)=\pi\xi(1-\xi)\cot(\pi\xi)+\xi$, and for $0<z<Z$ let
\begin{equation}\label{X:eq:WZ}
 \mathcal W_Z(z)=\mathcal R\Bigl(\frac zZ\Bigr)\frac{\sin(nz|T|)}z+\frac\pi Z\Bigl(1-\frac zZ\Bigr)\cos(nz|T|) .
\end{equation}

\begin{lemma}\label{X:lem:inversion}
Let $Z>0$, and let $\mathfrak d$ be a bounded measurable function on $(0,Z)$ with $\mathfrak d(z)\ge|\phi_{\mathsf Y}(nz)-\phi_{\mathsf X}(nz)|$ for almost all $z$. Then
\begin{equation}\label{X:eq:inversion}
 \Delta\le\frac{1.382\,\pi}{nZ}+\frac2\pi\int_0^Z\mathfrak d(z)\,|\mathcal W_Z(z)|\,dz .
\end{equation}
At points $z$ with $\mathcal W_Z(z)\ge0$ it is enough that $\mathfrak d(z)\ge(\phi_{\mathsf Y}-\phi_{\mathsf X})(nz)$. If $Z\ge2.5$, $z\le\frac5{64}$ and $nz\alpha\le3$, then $\mathcal W_Z(z)\ge0$.
\end{lemma}

\begin{proof}
\emph{The majorant.} This is a construction of Beurling and Selberg. We give the details. Let $k(x)=\sinc(\pi x)^2$ and
\[
 H(x)=\sum_{j\ge1}\bigl(k(x-j)-k(x+j)\bigr)+2x\,k(x).
\]
The Fourier transform of $k$ is the triangle $(1-|\xi|)^+$ (with the kernel $e^{-2\pi i\xi x}$). It vanishes at all integers $\xi\ne0$. So $\sum_{j\in\mathbb Z}k(x-j)=1$, since the left side is a continuous function of period $1$ with these Fourier coefficients. For $x>0$, not an integer, $k(x+j)=k(x)\,x^2(x+j)^{-2}$. So
\[
 1-H(x)=k(x)\Bigl(1-2x+2x^2\sum_{j\ge1}\frac1{(x+j)^2}\Bigr),\qquad\frac1x-\frac1{x^2}\le\frac1{x+1}\le\sum_{j\ge1}\frac1{(x+j)^2}\le\frac1x .
\]
Hence $|1-H(x)|\le k(x)$, and by continuity this holds for all $x>0$. $H$ is odd. So $|\sgn x-H(x)|\le k(x)$ for all $x$. ($H(0)=0$ and $k(0)=1$.) Let $\Omega>0$, $b=\frac\Omega{2\pi}$ and
\[
 \mathcal G(x)=\tfrac12\sum_\pm(H+k)\bigl(b(|T|\pm x)\bigr).
\]
Since $H+k\ge\sgn$ and $(H+k)(0)=1$, we have $\mathcal G\ge0$, and $\mathcal G\ge1$ on $[-|T|,|T|]$. The function $H-\sgn$ is odd and integrable. So $\int(\mathcal G-\one_{[-|T|,|T|]})=\frac1b\int k=\frac{2\pi}\Omega$.

\emph{Its Fourier transform.} The partial sums of the series for $H$ are bounded, because $\sum_jk(x-j)=1$. So $H$ is a tempered distribution, and its transform is computed term by term. It vanishes for $|\xi|>1$. On $0<\xi<1$ the shifts give the factor $\sum_{j\ge1}(e^{-2\pi ij\xi}-e^{2\pi ij\xi})$. Here the series is taken in the sense of distributions, and its value is the limit of $\sum_j\lambda^j(\cdots)$ for $\lambda\to1$, that is, $-i\cot\pi\xi$. The term $2xk(x)$ has the transform $\frac i\pi\frac d{d\xi}(1-\xi)=-\frac i\pi$. So $\widehat H(\xi)=-i\bigl[(1-\xi)\cot\pi\xi+\frac1\pi\bigr]=-\frac{i\mathcal R(\xi)}{\pi\xi}$ on $(0,1)$. The function $\mathcal G$ is integrable, so its transform is continuous. It vanishes for $|\omega|\ge\Omega$, and for $0<\omega<\Omega$, with $\xi=\omega/\Omega$,
\begin{equation}\label{X:eq:N6}
 \tfrac12\int\mathcal G(x)e^{-i\omega x}dx=\mathcal R(\xi)\frac{\sin(\omega|T|)}\omega+\frac\pi\Omega(1-\xi)\cos(\omega|T|).
\end{equation}

\emph{The bound.} We have $\PP(|\mathsf Y|<|T|)\le\EE\mathcal G(\mathsf Y)$. By Lemma~\ref{W3:lem:169} $\mathsf X$ has a density of at most $0.691$. So $\EE\mathcal G(\mathsf X)\le\PP(|\mathsf X|<|T|)+0.691\cdot\frac{2\pi}\Omega$. By Fourier inversion for $\mathcal G$, whose transform is continuous with compact support, $\EE\mathcal G(\mathsf Y)-\EE\mathcal G(\mathsf X)$ is $\frac1\pi$ times the integral over $(0,\Omega)$ of the transform times $\phi_{\mathsf Y}-\phi_{\mathsf X}$. Put $\Omega=nZ$ and $\omega=nz$. Then~\eqref{X:eq:N6} is $\frac1n\mathcal W_Z(z)$, and $d\omega=n\,dz$. This gives~\eqref{X:eq:inversion} and the remark after it.

\emph{The sign.} Let $\xi=\frac zZ\le\frac1{32}$ and $\theta=nz|T|\le3$. By~\eqref{X:eq:Rlow} below $\mathcal R(\xi)\ge1-2\xi\ge\frac{15}{16}$. For $\theta\le\frac\pi2$ both terms of $\mathcal W_Z$ are at least $0$. For $\frac\pi2\le\theta\le3$ we have $z\mathcal W_Z(z)\ge\frac{15}{16}\sin3-\frac\pi{32}>0\ck$.
\end{proof}

\begin{lemma}[computer-assisted]\label{X:lem:R}
For $0<\xi\le\frac12$
\begin{equation}\label{X:eq:Rlow}
 1-2\xi(1-\xi)\le\mathcal R(\xi)\le1-\tfrac13\pi^2\xi^2(1-\xi).
\end{equation}
For $0<\xi<1$ we have $\mathcal R(\xi)+\mathcal R(1-\xi)=1$, $0\le\mathcal R\le1$ and
\begin{equation}\label{X:eq:N7}
 \sqrt{\mathcal R(\xi)^2+\pi^2\xi^2(1-\xi)^2}\le1.04,\qquad\text{and}\quad\le3.728\,\xi(1-\xi)\ \text{ for }\xi\ge\tfrac12 .
\end{equation}
\end{lemma}

\begin{proof}
The reflection formula is clear. Let $x=\pi\xi\le\frac\pi2$. Then $x\cot x\ge\cos x\ge1-\frac{2x}\pi$, because $\cos$ is concave there. By~\eqref{eq:sincgauss} $\cot x-\frac1x=(\log\sinc x)'=-\sum_j\frac{2x}{j^2\pi^2-x^2}\le-\frac x3$. So $1-2\xi\le x\cot x\le1-\frac{\pi^2\xi^2}3$. This gives~\eqref{X:eq:Rlow}, and with the reflection $0\le\mathcal R\le1$. For $\xi\le\frac12$ the program (function \texttt{scalars} in \texttt{check\_fl7.py}) checks the first bound of~\eqref{X:eq:N7} on $500$ intervals of length $0.001$ with the upper bound in~\eqref{X:eq:Rlow}\ck. For $\xi\ge\frac12$ we have $\mathcal R(\xi)=1-\mathcal R(1-\xi)\le2\xi(1-\xi)$, and $\sqrt{4+\pi^2}<3.728\ck$. Since $\xi(1-\xi)\le\frac14$, this also gives the first bound.
\end{proof}

By the Cauchy--Schwarz inequality for the sine and the cosine in~\eqref{X:eq:WZ}, and by $0\le\mathcal R\le1$,
\begin{equation}\label{X:eq:P5}
 |\mathcal W_Z(z)|\le\min\Bigl(\frac{|\sin(nz|T|)|}z+\frac\pi Z,\ \frac{1.04}z\Bigr),\qquad|\mathcal W_Z(z)|\le\frac{3.728}Z\Bigl(1-\frac zZ\Bigr)\quad(z\ge\tfrac12Z).
\end{equation}

\subsection*{Three bounds for the difference of the characteristic functions}

Let $\omega\ge0$, $Q=1+T^2$, $Q_+=1+\alpha^2$ and $\mathsf D=\mathsf X-\mathsf Y$. By Lemma~\ref{lem:coupling} $\EE(\mathsf D\mid r)=0$ and $\EE\mathsf D^2=\frac Q{3n}$, where $r$ stands for all ranks. So
\begin{equation}\label{X:eq:quad}
 |\phi_{\mathsf Y}(\omega)-\phi_{\mathsf X}(\omega)|=\bigl|\EE e^{i\omega\mathsf Y}\bigl(e^{i\omega\mathsf D}-1-i\omega\mathsf D\bigr)\bigr|\le\frac{\omega^2}2\EE\mathsf D^2\le\frac{Q_+\omega^2}{6n} .
\end{equation}
This is the first bound. For the others we use the variable $\mathcal K$ of~\eqref{X:eq:Kchi} with $d=1$. We write $\widehat{\mathcal K}(\omega)=\EE\,\mathcal Ke^{i\omega\mathsf X}$, and $v_0=-T$, $V_0=0$ as there, and $\Sigma_k=\sum_{i=0}^mv_i^k$. So $\Sigma_1=0$ and $\Sigma_2=Q$.

\begin{lemma}\label{X:lem:spacing}
For $n\ge80$ we have $\EE|\EE(\mathsf D^3\mid r)|\le0.565\,Q^{3/2}n^{-2}$ and $\EE\mathsf D^4\le0.47\,Q^2n^{-2}$. Moreover $\EE\mathcal K^2\le\frac7{720}Q^2$.
\end{lemma}

\begin{proof}
In~\eqref{X:eq:Kchi} the terms $\chi(V_i-V_j)$ for different pairs $i<j$ are uncorrelated and have mean $0$ and second moment $\frac1{720}$. Indeed one of the labels different from $0$ occurs in only one of two different pairs, and $\int_0^1\chi=0$. So
\begin{equation}\label{X:eq:N3}
 \EE\Bigl(\mathcal K-\frac Q{12}\Bigr)^2=\frac{Q^2-\Sigma_4}{360},\qquad\EE\mathcal K^2=\frac{Q^2}{144}+\frac{Q^2-\Sigma_4}{360}\le\frac{7Q^2}{720} .
\end{equation}

Fix the ranks. The $n$ spacings $s_1,\dots,s_n$ of the points $V_i$ in $[0,1]$, with the two outer ones, are uniformly distributed on the simplex $\sum s_j=1$. Let $a_j=2\sum_{r_i\ge j}v_i$ and $c_j=a_j-\frac1n\sum_la_l$. Since $V_i=\sum_{j\le r_i}s_j$, we have $\mathsf X=\sum a_js_j-T$, $\mathsf Y=\frac1n\sum a_j-T$ and $\mathsf D=\sum c_js_j$. Let $p_l=\sum_jc_j^l$ and $(n)_l=n(n+1)\cdots(n+l-1)$. A monomial $\prod s_j^{d_j}$ of degree $l$ has the mean $\prod d_j!/(n)_l$. So $\EE(\mathsf D^l\mid r)$ is $l!/(n)_l$ times the coefficient of $z^l$ in $\prod_j(1-c_jz)^{-1}=\exp(\sum_{i\ge2}p_iz^i/i)$. Hence
\[
 \EE(\mathsf D^2\mid r)=\frac{p_2}{(n)_2},\qquad\EE(\mathsf D^3\mid r)=\frac{2p_3}{(n)_3},\qquad\EE(\mathsf D^4\mid r)=\frac{3p_2^2+6p_4}{(n)_4} .
\]
We have $p_2=4\sum_{i,j\ge1}v_iv_j\bigl(\min(r_i,r_j)-\frac{r_ir_j}n\bigr)=4(n+1)\,\EE(\mathcal K\mid r)$, because for $r_i\le r_j$ the conditional mean of $V_i(1-V_j)$ is $\frac{r_i(n-r_j)}{n(n+1)}$. So $\EE p_2=\frac{(n+1)Q}3$ and $\EE p_2^2\le16(n+1)^2\frac{7Q^2}{720}$.

\emph{The fourth moment.} Let the label $0$ have the rank $0$. For fixed $j$ we have $c_j=\sum_{i=0}^mv_i\cdot2(\one[r_i\ge j]-\frac{r_i}n)$. The $n$ coefficients of the ranks $0,\dots,n-1$ are $n$ consecutive numbers with step $\frac2n$, and the coefficient $0$ of the rank $0$ is the $j$-th smallest. Since $\sum_{i\ge0}v_i=0$, we may centre them. They become the numbers $w_i=\frac{2i-(n-1)}n$, $0\le i<n$. If $j$ is uniform and independent of the ranks, the $v_i$, $0\le i\le m$, are matched with the $w_i$ by a uniformly random permutation. So $\frac1n\EE p_4$ is the fourth moment of $\sum_iv_iw_{\pi(i)}$. Let $\mathsf W_k=\sum w_i^k$. Expand the fourth power according to the pattern of equal indices. For a list with sum $0$ the sums over ordered distinct indices of the products with the exponents $4$; $3,1$; $2,2$; $2,1,1$; $1,1,1,1$ are $\Sigma_4$, $-\Sigma_4$, $Q^2-\Sigma_4$, $2\Sigma_4-Q^2$, $3Q^2-6\Sigma_4$, and the same holds for $(w_i)$. The patterns occur $1,4,3,6,1$ times. So
\[
 \frac{\EE p_4}n=\frac{\Sigma_4\mathsf W_4}n\Bigl(1+\frac4{n-1}\Bigr)+\frac{3(Q^2-\Sigma_4)(\mathsf W_2^2-\mathsf W_4)}{n(n-1)}+\frac{(2\Sigma_4-Q^2)(2\mathsf W_4-\mathsf W_2^2)}{n(n-1)(n-2)}\Bigl(6+\frac9{n-3}\Bigr).
\]
The $w_i$ are the midpoints of $n$ equal intervals that fill $[-1,1]$. So $\mathsf W_2\le\frac n3$ and $\mathsf W_4\le\frac n5$ by convexity. In the first term $\frac15(1+\frac4{n-1})\le\frac n{3(n-1)}\ck$. So the first two terms are at most $\frac{nQ^2}{3(n-1)}$. In the last term both brackets are at most $Q^2$ and $\mathsf W_2^2$ in absolute value. So
\[
 \frac{\EE p_4}{nQ^2}\le\frac n{3(n-1)}+\frac{2n}{3(n-1)(n-2)}+\frac n{(n-1)(n-2)(n-3)}<0.35\ck\qquad(n\ge80).
\]

\emph{Conclusion.} Since $\sum c_j=0$, $|p_3|=|\sum c_j(c_j^2-\frac{p_2}n)|\le(p_2(p_4-\frac{p_2^2}n))^{1/2}$. So $\EE|p_3|\le(\EE p_2\,(\EE p_4-\frac1n(\EE p_2)^2))^{1/2}$. With $l=1+\frac1n\le\frac{81}{80}$ this gives
\[
 n^2\,\EE|\EE(\mathsf D^3\mid r)|\le2\Bigl(\frac l3\Bigl(0.35-\frac{l^2}9\Bigr)\Bigr)^{1/2}Q^{3/2}<0.565\,Q^{3/2}\ck ,
\]
because the function increases for $l\le\frac{81}{80}$. In the same way $n^2\EE\mathsf D^4\le Q^2\,\frac{n(\frac7{15}(n+1)^2+2.1n)}{(n+1)(n+2)(n+3)}\le0.47\,Q^2\ck$ for $n\ge80$.
\end{proof}

\begin{lemma}\label{X:lem:noise}
Let $p=\min(\frac{\omega^2}6,\frac{1.38}{\alpha^2})$, $b_l=e^{-p(1-l\alpha^2)}$, and $\beta_*=1-\alpha^2$ if $2p(1-\alpha^2)\ge1$, and $\beta_*=1$ otherwise. Then
\begin{equation}\label{X:eq:N1}
 |\phi_{\mathsf Y}(\omega)-\phi_{\mathsf X}(\omega)|\le\frac{2\omega^2}n\Bigl[\frac{Q_+b_0}{12}+\frac{\omega^2}{180}(2\alpha^2b_1+\beta_*b_2)\Bigr]+\frac{0.565\,Q_+^{3/2}\omega^3}{12n^2}+\frac{0.47\,Q_+^2\omega^4}{24n^2} .
\end{equation}
\end{lemma}

\begin{proof}
For a smooth function $f$ on $[0,1]$ two integrations by parts give $f(1)-f(0)=\frac12(f'(0)+f'(1))-\int_0^1\frac{s(1-s)}2f'''(s)\,ds$. Use this for $f(s)=e^{i\omega(\mathsf Y+s\mathsf D)}$ and take means. The term $\frac12\EE f'(0)$ is $0$, because $\EE(\mathsf D\mid r)=0$. For $\frac12\EE f'(1)$ use~\eqref{W3:eq:kernel} with $g(\Yc)=e^{i\omega(2\Yc-T)}$. It gives $n\,\EE\mathsf De^{i\omega\mathsf X}=4i\omega\widehat{\mathcal K}(\omega)$. In the last term $f'''(s)=(i\omega\mathsf D)^3e^{i\omega(\mathsf Y+s\mathsf D)}$. Replace $e^{i\omega(\mathsf Y+s\mathsf D)}$ by $e^{i\omega\mathsf Y}$. This costs at most $s\omega|\mathsf D|$ in this factor. The integrals of $\frac{s(1-s)}2$ and $\frac{s^2(1-s)}2$ are $\frac1{12}$ and $\frac1{24}$. So
\begin{equation}\label{X:eq:N1raw}
 \Bigl|\phi_{\mathsf Y}(\omega)-\phi_{\mathsf X}(\omega)-\frac{2\omega^2}n\widehat{\mathcal K}(\omega)\Bigr|\le\frac{\omega^3}{12}\EE\bigl|\EE(\mathsf D^3\mid r)\bigr|+\frac{\omega^4}{24}\EE\mathsf D^4 ,
\end{equation}
and Lemma~\ref{X:lem:spacing} bounds the right side.

It remains to bound $\widehat{\mathcal K}$. We have $|\sinc(\omega v_i)|\le e^{-pv_i^2}$. For $\omega|v_i|\le\pi$ this is~\eqref{eq:sincgauss}, and otherwise Lemma~\ref{X:lem:sinc} gives $e^{-1.52}\le e^{-1.38v_i^2/\alpha^2}$. The constant term $\frac Q{12}$ of~\eqref{X:eq:Kchi} contributes at most $\frac{Q_+}{12}b_0$. By~\eqref{X:eq:chipair} the pairs with the label $0$ contribute at most $2\sum_j|T||v_j|\frac{\omega^2v_j^2}{180}e^{-p(1-v_j^2)}\le\frac{\omega^2}{180}2\alpha^2b_1$, since $\sum|v_j|^3\le\alpha$. The other pairs contribute at most
\[
 \frac{\omega^2}{180}e^{-p}\sum_{i\ne j}y_iy_je^{p(y_i+y_j)},\qquad y_i=v_i^2\le\alpha^2 .
\]
The sum is at most $e^{2p\alpha^2}$. Let $2p(1-\alpha^2)\ge1$. By convexity $e^{p(y_i+y_j)}\le\frac12(e^{2py_i}+e^{2py_j})$, so the sum is at most $\sum_iy_i(1-y_i)e^{2py_i}$. The function $(1-y)e^{2py}$ increases for $2p(1-y)\ge1$. So this is at most $(1-\alpha^2)e^{2p\alpha^2}$.
\end{proof}

For the third bound let
\begin{equation}\label{X:eq:flowdefs}
 c_1=\frac{4\omega^2}n,\quad c_2=\frac{2\omega}n,\quad\delta_*=\frac{c_1Q}{24},\quad\Pi=\mathcal K-\frac Q{12},\quad\zeta(s)=\sum_{j=1}^mv_j(\one[s<V_j]-V_j),\quad\mathcal K_3=\int_0^1\zeta(s)^3ds .
\end{equation}
By~\eqref{W3:eq:square} $\mathcal K=\int_0^1\zeta^2$, and $\int_0^1\zeta=0$. Let $\widehat\Pi(\omega)=\EE\Pi e^{i\omega\mathsf X}$.

\begin{lemma}[computer-assisted]\label{X:lem:flow}
We have
\begin{equation}\label{X:eq:R1}
 \Bigl|e^{-\delta_*}\phi_{\mathsf Y}(\omega)-\phi_{\mathsf X}(\omega)-\frac{c_1}2\widehat\Pi(\omega)\Bigr|\le\frac{c_1^2}8\EE\Pi^2+\frac{c_1c_2}6(\EE\mathcal K_3^2)^{1/2},
\end{equation}
\begin{equation}\label{X:eq:R2}
 \EE\Pi^2\le\frac{1+2\alpha^2}{360},\qquad\EE\mathcal K_3^2=\frac{Q^3+3Q\Sigma_4+2\Sigma_6-6\Sigma_3^2}{5040}\le\frac{Q_+^3+3Q_+^2\alpha^2+2Q_+\alpha^4}{5040} .
\end{equation}
\end{lemma}

\begin{proof}
\emph{The flow.} Fix the ranks and use the spacings $s_j$ and the numbers $a_j$ of the proof of Lemma~\ref{X:lem:spacing}. Let $\overline a=\sum s_ja_j=\mathsf X+T$. On the $j$-th spacing $\zeta$ has the value $\frac12(a_j-\overline a)$. On the simplex consider the vector field $\dot s_j=\frac12s_j(a_j-\overline a)$. Since $\sum\dot s_j=0$ and $\dot s_j=0$ for $s_j=0$, it is tangent to the simplex and to its faces. In the coordinates $s_1,\dots,s_{n-1}$, where $\partial\overline a/\partial s_j=a_j-a_n$, its divergence is
\[
 \tfrac12\Bigl[\sum_{j<n}(a_j-\overline a)-\sum_{j<n}s_j(a_j-a_n)\Bigr]=\tfrac12\Bigl[\sum_{j=1}^na_j-n\overline a\Bigr]=-\tfrac n2\mathsf D ,
\]
since $\mathsf Y+T=\frac1n\sum a_j$. Along the field $\dot{\mathsf X}=\sum\dot s_ja_j=\frac12\sum s_j(a_j-\overline a)^2=2\mathcal K$. The value of $\zeta$ on a spacing changes by $-\frac12\dot{\overline a}$, the same for all spacings, and $\int\zeta=0$. So $\dot{\mathcal K}=\sum\dot s_j\frac14(a_j-\overline a)^2=\mathcal K_3$. The divergence theorem gives, for functions $f$ that are smooth on the closed simplex,
\begin{equation}\label{X:eq:div}
 n\,\EE[\mathsf Df]=2\,\EE\dot f .
\end{equation}
This also holds after the mean over the ranks.

\emph{An equation in $s$.} For $0\le s\le1$ and $f=1$, $\Pi$, $\mathcal K_3$ or $\Pi^2$ let
\[
 \mathcal U_f(s)=e^{-\delta_*(2s-s^2)}\,\EE\bigl[f\,e^{i\omega(\mathsf X-s\mathsf D)}\bigr] .
\]
The ranks are fixed along the field, so $\dot{\mathsf D}=\dot{\mathsf X}=2\mathcal K$. By~\eqref{X:eq:div}
\[
 \EE\bigl[-i\omega\mathsf Df\,e^{i\omega(\mathsf X-s\mathsf D)}\bigr]=-\frac{2i\omega}n\EE\bigl[\bigl(\dot f+2i\omega(1-s)\mathcal Kf\bigr)e^{i\omega(\mathsf X-s\mathsf D)}\bigr] .
\]
Since $\frac{d}{ds}\delta_*(2s-s^2)=c_1(1-s)\frac Q{12}$, we get
\[
 \mathcal U_f'(s)=c_1(1-s)\,\mathcal U_{\Pi f}(s)-ic_2\,\mathcal U_{\dot f}(s) .
\]
For $f=1$ this is $\mathcal U_1'=c_1(1-s)\mathcal U_\Pi$. We have $\mathcal U_1(1)=e^{-\delta_*}\phi_{\mathsf Y}(\omega)$, $\mathcal U_1(0)=\phi_{\mathsf X}(\omega)$ and $\mathcal U_\Pi(0)=\widehat\Pi(\omega)$. For $f=\Pi$ we have $\dot\Pi=\mathcal K_3$, so $|\mathcal U_\Pi(s)-\mathcal U_\Pi(0)|\le c_1(s-\frac{s^2}2)\EE\Pi^2+c_2s\,\EE|\mathcal K_3|$. Integrate $c_1(1-s)$ times this over $[0,1]$. The integrals of $(1-s)(s-\frac{s^2}2)$ and of $s(1-s)$ are $\frac18$ and $\frac16$. This proves~\eqref{X:eq:R1}.

\emph{The moments.} By~\eqref{X:eq:N3} $\EE\Pi^2=\frac1{360}(Q^2-\Sigma_4)$, and $\Sigma_4\ge T^4$. This gives the first part of~\eqref{X:eq:R2}. As in~\eqref{X:eq:Kchi} $\zeta(s)=\sum_{i=0}^mv_i\varsigma(s-V_i)$ with $V_0=0$. If we add a common random shift modulo $1$ to all $V_i$, then $\mathcal K_3$ does not change, and $V_0,\dots,V_m$ become independent and uniform. Let $\varsigma_i=\varsigma(s-V_i)$. We have $\int\varsigma_i^3=0$, and the reflection $s\mapsto V_i+V_j-s$ gives $\int\varsigma_i\varsigma_j^2=-\int\varsigma_i^2\varsigma_j$. So
\[
 \mathcal K_3=3\sum_{i<j}v_iv_j(v_i-v_j)\int\varsigma_i^2\varsigma_j+6\sum_{i<j<k}v_iv_jv_k\int\varsigma_i\varsigma_j\varsigma_k .
\]
The mean of each integral over any one of its variables $V_i$ is $0$. Hence the integrals for different sets of labels are orthogonal. Their second moments are $\frac1{7560}$ and $\frac1{30240}$. Indeed the second one is $\int_0^1\chi(w)^3dw$, and the first one is $\int_0^1\chi(w)\int_0^1\varsigma(s)^2\varsigma(s-w)^2ds\,dw$. The function \texttt{scalar\_flow} in \texttt{check\_fl7.py} computes both integrals of polynomials exactly\ck. Finally $\sum_{i<j}v_i^2v_j^2(v_i-v_j)^2=Q\Sigma_4-\Sigma_3^2$ and $6\sum_{i<j<k}v_i^2v_j^2v_k^2=Q^3-3Q\Sigma_4+2\Sigma_6$. This gives the formula in~\eqref{X:eq:R2}. For the bound use $\Sigma_4\le\alpha^2Q$ and $\Sigma_6\le\alpha^4Q$.
\end{proof}

\begin{lemma}\label{X:lem:transport}
Let $p=\frac{\omega^2}6$ if $\omega\alpha\le3.5$, and $p=\min(\frac{\omega^2}6,\frac{1.52}{\alpha^2})$ otherwise. For $\omega>0$ let
\begin{align*}
 D_0&=\sup_{0<s\le\alpha}e^{-p(1-s^2)}\min\Bigl(\frac{\omega^2s}{180},\frac{0.03727}s\Bigr),\\
 D_l&=\sup_{0<s\le\alpha}e^{-p(\frac12-s^2)}(1-s^2)^{l-1}\min\Bigl(0.074536\,\omega,\ \frac{0.16}s,\ \frac{0.65}{\omega s^2}\Bigr)\qquad(l=1,2).
\end{align*}
Then $|\widehat\Pi(\omega)|\le2\alpha D_0+D_1D_2$, and $\widehat\Pi(\omega)\le2\alpha D_0$ if $\omega\alpha\le\pi$. With $\delta_+=\frac{c_1Q_+}{24}$
\begin{equation}\label{X:eq:R4}
 |\phi_{\mathsf Y}(\omega)-\phi_{\mathsf X}(\omega)|\le(e^{\delta_+}-1)e^{-p}+e^{\delta_+}\Bigl[\frac{c_1}2(2\alpha D_0+D_1D_2)+\frac{c_1^2}8\EE\Pi^2+\frac{c_1c_2}6(\EE\mathcal K_3^2)^{1/2}\Bigr].
\end{equation}
If $\omega\alpha\le\pi$, then $\phi_{\mathsf Y}(\omega)-\phi_{\mathsf X}(\omega)$ is at most the right side without the term $D_1D_2$.
\end{lemma}

\begin{proof}
By Lemma~\ref{X:lem:sinc} $|\sinc(\omega v_i)|\le e^{-pv_i^2}$ for all $i$. (For $\omega\alpha>3.5$ and $\omega|v_i|\ge3.5$ use $1.52\ge1.52v_i^2/\alpha^2$.) So $|\phi_{\mathsf X}|\le e^{-p}$. By~\eqref{X:eq:Kchi} $\Pi=2\sum_{0\le i<j}v_iv_j\chi(V_i-V_j)$.

\emph{Pairs with the label $0$.} By~\eqref{X:eq:chipair} and since $(\int\chi^2)^{1/2}=\frac1{\sqrt{720}}<0.03727\ck$, the pair $\{0,j\}$ contributes at most $2|T||v_j|\min(\frac{\omega^2v_j^2}{180},0.03727)e^{-p(1-v_j^2)}\le2|T|v_j^2D_0$. Since $\sum v_j^2=1$, all these pairs contribute at most $2\alpha D_0$.

\emph{The other pairs.} Let $\eta(x)$ be the square root of the left side of~\eqref{X:eq:N5}. We show
\begin{equation}\label{X:eq:etabound}
 \eta(x)\le\min\Bigl(\frac{|x|}{\sqrt{180}},\ \frac1{2\pi},\ \frac{0.65}{|x|}\Bigr).
\end{equation}
The first bound is~\eqref{X:eq:N5}. The function $s\mapsto\EE\varsigma(s-V)e^{ix(2V-1)}$ is a convolution on the circle. The Fourier coefficients of $\varsigma$ are at most $\frac1{2\pi}$ in absolute value, and $e^{ix(2V-1)}$ has norm $1$. This is the second bound. For $|x|\le\pi$ the third one follows, since $\frac\pi{2\pi}<0.65$. For $|x|\ge\pi$ an integration gives, with $w=2s-1$,
\[
 \EE\,\varsigma(s-V)e^{ix(2V-1)}=\frac{w\sin x+i(e^{ixw}-\sinc x)}{2x} .
\]
The mean of the square of the absolute value over $w\in[-1,1]$ is
\[
 4x^2\eta(x)^2=1+\tfrac13\sin^2x+\frac{2\sin x\cos x}x-3\sinc^2x\le\frac43+\frac1\pi<4\cdot0.65^2\ck .
\]
This proves~\eqref{X:eq:etabound}. As in the proof of~\eqref{X:eq:chipair} the ordered pair $(i,j)$ contributes at most
\[
 |v_iv_j|\,\eta(\omega v_i)\eta(\omega v_j)\,e^{-p(1-v_i^2-v_j^2)}=v_i^2v_j^2\,k(|v_i|)k(|v_j|),\qquad k(s)=\frac{\eta(\omega s)}s\,e^{-p(\frac12-s^2)} .
\]
By~\eqref{X:eq:etabound} and $\frac1{\sqrt{180}}<0.074536$ we have $k\le D_1$ and $(1-s^2)k(s)\le D_2$ on $(0,\alpha]$. For fixed $i$ the sum of $v_j^2$ over $j\ne i$ is $1-v_i^2$. So the sum over all ordered pairs is at most $D_1\sum_iv_i^2(1-v_i^2)k(|v_i|)\le D_1D_2$.

\emph{The sign.} Let $\omega\alpha\le\pi$. We show that the other pairs contribute at most $0$. Let $x=\omega v_i$ and $x'=\omega v_j$ with $|x|,|x'|<\pi$. The Fourier series of $\chi$ gives
\[
 \EE\,\chi(V-V')e^{ix(2V-1)+ix'(2V'-1)}=\sum_{l\ne0}\frac{\sinc(x+\pi l)\,\sinc(x'-\pi l)}{(2\pi l)^2} .
\]
Here $\sin(x+\pi l)\sin(x'-\pi l)=\sin x\sin x'$, and $(x+\pi l)(x'-\pi l)<0$. So each term has the sign of $-\sin x\sin x'$, or it is $0$, and $v_iv_j\sin x\sin x'\ge0$. The other factors $\sinc(\omega v_k)$ are at least $0$. By continuity this holds also for $|x|=\pi$ or $|x'|=\pi$.

\emph{The conclusion.} Multiply~\eqref{X:eq:R1} by $e^{\delta_*}$ and write $\phi_{\mathsf Y}-\phi_{\mathsf X}=e^{\delta_*}(e^{-\delta_*}\phi_{\mathsf Y}-\phi_{\mathsf X})+(e^{\delta_*}-1)\phi_{\mathsf X}$. Since $\delta_*\le\delta_+$, this gives~\eqref{X:eq:R4} and the last claim.
\end{proof}

The next bound is used together with a bound for $|\phi_{\mathsf Y}|$.

\begin{lemma}\label{X:lem:phix}
For $\omega>0$
\begin{equation}\label{X:eq:A6}
 |\phi_{\mathsf X}(\omega)|\le\max\Bigl(e^{-\omega^2/6},\ \min\bigl(e^{-1.38/\alpha^2},\ (\omega\alpha)^{-\lfloor1/\alpha^2\rfloor}\bigr)\Bigr),
\end{equation}
where the power is left out for $\omega\alpha\le1$.
\end{lemma}

\begin{proof}
We show for each $i$ that $|\sinc(\omega v_i)|\le e^{-v_i^2\min(\omega^2/6,\,l)}$ with $l=\max(\frac{1.38}{\alpha^2},\lfloor\frac1{\alpha^2}\rfloor\log(\omega\alpha))$. The product of these bounds is~\eqref{X:eq:A6}. Let $x=\omega|v_i|$. For $x\le\pi$ use~\eqref{eq:sincgauss}. Let $x>\pi$. Then $|\sinc x|\le e^{-1.52}\le e^{-1.38v_i^2/\alpha^2}$. Moreover $\log x\ge\frac{x^2}{\omega^2\alpha^2}\log(\omega\alpha)=\frac{v_i^2}{\alpha^2}\log(\omega\alpha)$, because $x\le\omega\alpha$ and $s^{-2}\log s$ decreases for $s\ge\pi$. So $|\sinc x|\le\frac1x\le(\omega\alpha)^{-v_i^2/\alpha^2}$.
\end{proof}

\section{The characteristic function of a permutation sum}\label{X:sec:phiy}

We need upper bounds for $|\phi_{\mathsf Y}(\omega)|$. We write $\omega=nz$ with $z>0$. A \emph{state} consists of a set of \emph{slots} $s_1<\dots<s_M$ in $\{1,\dots,m\}$ and a list of $M$ real numbers $w_1,\dots,w_M$ with $\sum w_j=0$. Its \emph{modulus} is
\begin{equation}\label{X:eq:state}
 \Bigl|\EE\exp\Bigl(2iz\sum_js_jw_{\pi(j)}\Bigr)\Bigr|
\end{equation}
with a uniformly random permutation $\pi$. We call $h=m-M$ the number of \emph{holes}, and we put $P=\sum w_j^2$ and $A=\max|w_j|$. If a constant is added to all $w_j$, the expression~\eqref{X:eq:state} does not change. So we may centre a list at any time. In particular $|\phi_{\mathsf Y}(nz)|$ is the modulus of the state with the slots $1,\dots,m$ and the numbers $w_i=v_i-\frac Tm$. For it
\begin{equation}\label{X:eq:initial}
 h=0,\qquad1-\frac{\alpha^2}m\le P\le1,\qquad A\le\alpha\Bigl(1+\frac1m\Bigr).
\end{equation}

\subsection*{A product inequality}

\begin{lemma}\label{X:lem:W1}
Assign $M$ labels to $M$ positions uniformly at random. Let $F_1,F_2,\dots$ be functions of the labels in disjoint blocks of positions. Then
\begin{equation}\label{X:eq:W1}
 \bigl|\EE\prod_jF_j\bigr|\le\prod_j\bigl(\EE|F_j|^2\bigr)^{1/2} .
\end{equation}
\end{lemma}

\begin{proof}
We may assume that all $F_j$ are positive (take absolute values, add a small constant). For a function $f$ of the assignment let $\mathcal Lf$ be the sum over all transpositions of two positions of $f$ after the transposition minus $f$. The matrices $P_s=e^{s\mathcal L}$, $s\ge0$, have nonnegative entries and row sums $1$, and they preserve the uniform measure. The matrix $\mathcal L$ is symmetric and negative semidefinite, and its kernel consists of the constants, because the transpositions generate all permutations. So $P_sf\to\EE f$ for $s\to\infty$. If $f$ depends only on the labels in one block, then so does $\mathcal Lf$. Indeed a transposition with a position outside the block replaces the label by another one, and the sum over these positions is a sum over all labels that are not in the block. Put $f_j=(P_sF_j^2)^{1/2}$ and $f=\prod f_j$. Consider one transposition, and let $a,b$ be the quotients of the new and the old values of the at most two functions $f_j$ that change (with the value $1$ if there are fewer). Since $\frac{d}{ds}f_j^2=\mathcal Lf_j^2$, the transposition contributes $\frac12f\,(a^2-1+b^2-1)\ge f\,(ab-1)$ to $\frac{df}{ds}$. The right side is the change of $f$ by the transposition, and its mean is $0$. So $\EE f$ does not decrease in $s$. At $s=0$ it is $\EE\prod F_j$, and for $s\to\infty$ it tends to $\prod(\EE F_j^2)^{1/2}$.
\end{proof}

\subsection*{Pairs of slots at a fixed distance}

Consider a state with $M$ slots, and let $\nu\ge A$ and $P>0$. Put $x_j=w_j/\nu$, $y_j=x_j^2\in[0,1]$, $Q_\nu=P/\nu^2=\sum y_j$ and $\varrho=Q_\nu/M$. Let $\varrho_+\ge\varrho$. Suppose that there are $\mathsf n$ disjoint pairs $\{s,s+g\}$ of slots with the same distance $g$, and let
\begin{equation}\label{X:eq:pairdefs}
 \theta=gz\nu,\qquad0\le l\le\frac{2\mathsf n}M .
\end{equation}

\begin{lemma}\label{X:lem:pairs}
Let $c_j\ge0$, $u_j=1+c_jy_j$, $\overline u=\frac1M\sum u_j$ and $\mathsf Z=\frac12\bigl(\overline u^2+|\frac1M\sum_ju_je^{2i\theta x_j}|^2\bigr)$. Then the modulus $\mathsf m$ of the state satisfies
\begin{equation}\label{X:eq:pairs}
 \mathsf m^2\prod_ju_j\le\overline u^M\Bigl(\frac{\mathsf Z}{\overline u^2}\Bigr)^{lM/2} .
\end{equation}
\end{lemma}

\begin{proof}
After the assignment exchange the labels in each pair independently with probability $\frac12$. This does not change the law. For a pair with the labels $i,j$ the mean over the exchange is a number of modulus $1$ times $\cos(gz(w_i-w_j))=\cos(\theta(x_i-x_j))$. So $\mathsf m\le\EE\prod|\cos(\theta(x_i-x_j))|$, where the product is over the pairs. Multiply the factor of each pair by $\sqrt{u_iu_j}$, and give each slot that is not in a pair the factor $\sqrt{u_i}$. The product of all these numbers is the constant $\prod\sqrt{u_j}$. By~\eqref{X:eq:W1} $\mathsf m^2\prod u_j\le(\EE'u_iu_j\cos^2(\theta(x_i-x_j)))^{\mathsf n}\,\overline u^{M-2\mathsf n}$, where $\EE'$ is the mean over two different random labels. The mean over two independent random labels is $\mathsf Z$. It is a mean of $\EE'$ and of $\frac1M\sum u_j^2\ge\overline u^2\ge\mathsf Z$. So $\EE'\le\mathsf Z$. Finally $\mathsf Z\le\overline u^2$ and $\mathsf n\ge\frac{lM}2$.
\end{proof}

\begin{lemma}\label{X:lem:W4}
Let $0\le\theta\le1.57$, $0\le c\le\frac23\theta^2$, $\eta=\theta-\frac12\sin2\theta$,
\begin{equation}\label{X:eq:W3}
 b_0=\min\bigl(\theta^2,(1+c)\sin^2\theta\bigr),\qquad b_1=\theta^2\max\Bigl(1,\frac{1+c}{1+\theta^2/3}\Bigr),
\end{equation}
and $K_*=\min_{b\in\{b_0,b_1\}}\{2(b-c)-\varrho_+((b-c)^2+b^2+2\eta^2)\}$. Then
\begin{equation}\label{X:eq:W4}
 \mathsf m\le\exp\Bigl[-\frac{Q_\nu}2\Bigl(\log(1+c)-c+l\bigl(c+\tfrac12K_*\bigr)\Bigr)\Bigr].
\end{equation}
This remains true if $b_0$ is replaced by a smaller number, or $b_1$ or $\eta$ by a larger one.
\end{lemma}

\begin{proof}
Use~\eqref{X:eq:pairs} with $c_j=c$. So $\overline u=1+c\varrho$. Let $\mathsf b=\frac1M\sum u_j\sin^2(\theta x_j)$ and $\mathsf c=\frac1{2M}\sum u_j\sin(2\theta x_j)$. Then $\mathsf Z=(\overline u-\mathsf b)^2+\mathsf b^2+2\mathsf c^2$.

\emph{The number $\mathsf b/\varrho$} is a mean of the values of $\theta^2(1+cy)\sinc^2(\theta\sqrt y)$ for $y\in(0,1]$ with the weights $y_j/Q_\nu$. By~\eqref{eq:sincgauss} $\log\sinc\sqrt w=\sum_j\log(1-\frac w{j^2\pi^2})$ is concave for $0\le w<\pi^2$. So the logarithm of the function is concave in $y$, and its minimum on $[0,1]$ is at an end. This is $b_0$. Moreover $\sinc^2(\theta\sqrt y)\le e^{-\theta^2y/3}\le(1+\frac13\theta^2y)^{-1}$, and $\frac{1+cy}{1+\theta^2y/3}$ is monotone in $y$. This gives the upper bound $b_1$.

\emph{The number $\mathsf c$.} Since $\sum x_j=0$, $\mathsf c=\frac1{2M}\sum[u_j\sin(2\theta x_j)-2\theta x_j]$. For $0\le x\le1$ we have $(1+cx^2)\sin(2\theta x)\le e^{cx^2-(2\theta x)^2/6}\,2\theta x\le2\theta x$. So the absolute value of the bracket is at most $2\theta x-\sin(2\theta x)\le2\eta x^2$. The last step holds because $\frac{w-\sin w}{w^2}$ increases on $[0,\pi]$. Indeed the sign of its derivative is that of $2\sin w-w(1+\cos w)$, and $\tan\frac w2\ge\frac w2$. For $x<0$ use that the bracket is odd. So $|\mathsf c|\le\varrho\eta$.

\emph{Conclusion.} With $b=\mathsf b/\varrho$
\[
 \mathsf Z\le1-\varrho\bigl[2(b-c)-\varrho\bigl((b-c)^2+b^2+2\eta^2\bigr)\bigr] .
\]
The bracket is a concave function of $b$, and with $\varrho_+$ in place of $\varrho$ it becomes smaller. So $\mathsf Z\le1-\varrho K_*\le e^{-\varrho K_*}$. We have $\overline u\le e^{c\varrho}$, $M\varrho=Q_\nu$, and $\log(1+cy)\ge y\log(1+c)$ for $0\le y\le1$. So~\eqref{X:eq:pairs} gives $2\log\mathsf m\le-Q_\nu\log(1+c)+(1-l)cQ_\nu-\frac l2Q_\nu K_*$.
\end{proof}

In the next lemma the weights depend on the label.

\begin{lemma}\label{X:lem:J2}
Let $b=\theta^2$. For $0\le y\le1$ let $w=by$ and
\begin{equation}\label{X:eq:SKD}
 \mathsf S(w)=\sinc^2\sqrt w,\qquad\mathsf K(w)=2\sinc(2\sqrt w)-\mathsf S(w),\qquad\mathsf D(w)=\frac{1-\mathsf K(w)}w
\end{equation}
with $\mathsf D(0)=1$. For $c\ge0$ let
\begin{equation}\label{X:eq:J1}
 \mathsf G(y,c)=\frac{\log(1+cy)}y-c+l\Bigl[b\mathsf S-\varrho_+b^2\mathsf D+c\,(w\mathsf S+\varrho_+b\mathsf K)-\tfrac12\varrho_+c^2\Bigr],
\end{equation}
where the quotient is $c$ for $y=0$. If for each $y\in[0,1]$ there is a $c\ge0$ with $\mathsf G(y,c)\ge\mathsf G_*$, then $\mathsf m\le e^{-\frac12Q_\nu\mathsf G_*}$. There is no upper bound for $\theta$.
\end{lemma}

\begin{proof}
For each label $j$ take a $c_j$ that is suitable for $y=y_j$, and use~\eqref{X:eq:pairs}. Let $\EE_*$ be the mean over the labels with the weights $y_j/Q_\nu$. (Labels with $y_j=0$ get the weight $0$.) Let $f_j=\frac1{y_j}(u_je^{2i\theta x_j}-1-2i\theta x_j)$. Since $\sum x_j=0$, we have $\overline u=1+\varrho\,\EE_*c$ and $\frac1M\sum u_je^{2i\theta x_j}=1+\varrho\,\EE_*f$. So by Jensen's inequality
\[
 \mathsf Z-1\le\varrho\,\EE_*\Bigl[c+\operatorname{Re}f+\tfrac12\varrho_+(c^2+|f|^2)\Bigr] .
\]
With $w=\theta^2y$ we have $\sin^2(\theta x)=w\mathsf S$ and $2\theta x\sin(2\theta x)=2w(\mathsf K+\mathsf S)$. A calculation gives
\[
 c+\operatorname{Re}f=2c-2ub\mathsf S,\qquad c^2+|f|^2=2c^2+4b^2\mathsf D-4cb\mathsf K .
\]
For the second formula note $y^2|f|^2=c^2y^2+4u\,w\mathsf S+4w-4uw(\mathsf K+\mathsf S)=c^2y^2+4w(1-u\mathsf K)$. From~\eqref{X:eq:pairs} with $\log\overline u\le\overline u-1$ and $\log\mathsf Z\le\mathsf Z-1$ we get
\[
 2\log\mathsf m\le-\sum_j\log u_j+(1-l)M(\overline u-1)+\tfrac12lM(\mathsf Z-1)\le-Q_\nu\,\EE_*\mathsf G(y,c).
\]
Here we used $M\varrho=Q_\nu$ and $ub\mathsf S=b\mathsf S+cw\mathsf S$.
\end{proof}

\step{How the program uses Lemma~\ref{X:lem:J2}} For $0\le b\le4.5$, $0<\varrho_+\le\frac12$ and fixed $c$ and $l$ we have on every interval for $b$ with right end $b_+$
\begin{equation}\label{X:eq:J3}
 \begin{aligned}
 |\partial_y^2\mathsf G|&\le\tfrac23c^3+l\,b_+^2\bigl[0.09\,b_++0.045\,\varrho_+b_+^2+(0.67+0.45\,\varrho_+b_+)\,c\bigr],\\
 |\partial_b^2\mathsf G|&\le5+3c .
 \end{aligned}
\end{equation}
To see this write $\mathsf S(w)=\int_0^12(1-s)\cos(2s\sqrt w)\,ds$, $\mathsf K(w)=\int_0^12s\cos(2s\sqrt w)\,ds$ and $\mathsf D(w)=-\int_0^1\mathsf K'(sw)\,ds$. Every derivative of $\cos(d\sqrt w)$ with respect to $w$ has its largest absolute value at $w=0$, because $\frac{d}{dw}\cos(d\sqrt w)=-\frac{d^2}2\int_0^1\cos(sd\sqrt w)\,ds$. The same holds for $\mathsf S$, $\mathsf K$ and $\mathsf D$. The absolute values of these functions and of their first two derivatives at $0$ are
\[
 \bigl(1,\tfrac13,\tfrac4{45}\bigr),\qquad\bigl(1,1,\tfrac49\bigr),\qquad\bigl(1,\tfrac29,\tfrac2{45}\bigr).
\]
Moreover $w\mathsf S(w)=\sin^2\sqrt w=\frac12(1-\cos2\sqrt w)$ has a second derivative of at most $\frac23$ in absolute value, and the second derivative of $\frac{\log(1+cy)}y=\int_0^c\frac{ds}{1+sy}$ is at most $\frac23c^3$. This gives the first line. For the second line the sum of the terms is at most $\frac23+\frac4{45}b_++\frac23c+\varrho_+[2+\frac89b_++\frac2{45}b_+^2+c(2+\frac49b_+)]\le5+3c$.

If $|f''|\le c'$ on an interval of length $w'$, then $f$ is at least its linear interpolation minus $\frac18c'w'^2$. The program (function \texttt{gain} in \texttt{row9.cpp}) rounds $l$ down to a multiple of $\frac1{64}$ and $\varrho_+$ up to a multiple of $\frac1{256}$. It covers the interval for $\theta$ by intervals with the ends $\frac j{128}$, $j\le270$, and $[0,1]$ by $32$ intervals for $y$. On each rectangle in $(b,y)$ it chooses one $c=\frac k{32}$, $0\le k\le192$, and takes the least of the four values of $\mathsf G$ at the corners minus the two interpolation errors from~\eqref{X:eq:J3}. The choice of $c$ is made by bisection and has no influence on the validity. The functions~\eqref{X:eq:SKD} are enclosed by their alternating series up to index $12$. For the logarithm the lower bound
\[
 \frac{\log(1+cy)}y\ge\frac{2c}{2+cy}\sum_{j=0}^{19}\frac1{2j+1}\Bigl(\frac{cy}{2+cy}\Bigr)^{2j}
\]
is used. The least value over all rectangles, or $0$ if it is negative, is a number $\mathsf G_*$ as in Lemma~\ref{X:lem:J2}.

\subsection*{Removing the largest number}

We remove a number of largest absolute value, possibly with one or two others, together with their slots, and centre the rest. We need three facts. Let $j$ numbers be removed from a state with $M$ slots, let $\Sigma$ be their sum and $\Sigma'$ the sum of their squares. The other numbers have the sum $-\Sigma$. So
\begin{equation}\label{X:eq:energy}
 P-P_{\mathrm{new}}=\Sigma'+\frac{\Sigma^2}{M-j}\le\frac M{M-j}\Sigma',\qquad A_{\mathrm{new}}\le\frac M{M-j}A .
\end{equation}
For the second bound note $|\Sigma|\le jA$. For the first one use $\Sigma^2\le j\Sigma'$.

\begin{lemma}\label{X:lem:B8}
Consider a state with $M\ge3$ slots and $h$ holes, in which the number $+A$ has the largest absolute value. Let $\mathsf s=|\sin zA|>0$. For $j\ne A$, that is, for the other labels $j$, let $\mathsf d_j=|\sin(z(A+w_j))|$. Let $B_1$, $B_{2,j}$ and $B_{3,jk}$ be upper bounds, uniform in the slots, for the moduli of the states that remain if $A$, if $A,j$, and if $A,j,k$ are removed with any different slots of the state. Put $\mathsf e=1$ for $h>0$ and $\mathsf e=|\sin(z(m+1)A)|$ for $h=0$. Let $\EE_j$ be the mean over the $M-1$ labels other than $A$. Then the modulus $\mathsf m$ of the state satisfies
\begin{equation}\label{X:eq:B8}
 \mathsf m\le\frac1{M\mathsf s}\Bigl[(\mathsf e+h\mathsf s)B_1+\EE_j|\sin zw_j|\min\Bigl\{(m-1)B_{2,j},\ 2hB_{2,j}+\frac{(h+1)B_{2,j}+\sum_{k\ne A,j}|\sin2zw_k|B_{3,jk}}{\mathsf d_j}\Bigr\}\Bigr],
\end{equation}
where the second member of the minimum is left out if $\mathsf d_j=0$. If $0<zA<\pi$, then also
\begin{equation}\label{X:eq:A3}
 \mathsf m\le\frac{(1+hzA)B_1+z(m-1)\,\EE_j|w_j|B_{2,j}}{M\sin(zA)} .
\end{equation}
\end{lemma}

\begin{proof}
Write $e(x)=e^{2izx}$. So $|1-e(x)|=2|\sin zx|$. For integers $q\ge1$ we have $|\sin qx|\le q|\sin x|$. Let $C_l$ be the conditional mean of $e(\sum s_jw_{\pi(j)})$, given that $A$ is in the slot $s_l$. So the state has the modulus $\frac1M|\sum_lC_l|$, and $|C_l|\le B_1$. Let $g_l=s_{l+1}-s_l\ge1$. Then
\begin{equation}\label{X:eq:firstsum}
 (1-e(A))\sum_{l=1}^MC_l=C_1-e(A)C_M+\sum_{l=1}^{M-1}\bigl(C_{l+1}-e(A)C_l\bigr).
\end{equation}

\emph{The ends.} $|C_1-e(A)C_M|\le2B_1$. Let $h=0$. Let $\Phi$ be the mean of $e(\cdot)$ for the other $M-1$ numbers in the slots $1,\dots,m-1$. Their sum is $-A$. So $C_1=e(A)e(-A)\Phi=\Phi$ and $C_M=e(mA)\Phi$. Hence $|C_1-e(A)C_M|=|1-e((m+1)A)||\Phi|\le2\mathsf eB_1$.

\emph{The steps.} We have $\sum_lg_l\le m-1$ and $\sum_l(g_l-1)\le h$. In the $l$-th step replace $e(A)C_l$ by $e(g_lA)C_l$. This costs at most $2|\sin(z(g_l-1)A)|B_1\le2(g_l-1)\mathsf sB_1$, together at most $2h\mathsf sB_1$. For the difference $C_{l+1}-e(g_lA)C_l$ let $j$ be the label in $s_l$ if $A$ is in $s_{l+1}$, and compare with the assignment in which these two are exchanged. The rest contributes the same factor. So the difference is the mean over $j$ of a number of modulus $1$ times $1-e(g_lw_j)$ times the mean for the rest. This is at most $2\,\EE_j|\sin(zg_lw_j)|B_{2,j}$. The sum over $l$ is at most $2(m-1)\EE_j|\sin zw_j|B_{2,j}$. This proves~\eqref{X:eq:B8} with the first member of the minimum. If we use $|\sin x|\le|x|$ in all numerators, we get~\eqref{X:eq:A3}.

\emph{The second member.} Fix $j$. The gaps $g_l\ge2$ have the sum at most $\sum2(g_l-1)\le2h$. So these steps cost at most $2|\sin zw_j|\cdot2hB_{2,j}$. The other steps have slots $a$, $a+1$. Let $\Phi_a$ be the mean of $e(\cdot)$ for the numbers other than $A$ and $j$ in the slots other than $a$, $a+1$. The difference for $j$ is
\[
 e\bigl(A(a+1)+w_ja\bigr)\Phi_a-e(A)\,e\bigl(Aa+w_j(a+1)\bigr)\Phi_a=e(A)\,(1-e(w_j))\,e\bigl(a(A+w_j)\bigr)\Phi_a .
\]
The numbers $a$ for which $a$ and $a+1$ are slots form at most $h+1$ intervals of consecutive integers. Multiply $\sum_ae(a(A+w_j))\Phi_a$ by $1-e(A+w_j)$. The ends of the intervals contribute at most $2(h+1)B_{2,j}$. For two consecutive $a$, $a+1$ the rest is $e((a+1)(A+w_j))(\Phi_{a+1}-\Phi_a)$. In $\Phi_{a+1}$ the slot $a$ is occupied and $a+2$ is not, and in $\Phi_a$ it is the other way round. Let $k$ be the label in this slot and move it. This costs at most the mean over the $M-2$ labels $k$ of $2|\sin2zw_k|B_{3,jk}$. There are at most $M-2$ such $a$. So
\[
 2\mathsf d_j\Bigl|\sum_ae(a(A+w_j))\Phi_a\Bigr|\le2(h+1)B_{2,j}+2\sum_{k\ne A,j}|\sin2zw_k|B_{3,jk} .
\]
Insert this, take the mean over $j$, and divide~\eqref{X:eq:firstsum} by $M|1-e(A)|=2M\mathsf s$.
\end{proof}

\subsection*{An exponential bound}

Fix $\nu\le\alpha(1+\frac1m)$ with $m\nu^2>2$, and let $\lambda>0$. We want to show that the modulus of the first state is at most $e^{-\lambda P}$. If its $A$ is at most $\nu$, we use Lemma~\ref{X:lem:W4} or~\ref{X:lem:J2} at once. In general we make an induction over the number of slots. We consider all states that arise from the first one if we repeatedly, as long as $A>\nu$, remove a number of largest absolute value, alone or with one other number, with any slots. Each removal decreases $P$ by more than $\nu^2$. So by~\eqref{X:eq:energy} such a state with $h$ holes satisfies
\begin{equation}\label{X:eq:A1}
 P\le1-\lceil\tfrac h2\rceil\nu^2,\qquad A\le\alpha\Bigl(1+\frac1m\Bigr)\frac mM,\qquad h\le H=2\lfloor\nu^{-2}\rfloor .
\end{equation}

\step{States with $A\le\nu$} Here $\varrho=\frac P{M\nu^2}\le\frac1{m\nu^2}$, because $1-\lceil\frac h2\rceil\nu^2\le1-\frac hm$ for $m\nu^2>2$. If there are $\mathsf n$ disjoint pairs of distance $g$ in $\{1,\dots,m\}$, then at least $\mathsf n-h$ of them consist of slots. If $2\mathsf n\ge fm$, then
\begin{equation}\label{X:eq:coverage}
 l=\frac{fm-2H}{m-H}\le\frac{fm-2h}{m-h}
\end{equation}
is allowed in~\eqref{X:eq:pairdefs}. (The right side decreases in $h$, since $f\le1$.) So Lemma~\ref{X:lem:W4} or~\ref{X:lem:J2} gives the bound $e^{-\lambda P}$ with an explicit $\lambda$, since $Q_\nu=P/\nu^2$.

\step{States with $A>\nu$} Suppose that the claim holds for all states with fewer slots, and let $L\ge\frac{\lambda M}{M-2}$. By~\eqref{X:eq:energy} we may take $B_1=e^{-\lambda P+LA^2}$ and $B_{2,j}=e^{-\lambda P+L(A^2+w_j^2)}$. So by~\eqref{X:eq:A3} the claim holds for the state if $zA<\pi$ and
\begin{equation}\label{X:eq:A4}
 e^{LA^2}\Bigl[\frac1M+z\Bigl(\frac{hA}M+\frac{m-1}M\,\mathsf F\Bigr)\Bigr]\le\sin(zA),\qquad\mathsf F\ge\EE_j|w_j|e^{Lw_j^2} .
\end{equation}

\begin{lemma}\label{X:lem:A5}
Let $a_*\ge A$ and $\gamma=a_*^2$, and suppose $\EE_jw_j^2\le y<\gamma$ with $y>0$ and $Ly\le\frac15$. Let $f(x)=\sqrt x\,e^{Lx}$, and let $\ell$ be its tangent at $y$. Then $\mathsf F=f(y)+\frac y\gamma(f(\gamma)-\ell(\gamma))^+$ is allowed in~\eqref{X:eq:A4}.
\end{lemma}

\begin{proof}
For $x>0$ the sign of $f''(x)$ is that of $4L^2x^2+4Lx-1$. So $f''$ is first negative and then positive, and it is negative at $y$. Hence $f\le\ell$ on $[0,y]$. For $x\ge y$ the sign of the derivative of $\frac{f(x)-\ell(x)}x$ is that of $xf'(x)-f(x)+\ell(0)$. This is $0$ at $y$, and its derivative is $xf''(x)$. So it first decreases and then increases, and the quotient has its maximum on $[y,\gamma]$ at one of the ends. So $f(x)\le\ell(x)+cx$ on $[0,\gamma]$ with $c=\frac1\gamma(f(\gamma)-\ell(\gamma))^+$. The slope of $\ell+cx$ is positive. Take the mean for $x=w_j^2$.
\end{proof}

\step{All sizes at once} Let $n_0\le n\le n_1$, $m_0=n_0-1$ and $i\le h\le i'$. The program uses $M_0=m_0-i'$, $a_*\ge\alpha\frac{n_0}{m_0}\cdot\frac{m_0}{M_0}$, $y\ge\frac{(1-(\lceil i/2\rceil+1)\nu^2)^+}{M_0-1}$ and $L\ge\frac{\lambda M_0}{M_0-2}$, and the larger numbers $\frac1{M_0}$, $\frac{i'}{M_0}$ and $1+\frac{i'}{M_0}$ for $\frac1M$, $\frac hM$ and $\frac{m-1}M$ in~\eqref{X:eq:A4}. (For $y$ note that $A^2>\nu^2$ is not in the mean.) Now~\eqref{X:eq:A4} depends only on $A\in[\nu,a_*]$ and on $z$. It suffices to check it at the four corners of the rectangle for $(A,z)$. Indeed the quotient of the left side and the right side is log-convex in $A$ and in $z$: the logarithm of a positive affine function $c+c'A$ with $c,c'\ge0$ has second derivative at least $-A^{-2}$, and $-\log\sin(zA)$ has the second derivative $z^2\sin^{-2}(zA)\ge A^{-2}$. The same holds for $z$. The program requires $za_*\le3.14$. For $\nu\ge\alpha\frac{n_0}{m_0}$ no removal is necessary, and $H=0$. The ranges for $h$ stop at $2(\lfloor\nu^{-2}\rfloor-1)$, because for larger $h$ we have $P\le\nu^2$ and so $A\le\nu$. If the test fails for a value of $\lambda$, the program tries smaller ones. A smaller $\lambda$ remains valid for the ranges of $h$ that were tested before, because the bracket in~\eqref{X:eq:A4} with the old $\mathsf F$ is still an upper bound.

So
\begin{equation}\label{X:eq:expbound}
 |\phi_{\mathsf Y}(nz)|\le e^{-\lambda(1-\alpha^2/m_0)} .
\end{equation}

\subsection*{A table}

The bound~\eqref{X:eq:expbound} is too large at some frequencies. There the program uses~\eqref{X:eq:B8} in a table. Let $z$ be in an interval $[z_-,z_+]$ with $z_->0$, $n_0\le n\le n_1$, $m_0=n_0-1$, and $\nu\ge\alpha\frac{n_0}{m_0}$. For a state with $h$ holes let $M_0=m_0-h$. We consider the states with
\begin{equation}\label{X:eq:R5}
 P\le1-\frac h{m_0},\qquad A'\le\nu,\qquad A'=\frac{AM_0}{m_0} .
\end{equation}
The first state is of this kind. Suppose that $A^2>\frac3{m_0}$ and that $A$ and at most two other numbers are removed. Then~\eqref{X:eq:R5} remains true. Indeed $P$ decreases by more than $\frac3{m_0}$, and by~\eqref{X:eq:energy} $A$ is multiplied by at most $\frac M{M-j}\le\frac{M_0}{M_0-j}$. In particular $A'$ does not become larger.

Let $J$ and $H$ be positive integers. The table contains numbers $\mathsf B(h,j,i)$ for $0\le h\le H$, $j_0\le j\le j_1$ and $0\le i\le J$, where $j_0=\lceil3J/m_0\rceil$ and $j_1\ge J\nu^2$. The number $\mathsf B(h,j,i)$ is an upper bound for the moduli of all states of the kind~\eqref{X:eq:R5} with $h$ holes, for all sizes $n$ and all $z$ considered, with
\[
 P\ge\frac iJ,\qquad A'\le\sqrt{\frac jJ} .
\]
For $h>H$ we use $1$. The number we want is $\mathsf B(0,j_1,\lfloor J(1-\alpha^2/m_0)\rfloor)$. The table is computed for $h=H,H-1,\dots,0$, for each $h$ with increasing $j$ and for each $j$ with decreasing $i$. If $j_1\le j_0$, the bound $1$ is used.

\step{First bound} In a state with $A\le c_+=\min(\nu,\sqrt{j/J})\frac{m_0}{M_0}$ use~\eqref{X:eq:W4} or Lemma~\ref{X:lem:J2} with $c_+$ in the place of $\nu$ and with $h$ holes in place of $H$ in~\eqref{X:eq:coverage}. By~\eqref{X:eq:R5} $\varrho\le\frac1{m_0c_+^2}$. This gives a bound $e^{-\lambda i/J}$. The exponent for a larger $j$ is also valid for $j$, so the largest computed one is used. For $h=H$ and for $j=j_0$ this is the only bound.

\step{Second bound} Let $h<H$ and $j>j_0$. States with $A'\le\sqrt{(j-1)/J}$ are covered by $\mathsf B(h,j-1,i)$, and states with $P\ge\frac{i+1}J$ by $\mathsf B(h,j,i+1)$. It remains to consider $\frac iJ\le P\le p_i=\min(1,\frac{i+1}J)$ and
\[
 a_-=\sqrt{\frac{j-1}J}\cdot\frac{m_0}{M_0}<A\le c_+ .
\]
Here $A^2>\frac3{m_0}$. If $i+1<j-1$, there is no such state, because $A^2\le P$. Let $\mathsf s_*>0$ be a lower bound for $|\sin zA|$. (If there is none, only the first bound is used.) Divide~\eqref{X:eq:B8} by $M$ inside the bracket. With an upper bound $\mathsf e_*$ for $\mathsf e$ the modulus is at most
\begin{equation}\label{X:eq:R6}
 \min\Bigl(1,\ \frac{\mathsf e_*}{M_0\mathsf s_*}+\frac h{M_0}\Bigr)B_1+\frac1{\mathsf s_*}\EE_j|\sin zw_j|\,\mathsf w_j ,
\end{equation}
because $B_1$ alone is also a bound (condition on the slot of $A$), and
\begin{equation}\label{X:eq:R7}
 \mathsf w_j=\min\Bigl\{\Bigl(1+\frac{(h-1)^+}{M_0}\Bigr)B_{2,j},\ \frac{2h}{M_0}B_{2,j}+\frac1{\mathsf d_{*,j}}\Bigl(\frac{h+1}{M_0}B_{2,j}+\mathsf r_j\Bigr)\Bigr\},\qquad\mathsf r_j\ge\EE_k|\sin2zw_k|B_{3,jk} .
\end{equation}
Here $\EE_k$ is the mean over the $M-2$ labels other than $A$ and $j$, and $\mathsf d_{*,j}$ is a lower bound for $\mathsf d_j$. We used $\frac{m-1}M=1+\frac{h-1}M$ and $\frac{M-2}M\le1$. The numbers $B_1$, $B_{2,j}$, $B_{3,jk}$ come from the table for $h+1$, $h+2$, $h+3$. For a decrease of $P$ by at most $d$ write $i\ominus d=\max(0,i-\lceil Jd\rceil)$. By~\eqref{X:eq:energy}, if $|w_j|\le\varpi$ and $|w_k|\le\varpi'$,
\begin{equation}\label{X:eq:R5b}
\begin{aligned}
 B_1&=\mathsf B\Bigl(h+1,j,i\ominus\frac{c_+^2M_0}{M_0-1}\Bigr),\\
 B_{2,j}&=\mathsf B\Bigl(h+2,j,i\ominus\Bigl(c_+^2+\varpi^2+\frac{(c_++\varpi)^2}{M_0-2}\Bigr)\Bigr),\\
 B_{3,jk}&=\mathsf B\Bigl(h+3,j,d\ominus\Bigl(\varpi'^2+\frac{(2c_++\varpi')^2}{M_0-3}\Bigr)\Bigr)\quad\text{if }P-A^2-w_j^2\ge\frac dJ .
\end{aligned}
\end{equation}
In these three lines the second index is the index $j$ of the table and not the label. In the last line the sum of the three removed numbers is at most $2c_++\varpi'$ in absolute value. (By~\eqref{X:eq:energy} the decrease of $P$ is $A^2+w_j^2+w_k^2+\Sigma^2/(M-3)$.) The bound $\mathsf r_j$ depends on $j$ only through the lower bound $d=i\ominus(c_+^2+\varpi^2)$ for $J(P-A^2-w_j^2)$. It is computed first, for all $d$, as the maximum over the slices $\frac{d'}J\le P-A^2-w_j^2\le\frac{d'+1}J$ with $d'\ge d$.

\step{The means over the labels} In~\eqref{X:eq:R6} and~\eqref{X:eq:R7} we need the mean of $\Upsilon(|w|)$ over labels, where $\Upsilon$ is on each interval $[l,r]$ of a partition a constant times $|\sin(\gamma w)|$, with $\gamma=z$ or $2z$. The mean of $w^2$ is known to be at most a number $\overline y$. For the mean over $j$ it is $\frac{(p_i-a_-^2)^+}{M_0-1}$, and for the mean over $k$ it is $\frac1{M_0-2}\min(1,\frac{d'+1}J)$. Let $\gamma_+$ be the upper end for $\gamma$ and $w_*\ge\gamma_+l$. If $w_*<1.57$, then for $w\in[l,r]$
\[
 |\sin\gamma w|\le\sin w_*+\cos w_*\,\gamma_+(w-l) .
\]
Indeed for $\gamma w\le\frac\pi2$ the tangent of the sine at $w_*$ is an upper bound, and for larger $\gamma w$ the tangent at $\gamma_+w\ge\frac\pi2$ is at least $1$. Otherwise use $1$. As a function of $w^2$, the number $w$ lies above its chord on $[l,r]$ by
\[
 \frac{(w-l)(r-w)}{r+l}\le\frac{(r-l)^2}{4(r+l)} .
\]
So we get an upper bound that is affine in $w^2$ on each interval. At a common end of two intervals take the larger value, and replace the sequence of the values by its running maximum. The piecewise linear function of $w^2$ with these values is an upper bound for $\Upsilon$. Remove points as long as the slopes increase somewhere. Each removal makes the function larger. The result is a concave function of $w^2$ that does not decrease. It is extended by a constant to the right. By Jensen's inequality its value at $\overline y$ is an upper bound for the mean. The partition for $w$ has steps of $0.01$ to $0.05$ and ends at an upper bound for $|w|$.

After~\eqref{X:eq:R6} the program takes the maximum with $\mathsf B(h,j-1,i)$, the minimum with the first bound, and then the maximum with $\mathsf B(h,j,i+1)$. The last step is allowed after the minimum, because the first bound decreases in $i$.

\section{The program for the rows}\label{X:sec:row9}

\begin{proof}[Proof of Proposition~\ref{X:prop:fourier}]
The program \texttt{row9.cpp} treats one block $n_0\le n\le n_1$ of sizes and one $\alpha$ at a time. The driver \texttt{check\_prices11.py} calls it for the $13$ blocks
\begin{gather*}
 197\text{--}224,\ 225\text{--}256,\ 257\text{--}300,\ 301\text{--}360,\ 361\text{--}432,\ 433\text{--}512,\ 513\text{--}620,\\
 621\text{--}768,\ 769\text{--}960,\ 961\text{--}1200,\ 1201\text{--}1500,\ 1501\text{--}1800,\ 1801\text{--}2048
\end{gather*}
and the three values of $\alpha$. These are $39$ runs.

\step{Frequencies} The interval $0\le z\le7$ is divided into intervals $[z_-,z_+]$, called \emph{bins}. The first one starts at $0$. The length of a bin is about $\frac1{\mathsf q}\max(z_-,\frac1{n_1})$ with an integer $\mathsf q$ between $27$ and $37$ that belongs to the block, and half of this if $z_-n_0<13$. For each bin the program computes a number $\mathfrak d$ with $\mathfrak d\ge|\phi_{\mathsf Y}(nz)-\phi_{\mathsf X}(nz)|$ for all $z$ in the bin and all $n$ in the block. In the bins with $n_1z_+\alpha\le3$ and $z_+\le\frac5{64}$ it may use a bound for $(\phi_{\mathsf Y}-\phi_{\mathsf X})(nz)$ without absolute value. This is allowed by Lemma~\ref{X:lem:inversion}, because only $Z\ge2.5$ is used. The number $\mathfrak d$ is the least of these bounds:
\begin{itemize}\setlength\itemsep{1pt}
\item \eqref{X:eq:quad}, that is, $\frac16Q_+n_1z_+^2$;
\item \eqref{X:eq:N1}, with $n_0$ in the denominators, $\omega=n_1z_+$ in the powers of $\omega$, and $\omega=n_0z_-$ in the exponentials. It is used only for $n_1z_+\le11$;
\item \eqref{X:eq:R4} with~\eqref{X:eq:R2}, in the same way, for $n_1z_+\le14$. The suprema $D_0,D_1,D_2$ are bounded on $28$ equal intervals for $s$, with the right end in positive powers and the left end in negative powers. The rate $p$ is taken as the smaller one if $n_1z_+\alpha>3.5$. For $n_1z_+\alpha\le3$ and $z_+\le\frac5{64}$ the term $D_1D_2$ is left out;
\item for $n_1z_+>3$ the sum of~\eqref{X:eq:A6} at $\omega=n_0z_-$ and an upper bound for $|\phi_{\mathsf Y}|$.
\end{itemize}
The bound for $|\phi_{\mathsf Y}|$ is the least of~\eqref{X:eq:expbound}, for $\nu$ equal to $\alpha\frac{n_0}{m_0}$ or to one of the values $0.19,0.215,\dots,0.46$ below it, and of the table. The table is used only in some bins with $5<n_0z_-$ and $z_-\le5$. Which of several valid bounds are computed has no influence on the validity.

\step{Pairs of slots} For $\mathsf m$ slots and $g\le\frac{\mathsf m}2$ the blocks of $2g$ consecutive slots and the rest give
\[
 \mathsf n=g\Bigl\lfloor\frac{\mathsf m}{2g}\Bigr\rfloor+\max\bigl(0,(\mathsf m\bmod2g)-g\bigr)
\]
disjoint pairs of distance $g$. In a block of sizes the least value of $\frac{2\mathsf n}{\mathsf m}$ is attained at one of the ends or at the first odd multiple of $g$. Indeed between an even multiple of $g$ and the next odd one $\mathsf n$ is constant, then $\mathsf n$ increases by $1$ at each step up to the next even multiple, and the values at the odd multiples increase. The program also uses distances $g=\lfloor\frac{\mathsf m}{2j}\rfloor$ that depend on the size, with $j$ blocks. They cover at least the part $1-\frac{2j-1}{m_0}$ of all slots. Then $\theta$ is enclosed for all $g$ that occur. In Lemma~\ref{X:lem:W4} it takes $c=0$ or
\[
 c=\max\Bigl(0,\min\Bigl(\frac{\theta_-^2}{\sin^2\theta_-}-1,\ \frac23\theta_-^2\Bigr)\Bigr)
\]
at the left end $\theta_-$ of the interval for $\theta$, with the left end in $b_0$ and the right end in $b_1$ and $\eta$. Here $\theta\le1.57$. Lemma~\ref{X:lem:J2} is used for $\theta\le\frac{270}{128}$ and $\varrho_+\le\frac12$.

\step{The bound with a slope} Let $Z=\frac j{16}$ with $40\le j\le88$. We use Lemma~\ref{X:lem:inversion}. On a bin with left end $l$ we have by~\eqref{X:eq:P5}, for all $n$ in the block,
\begin{equation}\label{X:eq:P5b}
 |\mathcal W_Z(z)|\le\min\Bigl\{\frac\pi Z+\frac{\sin\min(n_1l|T|,\frac\pi2)}l,\ \frac{1.04}l,\ \frac{3.728}Z\Bigl(1-\frac lZ\Bigr)\Bigr\},
\end{equation}
where the first quotient is $n_1|T|$ for $l=0$, the second term is used for $l>0$ only, and the third one for $2l\ge Z$ only. Indeed $\sin(\min(w,\frac\pi2))/w$ does not increase in $w>0$. For $l=0$ the program also uses $|\mathcal W_Z|\le2n_1$. Fix a number $T_0\in(0,\frac12]$. Let $w=n_1lT_0$. If $w\le1.57$, then, because $\sin\min(\cdot,\frac\pi2)$ is concave,
\[
 \frac{\sin\min(n_1l|T|,\frac\pi2)}l\le\frac{\sin w-w\cos w}l+n_1|T|\cos w .
\]
If $w>1.57$, use $\frac1l$. So for each bin we have an upper bound for $|\mathcal W_Z|$ that is affine in $|T|$ with nonnegative coefficients. We multiply it by $\mathfrak d$ and by the full length of the bin and add over all bins with $l<Z$. (The full length of a bin that contains $Z$ is an overestimate. The factor of the integral is $\frac2\pi<0.637$.) With the first term of~\eqref{X:eq:inversion} this gives $\Delta\le c+c'|T|$. For the slope $s$ that we want, $\Delta\le c+\alpha(c'-s)^++s|T|$, because $|T|\le\alpha$. The program minimizes $c+\alpha(c'-s)^+$ over $Z$ and over the points $T_0$ of a bisection. Every choice gives a valid bound. The driver checks that the result $c_*$ satisfies $c_*^2\,(n-1)\le a_\alpha^2$ for the largest $n$ in the intersection of the block with each band of~\eqref{X:eq:fouriertable}, and that $s\le s_1$, respectively $s\le s_2$. For $n\le512$ the slopes are $s=0.045$ for $\alpha=0.50$ and $0.55$, and $s=0.055$ for $\alpha=0.577$. For $513\le n\le960$ they are $0.035$ and for $n\ge961$ they are $0.030$, for all $\alpha$.

\step{The uniform bound} Divide $[0,\alpha]$ into $96$ equal intervals for $|T|$. For each of them and each bin, $|\sin(nz|T|)|/z$ is at most $n_1|T|_{\max}$, and for $l>0$ also at most $\frac1l$ times the maximum of $|\sin|$ on the interval of all products $nz|T|$. If this interval is shorter than $2$, the maximum is computed as the maximum of $|\cos|$ on the interval shifted by $\frac\pi2$. Otherwise it is replaced by $1$. Use this in the first member of~\eqref{X:eq:P5}, and the two other bounds of~\eqref{X:eq:P5b}. Add over the bins and minimize over $Z$ for each of the $96$ intervals. This is allowed, because Lemma~\ref{X:lem:inversion} holds for each row and each $Z$. The largest of the $96$ results is the uniform bound. The driver checks that it is at most $h_\alpha$ for $\alpha=0.50$ and $\alpha=0.577$.

\step{Arithmetic} The program uses the arithmetic of Section~\ref{sec:programs}. In the table it uses nonnegative integers in units of $10^{-8}$ and rounds every product and every quotient up. The largest products are less than $10^{18}$. Upper bounds for $e^{-w}$ are computed as described there, after the argument is rounded down or capped. Lower bounds for the sine on $[0,3.14]$ use a Taylor polynomial of degree $15$. The number $\frac\pi2$ is enclosed in $1.5707963\pm0.00000012$, and $3.1416$ is used as an upper bound for $\pi$.

All $39$ runs satisfy the driver's comparisons. This proves~\eqref{X:eq:fourier} with~\eqref{X:eq:fouriertable}.
\end{proof}

\section{Active lists of at least \texorpdfstring{$2049$}{2049} magnitudes}\label{X:sec:hybrid}

In this section we prove Proposition~\ref{X:prop:hybridone}. Let $B$ be a generic list of $n\ge2049$ magnitudes, $m=n-1\ge2048$, and use the notation~\eqref{X:eq:shape} with $\norm C=1$. Let $\sigma=0.69$ and $\tau=0.22$. As in~\eqref{X:eq:target} and before it,
\begin{equation}\label{X:eq:hybtarget}
 \Theta(B)-1+\sigma\nabla U(B)=e(B)+(1-\sigma)\bigl(F(B)-1\bigr)+\sigma\bigl[(1-\tau)(J(B)-q(C))-\tau\,\delta(B)\bigr].
\end{equation}
We show that this is at most $0$ whenever $t\le2.6$ and $b\le0.987$, whatever the sign of $U(B)$ is. This suffices. Indeed $U(B)\le0$ in the other cases: for $t\ge2.6$ we have $t\,L(B)\le\frac1{4t}<0.22\,(0.46-\frac9{256t^3})\le0.22\,t\,q(B)$ by~\eqref{eq:Lup} and~\eqref{eq:qdown}. For $b\ge0.987$ we have $r<0.161$, and $2t\,L(B)\le r+\frac{r^2}{8b}<0.44\,(0.46-\frac9{256b^3})\le0.44\,t\,q(B)$ as in Section~\ref{X:sec:active}. The program checks both comparisons.

\subsection*{Two lemmas}

\begin{lemma}[Truncated sign counts]\label{X:lem:trunc}
Let $\Sigma$ be a sum of $c\ge234$ fair signs, $s=\sqrt{c+1}$, $\lambda\ge0$, and $\mathsf g(\lambda)=2\,\EE(\xi-\lambda)^+$ for a standard normal variable $\xi$. Then for every event $\mathcal E$
\begin{equation}\label{X:eq:trunc}
 \EE[|\Sigma|;\mathcal E]\le s\bigl[\lambda\,\PP(\mathcal E)+\mathsf g_+(\lambda)\bigr],\qquad\mathsf g_+(\lambda)=\Bigl(1+\frac1c\Bigr)\mathsf g(\lambda)+\frac{1.2}c .
\end{equation}
\end{lemma}

\begin{proof}
We have $|\Sigma|\one_{\mathcal E}\le\lambda s\one_{\mathcal E}+(|\Sigma|-\lambda s)^+$. The quotient of $\PP(\Sigma=j+2)$ and $\PP(\Sigma=j)$ is $\frac{s^2-(j+1)}{s^2+(j+1)}\le e^{-2(j+1)/s^2}$ for $j\ge0$. Multiply these numbers. For even $c$ we get $\PP(\Sigma=j)\le\mathsf p\,e^{-j^2/(2s^2)}$ with $\mathsf p=\PP(\Sigma=0)$, and for odd $c$ with $\mathsf p=\PP(\Sigma=1)\,e^{1/(2s^2)}$. By the proof of Lemma~\ref{lem:sumI} $\mathsf p\le(\frac2{\pi c})^{1/2}$, respectively $\mathsf p\le(\frac2{\pi s^2})^{1/2}e^{1/(2s^2)}$.

Let $f(y)=(|y|-\lambda s)^+e^{-y^2/(2s^2)}$. For each $x$ we have $|2f(x)-\int_{x-1}^{x+1}f|\le\frac12\Var_{[x-1,x+1]}(f')$, where $\Var$ is the total variation. So the sum of $f$ over the possible values of $\Sigma$, which have the distance $2$, is at most $\frac12\int f+\frac14\Var(f')$. With $w=y/s>\lambda$ we have $f'(y)=(1-(w-\lambda)w)e^{-w^2/2}$. This jumps by at most $1$ at $w=\lambda$. Then it decreases to a minimum of at least $-\max_w(w^2-1)e^{-w^2/2}=-2e^{-3/2}>-0.447$, and then it increases to $0$. Indeed the sign of its derivative is that of $w^2(w-\lambda)-(3w-\lambda)$. This function is convex for $w\ge\lambda$ and at most $0$ at $w=\lambda$. So $\Var(f')\le2(1+1+2\cdot0.447)<5.79$. Moreover $\int f=s^2\sqrt{2\pi}\,\mathsf g(\lambda)$. So $\frac1s\EE(|\Sigma|-\lambda s)^+\le\mathsf ps\sqrt{\frac\pi2}\,\mathsf g(\lambda)+\frac{5.79}4\cdot\frac{\mathsf p}s$. The factor of $\mathsf g(\lambda)$ is at most $\sqrt{1+\frac1c}$ for even $c$ and at most $e^{1/(2(c+1))}\le\frac{2c+2}{2c+1}$ for odd $c$, so it is at most $1+\frac1c$. And the last term is less than $\frac{1.2}c\ck$.
\end{proof}

\begin{lemma}[Hinge functions, no large number; computer-assisted]\label{X:lem:nolarge}
Let $n\ge3$ and let $Y,\Yc,T,d$ be as in~\eqref{eq:XY}. Suppose $|v_i|\le\beta$ for all $i$ and $d^2\ge7\beta^2$. Then for all real $c$ the difference in~\eqref{X:eq:hinge} is at most
\begin{equation}\label{X:eq:nolarge}
 \frac{1.382}{12}\Bigl(d+\frac{T^2}d\Bigr)+\frac{18.1\cdot0.00149\,d^4}{(d^2-2\beta^2)^{3/2}}+\frac{18.1}{360}\cdot\frac{|T|\,\beta\,d^2}{(d^2-\beta^2)^{3/2}} .
\end{equation}
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{X:lem:hinge} the difference is at most the supremum of the density of the measure $\EE[\mathcal K;\Yc\in dz]$. Insert~\eqref{X:eq:Kchi}. The constant term gives the first term of~\eqref{X:eq:nolarge}, because $\Yc$ has a density of at most $\frac{1.382}d$ by Lemma~\ref{W3:lem:169}.

Let $\psi(w)=w^2(1-w)^2$ on $[0,1]$, with period $1$. Then $\psi''=24\chi$.

\emph{Pairs with the label $0$.} Let $f_i$ be the density of $\Yc-v_iV_i$. The density at $z$ of the measure $\EE[\chi(V_i);\Yc\in dz]$ is $\int_0^1\chi(w)f_i(z-v_iw)\,dw=\frac{v_i^2}{24}\int_0^1\psi(w)f_i''(z-v_iw)\,dw$, since $\psi$ and $\psi'$ vanish at $0$ and $1$. Since $\int_0^1\psi=\frac1{30}$, its absolute value is at most $\frac{v_i^2}{720}\sup|f_i''|$.

\emph{The other pairs.} Let $f_{ij}$ be the density of $\Yc-v_iV_i-v_jV_j$, and let $\mathsf M(w,w')=\frac1{24}(\psi(w)+\psi(w')-\psi(w-w'))$. Then $\partial_w\partial_{w'}\mathsf M=\chi(w-w')$, and $\mathsf M$ vanishes if $w$ or $w'$ is $0$ or $1$. So two integrations by parts give the density $v_iv_j\int_0^1\int_0^1\mathsf M(w,w')f_{ij}''(z-v_iw-v_jw')\,dw\,dw'$ for the measure $\EE[\chi(V_i-V_j);\Yc\in dz]$. The program \texttt{scalars.py} shows $\int\int|\mathsf M|<0.00149$ with a sum of fractions over a grid and a Lipschitz constant\ck.

\emph{Second derivatives.} Let $f$ be the density of a sum $\sum v_iV_i$ with $\sum v_i^2=\varpi^2\ge5\beta^2$ and $|v_i|\le\beta$. With $p_i=\varpi^2/v_i^2\ge5$ for $v_i\ne0$, Fourier inversion and H\"older's inequality give
\[
 |f''|\le\frac1\pi\int_0^\infty w^2\prod_i\Bigl|\sinc\frac{v_iw}2\Bigr|dw\le\frac1\pi\prod_i\Bigl(\int_0^\infty w^2\Bigl|\sinc\frac{v_iw}2\Bigr|^{p_i}dw\Bigr)^{1/p_i}\le\frac8{\pi\varpi^3}\sup_{p\ge5}p^{3/2}\int_0^\infty w^2|\sinc w|^pdw .
\]
Use $|\sinc w|\le e^{-w^2/6}$ up to $\pi$ and $\frac1w$ beyond. The supremum is at most that of $\frac{\sqrt\pi}4\,6^{3/2}+\frac{p^{3/2}\pi^{3-p}}{p-3}$. The second term decreases for $p\ge5$. So $|f''|\le18.1\,\varpi^{-3}\ck$.

For $f_i$ we have $\varpi^2\ge d^2-\beta^2$ and for $f_{ij}$ we have $\varpi^2\ge d^2-2\beta^2\ge5\beta^2$. In~\eqref{X:eq:Kchi} the factor of $\chi(V_j)$ is $-2Tv_j$, and that of $\chi(V_i-V_j)$ is $2v_iv_j$ for $1\le i<j$. With $\sum|v_i|^3\le\beta d^2$ and $\sum_{i\ne j}v_i^2v_j^2\le d^4$ we get~\eqref{X:eq:nolarge}.
\end{proof}

\subsection*{The error}

We bound $e(B)=\sum_i\EE\one[|T_i|<a_i]\Delta_i$ by a mean of a function of $x$ or of $y$. All bounds below decrease in $n$. So the program uses them for $n=2049$. In three \emph{modes} we use three methods. We write $\overline c=1.574$. By Lemma~\ref{X:lem:range} the constant in Lemma~\ref{X:lem:insert} may be $\frac{11}7<\overline c$. So for every row in which $+A$ is a largest number, and with the notation of Lemma~\ref{X:lem:insert},
\begin{equation}\label{X:eq:hybinsert}
 m\Delta_i\le1+\frac{2|T|+\overline c\,d_0+2h_z}A .
\end{equation}
The program uses $2|T|$, although $|T|$ would be enough, and for $|T|>A$ it uses a still larger number.

\step{Sums over rows} Let $x=|S_C|$. For $i\in C$ let $I_i$ be the pivotal probability. As in Section~\ref{X:sec:outer} $\sum_{i\in C}a_iI_i=\EE[x;x>t]$, and Lemma~\ref{X:lem:trunc} with $c=m$ gives
\begin{equation}\label{X:eq:hybsum}
 \frac1m\sum_{i\in C}I_i\le\frac{\sqrt n}m\bigl(\lambda\,\PP(x>t)+\mathsf g_+(\lambda)\bigr).
\end{equation}
For the rows in $D$ with the shift $j\in\{u,v\}$ the same holds for $\sum_{i\in D}I_i^j$ with $y>j$ in place of $x>t$, by Lemma~\ref{X:lem:weak}, and with $c=m-1$ in $\mathsf g_+$. The program uses $c=2047$ in all cases. The number $\lambda\in[0,3]$ may be chosen for each list, and for both shifts separately.

\step{Mode $0$: $t\le0.235$} Here all numbers in all rows are small, and we use swaps. Let $\overline\sigma_i=\norm{B\setminus i}$. After division by $\overline\sigma_i$ the row $i$ has norm $1$ and a sum of absolute value $\vartheta=|T_i|/\overline\sigma_i$. As in the proof of Proposition~\ref{W3:smallrow} the event $Y\in J_T$ means that $\sum_jjX_j$ lies in an interval of length $\Lambda=(m+1)\vartheta(1-\frac{\vartheta^2}m)^{-1/2}$, where $(X_j)$ is a normalized list whose members are at most $A_0$ in absolute value. With $\mu_*$ an upper bound for the members and for $\vartheta$ we may take $A_0=\mu_*(1+\frac1m)^2$. The proofs of Lemma~\ref{lem:removal} and of Proposition~\ref{W3:smallrow} work with the distances $1,\dots,\mathsf R$ in place of $1,\dots,10$, with $\mathsf j$ removals in place of ten, and with an arbitrary number $\epsilon\in(0,1)$ in place of $0.018$. We list the changes. Let $l=m-\mathsf j$ for the smallest $m$, that is, $l=2048-\mathsf j$, and
\begin{equation}\label{X:eq:hybrec}
\begin{gathered}
 \alpha_r=\frac{2(\mathsf R+1-r)}{\mathsf R(\mathsf R+1)},\quad\sum_rr\alpha_r=\frac{\mathsf R+2}3,\quad\sum_r\alpha_r^2=\frac{4\mathsf R+2}{3\mathsf R(\mathsf R+1)},\quad\overline b=1-\frac{3(\mathsf R-1)^2}{l^2-1},\\
 \mathsf w=\frac{l-1}{l-2}\Bigl(\frac{3(l+\mathsf R)^2}{2\overline b(l^2-1)}-1\Bigr),\quad\mathsf v=\frac{6((l+\mathsf R)^2+\mathsf R^2)}{5\overline b(l^2-1)}\cdot\frac{4\mathsf R+2}{3\mathsf R(\mathsf R+1)}+\frac{2l}{(l-2)(l-3)} .
\end{gathered}
\end{equation}
The numbers $\mathsf w$ and $\mathsf v$ take the place of $0.517$ in~\eqref{eq:tlow} and of $0.156$ in~\eqref{eq:rem2}. The recursion becomes
\begin{align*}
 c_j'&=\frac1{1+\mathsf w-\epsilon}\Bigl(g_j+\frac{\mathsf wl}{l-1}\cdot\frac{c_{j+1}'}{\sqrt{1-\frac l{l-1}A_j^2}}\Bigr),\\
 c_j''&=\frac1{1+\mathsf w-\epsilon}\Bigl(\frac{2(\mathsf R+2)}3g_jA_j+\frac{\mathsf wl}{l-1}c_{j+1}''+\frac{\mathsf v}{4\epsilon}\Bigr)
\end{align*}
with $g_j=(1.382+0.25A_j^2)/\overline b$ and $A_j=A_0(1+\frac jl)(1-jA_0^2(1+\frac jl))^{-1/2}$. It starts with the pair $(2.2,6.25)$ of Theorem~\ref{thm:conc}. A step is made only if $A_j\le\frac25$. The numbers $A_j$ increase in $j$. So the steps that are left out are the first ones, and there the pair $(2.2,6.25)$ stays valid by Theorem~\ref{thm:conc}. For a list with the bound $A_0$ the result is
\begin{equation}\label{X:eq:hybdiffuse}
 m\,\PP(Y\in J_T)\le\mathsf c'\Lambda+\mathsf c'',\qquad\Lambda\le m\Bigl(1+\frac1m\Bigr)\Bigl(1+\frac{\vartheta^2}m\Bigr)\vartheta .
\end{equation}
The program chooses $\mathsf R$, $\mathsf j$ and $\epsilon$ from finite lists with $\mathsf R\le15$ and $\mathsf j\le12$. Every choice is valid. If the members of the row, divided by $\overline\sigma_i$, are at most $\mu'\le\frac25$, then Proposition~\ref{prop:normal} gives
\begin{equation}\label{X:eq:hybnormal}
 G(\vartheta)\ge2\int_0^\vartheta g_0\bigl(1-\tfrac32s^2\bigr)ds-0.28\,\mu'^2\vartheta\ge\bigl(1.381\,(1-\tfrac12\vartheta^2)-0.28\,\mu'^2\bigr)\vartheta
\end{equation}
for the probability $G(\vartheta)=\PP(\Yc\in J_T)$, since $2g_0>1.381\ck$.

For $i\in C$ we have $\overline\sigma_i^2=1+t^2-a_i^2\ge\mathsf d^2=1+t^2-\overline b_*^2\ge1$, where $\overline b_*\le t$ is an upper bound for $b$, $\vartheta\le a_i/\mathsf d$ and $\mu'\le t/\mathsf d$. So~\eqref{X:eq:hybdiffuse} and~\eqref{X:eq:hybnormal} give $\Delta_i\le\mathsf ea_i+\frac{\mathsf c''}m$ with
\[
 \mathsf e=\frac1{\mathsf d}\Bigl[\mathsf c'\Bigl(1+\frac1m\Bigr)\Bigl(1+\frac{\mathsf u^2}m\Bigr)-1.381+0.6905\,\mathsf u^2+0.28\,\frac{t^2}{\mathsf d^2}\Bigr],\qquad\mathsf u=\frac{\overline b_*}{\mathsf d} .
\]
In the row of $t$ the norm is $1$, $\vartheta=x<t$ and $\mu'\le t$. There $\Delta_t\le[\mathsf c'(1+\frac1m)(1+\frac{t^2}m)-1.381+0.28\,\overline b_*^2]x+0.6905\,x^3+\frac{\mathsf c''}m$ with the pair for $A_0=t(1+\frac1m)^2$. The program takes $\overline b_*=t$. With~\eqref{X:eq:hybsum} $e(B)$ is at most the mean of a function of $x$.

\step{Mode $1$: $0.235\le t\le2.6$ and $b\le0.2$} Let $r_b=\sqrt{1-b^2}$, $c_*=\frac{1.382}{12}$ and
\[
 Z_b=\max\Bigl((1-2b^2)^{-3/2},\ (1-b^2)^2(1-3b^2)^{-3/2}\Bigr),\quad X_b=18.1\cdot0.00149\,Z_b,\quad h_3=0.0503\,b\,Z_b .
\]
Consider a row $i\in C$ with $\eps_t=+1$. Then $A=t$, $z=C\setminus i$ with signs, $d_0^2=1-a_i^2\in[r_b^2,1]$ and $|T_0|\le t+a_i$. Since $8b^2\le1$, we have $d_0^2\ge7b^2$, and Lemma~\ref{X:lem:nolarge} with $\beta=b$ applies to $z$. For $s=d_0^2$ the function $s^2(s-2b^2)^{-3/2}$ first decreases, for $s\le8b^2$, and then increases. So its maximum on $[1-b^2,1]$ is $Z_b$. Also $s(s-b^2)^{-3/2}\le(1-b^2)(1-2b^2)^{-3/2}\le Z_b$. With $T_0^2\le t^2+(2t+b)a_i$ we get $h_z\le h_N+h_N'a_i$ for
\begin{equation}\label{X:eq:hybN}
 h_N=c_*\Bigl(1+\frac{t^2}{r_b}\Bigr)+X_b+h_3t,\qquad h_N'=\frac{c_*(2t+b)}{r_b}+h_3 .
\end{equation}
So~\eqref{X:eq:hybinsert} gives $m\Delta_i\le1+\frac{\overline c+2h_N}t+\frac{2+2h_N'}ta_i$. In the row of $t$, where $x<t$, Lemma~\ref{X:lem:nolarge} for $C$ gives the bound $h=c_*(1+x^2)+X_b+h_3x$ for the hinge functions. The variable $\Yc$ has a density of at most $1.382$. So as in the proof of~\eqref{W3:eq:D3} $\Delta_t\le2(2\cdot1.382\,h/n)^{1/2}$. If $b\ge b_->0.02$, the program also uses~\eqref{X:eq:hybinsert} with $A\ge b_-$, $|T|=x$ and $|T_0|\le x+b$.

\step{Mode $2$: $0.235\le t\le2.6$ and $0.2\le b\le0.987$} Here we use $y=|S_D|$. Let $i\in D$ with $\eps_t=+1$. For the shift $u$ use the second part of Lemma~\ref{X:lem:insert}, where $T_0+b=T-u\le a_i$. For the shift $v$ use~\eqref{X:eq:hybinsert} with $d_0\le1$. So
\begin{equation}\label{X:eq:hybtwo}
 m\Delta_i\le1+\frac{\overline c\,r+2h_z+3a_i}t\quad(\text{shift }u),\qquad m\Delta_i\le1+\frac{\overline c+2h_z+2a_i}t\quad(\text{shift }v).
\end{equation}
For $8b^2\le1$ we may take $h_z\le h_N+h_N'a_i$ as before. For all $b$ we use the bound in the proof of~\eqref{X:eq:hingeA} for the list $z$ of $\mu=m-1$ numbers with the member $\pm b$. Let $T'$ be the sum of the list if $b$ is oriented positively, and let $T_0'=T'-b$ be the sum of the $\mu-1$ others, whose sum of squares is $r^2-a_i^2$. That proof gives
\[
 h_z\le\frac{(\mu+1)(r^2-a_i^2+T_0'^2)}{24\mu b}+\frac18\Bigl(\frac{\mu T'-b}{\mu-1}\Bigr)^++\frac1{8\mu}\Bigl|\frac{\mu b-T'}{\mu-1}\Bigr|+r\sqrt{\frac{\mu+1}{48\mu}} ,
\]
because $\frac1{12}\sqrt{\frac{\mu-1}{\mu-2}}\le\sqrt{\frac{\mu+1}{48\mu}}$. For the shift $u$ we have $T'=t-T\in(0,t+a_i)$ and $|T_0'|\le u+a_i$. The second and the third term together are at most $\frac18(t+a_i)\bigl(1+\frac{\mu+1}{\mu(\mu-1)}\bigr)$. For the shift $v$ we have $T'=T-t<0$ and $|T_0'|\le v+a_i$. The second term is $0$. So $h_z\le h_u+h_u'a_i$, respectively $h_z\le h_v+h_v'a_i$, with
\begin{align*}
 h_u&=\frac{(\mu+1)(r^2+u^2)}{24\mu b}+r\sqrt{\frac{\mu+1}{48\mu}}+\frac t8+\frac{t(\mu+1)}{8\mu(\mu-1)},&h_u'&=\frac{(\mu+1)u}{12\mu b}+\frac18+\frac1\mu,\\
 h_v&=\frac{(\mu+1)(r^2+v^2)}{24\mu b}+r\sqrt{\frac{\mu+1}{48\mu}}+\frac1{8\mu}\Bigl(b+\frac v{\mu-1}\Bigr),&h_v'&=\frac{(\mu+1)v}{12\mu b}+\frac1\mu .
\end{align*}
Each shift has probability $\frac12$. In the row of $b$ the rest is $tD$, and $|T|=|t-y|<b$ occurs only for $u<y<v$, with probability $\frac12$. There~\eqref{X:eq:hybinsert} with $A=t$, $d_0=r$, $T_0=\pm y$ and Lemma~\ref{X:lem:hinge} give $m\Delta_b\le1+\frac1t(2|t-y|+\overline cr+0.70\,r+0.44\,\frac{y^2}r)$. In the row of $t$ the rest is $bD$, and $z=|T|$ is $|y-b|$ or $y+b$ with probability $\frac12$ each. We have $b-\frac tm\ge0.2-\frac{2.6}{2048}>0.198$. If $z<t$, then in the same way
\[
 m\Delta_t\le1+\frac{2z+\overline cr+0.70\,r+0.44\,y^2/r+(z-b)^+}{b-t/m} .
\]
The program uses these larger numbers. So $e(B)$ is at most the mean of a function of $y$.

\subsection*{The other terms}

The bounds for $F(B)$, $J(B)$, $1-\delta(B)$ and $q(C)$ are as follows. Let $h_\pm$, $\kappa_t$ and $q_-$ be as in the proof of Lemma~\ref{X:lem:start}, $K_t=\min(\frac1t,\frac{\kappa_t}{\norm B})$ and $\nu=\frac t{\norm B}$. So $\mathfrak f_0\le K_t$. Let $\mathsf p(w)=\PP(Z_C>w)$. It is bounded from above by $\overline p(w)$ and for $w\ge0$ from below by $\frac12-\kappa w$, with $\kappa=0.691$ if $3b^2\le1$ and $\kappa=0.70711$ otherwise. For $b\le\frac25$ Proposition~\ref{prop:normal} gives also $|\mathsf p(w)-\frac12(1-\mathcal N(w))|\le0.045\,b^2$ for $w\ge0$. Moreover $\mathsf p(-w)=1-\mathsf p(w)$.

\emph{One label} (modes $0$ and $1$). As in the proof of Lemma~\ref{X:lem:rows} the rows in $C$ contribute at most $\mathfrak f_0\EE[x;x>t]$ to $F(B)$, and the row of $t$ contributes $\EE[G_C(x);x<t]$ with $G_C(x)\le G_C(t)=t\mathfrak f_0$. So $F(B)$ is at most the mean of $\min(K_tt,1-2\mathsf p(x))$ for $x<t$ and $K_tx$ for $x>t$. The numbers $J(B)$ and $1-\delta(B)$ are the means over $z=x$ of the two expressions in~\eqref{X:eq:altJw}. They are at most $2$. For $\nu\le\frac12$ we have
\begin{equation}\label{X:eq:hybg}
 wf_{B/\norm B}(w)\cdot2\le\overline{\mathsf g}(w)=\min\bigl(1,\ 2w(0.691\,e^{-3w^2/2}+c_\nu\nu^2)\bigr),\qquad c_\nu=0.14\ (\nu\le\tfrac25),\quad c_\nu=0.172\ (\nu>\tfrac25),
\end{equation}
so that $2(z-t)^+\mathfrak f(|z-t|)\le2\,\overline{\mathsf g}(\frac{(z-t)^+}{\norm B})$ and $|z\pm t|\mathfrak f(|z\pm t|)\le\overline{\mathsf g}(\frac{|z\pm t|}{\norm B})$. For $\nu\le\frac25$ this is~\eqref{eq:N}. For $\frac25<\nu\le\frac12$ it follows from~\eqref{X:eq:density} with $\mathsf p=4$. Indeed $\pi_4(w)=0.3-0.45\,(w^2-1)^2$. This is negative for $w^2<0.18$. For $0.18\le w^2\le0.5$ we have $\pi_4(w)g(w)\le0.1875\cdot0.691\,e^{-0.27}<0.1$, and for $w^2\ge0.5$ we have $\pi_4(w)g(w)\le0.3\cdot0.691\,e^{-0.75}<0.1$. Since $V_4\le\nu^2$ and $0.0094<0.059\,\nu^2$, the density is at most $g(w)+0.159\,\nu^2$. (The program uses the larger number $0.172\,\nu^2$.)

\emph{Two labels} (mode $2$). By~\eqref{eq:FleR} $F(B)\le\EE R(y)$ with the function~\eqref{eq:H} and $2\kappa=\mathfrak f_0$. The numbers $J(B)$ and $1-\delta(B)$ are the means of the same expressions as before, averaged over $z=|y-b|$ and $z=y+b$. For $\mathfrak f$ and $\mathfrak f_0$ we use also~\eqref{X:eq:M}, where $h$ is enclosed by $r\,h_\pm(\cdot/r)$. For $\{j,j'\}=\{t,b\}$ and $z\ge0$ the function $G_{jD}(z)$ is at most the bound for $G_B$ in the proof of Lemma~\ref{X:lem:start}, applied to the list $jD$ divided by $r$. Moreover
\[
 G_{jD}(z)\le j'\mathfrak f_0+(z-j')^+\,\frac{\kappa_{j/r}}{\norm{jD}} ,
\]
because $G_{jD}(j')=2j'f_B(0)$ by~\eqref{eq:heights} and the derivative of $G_{jD}$ is at most $2f_{jD}(0)$.

Finally $q(C)\ge q_-\bigl(\frac{\overline b_*}{\sqrt{1-\overline b_*^2}}\bigr)$ for every upper bound $\overline b_*$ of $b$, by Lemma~\ref{X:lem:clip} for the list $D/r$.

\subsection*{The program}

\begin{proof}[End of the proof of Proposition~\ref{X:prop:hybridone}]
The program \texttt{ic.cpp} reads the file \texttt{c\_2049\_all.txt}. The first line contains the size $2049$, the numbers $0.22$ and $0.69$ and the limits $0.235$, $2.6$ and $0.987$ for the modes. Then there are four trees. The first one divides $0\le t\le0.235$ (mode $0$). The next two divide $0.235\le t\le2.6$ for $b\le0.1$ and for $0.1\le b\le0.2$ (mode $1$). The last one divides $0.2\le b\le0.987$, $0\le u\le2.4$ (mode $2$), where parts with $t$ outside $[0.235,2.6]$ are ignored. For each end interval or rectangle the file contains $\lambda$ for each shift and the coefficients of a function $\Psi$ of the form~\eqref{W3:eq:majorant} with $\kappa_0=0$ in the ranges~\eqref{W3:eq:ranges}. In the modes $0$ and $1$ it belongs to the list $C$ with members at most $\min(t,1)$, respectively at most $0.1$ or $0.2$. In mode $2$ it belongs to $D/r$ with members at most $\frac br$. The numbers $\mathsf g(\lambda)$ are enclosed by a power series.

Let $\Phi$ be the sum of the bounds for the terms of~\eqref{X:eq:hybtarget}, as a function of the argument $w=x$ or $w=y/r$. The program proves $\Phi\le\Psi$ for $0\le w\le20$ with~\eqref{W3:eq:chord}, by bisection of boxes and with the arithmetic described in Section~\ref{sec:programs}. It uses $70$ intervals and rectangles and $187\,298$ boxes, and it ends with \texttt{ALL PASS}. All error bounds decrease in $n$. So the program uses them only for $n=2049$.

Let $w\ge20$. For $n=2049$ we have $\frac{\sqrt n}m(\lambda+\mathsf g_+(\lambda))<0.02211\cdot3.02<0.067$ for $0\le\lambda\le3$. The program asserts on every box that the constants that multiply this number are at most $20$ (in mode~$0$ at most $10$) and the coefficients of $\frac wm$ at most $40$, and in mode~$0$ that the slopes are at most $1$. In mode $1$ and mode $2$ the rows other than those of $t$ and $b$ therefore cost at most $1.4+0.02w$. In mode $2$ the rows of $t$ and $b$ have denominators of at least $0.198$, and $z<t\le2.6$, $|t-y|<b$ and $r\le1$. Together they cost at most $\frac3{2m}\bigl(1+\frac{11+0.44\,w^2}{0.198}\bigr)<0.05+0.002w^2$. In mode $0$ the error is at most $0.7+w$. The other terms are at most $0.31\cdot1.415\,w+0.69\,(0.78\cdot2+0.22)$. So $\Phi\le3+1.5w+0.002w^2$. On the other hand $\Psi(w)\ge-0.35w^2-w-18+10^{-5}(w^6-15)$. At $w=20$ the first number is less than $34$ and the second one is greater than $460$. After division by $w^2$ the first one decreases and the second one increases. So $\Phi\le\Psi$ also for $w\ge20$, and the mean of $\Phi$ is at most $0$.
\end{proof}

\section{Inactive lists of at least \texorpdfstring{$2049$}{2049} magnitudes}\label{X:sec:inactive}

In this section we prove Proposition~\ref{X:prop:hybridtwo}. Let $B$ be a generic list of $n\ge2049$ magnitudes, $m=n-1\ge2048$, with
\begin{equation}\label{X:eq:inhyp}
 L(B)\le\tau\,q(B),\quad\tau=0.22,\qquad\text{and}\qquad s=\frac{\norm D}b\ge\frac18 .
\end{equation}
We use the notation~\eqref{X:eq:shape} with $\norm C=1$, so $s=r/b$. Nothing else is assumed about $B$. In particular $B$ need not be a counterexample, and Theorem~\ref{WE:thmE} is not used.

\subsection*{The shape}

\emph{Let $b\ge0.89$.} Then $s^2=\frac1{b^2}-1\le\frac1{0.89^2}-1<0.52^2\ck$. With~\eqref{X:eq:inhyp} we have $\frac18\le s\le0.52$, and Proposition~\ref{X:prop:outer}(a) gives $\Theta(B)\le1$.

\emph{Let $b\le0.89$ and $t\ge2.2$.} Then $s^2\ge\frac1{0.89^2}-1>\frac14\ck$, and Proposition~\ref{X:prop:outer}(b) gives $\Theta(B)\le1$.

\emph{Let $t\le0.45$.} This is impossible. By Lemma~\ref{lem:rho} $\rho(B)\le\frac12$, and by Lemma~\ref{X:lem:clip} $q(B)\ge1-0.70711\cdot0.45$. By~\eqref{X:eq:inhyp} $\rho(B)=q(B)-L(B)\ge0.78\,q(B)\ge0.78\,(1-0.70711\cdot0.45)>\frac12\ck$. This is a contradiction.

So from now on
\begin{equation}\label{X:eq:inbox}
 0.45\le t\le2.2,\qquad0<b\le0.89 .
\end{equation}

\subsection*{The error}

Let $h_0$ and $c_0$ be the functions~\eqref{W3:eq:hc}, that is, $h_0(t)=1+\frac{2.273}t+0.44\,t$ and $c_0(t)=\frac1t\bigl(2+0.44\,(2t+2+\frac{25}{24}(t+1)^2)\bigr)$.

\begin{lemma}[Error]\label{X:lem:inerror}
Let $n\ge2049$ and $0.45\le t\le2.2$. Let $\varsigma_b=0.56$ if $b\ge0.82$, and $\varsigma_b=0.801$ otherwise.\\
\textup{(a)} If $b\le0.15$, then $e(B)\le E$ with
\begin{equation}\label{X:eq:inEa}
 E=\frac{0.801\,h_0(t)+\min(2.55,\,2+0.64\,t^2)}{45}+\frac{1.001\,c_0(t)}{45^2} .
\end{equation}
\textup{(b)} If $b\ge b_-$ for a number $b_-\ge0.15$, then $e(B)\le E$ with
\begin{equation}\label{X:eq:inEb}
 E=\frac{\varsigma_b\,h_0(t)}{45}+\frac{1.001}{45^2}\Bigl(c_0(t)+1+\frac{2\min(1,t)+2.713+t}{b_--t/2048}\Bigr).
\end{equation}
In both cases $E<0.2$.
\end{lemma}

\begin{proof}
We have $\sqrt n>45$, $\frac1m\le\frac1{2048}<\frac{1.001}{45^2}$ and $\frac{\sqrt n}m=\frac nm\cdot\frac1{\sqrt n}\le\frac{2049}{2048}\cdot\frac1{45}$, since $45^2=2025$.

\emph{The rows in $C$.} For $i\in C$ let $I_i=\PP(|T_i|<a_i)$. By Lemma~\ref{W3:lem:rows} these rows contribute at most $\frac1m\bigl(h_0(t)\sum_{i\in C}I_i+c_0(t)\bigr)$ to $e(B)$, and $\sum_{i\in C}I_i\le0.8\sqrt n$. Since $0.8\cdot\frac{2049}{2048}<0.801\ck$, this is at most $\frac{0.801\,h_0}{45}+\frac{1.001\,c_0}{45^2}$.

\emph{The case $b\ge0.82$.} We show $\frac1m\sum_{i\in C}I_i\le\frac{0.56}{45}$. In the row of $b$ let $\eps_t=+1$. The row is pivotal only if $S_D<b-t<0$, and this has a probability of at most $\frac12$. So $I_b\le\frac12$. For $i\in D$ we have $I_i=\frac12(I_i^u+I_i^v)$ with the numbers of Lemma~\ref{X:lem:weak}, because each shift has probability $\frac12$. By~\eqref{X:eq:weaksum} $\sum_{i\in D}I_i^u\le\EE|\Sigma|$, where $\Sigma$ is the sum of $n-2$ fair signs. If we add two independent signs, the mean of the absolute value does not become smaller. So $\EE|\Sigma|\le0.8\sqrt n$ by the proof of Lemma~\ref{lem:sumI}. For the shift $v\ge2b$ the Cauchy--Schwarz inequality and Lemma~\ref{WE:lem:shift} for the list $D$ give
\[
 \sum_{i\in D}I_i^v\le\sqrt n\cdot2\exp\Bigl(-\frac{v^2}{4r^2}\Bigr)\le2\sqrt n\,\exp\Bigl(-\frac{b^2}{1-b^2}\Bigr)\le2\sqrt n\,\exp\Bigl(-\frac{0.82^2}{1-0.82^2}\Bigr).
\]
So
\[
 \frac1{\sqrt n}\sum_{i\in C}I_i\le\frac1{90}+0.4+\exp\Bigl(-\frac{0.82^2}{1-0.82^2}\Bigr)<0.559,\qquad0.559\cdot\frac{2049}{2048}<0.56\ck .
\]

\emph{The row of $t$ for $b\le0.15$.} By Lemma~\ref{W3:lem:rows} it contributes at most $\min(2.55,\,2+0.64\,t^2)/\sqrt n$. This proves~(a).

\emph{The row of $t$ for $b\ge b_-$.} The row is the list $C$ with signs. By symmetry let $\eps_b=+1$. We use Lemma~\ref{X:lem:insert} with $A=b$. Here $T_0=S_D$ and $d_0=r>0$, and by Lemma~\ref{X:lem:range} we may take $c=\frac{11}7$. The list $D$ has $m-1\ge78$ members. So by~\eqref{X:eq:hinge} $2h_z=0.436\,r+0.31\,S_D^2/r$, and for every value of $T=T_t$
\[
 m\Delta_t\le1+\frac1b\Bigl(|T|+\Bigl(\frac{11}7+0.436\Bigr)r+0.31\,\frac{S_D^2}r\Bigr).
\]
The row is pivotal for $|T|<t$. We have $\EE[|T|;|T|<t]\le\min(1,t)$, $\EE S_D^2=r^2$ and $r\le1$. So the row contributes at most $\frac1m\bigl(1+\frac1b(\min(1,t)+2.318)\bigr)$. This is at most $\frac1m$ times the sum of $1$ and the quotient in~\eqref{X:eq:inEb}, because $0<b_--\frac t{2048}\le b$. This proves~(b). (The program uses the larger number in~\eqref{X:eq:inEb}. It is the one that the proof of Lemma~\ref{W3:lem:rows} gives if $0.15$ is replaced by $b_-$.)

\emph{The size of $E$.} The functions $h_0$ and $c_0$ are convex. With their values at $t=0.45$ and $t=2.2$ we get $h_0\le6.25$ and $c_0\le9.5$. The quotient in~\eqref{X:eq:inEb} increases in $t$ and decreases in $b_-$, so it is at most $46.5$. Hence in both cases $E$ is at most $\frac{0.801\cdot6.25+2.55}{45}+\frac{1.001\cdot57}{45^2}<0.2$. (The term $2.55$ occurs only in~(a), and $47.5=1+46.5$ in $57=9.5+47.5$ occurs only in~(b).)
\end{proof}

\subsection*{The comparison}

For $z\ge0$ and $\nu=\frac t{\norm B}$ let
\begin{equation}\label{X:eq:inG}
 \underline G(z)=\begin{cases}\max\bigl(1-2\,\overline p(z/\norm B),\ \mathcal N(z/\norm B)-0.09\,\nu^2\bigr)&(\nu\le\frac25),\\1-2\,\overline p(z/\norm B)&(\nu>\frac25),\end{cases}
\end{equation}
with the function $\overline p$ of~\eqref{W3:eq:pbar}. By Lemma~\ref{W3:lem:tail} and Proposition~\ref{prop:normal}, both for the list $B/\norm B$ whose largest member is $\nu$, we have $0\le\underline G(z)\le G_B(z)$. For $x\ge0$ put
\begin{equation}\label{X:eq:inlR}
 \underline\ell(x)=\underline G\bigl((x-t)^+\bigr),\qquad\overline\rho(x)=1-\tfrac12\bigl[\underline G(|x-t|)+\underline G(x+t)\bigr].
\end{equation}
By~\eqref{eq:Lcond} $L(B)=\EE\,G_B((|S_C|-t)^+)$. Given $|S_C|=x$, the number $|S_B|$ is $x+t$ or $|x-t|$ with probability $\frac12$ each, and $\rho(B)=1-\EE G_B(|S_B|)$. So
\[
 \EE\,\underline\ell(|S_C|)\le L(B),\qquad\EE\,\overline\rho(|S_C|)\ge\rho(B).
\]
Let $\overline q(t)$ be the function of Lemma~\ref{X:lem:clip} and $q_-(t)$ that of the proof of Lemma~\ref{X:lem:start}. So $q_-(t)\le q(B)\le\overline q(t)$. (The two bounds in $q_-$ do not need $t\le1$.) By~\eqref{X:eq:inhyp}
\begin{equation}\label{X:eq:intests}
\begin{aligned}
 \EE\bigl[\tau\,\overline q(t)-\underline\ell(|S_C|)\bigr]&\ge\tau q(B)-L(B)\ge0,\\
 \EE\bigl[\overline\rho(|S_C|)-(1-\tau)\,q_-(t)\bigr]&\ge\rho(B)-(1-\tau)\,q(B)=\tau q(B)-L(B)\ge0 .
\end{aligned}
\end{equation}
This is the only place where $L(B)\le\tau q(B)$ is used after~\eqref{X:eq:inbox}. For $\eta,\xi\ge0$ and a function $\overline F$ with $F(B)\le\EE\overline F$ let
\begin{equation}\label{X:eq:inPhi}
 \Phi=\overline F-1+E+\eta\,\bigl(\tau\,\overline q(t)-\underline\ell\bigr)+\xi\,\bigl(\overline\rho-(1-\tau)\,q_-(t)\bigr).
\end{equation}
Since $\Theta(B)-1=F(B)-1+e(B)$, Lemma~\ref{X:lem:inerror} and~\eqref{X:eq:intests} give $\Theta(B)-1\le\EE\Phi$. The error $E$ is a term of $\Phi$. So $\EE\Phi\le0$ gives $\Theta(B)\le1$ and not only an approximate inequality.

The functions $\overline F$ are those of Section~\ref{X:sec:hybrid}. We use two versions.

\emph{One label.} Let $b\le0.35$. The variable is $x=|S_C|$, and
\[
 \overline F(x)=\min\bigl(K_tt,\ 1-2\,\mathsf p(x)\bigr)\quad(x<t),\qquad\overline F(x)=K_tx\quad(x>t),
\]
where $\mathsf p(x)$ is bounded from below as in Section~\ref{X:sec:hybrid}. If $b\le0.15$, we use~\eqref{X:eq:inEa}. If $0.15\le b\le0.35$, we use~\eqref{X:eq:inEb} with $b_-=0.15$.

\emph{Two labels.} Let $0.35\le b\le0.89$. The variable is $x=y/r$ with $y=|S_D|$. Given $y$, the number $|S_C|$ is $|y-b|$ or $y+b$ with probability $\frac12$ each. So $\underline\ell$ and $\overline\rho$ are replaced by the means of their values at these two numbers. The function $\overline F$ is $R(y)$ of~\eqref{eq:H} with the upper bounds of Section~\ref{X:sec:hybrid} for $G_{bD}$, $G_{tD}$ and $2\kappa=\mathfrak f_0$. For $E$ we use~\eqref{X:eq:inEb}, where $b_-$ is a lower bound for $b$ on the box.

\subsection*{The program}

\begin{proof}[End of the proof of Proposition~\ref{X:prop:hybridtwo}]
The program \texttt{star6check.cpp} reads the file \texttt{star6\_data.txt}. This file contains seven binary trees with the numbers $0$ to $6$. Here we need the trees $3$, $4$ and $6$, which are marked as \emph{inactive} in the program.
\begin{equation}\label{X:eq:intrees}
\begin{array}{@{}cclcrr@{}}
\toprule
\text{tree}&\text{version}&\text{parameters}&\beta&\text{cells}&\text{boxes}\\
\midrule
3&\text{one label}&0.45\le t\le2.2,\ b\le0.15&0.15&15&14\,093\\
4&\text{one label}&0.45\le t\le2.2,\ 0.15\le b\le0.35&\min(t,0.35)&13&9\,455\\
6&\text{two labels}&0.35\le b\le0.89,\ 0\le u\le1.85&b/r&69&547\,455\\
\bottomrule
\end{array}
\end{equation}
The trees $3$ and $4$ divide the interval for $t$, the tree $6$ divides the rectangle for $(b,u)$, always by bisection. Both halves contain the common edge. In the tree $6$ we have $t=b+u$. Parts with $t$ outside $[0.45,2.2]$ are ignored, and otherwise the interval for $t$ is cut to $[0.45,2.2]$. The three trees cover~\eqref{X:eq:inbox}: if $b\ge0.35$ and $t\le2.2$, then $u=t-b\le1.85$. The common values $b=0.15$ and $b=0.35$ belong to both neighbours, and two almost equal largest magnitudes ($u$ near $0$) are contained in the tree~$6$ if $b\ge0.35$ and in the trees $3$ and $4$ otherwise.

For each end interval or rectangle (\emph{cell}) the file contains the numbers $\eta,\xi\in[0,8]$ and the coefficients of a function $\Psi$ of the form~\eqref{W3:eq:majorant} with $\kappa_0=0$. The program checks~\eqref{W3:eq:ranges}. The function belongs to the list $E=C$ for one label and to $E=D/r$ for two labels. The table gives the bound $\beta$ for the members of $E$. The program takes it at the right end of the cell, raises it to $0.05$ if it is smaller, and computes the $b_i$ with~\eqref{W3:eq:cos1} and~\eqref{W3:eq:cos2}. By Lemma~\ref{W3:lem:cos} $\EE\Psi(|S_E|)\le0$.

\step{Boxes} For each cell the program starts with the box cell times $[0,20]$ for $x$. On a box it bounds $\Phi$ from above with intervals. If the box meets several of the cases $x<t$, $x>t$, respectively $y<u$, $u<y<v$, $y>v$, it takes the largest of their bounds. It uses $\varsigma_b=0.56$ only if $b\ge0.82$ on the whole box, $\kappa=0.691$ only if $3b^2\le1$, respectively $3t^2\le1$, on the whole box, and $\mathcal N$ in~\eqref{X:eq:inG} only if $\nu\le\frac25$ on the whole box. It bounds $\Psi$ from below with~\eqref{W3:eq:chord}. If the upper bound for $\Phi$ minus the lower bound for $\Psi$ is not at most $0$, the box is bisected and both halves are kept. The program stops with an error if a box becomes too small or if a cell needs more than $5\cdot10^6$ boxes. It also checks that the file has been read to its end.

\step{Arithmetic} The arithmetic is that of Section~\ref{sec:programs}, with integer ends in units of $10^{-8}$ and outward rounding. The bounds for $e^{-z}$, $\overline p$, the square roots and the cosines are those described there, and the tables for $\mathcal N$ are those described in Section~\ref{X:sec:active}. An upper bound for $\mathcal N$ is read at the next table point to the right, a lower bound at the next one to the left.

\step{Result} The program ends with \texttt{PASS}. The three trees have $97$ cells and $571\,003$ boxes, where boxes that were divided are counted, too. (All seven trees have $148$ cells and $1\,246\,106$ boxes. The trees $0$, $1$, $2$ and $5$ belong to another proof of Proposition~\ref{X:prop:hybridone}, which we do not use.) So $\Phi\le\Psi$ for $0\le x\le20$ and all parameters~\eqref{X:eq:inbox}. The daggers of this section are checked in \texttt{star6.py} (function \texttt{parameters}) and \texttt{starouter.py}.

\step{Large $x$} Let $x\ge20$. In both versions $\overline F(x)-1\le1.415\,x$, because $K_t\le1.41422$ for one label, and $R(y)\le1+\mathfrak f_0y$ and $\mathfrak f_0r\le1.41422$ for two labels. By Lemma~\ref{X:lem:inerror} $E<0.2$. The numbers $\overline q$, $\underline\ell$, $\overline\rho$ and $q_-(t)$ are in $[0,1]$, and $\eta,\xi\le8$. So
\[
 \Phi(x)\le1.415\,x+0.2+8\cdot0.22+8<10+1.5\,x .
\]
On the other hand~\eqref{W3:eq:ranges} gives $\Psi(x)\ge-0.35\,x^2-x-18+10^{-5}(x^6-15)$. At $x=20$ the first number is $40$, and the second one is greater than $460$. After division by $x^2$ the first one decreases and the second one increases. So $\Phi\le\Psi$ also for $x\ge20$.

Together $\EE\Phi\le\EE\Psi\le0$, and so $\Theta(B)\le1$.
\end{proof}

%------------------------------------------------------------------ FINITE PROCEDURE
\Appendices

\section{What a finite computation would have to do}\label{sec:finite}

A first counterexample to K has at most $\Mlast$ kicks. K implies the Chad conjecture; this does not reduce the Chad conjecture to finitely many degrees. So, to decide Conjecture~\ref{conj:K}, it remains to decide it for the sizes $2\le M\le\Mlast$ (Theorem~\ref{thm:main}). With the results reported in Section~\ref{sec:intro}, the sizes from $11$ to $\Mlast$ remain. We describe a finite procedure for one size $M\ge2$. We have not carried it out for any size.

\step{Cells} For given order and signs, the positions at the times $1,\dots,M$ and the final velocity are linear forms $\sum_iz_ia_i$ in the magnitudes, with integers $z_i$ that are not all $0$ and satisfy $|z_i|\le M$. Remove the hyperplanes $\sum_iz_ia_i=0$ for all $z\in\{-M,\dots,M\}^M$, $z\ne0$, from the set of all $(a_1,\dots,a_M)$ with $a_i>0$. What is left consists of finitely many open convex cones, the \emph{cells}. In a cell the signs of all these forms are constant. The number of passages is the number of sign changes in the sequence of the positions and the final velocity (Section~\ref{sec:deletion}). So it is constant in the cell for each order and all signs, and hence $\nu$ is constant in each cell.

\step{One point in each cell} A cell is given by the signs of the forms. For a given choice of signs $\sigma_z=\pm1$ maximize the number $t$ under the conditions
\[
 \sigma_z\sum_iz_ia_i\ge t\quad(z\ne0),\qquad a_i\ge t\quad(1\le i\le M),\qquad\sum_ia_i=1 .
\]
This is a linear program with rational data. The cell is not empty if and only if the maximum is positive, and then the program has a rational solution in the cell. At this point $\nu$ is the average of $2^MM!$ integers, one for each choice of order and signs. Compare it with the rational number $\frac12(H_M-1)$.

\step{The hyperplanes need no check} Every list on one of the hyperplanes is a limit of points of one cell, because there are only finitely many cells. Since $\nu$ is lower semicontinuous (Section~\ref{sec:deletion}), its value at the limit is at most its value in the cell. So Conjecture~\ref{conj:K} holds for the size $M$ if and only if it holds at the chosen point of each cell.

If the sizes are treated in increasing order and no counterexample has been found among smaller lists, one can also compute $\Theta$ in place of $\nu$. By~\eqref{eq:recursion} only cells with $\Theta>1$ can contain a counterexample. (The chosen point is rational, and so it is not generic in the sense of Section~\ref{sec:deletion}. But the conditions in~\eqref{eq:Theta} depend only on the signs of forms $\sum_iz_ia_i$ with integers $z_i$ that are not all $0$ and satisfy $|z_i|\le M$. So $\Theta$, like $\nu$, is constant in each cell, and each cell contains generic lists.)

\step{Why this is out of reach} There are $N=\frac12\bigl((2M+1)^M-1\bigr)$ pairs $\pm z$. Up to multiples a cell is a region of an arrangement of at most $N$ hyperplanes in a space of dimension $M-1$. So there are at most $\sum_{j=0}^{M-1}\binom Nj$ cells. For $M=8$, a size now covered by a separate computation, this bound is greater than $10^{63}$. It is crude, and the true number is smaller. But also the average at a single point has $2^MM!$ terms, which is more than $10^{32}$ for $M=25$. Under the reduction proved here, the remaining sizes go up to $\Mlast$. There may be much better procedures. We do not know one that comes near this range. So the problem is finite in principle, but not in practice.

%------------------------------------------------------------------ PROGRAMS
\section{The programs}\label{sec:programs}

All programs were written by AI systems, and no human has checked them. All inequalities are proved with integers and fractions, and no random numbers are used. Floating point numbers occur at one place in the checks: \texttt{ic.cpp} uses them to choose between pairs $(\mathsf c',\mathsf c'')$ in~\eqref{X:eq:hybdiffuse} that are all valid. (Some programs also print rounded decimal numbers.) The files are in the folder \texttt{anc/programs} that belongs to this text. They need Python with its standard library and a C++17 compiler \texttt{c++} with $128$-bit integers. One has to trust the compiler, the Python interpreter and the processor.

\subsection*{How the programs work}

\step{Boxes} Most of the computations prove an inequality $\Phi\le\Psi$ between two explicit functions. The programs work with boxes, which are products of closed intervals, for the parameters of the shape and for $x$. For a box a program computes an upper bound of $\Phi-\Psi$ that holds on the whole box. If this bound is at most $0$, the box is done. Otherwise the box is bisected, and both closed halves are treated in the same way. A program ends with \texttt{PASS} only if no box is left. If a box that is not done becomes too small, or if there are too many boxes, it stops with an error. So the output \texttt{PASS} proves the inequality for all real points of the starting box. The shape of a given list does not depend on the signs, and it lies in one of the closed starting boxes. This fixes the coefficients of $\Psi$, and we may insert the random value of $x$ and take the mean. The numbers of boxes in this text include the boxes that were divided.

\step{Data files} The files with the ending \texttt{\_data.txt} and the file \texttt{c\_2049\_all.txt} contain binary trees, which divide the range of the shapes by bisection, and for each end interval or end rectangle the coefficients of a function $\Psi$ and some other parameters. They are only proposals. The programs check that the pieces cover the whole range and that the inequality holds on each piece. How they were found is not part of the proof.

\step{Arithmetic} An interval has integer endpoints in units of $10^{-8}$. Products and quotients are formed with $128$-bit integers and rounded outwards, and all endpoints are checked to be less than $2^{56}$ in absolute value. Square roots are integer square roots, and the result is checked by squaring. The square root of an interval is enclosed between the integer square root at the left end and the integer square root at the right end plus one unit. The cosine of an interval is bounded as follows. Take the absolute value of its midpoint and halve it until it is in $[0,1]$, use the power series up to the term of degree ten, where the factor $1-\frac{z^2}{11\cdot12}+\cdots$ of the last term is replaced by the interval $[0.99,1]$, and go back with $\cos2z=2\cos^2z-1$. This encloses the cosine of the midpoint. Extend the result at both ends by half the length of the given interval, since $|\cos'|\le1$, and intersect it with $[-1,1]$. This arithmetic is in the file \texttt{interval.hpp}.

\step{Comparison functions} For the numbers $b_i$ in~\eqref{W3:eq:majorant} and for the bounds of Section~\ref{W3:sec:compare} the programs use the following.
\begin{itemize}\setlength\itemsep{1pt}
\item $e^{-z}\le(1+\frac z{256}+\frac12(\frac z{256})^2)^{-256}$ for $z\ge0$.
\item The function $\overline p$ of~\eqref{W3:eq:pbar} is evaluated at the left end of the interval for the argument. This is allowed because $\PP(Z_E>y)$ does not increase in $y$.
\item In~\eqref{W3:eq:cos1} the number $\sqrt{1-l\beta^2}$ may be replaced by a larger number that is at most $\beta$, since this makes the cosine smaller.
\item The bound $\beta$ for the members of $E$ is taken at the end of the interval where it is largest, and it is raised to $0.05$ if it is smaller.
\end{itemize}

\subsection*{What each program proves}

The following statements, and nothing else in the proof, rest on programs. The name before the colon is the name of the check in the command below. It is followed by the file that has to be run. Numbers in the names of files have no meaning.
\begin{itemize}\setlength\itemsep{2pt}
\item \texttt{fourier}: \texttt{fourier.py} (fractions). The Bernstein coefficients in the proof of Lemma~\ref{lem:charfct} are nonnegative. The daggered comparisons in Section~\ref{sec:uniform}, except the one for~\eqref{eq:N1}, and in Section~\ref{sec:two} hold: the constants in the proof of Ball's theorem, and the numbers $0.131648$ and $0.076681$ in Proposition~\ref{prop:normal}. The number $\pi$ is enclosed by the series for $16\arctan\frac15-4\arctan\frac1{239}$.
\item \texttt{permutation}: \texttt{permutation\_bound.py} (fractions). The induction step in the proof of Theorem~\ref{thm:conc}: inequality~\eqref{eq:impossible} is false for all $m>c_2$ and all $p\in[c_2,m]$. For $m\ge4096$ this uses $\frac1{3\sqrt3}<0.192451$ and the values of the bounds~\eqref{eq:rhobound} at $m=4096$. The bounds themselves are proved by hand. The constants in Case~1 of the proof suffice. In the program the letters \texttt{C}, \texttt{B}, \texttt{c}, \texttt{z}, \texttt{r} stand for $c_1$, $c_2$, $\theta$, $\zeta$, $\varrho$.
\item \texttt{scalars}: three functions of \texttt{reduction\_scalars.py} (fractions), which imports \texttt{check\_clev.py} and \texttt{lev\_diffuse.py}. The first comparison in \texttt{deficit} is the one for~\eqref{eq:N1}. The function \texttt{grid} checks the constant $1.7$ in Lemma~\ref{lem:range}. The function \texttt{continuous} checks the comparisons in the proof of Lemma~\ref{W3:lem:169}.
\item \texttt{ranks}: the functions \texttt{kernel}, \texttt{diffuse} and \texttt{pricing} of \texttt{grid3.py} (integers and fractions). The daggered comparisons in Parts~III and~V, except those listed above. The recursion in the proof of Proposition~\ref{W3:smallrow}.
\item \texttt{triangles}: \texttt{triangles.py} (integers). Inequality~\eqref{WE:eq:ST} for $1.9\le R<80$, and the comparison for $R\ge80$. There are $3\,202\,290$ pairs.
\item \texttt{pair}: \texttt{check\_pair3.py}, which runs three programs. \texttt{pair3.py} (fractions) imports \texttt{lev\_diffuse.py}. It checks the daggered comparisons of Sections~\ref{WE:sec:tools} and~\ref{WE:sec:loss} to~\ref{WE:sec:two}. For $e^x$ with $x>0$ it uses partial sums of the power series, which are lower bounds. \texttt{pair3check.cpp} (integers) proves Lemma~\ref{WE:lem:finite}, with $9324$ comparisons. \texttt{rhocheck.cpp} with \texttt{rho\_data.txt} (intervals) proves $\Phi\le\Psi$ in the proof of Proposition~\ref{WE:rho}, with $17$ intervals and $36\,979$ boxes.
\item \texttt{rows}: \texttt{check\_prices11.py}. The daggered comparisons of Parts~VI and~VII, except those named below. Lemma~\ref{X:lem:schedule}. Lemma~\ref{X:lem:binom} for all $m$ from $196$ to $2047$. \texttt{density8.cpp} and \texttt{density11.cpp} (intervals): Lemma~\ref{X:lem:density} and~\eqref{X:eq:qtriangle}. The function \texttt{scalar\_flow} of \texttt{check\_fl7.py}: the bound for $|\sin x|$ on $[3.5,4.6]$ in the proof of Lemma~\ref{X:lem:sinc}, and two integrals in the proof of Lemma~\ref{X:lem:flow}. The function \texttt{scalars} of the same file: the first bound in~\eqref{X:eq:N7}. \texttt{row9.cpp} (intervals and integers): Proposition~\ref{X:prop:fourier}, $39$ runs. The driver imports \texttt{check\_active9.py}, \texttt{check\_pivot8.py}, \texttt{check\_hinge9.py}, \texttt{check\_fl7.py}, \texttt{path5.py} and \texttt{grid3.py}.
\item \texttt{active}: \texttt{check\_track11.py} with \texttt{track11.cpp} and \texttt{track11\_data.txt} (intervals). Proposition~\ref{X:prop:active}. There are $24$ trees, $968$ outer rectangles and $3\,811\,746$ boxes.
\item \texttt{last}: \texttt{check\_cut16.py}. The bounds~\eqref{X:eq:tauvalue} for $\tau_{1336}$. \texttt{ratio16.cpp} with \texttt{ratio16\_data.txt} (intervals): Lemma~\ref{X:lem:ratio}, $1$ interval and $485$ boxes. \texttt{end16.cpp} with \texttt{end16\_data.txt} (intervals): Proposition~\ref{X:prop:last}, $232$ outer rectangles and $252\,588$ boxes. The driver checks some comparisons of numbers in Section~\ref{X:sec:last} and in the proof of Lemma~\ref{X:lem:ratio}. It also compares the two sources with \texttt{second.cpp} and \texttt{end11.cpp}, from which they were made by changing a few numbers. These two files prove nothing here.
\item \texttt{start}: \texttt{check\_path5.py}, which runs \texttt{path5.py} (fractions) and \texttt{path5check.cpp} with \texttt{path5\_data.txt} (intervals). The dagger in the proof of Lemma~\ref{X:lem:start} and the comparison there. This is the first of the $16$ trees, with $15$ intervals and $30\,063$ boxes. The other trees are not used.
\item \texttt{outer}: \texttt{starouter.py} (fractions). The daggers in the proof of Proposition~\ref{X:prop:outer}.
\item \texttt{long}: \texttt{scalars.py} (fractions) and \texttt{ic check < c\_2049\_all.txt}, where \texttt{ic} is the program \texttt{ic.cpp} (intervals), which includes \texttt{icgen.hpp}. Proposition~\ref{X:prop:hybridone}. There are $70$ intervals and rectangles and $187\,298$ boxes. Lemma~\ref{X:lem:nolarge} and the daggers of Section~\ref{X:sec:hybrid} are checked in \texttt{scalars.py}. The program \texttt{ic} has other modes, which search for coefficients with floating point numbers. They are not used.
\item \texttt{inactive}: Proposition~\ref{X:prop:hybridtwo}. The driver \texttt{check\_star6.py} runs \texttt{star6.py} (fractions) and the program \texttt{star6check.cpp} (intervals), which reads \texttt{star6\_data.txt}. The trees $3$, $4$ and $6$ are used, with $97$ intervals and rectangles and $571\,003$ boxes. The program checks all seven trees, with $148$ intervals and rectangles and $1\,246\,106$ boxes.
\end{itemize}
Some of the files also contain comparisons and functions for statements that are not in this text. Nothing here uses them, and the command below does not run all of them.

\step{The functions of \texttt{pair3.py}} The function \texttt{single} belongs to Sections~\ref{WE:sec:loss} and~\ref{WE:sec:one}, to the rows with equal signs in Lemma~\ref{WE:lem:start} and to the properties of $\phi_q$ in Lemma~\ref{WE:lem:gainq}. The function \texttt{coarse} belongs to Lemmas~\ref{WE:lem:walk} and~\ref{WE:lem:start}, Proposition~\ref{WE:prop:general} and Lemmas~\ref{WE:lem:rowc} to~\ref{WE:lem:cost}, \texttt{reflected} belongs to Lemmas~\ref{WE:lem:profile} and~\ref{WE:lem:secondloss} and Proposition~\ref{WE:prop:small}, and \texttt{large} belongs to the case $m\ge1536$. In the comparisons that contain $-2-2s$ from~\eqref{WE:eq:firstloss} the program has the larger number $3.2\,s$ in place of $2s$. So it checks a little more than we need. The second half of \texttt{large} contains comparisons for much longer lists. They are not used here.

\step{The certificate for long active lists} The file \texttt{c\_2049\_all.txt} contains the parameters $n\ge2049$, $\tau=0.22$, $\sigma=0.69$, the limits $0.235$, $2.6$ and $0.987$, and four trees. If \texttt{ic check} accepts it, the following is proved. For every generic list $B$ of $n\ge2049$ magnitudes with $t\le2.6$ and $b\le0.987$ the number~\eqref{X:eq:hybtarget} is at most $0$, whatever the sign of $L(B)-0.22\,q(B)$ is. At the start the program also checks the two comparisons that give $L(B)\le0.22\,q(B)$ for $t\ge2.6$ and for $b\ge0.987$. Together this is Proposition~\ref{X:prop:hybridone}.

\step{The trees for long inactive lists} The trees $3$, $4$ and $6$ of \texttt{star6\_data.txt} prove $\Phi\le\Psi$ for the function~\eqref{X:eq:inPhi}, for all $n\ge2049$ at once. They cover $0.45\le t\le2.2$, $b\le0.89$ and $0\le x\le20$. The other shapes are excluded in Section~\ref{X:sec:inactive} with \texttt{starouter.py}. In the trees the size $n$ occurs only in the error $E$ of Lemma~\ref{X:lem:inerror}, and there it has been replaced by its worst value.

\subsection*{How to run them}

The ancillary files contain the Python programs in the folder \texttt{anc/programs}. The C++ programs, the data files, \texttt{README.md} and \texttt{SHA256SUMS} are stored unchanged as text in the one file \texttt{anc/sources.json}. The command \texttt{python3 -B unpack.py} in the folder \texttt{anc} writes them into \texttt{anc/programs}. It has to be used once, before everything else. Then, in the folder \texttt{anc/programs}, the command
{\small
\begin{verbatim}
python3 -B run_all.py
\end{verbatim}
}
\noindent runs all checks, one after the other. It compiles the C++ programs with assertions switched on, and it stops with an error unless each check ends with \texttt{PASS}. The last output is \texttt{PASS}. One or several names of checks can be given as arguments, for example \texttt{python3 -B run\_all.py ranks pair}. On the computers of the readers the $39$ runs of \texttt{row9.cpp} took about four minutes and \texttt{track11.cpp} about $50$ seconds of processor time. For every other program at least one reader measured less than a minute. Some drivers stop if one step takes more than $900$ or $1050$ seconds of real time. On a busy computer this can happen although nothing is wrong. The drivers make temporary folders next to the folder \texttt{anc/programs} and remove them again. So it must be possible to write there. Only \texttt{run\_all.py} should be used. Some drivers, if they are started alone or with other options, look for files of the working texts that are not here.

The comments in the programs were written before this text. They cite numbers of sections and formulas of the working texts, not of this text. All files except \texttt{run\_all.py} and \texttt{README.md} are unchanged copies of files that belong to the working texts. The file \texttt{SHA256SUMS} contains the SHA-256 values of all files except itself and \texttt{README.md}. Its own value is
\begin{center}\scriptsize\texttt{2136ca796c5f93653b1a7bb9f661b635c1bd3d879a515d3283b2cd81f3747cc6}.\end{center}

\end{document}